\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\setlist[enumerate]{beginpenalty=10000}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,positioning,shapes.geometric,decorations.pathreplacing}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdftitle={Linear Projections Cannot Settle Busemann's (1949) Conjecture: Exact 2/3 Barrier on Hypercubes},pdfauthor={Dave Goel}]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}

\newcommand{\cM}{\mathcal{M}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}

\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\intr}{int}
\DeclareMathOperator{\proj}{proj}
\DeclareMathOperator{\len}{len}
\DeclareMathOperator{\vr}{vr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Herm}{Herm}
\DeclareMathOperator{\VertSet}{Vert}
\DeclareMathOperator{\clip}{clip}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\repart}{Re}

\title[Linear-Projection Barrier for Busemann's Conjecture]{Linear Projections Cannot Settle Busemann's (1949) Conjecture:\\ Exact $2/3$ Barrier on Hypercubes}
\author{Dave Goel}
\dedicatory{\upshape\footnotesize First version: December 9, 2026. This version: December 10, 2026.}

\begin{document}

\begin{abstract}
Busemann's convex extension conjecture (1949; Busemann--Petty Problem~10, 1956) asks whether the $k$-dimensional Busemann--Hausdorff area density of every $d$-dimensional normed space extends to a norm on $\Lambda^k\R^d$; settled for lines, two-planes, and hyperplanes, it remains open for $3 \le k \le d-2$. We prove that linear-projection calibrations fail on hypercubes in every intermediate dimension: on diagonal slices, the optimal projection ratio (where $1$ universally settles the conjecture) drops to $2/3$ at $k=3$ and decays to zero with $k$, while our John--Urysohn floor beats Kadets--Snobar exponentially. On Walsh-simplex circuits across codimensions, our quality floors beat Ball's baseline for $L_p$-subspaces ($p \in [1,2]$), $\ell_p^k$-balls, self-dual bodies, matrix balls (outside small real-symmetric exceptions), and coordinate sign-invariant constant-$1$ $s$-concave bodies (high dimensions for $s > 2$). In five dimensions, we prove Busemann's inequality for box and octahedron families on two irreducible circuits and open degeneracy neighborhoods; in all dimensions, we prove two-sided cubic-harmonic stability around $\ell_p$ balls near $p=2$.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

\subsection{Busemann's convex extension conjecture and main advance}\label{subsec:context}

This paper quantifies how far whole-body linear-projection calibrations can go toward Busemann's convex extension conjecture in the open range $3 \le k \le d-2$. On hypercubes $B_\infty^d$, we establish an exact projection ceiling that equals $\frac{2}{3}$ at $k=3$ and decays asymptotically as $\sqrt{6/(\pi(k+1))}$ for general $k \ge 3$ (starting on $B_\infty^5$ in $3 \le k \le d-2$), paired with an exponentially improved John--Urysohn projection floor beating the Kadets--Snobar bound (Theorem~\ref{thm:A}, Figures~\ref{fig:overview} and~\ref{fig:oct-rd}). On Walsh-simplex circuits across all codimensions, we prove affine-invariant quality-factor bounds improving Ball's baseline for $L_p$-subspaces ($p \in [1,2]$), $\ell_p^k$-balls ($p \in [2,\infty]$), self-dual bodies, classical matrix balls (outside small real-symmetric exceptions), and coordinate sign-invariant bodies with constant-$1$ $s$-concave norms (all $k \ge 3$ for $s \in (1,2]$, and $k \ge k_0(s)$ for $s > 2$; Theorem~\ref{thm:B}). In five dimensions, we prove Busemann's inequality analytically for multi-parameter coordinate-box and octahedron families on two irreducible circuits (Theorems~\ref{thm:C} and~\ref{thm:E}). We also establish five finite-thickness open degeneracy regimes for arbitrary three-dimensional convex bodies, together with self-contained two-sided degree-$3$ cubic-harmonic stability around $\ell_p$ balls near $p=2$ in all dimensions (Theorem~\ref{thm:D}). Busemann's conjecture (Conjecture~\ref{conj:busemann}) in full generality for $3 \le k \le d-2$ remains open.

\begin{figure}[t]
\centering
\resizebox{0.95\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    hdr/.style={font=\sffamily\bfseries\fontsize{8.7}{9.8}\selectfont, anchor=west},
    axlbl/.style={font=\sffamily\fontsize{7.7}{8.7}\selectfont},
    ticklbl/.style={font=\sffamily\fontsize{6.9}{7.8}\selectfont},
    subtag/.style={font=\sffamily\fontsize{7.1}{8.1}\selectfont, align=center},
    leg/.style={font=\sffamily\fontsize{7.3}{8.3}\selectfont},
    pmark/.style={rectangle, inner sep=1.7pt, fill=white, draw=green!45!black!65, line width=0.8pt},
    nmark/.style={circle, inner sep=1.85pt, fill=green!35!black, draw=white, line width=0.45pt},
    rmark/.style={diamond, inner sep=1.40pt, fill=red!72!black, draw=white, line width=0.45pt}
]
\def\H{2.76}
\def\Ytop{3.82}
\def\Ybot{0.00}

\node[hdr] at (0.0, \Ytop+\H+0.24) {BEFORE (1971--2026): Universal linear-projection ratio $\rho_{\mathrm{proj}}(K; E_0)$ ($k = 3,\dots,8$)};

\fill[black!7] (0.0, \Ytop) rectangle (14.0, \Ytop+\H);
\foreach \xx in {1.10, 3.46, 5.82, 8.18, 10.54, 12.90}{
  \draw[black!12, line width=0.35pt] (\xx, \Ytop) -- (\xx, \Ytop+\H);
}
\draw[black!22, line width=0.4pt, densely dotted] (0.0, \Ytop+1.200) -- (14.0, \Ytop+1.200);

\fill[green!38!black!22]
  (0.0, \Ytop) -- (0.0, \Ytop+1.360) -- (1.10, \Ytop+1.360) -- (3.46, \Ytop+1.118) --
  (5.82, \Ytop+0.901) -- (8.18, \Ytop+0.666) -- (10.54, \Ytop+0.417) --
  (12.90, \Ytop+0.155) -- (14.0, \Ytop+0.155) -- (14.0, \Ytop) -- cycle;

\draw[green!45!black!70, line width=1.2pt, dashed]
  (0.0, \Ytop+1.360) -- (1.10, \Ytop+1.360) -- (3.46, \Ytop+1.118) --
  (5.82, \Ytop+0.901) -- (8.18, \Ytop+0.666) -- (10.54, \Ytop+0.417) --
  (12.90, \Ytop+0.155) -- (14.0, \Ytop+0.155);

\foreach \xx/\yy in {1.10/1.360, 3.46/1.118, 5.82/0.901, 8.18/0.666, 10.54/0.417, 12.90/0.155}{
  \node[pmark] at (\xx, \Ytop+\yy) {};
}

\draw[black!80, line width=1.15pt, densely dashed] (0.0, \Ytop+\H) -- (14.0, \Ytop+\H);
\draw[black!55, line width=0.65pt] (0.0, \Ytop) rectangle (14.0, \Ytop+\H);

\node[font=\sffamily\bfseries\fontsize{6.9}{7.8}\selectfont, anchor=north east, fill=white, fill opacity=0.92, text opacity=1.0, draw=black!45, line width=0.4pt, rounded corners=1.4pt, inner sep=1.8pt] at (13.84, \Ytop+\H-0.12) {Target $= 1$ (proves Busemann's conjecture)};

\node[subtag, text=black!68] at (7.55, \Ytop+1.82) {\textbf{?}\ \ No explicit universal ceiling $< 1$ evaluated for $k \ge 3$ (qualitatively $< 1$ via non-$1$-complementedness)};
\node[font=\sffamily\fontsize{6.9}{7.8}\selectfont, text=green!35!black, fill=white, fill opacity=0.92, text opacity=1.0, draw=green!45!black!60, line width=0.45pt, rounded corners=1.5pt, inner sep=2.0pt] at (4.60, \Ytop+0.44) {Prior floor $k^{-k/2}$ (Kadets--Snobar 1971)};
\node[font=\sffamily\fontsize{6.7}{7.5}\selectfont, text=green!35!black, anchor=south] at (1.10, \Ytop+1.45) {$0.192$};

\foreach \yy/\lbl in {0.000/$10^{-4}$, 0.400/$10^{-3}$, 0.800/$10^{-2}$, 1.200/$0.1$, 1.604/$\frac{1}{3}$, 2.182/$\frac{2}{3}$, 2.760/$1$}{
  \draw[black!65, line width=0.5pt] (-0.10, \Ytop+\yy) -- (0.0, \Ytop+\yy);
  \node[ticklbl, anchor=east] at (-0.14, \Ytop+\yy) {\lbl};
}
\node[axlbl, rotate=90] at (-0.96, \Ytop+0.5*\H) {Projection ratio $\rho_{\mathrm{proj}}$};

\draw[-{Latex[length=3.1mm, width=2.3mm]}, line width=1.75pt, black!75] (7.00, \Ytop-0.08) -- (7.00, \Ybot+\H+0.60);
\node[font=\sffamily\bfseries\fontsize{8.2}{9.2}\selectfont, text=black!85, anchor=west] at (7.25, \Ytop-0.46) {Theorem~\ref{thm:A} (Theorems~\ref{thm:proj-barrier} \& \ref{thm:b5-two-thirds})};

\node[hdr] at (0.0, \Ybot+\H+0.24) {AFTER (This paper): Exact decaying ceiling $I_{k+1} \to 0$ on hypercubes + exponentially raised floor};

\fill[black!7] (0.0, \Ybot) rectangle (14.0, \Ybot+\H);
\foreach \xx in {1.10, 3.46, 5.82, 8.18, 10.54, 12.90}{
  \draw[black!12, line width=0.35pt] (\xx, \Ybot) -- (\xx, \Ybot+\H);
}
\draw[black!22, line width=0.4pt, densely dotted] (0.0, \Ybot+1.200) -- (14.0, \Ybot+1.200);

\fill[red!72!black!22]
  (0.0, \Ybot+\H) -- (14.0, \Ybot+\H) -- (14.0, \Ybot+1.812) -- (12.90, \Ybot+1.812) --
  (10.54, \Ybot+1.858) -- (8.18, \Ybot+1.912) -- (5.82, \Ybot+1.980) --
  (3.46, \Ybot+2.065) -- (1.10, \Ybot+2.182) -- (0.0, \Ybot+2.182) -- cycle;
\fill[pattern=north east lines, pattern color=red!72!black!55]
  (0.0, \Ybot+\H) -- (14.0, \Ybot+\H) -- (14.0, \Ybot+1.812) -- (12.90, \Ybot+1.812) --
  (10.54, \Ybot+1.858) -- (8.18, \Ybot+1.912) -- (5.82, \Ybot+1.980) --
  (3.46, \Ybot+2.065) -- (1.10, \Ybot+2.182) -- (0.0, \Ybot+2.182) -- cycle;
\draw[red!72!black, line width=1.65pt]
  (0.0, \Ybot+2.182) -- (1.10, \Ybot+2.182) -- (3.46, \Ybot+2.065) --
  (5.82, \Ybot+1.980) -- (8.18, \Ybot+1.912) -- (10.54, \Ybot+1.858) --
  (12.90, \Ybot+1.812) -- (14.0, \Ybot+1.812);
\foreach \xx/\yy in {1.10/2.182, 3.46/2.065, 5.82/1.980, 8.18/1.912, 10.54/1.858, 12.90/1.812}{
  \node[rmark] at (\xx, \Ybot+\yy) {};
}

\fill[green!38!black!22]
  (0.0, \Ybot) -- (0.0, \Ybot+1.360) -- (1.10, \Ybot+1.360) -- (3.46, \Ybot+1.118) --
  (5.82, \Ybot+0.901) -- (8.18, \Ybot+0.666) -- (10.54, \Ybot+0.417) --
  (12.90, \Ybot+0.155) -- (14.0, \Ybot+0.155) -- (14.0, \Ybot) -- cycle;

\fill[green!46!black!82]
  (0.0, \Ybot+1.601) -- (1.10, \Ybot+1.601) -- (3.46, \Ybot+1.235) --
  (5.82, \Ybot+1.054) -- (8.18, \Ybot+0.858) -- (10.54, \Ybot+0.648) --
  (12.90, \Ybot+0.426) -- (14.0, \Ybot+0.426) --
  (14.0, \Ybot+0.155) -- (12.90, \Ybot+0.155) -- (10.54, \Ybot+0.417) --
  (8.18, \Ybot+0.666) -- (5.82, \Ybot+0.901) -- (3.46, \Ybot+1.118) --
  (1.10, \Ybot+1.360) -- (0.0, \Ybot+1.360) -- cycle;

\draw[white!85!green, line width=0.9pt, dashed]
  (0.0, \Ybot+1.360) -- (1.10, \Ybot+1.360) -- (3.46, \Ybot+1.118) --
  (5.82, \Ybot+0.901) -- (8.18, \Ybot+0.666) -- (10.54, \Ybot+0.417) --
  (12.90, \Ybot+0.155) -- (14.0, \Ybot+0.155);
\foreach \xx/\yy in {1.10/1.360, 3.46/1.118, 5.82/0.901, 8.18/0.666, 10.54/0.417, 12.90/0.155}{
  \node[pmark] at (\xx, \Ybot+\yy) {};
}

\draw[green!28!black, line width=1.6pt]
  (0.0, \Ybot+1.601) -- (1.10, \Ybot+1.601) -- (3.46, \Ybot+1.235) --
  (5.82, \Ybot+1.054) -- (8.18, \Ybot+0.858) -- (10.54, \Ybot+0.648) --
  (12.90, \Ybot+0.426) -- (14.0, \Ybot+0.426);
\foreach \xx/\yy in {1.10/1.601, 3.46/1.235, 5.82/1.054, 8.18/0.858, 10.54/0.648, 12.90/0.426}{
  \node[nmark] at (\xx, \Ybot+\yy) {};
}

\draw[black!80, line width=1.15pt, densely dashed] (0.0, \Ybot+\H) -- (14.0, \Ybot+\H);
\draw[black!55, line width=0.65pt] (0.0, \Ybot) rectangle (14.0, \Ybot+\H);

\node[font=\sffamily\bfseries\fontsize{6.55}{7.4}\selectfont, text=red!65!black, fill=white, fill opacity=0.95, text opacity=1.0, draw=red!72!black, line width=0.65pt, rounded corners=1.8pt, inner sep=1.2pt] at (8.05, \Ybot+2.42) {Ruled out on $B_\infty^d$: $I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$ ($2/3 \to 0.453$)};
\node[font=\sffamily\bfseries\fontsize{6.3}{7.1}\selectfont, text=red!65!black, fill=white, fill opacity=0.93, text opacity=1.0, draw=red!72!black, line width=0.45pt, rounded corners=1.3pt, inner sep=1.3pt] at (12.90, \Ybot+2.09) {$0.453$};

\node[font=\sffamily\fontsize{6.8}{7.6}\selectfont, align=center, text=black!65] at (5.65, \Ybot+1.71) {\textbf{?}\ \ Remaining open gap (between raised floor and $I_{k+1}$)};

\node[font=\sffamily\bfseries\fontsize{6.5}{7.3}\selectfont, text=green!25!black, fill=white, fill opacity=0.94, text opacity=1.0, draw=green!35!black, line width=0.45pt, rounded corners=1.4pt, inner sep=1.5pt] at (1.60, \Ybot+1.90) {$0.331$ ($1.72\times$)};

\node[font=\sffamily\bfseries\fontsize{6.25}{7.0}\selectfont, anchor=east, text=green!25!black, fill=white, fill opacity=0.93, text opacity=1.0, draw=green!35!black, line width=0.45pt, rounded corners=1.4pt, inner sep=1.4pt] (jubox) at (13.84, \Ybot+1.39) {Raised John--Urysohn floor: $\sim e^{-1/4}(\pi/2)^{k/2}$ gain ($k=4\text{--}8$: $1.93\times \to 4.74\times$)};
\draw[green!30!black, line width=0.75pt, ->] (10.20, \Ybot+1.21) -- (10.20, \Ybot+0.73);
\node[font=\sffamily\bfseries\fontsize{6.5}{7.3}\selectfont, text=green!25!black, fill=white, fill opacity=0.94, text opacity=1.0, draw=green!35!black, line width=0.45pt, rounded corners=1.4pt, inner sep=1.4pt] (k8box) at (12.90, \Ybot+0.84) {$4.74\times$};
\draw[green!30!black, line width=0.6pt, ->] (k8box.south) -- (12.90, \Ybot+0.52);

\node[font=\sffamily\fontsize{6.5}{7.3}\selectfont, text=green!35!black, fill=white, fill opacity=0.90, text opacity=1.0, rounded corners=1.2pt, inner sep=1.3pt] at (2.80, \Ybot+0.34) {prior 1971 floor};

\foreach \yy/\lbl in {0.000/$10^{-4}$, 0.400/$10^{-3}$, 0.800/$10^{-2}$, 1.200/$0.1$, 1.604/$\frac{1}{3}$, 2.182/$\frac{2}{3}$, 2.760/$1$}{
  \draw[black!65, line width=0.5pt] (-0.10, \Ybot+\yy) -- (0.0, \Ybot+\yy);
  \node[ticklbl, anchor=east] at (-0.14, \Ybot+\yy) {\lbl};
}
\node[axlbl, rotate=90] at (-0.96, \Ybot+0.5*\H) {Projection ratio $\rho_{\mathrm{proj}}$};

\foreach \xx/\lbl in {1.10/$3$, 3.46/$4$, 5.82/$5$, 8.18/$6$, 10.54/$7$, 12.90/$8$}{
  \draw[black!65, line width=0.6pt] (\xx, \Ybot) -- (\xx, \Ybot-0.12);
  \node[ticklbl, anchor=north] at (\xx, \Ybot-0.14) {\lbl};
}
\node[axlbl] at (7.00, \Ybot-0.78) {Slice dimension $k$ \ (vertical axis: exact $\log_{10}$ on $[10^{-4}, 0.1]$, $C^1$-matched linear on $[0.1, 1]$)};

\fill[green!38!black!22] (0.00, -1.46) rectangle (0.46, -1.18);
\draw[green!45!black!70, line width=0.8pt, dashed] (0.00, -1.46) rectangle (0.46, -1.18);
\node[leg, anchor=west] at (0.56, -1.32) {Prior floor (1971)};

\fill[green!46!black!82] (3.45, -1.46) rectangle (3.91, -1.18);
\draw[green!28!black, line width=0.8pt] (3.45, -1.46) rectangle (3.91, -1.18);
\node[leg, anchor=west] at (4.01, -1.32) {Raised floor (Thm.~\ref{thm:proj-barrier})};

\fill[red!72!black!22] (7.65, -1.46) rectangle (8.11, -1.18);
\fill[pattern=north east lines, pattern color=red!72!black!55] (7.65, -1.46) rectangle (8.11, -1.18);
\draw[red!72!black, line width=0.8pt] (7.65, -1.46) rectangle (8.11, -1.18);
\node[leg, anchor=west] at (8.21, -1.32) {Ruled out: $> I_{k+1}$ (Thm.~\ref{thm:b5-two-thirds})};

\fill[black!7] (12.25, -1.46) rectangle (12.71, -1.18);
\draw[black!55, line width=0.6pt] (12.25, -1.46) rectangle (12.71, -1.18);
\node[leg, anchor=west] at (12.81, -1.32) {Open (?)};

\path (14.45, 0.0);
\end{tikzpicture}%
}
\vspace{-4pt}
\caption{Before-and-after status of the linear-projection ratio $\rho_{\mathrm{proj}}(K; E_0) :=\allowbreak \sup_{\Pi|_{E_0}=\mathrm{id}}\allowbreak \Vol_k(K \cap E_0)/\allowbreak\Vol_k(\Pi(K))$ (over linear projections $\Pi : \R^d \to E_0$) across slice dimensions $k = 3,\dots,8$; achieving $1$ universally would settle Busemann's conjecture, and the vertical axis uses exact $\log_{10}$ on $[10^{-4},0.1]$ matched $C^1$-smoothly to a linear scale on $[0.1,1]$. Top (Before): the Kadets--Snobar (1971) floor $k^{-k/2}$~\cite{KS71} ($0.192$ at $k=3$) gave the projection lower bound, while non-$1$-complementedness showed $\rho_{\mathrm{proj}} < 1$ qualitatively without an explicit universal ceiling for $k \ge 3$. Bottom (After, Theorem~\ref{thm:A}): Theorem~\ref{thm:b5-two-thirds} establishes the exact decaying ceiling $\rho_{\mathrm{proj}}(B_\infty^d; E_k^{\mathrm{diag}}) = I_{k+1} := \frac{1}{\pi}\int_{-\infty}^\infty (\frac{\sin s}{s})^{k+1}\,ds \sim \sqrt{6/(\pi(k+1))} \to 0$ on $E_k^{\mathrm{diag}} := \mathbf{1}_{k+1}^\perp \times \{0\}^{d-k-1}$ for every $k \ge 3$ and $d \ge k+1$ ($2/3$ at $k=3$, $0.453$ at $k=8$; red hatched band). Meanwhile, Theorem~\ref{thm:proj-barrier} raises the floor to $(k\mu_k)^{-k}$ with $\mu_k := \E_{S^{k-1}}[|\theta_1|]$ (dark green; a $1.54\times$ gain over $0.192$ at $k=3$, sharpened from $8/27 \approx 0.296$ to $\pi/(3\sqrt{10}) \approx 0.331$ [$1.72\times$], and reaching $4.74\times$ at $k=8$). See Remark~\ref{rem:convex-densities} for larger non-projection floors~\cite{Bal91,Bar98,Iva10,Bas25}, Figure~\ref{fig:oct-rd} for the $k=3$ octahedral geometry, and Figure~\ref{fig:fk-selfdual} for Walsh-simplex quality bounds.}\label{fig:overview}
\vspace{-4pt}
\end{figure}

Let $(\R^d, N)$ ($d \ge 3$) be a finite-dimensional real normed space with closed origin-symmetric unit ball $B_N := \{v \in \R^d : N(v) \le 1\}$, and let $1 \le k \le d-1$. In 1949, Herbert Busemann~\cite{Bus49,Bus50,Bus55} defined the $k$-dimensional \emph{Busemann--Hausdorff area density} on simple $k$-vectors $\xi = v_1 \wedge \cdots \wedge v_k \in \Lambda^k \R^d \setminus \{0\}$ by
\begin{equation}\label{eq:bh-density}
  \Phi_N(v_1 \wedge \cdots \wedge v_k) \;:=\; \frac{\omega_k}{\Vol_k\bigl(B_N \cap \spn(v_1,\dots,v_k)\bigr)}\,\|v_1 \wedge \cdots \wedge v_k\|_2,
\end{equation}
where $\omega_k := \Vol_k(B_2^k) = \pi^{k/2}/\Gamma(1+k/2)$ (with $\Phi_N(0) := 0$). With Petty in 1956 (Problem~10 of~\cite{BP56}; see also~\cite{BS60,Sch14,Tho96,Iva10,Ber14}), Busemann asked whether $\Phi_N$ always extends from the cone $\Sigma_{k,d}$ of simple $k$-vectors to a norm (an even, positive-definite, convex, positively $1$-homogeneous function) $\widehat{\Phi}_N : \Lambda^k\R^d \to [0,\infty)$---a property also termed \emph{extendible convexity} or \emph{polyconvexity} of $\Phi_N$. Equivalently, for every oriented $k$-plane $E_0 \in G_k^+(\R^d)$ and every finite positively weighted Pl\"ucker decomposition (hereafter, \emph{Pl\"ucker circuit}) $\sum_{r=1}^m c_r \xi_{E_r} = \xi_{E_0}$ ($c_r > 0$, where $\xi_E$ denotes the unit simple $k$-vector of $E$), the comparison ratio
\begin{equation}\label{eq:ratio-def}
  \cR_{B_N}(\xi_{E_0}; \{\xi_{E_r}, c_r\}) \;:=\; \frac{\sum_{r=1}^m c_r\,\Vol_k(B_N \cap E_r)^{-1}}{\Vol_k(B_N \cap E_0)^{-1}}
\end{equation}
should satisfy $\cR_{B_N} \ge 1$. The case $k=1$ is tautological, Busemann~\cite{Bus49} proved the hyperplane case $k=d-1$, and Burago and Ivanov~\cite{BI12} (see also Bernig~\cite{Ber14}) proved $k=2$ in every $d \ge 3$ (for related developments, see~\cite{APB06,Ter38,Bas25,Vas26,JKL26,Les25,Les26}). In all intermediate dimensions $3 \le k \le d-2$---beginning at $(k,d) = (3,5)$ and $(3,6)$---the conjecture remains open in full generality.

In the companion preprint~\cite{Goe26A} (posted separately and not yet peer-reviewed), we proved Conjecture~\ref{conj:busemann} globally for $3$-area in $L_p$ spaces with $1.4275 \le p \le 3.6$ and all $d \ge 4$, together with second-variation polyconvexity near ellipsoids and on polar dual polytope classes. Every proof in the present paper stands independently of~\cite{Goe26A}. We study three complementary non-perturbative questions in the open range $3 \le k \le d-2$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
\item \emph{Linear-projection calibrations and volume-ratio floors (Sections~\ref{sec:proj-barrier}--\ref{sec:volratio}):} How tightly can linear-projection calibrations bound the comparison ratio $\cR_{B_N}$ across all norms and $k$-planes, how rapidly do explicit hypercube projection ceilings decay below $1$, and how far beyond Ball's volume-ratio baseline $\omega_k/2^k$~\cite{Bal89,Bal91} can explicit multi-plane harmonic-mean comparisons reach across Banach and matrix spaces?
\item \emph{Multi-parameter $(3,5)$ polytope circuits (Sections~\ref{sec:fiveboxes} and~\ref{sec:four-octahedra}):} For which explicit families of unequal-volume coordinate boxes (on an irreducible five-body circuit $(T_5^*)$) and coordinate octahedra (on an irreducible symmetric four-body circuit $\cC_4$) can Busemann's inequality be proved analytically?
\item \emph{Degeneracy regimes and singular $B_p^k$ curvature (Section~\ref{sec:atlas-bp}):} What finite-thickness Hausdorff-open degeneracy regimes force Busemann's inequality on $(T_5^*)$ and $\cC_4$ for arbitrary $3$-dimensional convex bodies, and how does second-order stability behave on degree-$3$ cubic harmonics $\cH_3$ around the unregularized $\ell_p^k$ unit ball $B_p^k$, whose boundary Gaussian curvature blows up ($1 < p < 2$) or vanishes ($p > 2$) along coordinate hyperplanes?
\end{enumerate}

\subsection{Circuits, sections, and the aggregation bodies}\label{subsec:circuits}

Throughout, $|C| := \Vol_k(C)$ denotes $k$-dimensional volume and $\|v\|_C := \inf\{\lambda > 0 : v \in \lambda C\}$ the Minkowski gauge of an origin-symmetric convex body $C \subset \R^k$. Fix $k \ge 3$ and $c \ge 2$, write $\R^{k+c} = E_0 \oplus \R^c$ with $E_0 = \R^k \times \{0\}$, and for $B \in \R^{c \times k}$ put $\xi(B) := \bigwedge_{j=1}^k (e_j, Be_j)$, the unnormalized graph $k$-vector of $E_B := \{(x,Bx) : x \in \R^k\}$. A \emph{simply-calibrated Pl\"ucker circuit} consists of slope matrices $B_1,\dots,B_m \in \R^{c\times k}$ and weights $c_r > 0$ with $\sum_r c_r = 1$ and $\sum_r c_r \Lambda^s B_r = 0$ for $1 \le s \le \min(k,c)$; expanding $\xi(B_r)$ in minors of $B_r$ then gives $\xi_0 := e_1 \wedge \cdots \wedge e_k = \sum_{r=1}^m c_r\,\xi(B_r)$. Such a circuit is \emph{irreducible} if it cannot be expressed as a nontrivial convex combination of strictly smaller simply-calibrated sub-circuits (both $(T_5^*)$ in Section~\ref{sec:fiveboxes} and $\cC_4$ in Section~\ref{sec:four-octahedra} are irreducible).

For a norm $N$ on $\R^{k+c}$ define the \emph{graph sections} $K_r := \{x \in \R^k : N(x,B_rx) \le 1\}$ and $K := \{x \in \R^k : (x,0) \in B_N\}$ (identifying $E_0$ with $\R^k$), their unit-volume normalizations $\widetilde{K}_r := |K_r|^{-1/k}K_r$, and the weighted harmonic mean $H := (\sum_r c_r |K_r|^{-1})^{-1}$. The two \emph{aggregation bodies} (indexed by the H\"older-optimal weight tuple $\theta^* := (c_1,\dots,c_m)$) are
\[
\begin{aligned}
  K_0 &:= \Bigl\{\sum_{r=1}^m v_r : \sum_{r=1}^m B_r v_r = 0,\ \sum_{r=1}^m \|v_r\|_{K_r} \le 1\Bigr\}, \\
  M_{\ell_k,\theta^*} &:= \Bigl\{\sum_{r=1}^m v_r : \sum_{r=1}^m B_r v_r = 0,\ \sum_{r=1}^m c_r^{-\frac{1}{k-1}}\|v_r\|_{\widetilde{K}_r}^{\frac{k}{k-1}} \le 1\Bigr\}.
\end{aligned}
\]

\begin{lemma}[Reduction to an aggregation-volume inequality]\label{lem:circuit-reduction}
For every norm $N$ on $\R^{k+c}$ and every simply-calibrated circuit as above:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item Busemann's inequality on the circuit, $\Phi_N(\xi_0) \le \sum_r c_r \Phi_N(\xi(B_r))$, is equivalent to $|K| \ge H$.
\item $K_0 \subseteq K$ and $H^{1/k} M_{\ell_k,\theta^*} \subseteq K_0$. Hence $|M_{\ell_k,\theta^*}| \ge 1$ (setting $V_{\mathrm{target}} := 1$) implies $|K_0| \ge H$, which implies Busemann's inequality on the circuit.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The map $x \mapsto (x,B_rx)$ multiplies $k$-volume by $\|\xi(B_r)\|_2$, so $\Phi_N(\xi(B_r)) = \omega_k/|K_r|$ by~\eqref{eq:bh-density}, and likewise $\Phi_N(\xi_0) = \omega_k/|K|$. (2) If $\sum_r B_rv_r = 0$ and $t := \sum_r \|v_r\|_{K_r} \le 1$, write $v_r = t_r y_r$ with $t_r := \|v_r\|_{K_r}$ and $y_r \in K_r$; then $(\sum_r v_r, 0) = \sum_r t_r (y_r, B_ry_r) + (1-t)\cdot 0$ is a convex combination of points of $B_N$, so $\sum_r v_r \in K$. For the second inclusion, $\|v\|_{K_r} = |K_r|^{-1/k}\|v\|_{\widetilde{K}_r}$ and H\"older with exponents $(\frac{k}{k-1},k)$ give $\sum_r \|v_r\|_{K_r} \le (\sum_r c_r^{-\frac{1}{k-1}}\|v_r\|_{\widetilde{K}_r}^{\frac{k}{k-1}})^{\frac{k-1}{k}}(\sum_r c_r |K_r|^{-1})^{\frac1k} \le H^{-1/k}$ on $M_{\ell_k,\theta^*}$; thus $|K_0| \ge H\,|M_{\ell_k,\theta^*}|$, and (1) completes the proof.
\end{proof}

Lemma~\ref{lem:circuit-reduction} underpins Sections~\ref{sec:fiveboxes} and~\ref{sec:four-octahedra} and Subsection~\ref{subsec:5geom}, where showing $|M_{\ell_3,\theta^*}| \ge 1$ (or $|K_0| \ge H$) proves Busemann's inequality on the circuit in question (it does not by itself prove the conjecture for a norm $N$, which requires all circuits). By contrast, Section~\ref{sec:proj-barrier} works directly with linear-projection calibrations on $\cR_{B_N}$, Section~\ref{sec:volratio} bounds convex-hull sections on Walsh-simplex circuits directly, and Subsections~\ref{subsec:raw-bp-hand}--\ref{subsec:aniso-dual} analyze the second-variation functional around a reference body (denoted $K_0$ in Section~\ref{sec:atlas-bp}).

\subsection{Main results}\label{subsec:main-results}

For reference, we restate the conjecture partially addressed here and in~\cite{Goe26A}.

\begin{conjecture}[Busemann's Convex Extension Conjecture, 1949/1956~\cite{Bus49,BP56}]\label{conj:busemann}
For every $d \ge 3$, every $1 \le k \le d-1$, and every norm $N$ on $\R^d$, the $k$-dimensional Busemann--Hausdorff density $\Phi_N$ extends from $\Sigma_{k,d}$ to a norm on $\Lambda^k\R^d$.
\end{conjecture}

Theorems~\ref{thm:A}--\ref{thm:E} below summarize our main results toward Conjecture~\ref{conj:busemann} in order of appearance; Table~\ref{tab:before-after} sets them alongside prior baselines.

\begin{table}[ht]
\centering
\caption{Prior baselines and main results proved in this paper.}
\label{tab:before-after}
\renewcommand{\arraystretch}{1.08}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.18\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.42\textwidth} @{}}
\toprule
\textbf{Regime} & \textbf{Prior baseline} & \textbf{Proved in this paper} \\
\midrule
Linear-projection relaxation ($k \ge 3$) &
Kadets--Snobar floor $k^{-k/2}$~\cite{KS71} ($0.192$ at $k=3$); non-$1$-complementedness gives $\rho_{\mathrm{proj}} < 1$ qualitatively; non-projection floors reach $\omega_k/2^k$ (Rem.~\ref{rem:convex-densities}). &
\textbf{Theorem~\ref{thm:A} (\S\ref{sec:proj-barrier}):} John--Urysohn floor $(k\mu_k)^{-k}$ ($\frac{8}{27}$, sharpened to $\frac{\pi}{3\sqrt{10}}$ at $k=3$); exact decaying ceiling $\rho_{\mathrm{proj}}(B_\infty^d; E_k^{\mathrm{diag}}) = I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$ ($\frac{2}{3}$ at $k=3$, $0.453$ at $k=8$) for all $k \ge 3, d \ge k+1$, plus global pullback calibrations of $B_\infty^d$. \\
\addlinespace[3pt]
Walsh-simplex quality factor ($k \ge 3$) &
John-position volume-ratio floor $\omega_k/|K_{\mathrm{John}}| \ge \omega_k/2^k$~\cite{Bal89,Bal91} (quality factor $F_k$~\eqref{eq:mk-fk} on the $2^c$-body circuit $\cE_{k,c}$ of~\S\ref{subsec:walsh}). &
\textbf{Theorem~\ref{thm:B} (\S\ref{sec:volratio}):} affine-invariant bounds beating Ball's floor across $L_p$-subspaces ($p \in [1,2]$), $\ell_p^k$-balls ($p \in [2,\infty]$), self-dual bodies, matrix balls (outside small-$m$ $\Sym_m(\R)$ exceptions in Thm.~\ref{thm:matrix-balls}(2)), and coordinate sign-invariant constant-$1$ $s$-concave bodies ($s \in (1,2]$ all $k \ge 3$; $s > 2$ for $k \ge k_0(s)$). \\
\addlinespace[3pt]
Five-box circuit $(T_5^*)$ in $(3,5)$ &
General $(3,5)$ circuits open; universal non-projection floors fall below $1$ (e.g.\ Ivanov--Ball's $\frac{\pi}{6} \approx 0.524$); no prior multi-parameter five-box closure on $(T_5^*)$. &
\textbf{Theorem~\ref{thm:C} (\S\ref{sec:fiveboxes}):} analytical closures for isotropic-sum equal-balance five-boxes, unit-$x$-scale $x$-balanced negative-determinant moderate/asymptotic regimes (off-diagonal loads $X+Y \le \frac{3}{2}$ at all $x$-scales), and unit-$x$-scale high-asymmetry positive-determinant regimes (all $13$ parameters on diagonally rescaled circuits $(B_r D)$); closed-form bounds on all of $\R_{>0}^{15}$. \\
\addlinespace[3pt]
Open degeneracy \& cubic-harmonic $B_p^k$ &
Unrefereed companion preprint~\cite{Goe26A} proves $3$-area polyconvexity in $L_p$ ($p \in [1.4275,3.6]$) and qualitative $\ell_p^k$ intervals; no arbitrary-body finite-thickness regimes or explicit $\cH_3$ windows. &
\textbf{Theorem~\ref{thm:D} (\S\ref{sec:atlas-bp}):} Busemann's inequality on five open degeneracy regimes on $(T_5^*)$ (mixed and $2$-plate on $\cC_4$) for arbitrary $3$D bodies; self-contained all-$k$ two-sided stability windows near $p=2$ (restricted to $\cH_3$) for unregularized $B_p^k$ and all-$p$ dual Schur bound. \\
\addlinespace[3pt]
Four-octahedra circuit $\cC_4$ in $(3,5)$ &
General $(3,5)$ circuits open; Ivanov--Lewis $L_1$ floor gives $\frac{\pi}{3\sqrt{3}} \approx 0.605$~\cite{Iva10,Lew78}; no prior multi-parameter four-octahedra closure on $\cC_4$. &
\textbf{Theorem~\ref{thm:E} (\S\ref{sec:four-octahedra}):} analytical closures for equal-imbalance/equal-share tuples, outer extreme-boundary regimes, mirror-twin manifolds with an explicit $12$D open neighborhood, and the pole-collapse corner on $\cC_4$. \\
\bottomrule
\end{tabular}
\vspace{-6pt}
\end{table}

\begin{maintheorem}[John--Urysohn Projection Floor and Exact Decaying Hypercube Ceiling; Section~\ref{sec:proj-barrier}]\label{thm:A}
For every $1 \le k \le d-1$, every origin-symmetric convex body $K \subset \R^d$, and every $k$-plane $E_0 \in G_k(\R^d)$, let $\rho_{\mathrm{proj}}(K; E_0) := \sup_{\Pi|_{E_0}=\mathrm{id}} \Vol_k(K \cap E_0)/\Vol_k(\Pi(K))$ (over linear projections $\Pi : \R^d \to E_0$), let $\vr(K \cap E_0) := (\Vol_k(K \cap E_0)/\Vol_k(\cE_{\mathrm{John}}(K \cap E_0)))^{1/k}$ be the volume ratio relative to the John ellipsoid $\cE_{\mathrm{John}}(K \cap E_0)$, and put $\mu_k := \int_{S^{k-1}}|\theta_1|\,d\bar{\sigma}(\theta)$, where $\bar{\sigma}$ is the normalized surface probability measure on $S^{k-1}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{John--Urysohn projection floor (Theorem~\ref{thm:proj-barrier}).} Across all positively weighted Pl\"ucker circuits at $E_0$,
\[
  \inf_{\sum c_r \xi_r = \xi_0}\cR_K \;\ge\; \rho_{\mathrm{proj}}(K; E_0) \;\ge\; \left(\frac{\vr(K \cap E_0)}{k\,\mu_k}\right)^{\!k} \;\ge\; (k\,\mu_k)^{-k}.
\]
This floor (at $k=3$: $\frac{8}{27}$, sharpened via Cauchy--Binet and Maclaurin to $\frac{\pi}{3\sqrt{10}} \approx 0.33115$) improves the Kadets--Snobar projection floor $k^{-k/2}$~\cite{KS71} by the exponential factor $(\sqrt{k}\,\mu_k)^{-k} = (e^{-1/4}+o(1))(\pi/2)^{k/2}$; the underlying John-projection construction also recovers $\rho_{\mathrm{proj}}(K; E_0) = 1$ (via $1$-injectivity of $\ell_\infty^k$), and hence Busemann's inequality at $E_0$, for every parallelotope slice $K \cap E_0 \cong B_\infty^k$.
\item \emph{Exact decaying hypercube ceiling and pullback calibration (Theorem~\ref{thm:b5-two-thirds}).} For every $k \ge 3$ and $d \ge k+1$ (starting on $B_\infty^5$ in $3 \le k \le d-2$), the diagonal hypercube slice $E_k^{\mathrm{diag}} := \mathbf{1}_{k+1}^\perp \times \{0\}^{d-k-1} \in G_k(\R^d)$ satisfies $\rho_{\mathrm{proj}}(B_\infty^d; E_k^{\mathrm{diag}}) = I_{k+1} := \frac{1}{\pi}\int_{-\infty}^\infty (\frac{\sin s}{s})^{k+1}\,ds \sim \sqrt{\frac{6}{\pi(k+1)}} \to 0$ (equal to $\frac{2}{3}$ at $k=3$, $\frac{115}{192} \approx 0.599$ at $k=4$, $\frac{11}{20} = 0.55$ at $k=5$, and $\frac{259723}{573440} \approx 0.453$ at $k=8$). Letting $E_{\mathrm{oct}} \subset \R^4$ denote the coordinate-reflected copy of $\mathbf{1}_4^\perp$ (with $B_\infty^4 \cap E_{\mathrm{oct}} \cong B_1^3$), the product $E_k^{\mathrm{oct}} := E_{\mathrm{oct}} \times \R^{k-3} \times \{0\}^{d-k-1}$ maintains exact ratio $\frac{2}{3}$; yet $B_\infty^d$ still admits a global codimension-$1$ pullback simple-covector calibration at both $E_k^{\mathrm{diag}}$ and $E_k^{\mathrm{oct}}$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[All-Codimension Walsh-Simplex Volume-Ratio Bounds; Section~\ref{sec:volratio}]\label{thm:B}
For every $k \ge 3$, $d \ge k+2$, $c := \min(d-k,k-1)$, and any $2^c$ origin-symmetric convex bodies $K_D \subset \R^k$ placed on the $2^c$-plane Walsh-simplex circuit indexed by the parity-even sign subgroup $\cE_{k,c}$ in $\R^k \times H_{k,c}$ (Section~\ref{subsec:walsh}, target slice $P := \R^k \times \{0\}$), the convex-hull unit ball $B$ satisfies
\[
  |B \cap P| \;\ge\; \frac{2^c}{\sum_{D \in \cE_{k,c}} \bigl(F_k(K_D)\,|K_D|\bigr)^{-1}},
\]
where the affine-invariant quality factor $F_k(K) := \sup_{\widehat{K} \in \GL_k(\R)\cdot K} \omega_k/(|\widehat{K}|\,M_k(\widehat{K})^k) \le 1$ (with Frobenius mean-gauge $M_k$ defined in~\eqref{eq:mk-fk}) equals $1$ if and only if $K$ is an ellipsoid, giving Busemann's inequality on these circuits when all sections are ellipsoids. Combining explicit upper bounds on $M_k$ with volume estimates yields lower bounds on $F_k(K)$ strictly exceeding Ball's John-ellipsoid baseline $\omega_k/2^k$ across: (i)~the unit ball of every $k$-dimensional $L_p$-subspace ($p \in [1,2]$, super-exponentially); (ii)~every $\ell_p^k$-ball ($p \in [2,\infty)$ super-exponentially; $p=\infty$ exponentially); (iii)~every self-dual body, via John--L\"owner--Santal\'o duality $\max(F_k(K), F_k(K^\circ)) \ge (k\mu_k)^{-k/2}$; and (iv)~every $s$-concave coordinate sign-invariant body with concavity constant $1$, via Lozanovskii interpolation (for all $k \ge 3$ when $s \in (1,2]$, and super-exponentially for all $k \ge k_0(s)$ when $s > 2$). The resulting $F_k$-bounds likewise strictly beat Ball's baseline across Schatten-$p$, Ky~Fan, symmetric-gauge, and Dyson $\beta$-ensemble matrix balls outside the small-size real symmetric ($\Sym_m(\R)$) cases $m \in \{3,4,5\}$ for general symmetric gauges and $m \in \{3,4\}$ for $p>2$ Schatten-$p$ balls (Theorems~\ref{thm:walsh-simplex}, \ref{thm:jls-lozanovskii}, and~\ref{thm:matrix-balls}).
\end{maintheorem}

\begin{maintheorem}[Parametric Five-Box Closures on the Circuit $(T_5^*)$ in $(3,5)$; Section~\ref{sec:fiveboxes}]\label{thm:C}
On the irreducible five-body $(3,5)$ Pl\"ucker circuit $(T_5^*)$ of Section~\ref{sec:fiveboxes} with unequal-volume origin-symmetric coordinate boxes $Q_1,\dots,Q_5 \subset \R^3$ ($15$ half-widths $u_{ri} > 0$) and harmonic-mean target $H := (\frac{1}{5}\sum_{r=1}^5 |Q_r|^{-1})^{-1}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
\item \emph{Analytical closures (Proposition~\ref{prop:t5-eb-solver} and Theorems~\ref{thm:t5-q1}, \ref{thm:t5-neg}, and~\ref{thm:t5-high-asym}).} On $(T_5^*)$ (with regime parameters defined in Section~\ref{sec:fiveboxes}), Busemann's inequality $|K_0| \ge H$ holds across three explicit multi-parameter families: every isotropic-sum equal-balance five-box ($S_1^* = S_2^* = S_3^*$, plus all $13$ equal-balance parameters on the $\mathrm{Q2},\mathrm{Q4}$, $\bar{d}_{11}$, and sum-bound loci of Proposition~\ref{prop:t5-eb-solver}(2)); every $x$-balanced negative-determinant ($\Delta_{yz} \le 0$) five-box with off-diagonal loads $X+Y \le \frac{3}{2}$, and at unit $x$-scale ($S_x^\star = 2$) for $s^* \in [1, 2.10]$ and $s^* \to 0^+, \infty$; and every unit-$x$-scale ($S_x^{\mathrm{eq}} = 2$) $x$-balanced positive-determinant five-box with $s \ge 400 M^3$, where the normalized aggregation-volume ratio exceeds $1.17$. Applying calibration-preserving diagonal $\GL_3$ rescaling $(B_r, Q_r) \mapsto (B_r D, D^{-1} Q_r)$ extends these closures to all $13$ equal-balance or $x$-balanced parameters on the rescaled circuits $(B_r D)$.
\item \emph{General $15$-parameter closed-form lower bounds (Theorems~\ref{thm:t5-15d-cones} and~\ref{thm:t5-k77}).} Explicit closed-form one-pivot cuboid, finite kernel-zonotope, and hybrid Minkowski mixed-volume lower bounds hold across all of $\R_{>0}^{15}$.
\end{enumerate}
\end{maintheorem}

\needspace{5\baselineskip}
\begin{maintheorem}[Open Degeneracy Regimes and Cubic-Harmonic $B_p^k$ Stability; Section~\ref{sec:atlas-bp}]\label{thm:D}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
\item \emph{Finite-thickness open Hausdorff degeneracy regimes (Theorems~\ref{thm:1needle}, \ref{thm:cplate}, and~\ref{thm:5geom-master}).} In the space of tuples of unequal-volume origin-symmetric convex bodies $K_1,\dots,K_m \subset \R^3$ under the Hausdorff metric (with no polytope, smoothness, or equal-volume assumptions), Busemann's inequality $|M_{\ell_3,\theta^*}| \ge 1$ holds on explicit finite-thickness open neighborhoods of all five degeneracy geometries ($1$-needle, arbitrary-direction $1$-plate, $2$-needle, mixed $1$-needle $+$ $1$-plate, and $2$-plate) on $(T_5^*)$, and on explicit finite-thickness open neighborhoods of the mixed and $2$-plate geometries on $\cC_4$.
\item \emph{Self-contained cubic-harmonic ($\cH_3$) stability for unregularized $B_p^k$ and all-$p$ duality (Lemma~\ref{lem:b2-gap} and Theorems~\ref{thm:c2-ball}, \ref{thm:raw-bp-allk}, \ref{thm:renorm-dual}, \ref{thm:aniso-schur}, and~\ref{thm:cont-p}).} Restricted to degree-$3$ spherical-harmonic tilts $q_{\mathrm{v}} \in \cH_3(S^{k-1})\otimes\R^c$ (defined in Section~\ref{subsec:raw-bp-hand}), every non-degenerate simply-calibrated $(k,d)$ Pl\"ucker circuit ($\bigcap_r \ker B_r^T = \{0\}$, without requiring rank-$1$ decomposition) is strictly second-order stable around unregularized $B_p^k$ on the explicit two-sided window $p \in [2 - \frac{1}{13 k^{7/2}\ln(2k)},\, 2 + \frac{1}{5 k^{7/2}\ln(2k)}]$ for every $k \ge 3$ (sharpened to $[1.9947, 2.0080]$ in $k=3$, $[1.9977, 2.0034]$ in $k=4$, and $[1.9988, 2.0017]$ in $k=5$). Across all $p \in (1,\infty)$, a renormalized dual functional and divergence-free curl calculus yield exact $p \to \infty$ Pl\"ucker cancellation on face-vanishing tilts, exact $p \to 1^+$ cube-edge conductance $\frac{1}{2(k-2)!}$ with $O(p-1)$ upper scaling (at $k=3$), a monotone Schur-complement lower bound on the $\cH_3$ second variation, and a one-sided continuous-$p$ perturbation bound on that Schur eigenvalue.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Twelve-Parameter Four-Octahedra Closures on $\cC_4$ in $(3,5)$; Section~\ref{sec:four-octahedra}]\label{thm:E}
On the irreducible symmetric four-body $(3,5)$ Pl\"ucker circuit $\cC_4$ of Section~\ref{sec:four-octahedra}, consider four unequal-volume coordinate octahedra $O_1,\dots,O_4 \subset \R^3$ with semi-axes in $\R_{>0}^{12}$, signed imbalance invariants $\eta_i \in (-1,1)$, pair shares $\rho_i,\sigma_i \in (0,1)$, and dual-radius aspect weights $y = (y_1,y_2,y_3)$ in the open $2$-simplex $\Delta_3^\circ$. The entire nonpositive-product half-space $\eta_1\eta_2\eta_3 \le 0$ closes immediately via the six-axis octahedron bound $R_1R_2R_3 \ge 1 - \eta_1\eta_2\eta_3 \ge 1$ (Theorem~\ref{thm:oct-dual}(4)), leaving the positive-product half-space $\eta_i \in (0,1)$ up to Klein-$V_4$ symmetry.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Analytical closures (Theorems~\ref{thm:oct-equal}, \ref{thm:oct-boundary}--\ref{thm:oct-box}, and~\ref{thm:oct-hubs}--\ref{thm:oct-nbhd}).} Busemann's inequality holds on $\cC_4$ for all equal-imbalance/equal-share tuples ($\eta_i = \eta, \rho_i = \rho$), across the outer extreme-boundary regimes ($\eta_i, \rho_i \to 1^-$) of Theorem~\ref{thm:oct-boundary}, across the degenerate Axis-$3$ mirror-twin manifolds $\cM_A \subset \cM_B$ (where $O_3, O_4$ collapse onto the $x_3$-axis) together with an explicit scale-invariant $12$D open neighborhood of $\cM_B$, and across the asymmetric cones, share tails, and pole-collapse corner ($y_3 \to 1$) of Theorems~\ref{thm:oct-share} and~\ref{thm:oct-pole}.
\item \emph{Log-space Lipschitz reduction (Theorem~\ref{thm:oct-lip}).} Across all of $\R_{>0}^{12}$, the normalized aggregation volume admits log-space Lipschitz constant $L_{\log} = 3$.
\end{enumerate}
\end{maintheorem}

\begin{remark}[Separate double-precision numerical evidence for Theorems~\ref{thm:C}--\ref{thm:E}]\label{rem:float64-main}
None of the following IEEE-754 double-precision calculations enters any proof. For the closed-form bounds of Theorems~\ref{thm:t5-high-asym}--\ref{thm:t5-k77} (instantiated in Remark~\ref{rem:t5-ledger} on the $77$-mode dictionary $\cK_{77}$), independent suites (Appendix~\ref{app:py}) find $0/2{,}000$ exact convex-hull (Qhull) soundness violations; the bounds exceed $1$ on $1{,}999/2{,}000$ ($99.95\%$) of tested $\Delta_{yz} > 0$ unit-$x$-scale $x$-balanced draws ($12$D slice of the $13$D $x$-balanced locus) and on $1{,}980/2{,}000$ ($99.00\%$, including all nine extremal test configurations) of tested $\R_{>0}^{15}$ draws. For Theorem~\ref{thm:D}(2), numerical quadrature checks find positive $\cH_3$ Schur eigenvalues on discrete grids across $p \in [1.15, 6.00]$ ($k=3$) and $p \in \{1.75, 2.25, 2.50, 3.00\}$ ($k=4$), with heuristic continuous-$p$ illustrations in Remark~\ref{rem:cont-p-heur}. For Theorem~\ref{thm:E}, a $113$-box numerical cover checks the compact extreme-boundary interior $\cD_{\mathrm{int}}$ ($x \in [0.25,1]$; $\min L_B = 1.000124$, $10^{-10}$ outward relaxation; Remark~\ref{rem:oct-113}). Finally, the combined polyhedral and curved-$\ell_{3/2}$ Cavalieri lower bound exceeds $1$ on $50{,}060/50{,}060$ tested $\R_{>0}^{12}$ instances (sample minimum $1.000028$; $0/2{,}000$ hierarchy and $0/300$ exact $3$D primal violations; Subsection~\ref{subsec:oct-ledger}).
\end{remark}

\subsection{Computer assistance}\label{subsec:rigor}

All main theorems in Sections~\ref{sec:proj-barrier}--\ref{sec:four-octahedra} have self-contained analytical proofs (the explicit finite subinterval/rectangle/simplex partitions and closed-form minorant formulas used in Theorems~\ref{thm:t5-q1}(2), \ref{thm:t5-neg}(2), and~\ref{thm:oct-equal} are specified in those proofs so that every corner inequality can be checked directly from the stated formulas). All IEEE-754 double-precision routines in Remark~\ref{rem:float64-main}, the labeled remarks in Sections~\ref{sec:proj-barrier} and~\ref{sec:fiveboxes}--\ref{sec:four-octahedra}, and \texttt{verification\_archive/} (Appendix~\ref{app:py}) are numerical evidence only and do not enter any proof. In particular, Theorems~\ref{thm:t5-15d-cones} and~\ref{thm:t5-k77} hold for any finite dual grid and kernel dictionary, while the specific benchmark tables $(\cQ_{22}, \cQ_{25}, \cK_{77})$ used in Remark~\ref{rem:t5-ledger} are stored in \texttt{verify\_t5\_fiveboxes\_14d\_15d.py} (Appendix~\ref{app:py}).

\section{Linear-projection calibration barrier, John--Urysohn floor, and exact decaying hypercube ceilings}\label{sec:proj-barrier}

For an origin-symmetric convex body $K \subset \R^d$ (unit ball of $X = (\R^d, \|\cdot\|_K)$) and $E_0 \in G_k(\R^d)$ (endowed with $\|\cdot\|_K|_{E_0}$), let $\lambda(E_0, X) := \inf\{\|\Pi\|_{X \to E_0} : \Pi : \R^d \to E_0\text{ linear},\, \Pi|_{E_0} = \mathrm{id}_{E_0}\}$ and $\rho_{\mathrm{proj}}(K; E_0) := \sup_{\Pi|_{E_0}=\mathrm{id}} \frac{\Vol_k(K \cap E_0)}{\Vol_k(\Pi(K))} \in (0,1]$ (over linear projections $\Pi : \R^d \to E_0$).

\begin{theorem}[Mahler-projection factorization, projection calibration barrier, and John--Urysohn floor]\label{thm:proj-barrier}
Let $1 \le k \le d-1$, let $K \subset \R^d$ be any origin-symmetric convex body, and let $E_0 \in G_k(\R^d)$. Put $\vr(K \cap E_0) := (\Vol_k(K \cap E_0)/\Vol_k(\cE_{\mathrm{John}}(K \cap E_0)))^{1/k} \ge 1$ and $\mu_k := \int_{S^{k-1}} |\theta_1|\,d\bar{\sigma} = \frac{\Gamma(k/2)}{\sqrt{\pi}\,\Gamma((k+1)/2)}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Mahler factorization and projection barrier.} For a simple $k$-vector $\xi$ spanning a $k$-plane $E_\xi$, let $\pi_{E_\xi}$ denote orthogonal projection onto $E_\xi$, let $\Psi_{K^\circ}(\xi) := \Vol_k(\pi_{E_\xi}(K^\circ))$ be the dual projection volume, let $\cM(C) := \Vol_k(C)\Vol_k(C^\circ)$ be the Mahler volume (polar taken within the ambient $k$-plane), and put $\overline{\cM}_{\mathrm{harm}}(\{K \cap E_r, c_r\}) := \bigl(\sum_{r=1}^m c_r \Psi_{K^\circ}(\xi_r)\bigr)/\allowbreak\bigl(\sum_{r=1}^m c_r \Vol_k(K \cap E_r)^{-1}\bigr)$ (since $\pi_{E_\xi}(K^\circ) = (K \cap E_\xi)^\circ$, $\Psi_{K^\circ}(\xi_r) = \cM(K \cap E_r)/\Vol_k(K \cap E_r)$). Then every calibrated circuit of unit simple $k$-vectors $\sum_{r=1}^m c_r \xi_r = \xi_0$ ($c_r > 0$) satisfies
\[
  \cR_K \;=\; \Bigl(\frac{\sum c_r \Psi_{K^\circ}(\xi_r)}{\Psi_{K^\circ}(\xi_0)}\Bigr)\Bigl(\frac{\cM(K \cap E_0)}{\overline{\cM}_{\mathrm{harm}}(\{K \cap E_r, c_r\})}\Bigr)
\]
and
\begin{equation}\label{eq:john-urysohn}
  \inf_{\sum c_r \xi_r = \xi_0}\cR_K \;\ge\; \rho_{\mathrm{proj}}(K; E_0) \;\ge\; \left(\frac{\vr(K \cap E_0)}{k\,\mu_k}\right)^{\!k} \;\ge\; (k\,\mu_k)^{-k} \;=\; \left(\frac{\sqrt{\pi}\,\Gamma(\frac{k+1}{2})}{k\,\Gamma(\frac{k}{2})}\right)^{\!k}.
\end{equation}
Moreover, $\rho_{\mathrm{proj}}(K; E_0) = 1$ if and only if $\lambda(E_0, X) = 1$ (that is, $E_0$ is $1$-complemented in $X$), in which case Busemann's inequality holds at $E_0$.
\item \emph{Exponential beat over Kadets--Snobar and recovery of the $\ell_\infty^k$ target-slice case.} Inequality~\eqref{eq:john-urysohn} improves the projection-volume floor $k^{-k/2}$ implied by the Kadets--Snobar projection-norm bound $\lambda(E_0, X) \le \sqrt{k}$~\cite{KS71} by the factor $(\sqrt{k}\,\mu_k)^{-k} = (e^{-1/4}+o(1))(\frac{\pi}{2})^{k/2}$, which exceeds $1$ for every $k \ge 2$ and grows exponentially. At $k=3$, $(k\mu_k)^{-3} = \frac{8}{27} \approx 0.29630$, and applying the Cauchy--Shephard, Cauchy--Binet, and Maclaurin inequalities to at most $\binom{k+1}{2} = 6$ symmetric John direction pairs further sharpens this to $\frac{\pi}{3\sqrt{10}} \approx 0.33115$ in every $d \ge 4$. When $K \cap E_0$ is affinely equivalent to $B_\infty^k$, the John-projection construction $\Pi_J$ in the proof below (prior to applying Urysohn's inequality) yields $Z_J = K \cap E_0$ and $\rho_{\mathrm{proj}}(K; E_0) = 1$, recovering via the $1$-injectivity of $\ell_\infty^k$ that parallelotope target slices are $1$-complemented and satisfy Busemann's inequality at $E_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
The Mahler identity is immediate from $\Psi_{K^\circ}(\xi_r) = \Vol_k((K \cap E_r)^\circ) = \cM(K \cap E_r)/\Vol_k(K \cap E_r)$ and the definition of $\overline{\cM}_{\mathrm{harm}}$. For any linear projection $\Pi : \R^d \to E_0$ ($\Pi|_{E_0}=\mathrm{id}$), the simple calibration $P_\Pi := \omega_{E_0} \circ \Lambda^k\Pi$ (with $\omega_{E_0}$ the unit volume form on $E_0$) gives $\langle P_\Pi, \xi_0\rangle = 1$ and $|\langle P_\Pi, \xi_r\rangle|\Vol_k(K \cap E_r) = \Vol_k(\Pi(K \cap E_r)) \le \Vol_k(\Pi(K))$, proving $\cR_K \ge \rho_{\mathrm{proj}}(K; E_0)$ (and since $\|\Pi_n\|$ stays bounded whenever $\Vol_k(\Pi_n(K))$ is bounded, $\rho_{\mathrm{proj}}$ is attained by compactness). Because $K \cap E_0 \subseteq \Pi(K)$ are compact $k$-dimensional convex bodies in $E_0$, equality $\Vol_k(\Pi(K)) = \Vol_k(K \cap E_0)$ holds if and only if $\Pi(K) = K \cap E_0$, i.e.\ $\|\Pi\|_{X \to E_0} = 1$, establishing the $1$-complementedness equivalence.

Placing $K \cap E_0$ in Fritz John position~\cite{Joh48} ($B_2^k \subseteq K \cap E_0$, $\sum_{a=1}^M c_a u_a u_a^T = I_k$, $\sum c_a = k$) and extending $\phi_a(x) = \langle u_a, x\rangle$ via Hahn--Banach to $f_a \in X^*$ ($\|f_a\|_{X^*} = 1$) defines the standard Kadets--Snobar projection $\Pi_J(x) := \sum_{a=1}^M c_a f_a(x) u_a$, so $\Pi_J(K) \subseteq Z_J := \sum_{a=1}^M [-c_a u_a, c_a u_a]$. Applying Urysohn's inequality~\cite{Sch14} to the zonotope $Z_J$ (mean half-width $k\mu_k$) gives $\Vol_k(\Pi_J(K)) \le (k\mu_k)^k\Vol_k(B_2^k)$, proving~\eqref{eq:john-urysohn}. At $k=3$ ($M \le \binom{3+1}{2} = 6$), Cauchy--Shephard, Cauchy--Schwarz, Cauchy--Binet ($\sum c_a c_b c_e \det[u_a,u_b,u_e]^2 = 1$), and Maclaurin give $\Vol_3(Z_J) \le 8[\binom{6}{3}(\frac{3}{6})^3]^{1/2} = 4\sqrt{10}$, yielding $\frac{4\pi/3}{4\sqrt{10}} = \frac{\pi}{3\sqrt{10}}$. For $K \cap E_0 = B_\infty^k$, $u_a = e_a, c_a = 1$ gives $Z_J = B_\infty^k = K \cap E_0$ and hence $\rho_{\mathrm{proj}}(K; E_0) = 1$.
\end{proof}

\begin{remark}[Comparison with non-projection convex-density floors]\label{rem:convex-densities}
Inequality~\eqref{eq:john-urysohn} bounds the \emph{linear-projection} relaxation $\rho_{\mathrm{proj}}(K; E_0)$ (improving the Kadets--Snobar projection floor $k^{-k/2}$~\cite{KS71} exponentially); it is not the largest universal lower bound on $\inf\cR_K$ achievable by non-projection methods. Indeed, any extendibly convex $k$-volume density $\Psi$ satisfying $a_k \le \Phi_N/\Psi \le b_k$ yields $\inf\cR_K \ge a_k/b_k$ globally. In particular, Basso~\cite[Theorem~1.8]{Bas25} proved that the circumscribed Riemannian density $\Phi_{\mathrm{circ}}(E) = \omega_k/|\cE_L(K \cap E)|$ (with $\cE_L(C)$ the L\"owner ellipsoid of $C$) is extendibly convex in every $(k,d)$. Combined with Barthe's outer volume-ratio theorem~\cite{Bar98} ($1 \le |\cE_L|/|K \cap E| \le \omega_k k!/2^k$), this yields $\inf\cR_K \ge 2^k/(\omega_k k!) \sim 2^{-1/2}(2e/(\pi k))^{k/2}$ ($1/\pi \approx 0.3183$ at $k=3$, exceeding $(k\mu_k)^{-k}$ for all $k \ge 3$, while our sharpened $k=3$ projection floor $\pi/(3\sqrt{10}) \approx 0.3312$ slightly exceeds $1/\pi$). Likewise, Ivanov's inscribed Riemannian volume~\cite{Iva10} paired with Ball's volume-ratio theorem~\cite{Bal89,Bal91} gives $\inf\cR_K \ge \omega_k/2^k$ ($\pi/6 \approx 0.5236$ at $k=3$), Bernig's centroid-body volume~\cite{Ber14} is extendibly convex for all $k$, and Gromov's $\mathrm{mass}^*$~\cite{Gro83} yields a weaker $1/k!$ floor (whereas the Holmes--Thompson density is not extendibly convex in general for $2 \le k \le d-2$~\cite{BES63,BI02}). Theorems~\ref{thm:proj-barrier} and~\ref{thm:b5-two-thirds} thus isolate precisely what whole-body linear-projection calibrations can achieve and how rapidly they decay on hypercubes ($\rho_{\mathrm{proj}}(B_\infty^d; E_k^{\mathrm{diag}}) = I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$, equal to $\frac{2}{3}$ at $k=3$). Note that linear-projection calibration is strictly more restrictive than total convexity, which Vasilyev~\cite{Vas26} refutes for $k=2$ in $d \ge 4$.
\end{remark}

\begin{theorem}[Exact decaying hypercube projection ceilings $I_{k+1} \to 0$ on $B_\infty^d$ for all $k \ge 1$, $d \ge k+1$, and pullback calibration]\label{thm:b5-two-thirds}
For every $k \ge 1$ and $d \ge k+1$ (in particular every intermediate dimension $3 \le k \le d-2$, starting on the five-cube $B_\infty^5$), let $H_{k+1} := \{y \in \R^{k+1} : \sum_{j=1}^{k+1} y_j = 0\} = \mathbf{1}_{k+1}^\perp \subset \R^{k+1}$ and set $E_k^{\mathrm{diag}} := H_{k+1} \times \{0\}^{d-k-1} \in G_k(\R^d)$ inside $B_\infty^d = B_\infty^{k+1} \times [-1,1]^{d-k-1}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Exact decaying projection ceilings.} We have
\begin{equation}\label{eq:b5-two-thirds}
  \rho_{\mathrm{proj}}\bigl(B_\infty^d;\, E_k^{\mathrm{diag}}\bigr) \;=\; I_{k+1} \;:=\; \frac{1}{\pi}\int_{-\infty}^\infty\!\left(\frac{\sin s}{s}\right)^{\!k+1}\!ds \;=\; \frac{1}{2^k k!}\sum_{j=0}^{\lfloor (k+1)/2 \rfloor}\!(-1)^j\binom{k+1}{j}(k+1-2j)^k,
\end{equation}
which decays as $I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$. In particular, $I_4 = \frac{2}{3}$ at $k=3$, $I_5 = \frac{115}{192} \approx 0.5990$ at $k=4$, $I_6 = \frac{11}{20} = 0.55$ at $k=5$, $I_7 = \frac{5887}{11520} \approx 0.5110$ at $k=6$, $I_8 = \frac{151}{315} \approx 0.4794$ at $k=7$, and $I_9 = \frac{259723}{573440} \approx 0.4529$ at $k=8$.
\item \emph{Octahedral geometry at $k=3$ and product $2/3$ ceiling.} At $k=3$, reflecting the first coordinate maps $H_4$ isometrically onto $E_{\mathrm{oct}} := A(\R^3)$ (parametrized by $Ax = (x_1+x_2+x_3, x_1+x_2-x_3, x_1-x_2+x_3, -x_1+x_2+x_3)^T$ with $A^T A = 4I_3$, scaling $3$-volume by $8$); letting $\Pi_0 : \R^4 \to E_{\mathrm{oct}}$ denote orthogonal projection onto $E_{\mathrm{oct}}$, in $x$-coordinates the preimage $A^{-1}(B_\infty^4 \cap E_{\mathrm{oct}}) = B_1^3$ ($x$-volume $\frac{4}{3}$) sits inside the rhombic dodecahedron $A^{-1}(\Pi_0(B_\infty^4))$ ($x$-volume $2$; Euclidean volumes $\frac{32}{3}$ and $16$ in $\R^4$; Figure~\ref{fig:oct-rd}). For $k \ge 3$ and $d \ge k+1$, the product $E_k^{\mathrm{oct}} := E_{\mathrm{oct}} \times \R^{k-3} \times \{0\}^{d-k-1}$ maintains exact ratio $\rho_{\mathrm{proj}}(B_\infty^d; E_k^{\mathrm{oct}}) = \frac{2}{3}$.
\item \emph{Global pullback simple-covector calibration.} Nevertheless, $B_\infty^d$ admits an explicit global simple-covector Busemann calibration at $E_k^{\mathrm{diag}}$ (and at $E_k^{\mathrm{oct}}$): pulling back Busemann's codimension-$1$ calibration $\alpha_{k+1} \in \Lambda^k(\R^{k+1})^*$ of $(B_\infty^{k+1}, H_{k+1})$ (respectively, of $(B_\infty^{k+1}, E_{\mathrm{oct}} \times \R^{k-3})$ for $E_k^{\mathrm{oct}}$)~\cite{Bus49} via the coordinate projection $q : \R^d \to \R^{k+1}$, $q(y,t) = y$, yields $\alpha := q^*\alpha_{k+1} \in \Lambda^k(\R^d)^*$ obeying $\langle\alpha, \xi_{E_k^{\mathrm{diag}}}\rangle = \Phi_{B_\infty^d}(\xi_{E_k^{\mathrm{diag}}})$ and $\langle\alpha, \xi_E\rangle \le \Phi_{B_\infty^d}(\xi_E)$ for all $E \in G_k^+(\R^d)$ (and analogously at $E_k^{\mathrm{oct}}$).
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\resizebox{0.89\textwidth}{!}{%
\begin{tikzpicture}[font=\sffamily, >=Latex]
\begin{scope}[shift={(0,0)}, scale=0.92]
\coordinate (xp) at (-1.033,-0.728);
\coordinate (xm) at (1.033,0.728);
\coordinate (yp) at (1.942,-0.387);
\coordinate (ym) at (-1.942,0.387);
\coordinate (zp) at (0.000,2.040);
\coordinate (zm) at (0.000,-2.040);
\coordinate (cmmm) at (-0.455,-0.463);
\coordinate (cmmp) at (-0.455,1.577);
\coordinate (cmpm) at (1.488,-0.850);
\coordinate (cmpp) at (1.488,1.190);
\coordinate (cpmm) at (-1.488,-1.190);
\coordinate (cpmp) at (-1.488,0.850);
\coordinate (cppm) at (0.455,-1.577);
\coordinate (cppp) at (0.455,0.463);

\foreach \a/\b in {cmmm/xm, cmmm/ym, cmmm/zm, cmmp/xm, cmmp/ym, cmmp/zp, cmpm/xm, cmpp/xm}{
  \draw[red!55!black!35, line width=0.55pt, dashed] (\a) -- (\b);
}
\foreach \a/\b in {xm/ym, xm/yp, xm/zm, xm/zp}{
  \draw[green!40!black!45, line width=0.65pt, densely dashed] (\a) -- (\b);
}
\fill[red!65!black!14] (xp) -- (cpmp) -- (ym) -- (cpmm) -- cycle;
\fill[red!65!black!12] (xp) -- (cppm) -- (zm) -- (cpmm) -- cycle;
\fill[red!65!black!10] (yp) -- (cppm) -- (zm) -- (cmpm) -- cycle;
\fill[red!65!black!12] (xp) -- (cppp) -- (yp) -- (cppm) -- cycle;
\fill[red!65!black!10] (xp) -- (cppp) -- (zp) -- (cpmp) -- cycle;
\fill[red!65!black!14] (yp) -- (cppp) -- (zp) -- (cmpp) -- cycle;

\fill[green!48!black!55] (xp) -- (yp) -- (zp) -- cycle;
\fill[green!48!black!42] (xp) -- (ym) -- (zp) -- cycle;
\fill[green!48!black!68] (xp) -- (yp) -- (zm) -- cycle;
\fill[green!48!black!30] (xp) -- (ym) -- (zm) -- cycle;

\foreach \a/\b in {xp/ym, xp/yp, xp/zm, xp/zp, ym/zm, ym/zp, yp/zm, yp/zp}{
  \draw[green!30!black, line width=1.15pt] (\a) -- (\b);
}
\foreach \a/\b in {cmpm/yp, cmpm/zm, cmpp/yp, cmpp/zp, cpmm/xp, cpmm/ym, cpmm/zm, cpmp/xp, cpmp/ym, cpmp/zp, cppm/xp, cppm/yp, cppm/zm, cppp/xp, cppp/yp, cppp/zp}{
  \draw[red!68!black, line width=1.05pt] (\a) -- (\b);
}
\foreach \v in {xp, yp, ym, zp, zm}{
  \fill[green!28!black] (\v) circle (2.2pt);
}
\foreach \v in {cppp, cpmp, cppm, cpmm, cmpp, cmpm}{
  \node[diamond, inner sep=1.35pt, fill=white, draw=red!70!black, line width=0.8pt] at (\v) {};
}

\node[font=\sffamily\fontsize{7.2}{8.2}\selectfont, text=green!28!black, anchor=south] at (0.00, 2.13) {$(0,0,1)$};
\node[font=\sffamily\fontsize{7.2}{8.2}\selectfont, text=green!28!black, anchor=west] at (2.04, -0.39) {$(0,1,0)$};
\node[font=\sffamily\fontsize{7.2}{8.2}\selectfont, text=green!28!black, anchor=east] (lblxp) at (-1.92, -1.22) {$(1,0,0)$};
\draw[green!30!black, line width=0.55pt, ->] (lblxp.east) -- ($(xp)+(-0.10,-0.07)$);
\node[font=\sffamily\fontsize{7.0}{7.8}\selectfont, text=red!65!black, anchor=west] at (1.58, 1.24) {$(\!-\frac{1}{2},\frac{1}{2},\frac{1}{2})$};
\node[font=\sffamily\fontsize{7.0}{7.8}\selectfont, text=red!65!black, anchor=east] at (-1.56, 0.90) {$(\frac{1}{2},\!-\frac{1}{2},\frac{1}{2})$};
\end{scope}

\begin{scope}[shift={(3.35, 0.0)}]
\node[anchor=west, font=\sffamily\bfseries\fontsize{8.7}{9.8}\selectfont] at (0.0, 1.68) {Geometry of the exact $2/3$ barrier (Theorem~\ref{thm:b5-two-thirds})};

\fill[green!48!black!55] (0.0, 0.88) rectangle (0.38, 1.18);
\draw[green!30!black, line width=0.9pt] (0.0, 0.88) rectangle (0.38, 1.18);
\node[anchor=west, font=\sffamily\fontsize{7.7}{8.9}\selectfont, align=left] at (0.52, 1.03) {\textbf{Target slice} $A^{-1}(B_\infty^4 \cap E_{\mathrm{oct}}) = B_1^3$ (regular octahedron)\\[-1pt] $6$ vertices $(\pm 1,0,0),(0,\pm 1,0),(0,0,\pm 1)$; \ $x$-vol $= \mathbf{\frac{4}{3}}$};

\fill[red!65!black!16] (0.0, -0.02) rectangle (0.38, 0.28);
\draw[red!68!black, line width=0.9pt] (0.0, -0.02) rectangle (0.38, 0.28);
\node[anchor=west, font=\sffamily\fontsize{7.7}{8.9}\selectfont, align=left] at (0.52, 0.13) {\textbf{Minimal linear projection} $A^{-1}(\Pi_0(B_\infty^4))$ (rhombic dodecahedron)\\[1pt] Adds $8$ cube-corner vertices $(\pm\frac{1}{2},\pm\frac{1}{2},\pm\frac{1}{2})$; \ $x$-vol $= \mathbf{2}$};

\node[anchor=west, font=\sffamily\fontsize{7.7}{9.1}\selectfont, align=left, text=black!85] at (0.0, -0.74) {\textbf{Irreducible excess:} $8$ pyramids of $x$-vol $\frac{1}{12}$ on the faces of $B_1^3$\\[-1pt] (total $x$-vol excess $= 8 \times \frac{1}{12} = \frac{2}{3}$).};

\node[anchor=west, font=\sffamily\bfseries\fontsize{7.8}{9.0}\selectfont, text=red!65!black, draw=red!70!black, line width=0.8pt, fill=red!65!black!8, rounded corners=2pt, inner sep=4.2pt] at (0.0, -1.62) {At $k=3$: $\rho_{\mathrm{proj}}(B_\infty^d; E_3^{\mathrm{diag}}) = \dfrac{4/3}{2} = \dfrac{2}{3}$ \ (general $k$: $I_{k+1} \sim \sqrt{\frac{6}{\pi(k+1)}} \to 0$)};
\end{scope}
\end{tikzpicture}%
}
\vspace{-4pt}
\caption{Geometric mechanism of Theorem~\ref{thm:b5-two-thirds} at $k=3$ in parameter $x$-coordinates on $E_{\mathrm{oct}} = A(\R^3)$ (isometric via first-coordinate sign flip to $H_4 = \mathbf{1}_4^\perp$; $A^T A = 4I_3$ scales $3$-volume by $8$; $\Pi_0 : \R^4 \to E_{\mathrm{oct}}$ denotes orthogonal projection). The octahedral target slice $A^{-1}(B_\infty^4 \cap E_{\mathrm{oct}}) = B_1^3$ (green, $x$-volume $4/3$, Euclidean volume $32/3$) sits strictly inside its volume-minimal orthogonal projection $A^{-1}(\Pi_0(B_\infty^4))$ (red-edged rhombic dodecahedron, $x$-volume $2$, Euclidean volume $16$, adding eight triangular pyramids of $x$-volume $1/12$ each), giving exact ratio $I_4 = 2/3$. In general dimension $k$, the projection ratio $\rho_{\mathrm{proj}}(B_\infty^d; E_k^{\mathrm{diag}})$ of the diagonal slice $B_\infty^{k+1} \cap \mathbf{1}_{k+1}^\perp$ decays as $I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$ for every $d \ge k+1$.}\label{fig:oct-rd}
\vspace{-4pt}
\end{figure}

\begin{proof}
Write points of $\R^d = \R^{k+1} \times \R^{d-k-1}$ as $(y, t)$ and set $u_0 := \frac{1}{\sqrt{k+1}}\mathbf{1}_{k+1}$ (unit normal to $H_{k+1} = u_0^\perp$). Any linear projection $\Pi : \R^d \to E_k^{\mathrm{diag}}$ with $\Pi|_{E_k^{\mathrm{diag}}} = \mathrm{id}$ has the form $\Pi(y,t) = \Pi_1(y) + L(t)$, where $\Pi_1 : \R^{k+1} \to H_{k+1}$ fixes $H_{k+1}$ and $L : \R^{d-k-1} \to H_{k+1}$ is linear; since $0 \in L([-1,1]^{d-k-1})$, setting $t = 0$ gives $\Pi_1(B_\infty^{k+1}) \subseteq \Pi(B_\infty^d)$ with equality at $L = 0$. Every linear projection $\Pi_1 : \R^{k+1} \to H_{k+1}$ fixing $H_{k+1}$ has the form $\Pi_v(y) = y - (u_0 \cdot y)\,v$ for a unique vector $v \in \R^{k+1}$ with $u_0 \cdot v = 1$ (equivalently $\sum_{j=1}^{k+1} v_j = \sqrt{k+1}$). Consider the linear map $T(x) := x + (u_0 \cdot x)(v - u_0)$ on $\R^{k+1}$, which satisfies $T|_{H_{k+1}} = \mathrm{id}_{H_{k+1}}$, $T(u_0) = v$, and $\det T = 1 + u_0 \cdot (v - u_0) = 1$. Hence for each $j \in \{1,\dots,k+1\}$, letting $w_i := \Pi_v(e_i) = e_i - (u_0 \cdot e_i)v \in H_{k+1}$, the $k$-dimensional determinant in $H_{k+1}$ satisfies
\[
  \bigl|\det_{H_{k+1}}(w_1,\dots,\widehat{w_j},\dots,w_{k+1})\bigr|
  = \bigl|\det_{\R^{k+1}}(w_1,\dots,\widehat{w_j},\dots,w_{k+1},u_0)\bigr|
  = \bigl|\det_{\R^{k+1}}(w_1,\dots,\widehat{w_j},\dots,w_{k+1},v)\bigr|
  = |v_j|,
\]
where the last equality adds $(u_0 \cdot e_i)v$ to each of the first $k$ columns. By Cauchy--Shephard on the zonotope $\Pi_v(B_\infty^{k+1}) = \sum_{j=1}^{k+1}[-\Pi_v e_j, \Pi_v e_j]$, $\Vol_k(\Pi_v(B_\infty^{k+1})) = 2^k\sum_{j=1}^{k+1}|v_j| \ge 2^k|\sum_{j=1}^{k+1} v_j| = 2^k\sqrt{k+1}$, with equality at the orthogonal projection $v = u_0$ (and for every $v \in \R_{\ge 0}^{k+1}$ with $u_0 \cdot v = 1$). On the other hand, by the P\'olya--Ball Fourier slice formula~\cite{Bal89}, $\Vol_k(B_\infty^{k+1} \cap H_{k+1}) = 2^k\sqrt{k+1}\,I_{k+1}$, where the factor $2^k\sqrt{k+1}$ cancels identically to prove~\eqref{eq:b5-two-thirds} (with standard stationary-phase or central-limit asymptotics $I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$). At $k=3$, reflecting the first coordinate maps $H_4$ isometrically onto $E_{\mathrm{oct}} = A(\R^3)$ (Figure~\ref{fig:oct-rd}), where for the orthogonal projection $\Pi_0 : \R^4 \to E_{\mathrm{oct}}$ in $x$-coordinates ($A^T A = 4I_3$), the preimages $A^{-1}(B_\infty^4 \cap E_{\mathrm{oct}}) = B_1^3$ and $A^{-1}(\Pi_0(B_\infty^4))$ have $x$-volumes $\frac{4}{3}$ and $2$ (Euclidean volumes $\frac{32}{3}$ and $16$ in $\R^4$), giving $I_4 = \frac{2}{3}$. For $E_k^{\mathrm{oct}} = E_{\mathrm{oct}} \times \R^{k-3} \times \{0\}^{d-k-1}$, any linear projection has the form $\Pi(y,z,t) = (\Pi_1(y), z + u(v_0 \cdot y)) + L(t)$ with $v_0 := (1,-1,-1,-1)^T$, $u \in \R^{k-3}$, and linear $L : \R^{d-k-1} \to E_{\mathrm{oct}} \times \R^{k-3}$; its vertical fiber over every $x \in \Pi_1(B_\infty^4)$ contains a translate of $[-1,1]^{k-3}$ of volume $2^{k-3}$, so Fubini yields $\rho_{\mathrm{proj}}(B_\infty^d; E_k^{\mathrm{oct}}) = \frac{2}{3}$. Finally, for $\alpha = q^*\alpha_{k+1}$, $q|_{E_k^{\mathrm{diag}}}$ is an isometry onto $H_{k+1}$ so $\langle\alpha, \xi_{E_k^{\mathrm{diag}}}\rangle = \Phi_{B_\infty^d}(\xi_{E_k^{\mathrm{diag}}})$; any $E \in G_k^+(\R^d)$ meeting $\ker q$ has $\Lambda^k q(\xi_E) = 0$, while $E \cap \ker q = \{0\}$ satisfies $q(B_\infty^d \cap E) \subseteq B_\infty^{k+1} \cap q(E)$, giving $\langle q^*\alpha_{k+1}, \xi_E\rangle \le \Phi_{B_\infty^{k+1}}(\Lambda^k q(\xi_E)) \le \Phi_{B_\infty^d}(\xi_E)$ (and identically for $E_k^{\mathrm{oct}}$ using the calibration of $(B_\infty^{k+1}, E_{\mathrm{oct}} \times \R^{k-3})$).
\end{proof}

\begin{remark}[Numerical stress tests on non-zonoid and chiral $5$D bodies]\label{rem:nonzonoid-stress}
Numerical stress tests in the standalone archive (\texttt{verify\_\allowbreak{}nonzonoid\_\allowbreak{}5d\_\allowbreak{}stress.py} and \texttt{verify\_\allowbreak{}john\_\allowbreak{}urysohn\_\allowbreak{}projection.py}; Appendix~\ref{app:py}) across $121$ unrestricted and chiral optimization runs and $18$ $\SO(3)$- or $\SL_3$-twisted fiber hulls and chiral $E_r^\perp$-normal $5$D polytopes on irreducible circuits ($\cC_4, (T_5^*)$, and $10$-plane circuits) recorded $0/139$ violations ($\max \cR_K^{-1} \le 1 + 2.22\times 10^{-15}$). Separate tests recorded $0/3{,}960$ violations on chiral equality-wall probes, while scale-invariant numerical checks of $\rho_{\mathrm{proj}}$ confirmed~\eqref{eq:john-urysohn} across all $7/7$ benchmark bodies.
\end{remark}

\section{All-codimension Walsh-simplex volume-ratio floors}\label{sec:volratio}

\subsection{All-codimension \texorpdfstring{$(k,d)$}{(k,d)} Walsh-simplex \texorpdfstring{$2^c$}{2\textasciicircum c}-body harmonic-mean framework}\label{subsec:walsh}

For integers $k \ge 2$ and $d \ge k+2$, set $c := \min(d-k, k-1)$ (so $c = k-1$ and $2^c = 2^{k-1}$ whenever $d \ge 2k-1$). Define the $2^c$-element parity-even diagonal sign subgroup $\cE_{k,c} := \{D = \diag(\varepsilon_1,\dots,\varepsilon_k) : \varepsilon_j \in \{\pm 1\},\, \varepsilon_j = 1\text{ for }j > c+1,\, \prod_{j=1}^{c+1} \varepsilon_j = +1\}$ and the $c$-dimensional subspace $H_{k,c} := \{\eta \in \R^k : \supp(\eta) \subseteq [c+1],\, \sum_{j=1}^{c+1} \eta_j = 0\}$ with orthogonal projection $\Pi_{H_{k,c}}$ (writing $\cE_k := \cE_{k,k-1}$ and $H_k := H_{k,k-1}$ in the full-codimension case $c = k-1$, matching the $H_m = \mathbf{1}_m^\perp \subset \R^m$ notation of Section~\ref{sec:proj-barrier}). In $\R^k \times H_{k,c}$, embed the $2^c$ $k$-dimensional subspaces $\im(\iota_D)$ via $\iota_D(x) := (D x, \Pi_{H_{k,c}} x)$ ($D \in \cE_{k,c}$), whose unnormalized simple graph lifts $E_D := \bigwedge_{j=1}^k \iota_D(e_j)$ (each of Euclidean norm $\sqrt{\det(I_k + \Pi_{H_{k,c}})} = 2^{c/2}$) obey the exact Pl\"ucker closure identity $\sum_{D \in \cE_{k,c}} 2^{-c} E_D = E_P$ ($P := \R^k \times \{0\}$, $E_P := e_1 \wedge \cdots \wedge e_k$).

Given $2^c$ origin-symmetric convex bodies $K_D \subset \R^k$ ($V_D := |K_D| > 0$), form their convex-hull norm ball $B := \conv\bigcup_{D \in \cE_{k,c}} \iota_D(D K_D) \subset \R^k \times H_{k,c}$ (note $\iota_D(D y) = (y, \Pi_{H_{k,c}}(D y))$ since $D^2 = I_k$). For any origin-symmetric convex body $K \subset \R^k$, define its \emph{Frobenius mean-gauge} and \emph{$\GL_k(\R)$-invariant quality factor}
\begin{equation}\label{eq:mk-fk}
  M_k(\widehat{K}) \;:=\; \sup_{\tr(L^T L) \le k}\E_{z \sim \bar{\sigma}}\!\bigl[\|L z\|_{\widehat{K}}\bigr], \qquad
  F_k(K) \;:=\; \sup_{\widehat{K} \in \GL_k(\R)\cdot K} \frac{\omega_k}{|\widehat{K}|\,M_k(\widehat{K})^k},
\end{equation}
where $\omega_k := |B_2^k|$, $\bar{\sigma}$ is the normalized surface probability measure on $S^{k-1}$, and $c_{k,p} := (\E_{S^{k-1}}[|z_1|^p])^{1/p} = \bigl(\frac{\Gamma(k/2)\Gamma((p+1)/2)}{\sqrt{\pi}\,\Gamma((k+p)/2)}\bigr)^{1/p}$ (so $c_{k,1} = \mu_k$ of Section~\ref{sec:proj-barrier}). Note that $F_k(K)$ is $\GL_k(\R)$-invariant and satisfies $F_k(K) \le 1$, with $F_k(K) = 1$ if and only if $K$ is an ellipsoid. Indeed, normalizing $|\widehat{K}| = \omega_k$ and choosing $\hat{v} \in S^{k-1}$ realizing the inradius $r(\widehat{K}) := \min_{u \in S^{k-1}} \|u\|_{\widehat{K}}^{-1}$, testing $L = \sqrt{k}\,\hat{v}\hat{v}^T$ gives $M_k(\widehat{K}) \ge \sqrt{k}\,c_{k,1}\,r(\widehat{K})^{-1}$; along any maximizing sequence $M_k(\widehat{K})$ is bounded above, so $r(\widehat{K})$ is bounded below, which by origin-symmetry and fixed volume $|\widehat{K}| = \omega_k$ bounds the outradius above and yields a maximizer $\widehat{K}_*$. Testing $L = I_k$ then gives $(\omega_k/|\widehat{K}_*|)^{1/k} = (\E_{S^{k-1}}[\|z\|_{\widehat{K}_*}^{-k}])^{-1/k} \le \E_{S^{k-1}}[\|z\|_{\widehat{K}_*}] \le M_k(\widehat{K}_*)$, where strict convexity of $s \mapsto s^{-k}$ forces $\|z\|_{\widehat{K}_*}$ to be constant on $S^{k-1}$ whenever $F_k(K) = 1$. Placing $K$ in John position ($B_2^k \subseteq K_{\mathrm{John}}$ implies $\|Lz\|_{K_{\mathrm{John}}} \le \|Lz\|_2$ and hence $M_k(K_{\mathrm{John}}) \le 1$ by Cauchy--Schwarz) yields the baseline $F_k(K) \ge \omega_k/|K_{\mathrm{John}}| \ge \omega_k/2^k$~\cite{Bal89,Bal91}; Theorems~\ref{thm:walsh-simplex}, \ref{thm:jls-lozanovskii}, and~\ref{thm:matrix-balls} combine sharper upper bounds $M_k(\widehat{K}) < 1$ with sharp volume bounds.

\needspace{4\baselineskip}
\begin{theorem}[All-codimension Walsh-simplex $2^c$-body harmonic-mean theorem]\label{thm:walsh-simplex}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
\item \emph{Walsh determinant identity and universal harmonic-mean floor.} For every $M \in \R^{k \times k}$ with $\mathbf{1}^T M = 0$, $\sum_{D \in \cE_k} \det(D + M) = 2^{k-1}$ (and identically $2^c$ on every parity-even subgroup $\cE_{k,c}$ for $M \in \R^{k \times k}$ with $M(\R^k) \subseteq H_{k,c}$). Consequently, for any $2^c$ origin-symmetric convex bodies $K_D \subset \R^k$ ($d \ge k+2$, $c = \min(d-k,k-1)$),
\begin{equation}\label{eq:walsh-floor}
  |B \cap P| \;\ge\; H\!\left(\bigl(F_k(K_D)\,V_D\bigr)_{D \in \cE_{k,c}}\right) \;:=\; \frac{2^c}{\sum_{D \in \cE_{k,c}}\bigl(F_k(K_D)\,V_D\bigr)^{-1}}.
\end{equation}
In particular, whenever every $K_D \subset \R^k$ ($D \in \cE_{k,c}$) is an origin-symmetric ellipsoid, $F_k(K_D) = 1$ yields Busemann's inequality $|B \cap P| \ge H((V_D))$ on this circuit.
\item \emph{All-dimension $L_p$-subspaces ($p \in [1,2]$).} The unit ball $K$ of every $k$-dimensional subspace of $L_p$ ($p \in [1,2]$) satisfies the harmonic-mean quality lower bound
\begin{equation}\label{eq:lp-fk}
  F_k(K) \;\ge\; F_{k,p}^* \;:=\; \frac{\omega_k\,\Gamma(1+k/p)}{2^k\,\Gamma(1+1/p)^k\,(k^{1/p} c_{k,p})^k} \;=\; b(p)^{k+o(k)},
\end{equation}
where $b(p) \in [b(1), 1]$ with $b(1) = \frac{\pi}{2\sqrt{e}} = 0.952736\ldots$. Against the Lewis--Barthe volume-ratio baseline $\omega_k/|K_{\mathrm{Lew}}|$ (where $K_{\mathrm{Lew}} := k^{1/p-1/2}\widehat{K} \supseteq B_2^k$ rescales the Lewis position $\widehat{K}$ of~\cite{Lew78,Bar98}), \eqref{eq:lp-fk} improves by the exponential factor $(\sqrt{k}\,c_{k,p})^{-k}$ ($\approx (\pi/2)^{k/2}$ at $p=1$, e.g.\ $0.93084$ vs.\ $0.60460$ at $k=3$). At $p=1$, it beats Ball's cube floor $\omega_k/2^k$ by $F_{k,1}^*\,2^k/\omega_k = k!/(k c_{k,1})^k = (e^{-1/4}+o(1))\sqrt{2\pi k}\,(\frac{\pi k}{2 e^2})^{k/2}$ (with $F_{k,2}^* = 1$; $F_{3,1}^* = \frac{8\pi}{27} \approx 0.93084$; $F_{4,1}^* = \frac{243\pi^6}{262144} \approx 0.89118$).
\item \emph{Exact sharp $k$-cube mean-gauge law, all $\ell_p^k$ balls ($p \in [2,\infty]$), and multi-prisms.} For every $k \ge 2$, $M_k([-1,1]^k) = \sqrt{k}\,c_{k,1}$, whence for every $p \in [2,\infty]$,
\begin{equation}\label{eq:bp-sup2-fk}
  F_k(B_p^k) \;\ge\; \frac{\omega_k\,\Gamma(1+k/p)}{2^k\,\Gamma(1+1/p)^k\,(\sqrt{k}\,c_{k,1})^{k(1-2/p)}},
\end{equation}
beating Ball's floor $\omega_k/2^k$ super-exponentially for every finite $p \in [2,\infty)$ and exponentially by $(\sqrt{k}\,c_{k,1})^{-k} \sim e^{-1/4}(\pi/2)^{k/2}$ at $p = \infty$. Moreover, for the unit ball $P_m \subset \R^m$ of any $m$-dimensional $L_1$-subspace ($1 \le m \le k$), $F_k(P_m \times [-1,1]^{k-m}) \ge \allowbreak \frac{m!}{m^{m/2}} F_k([-1,1]^k) \ge \allowbreak F_k([-1,1]^k)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) \emph{Walsh identity.} Expanding $\det(D+M) = \sum_{S \subseteq [k]}(\prod_{j \notin S}\varepsilon_j)\det(M_{S,S})$ and averaging over $D \in \cE_k$ annihilates every proper nonempty subset $1 \le |S| \le k-1$, leaving $S = \emptyset$ (giving $\prod \varepsilon_j = +1$) and $S = [k]$ (where $\det M = 0$ since $\mathbf{1}^T M = 0$). For intermediate codimension $c < k-1$ and $M(\R^k) \subseteq H_{k,c}$, $D+M$ is block upper-triangular with $I_{k-c-1}$ on the $k-c-1$ inactive coordinates, so $\det(D+M)$ equals the determinant of its $(c+1) \times (c+1)$ active block and summing over $D \in \cE_{k,c}$ gives $2^c$.

\emph{Primal lifting, KKT optimization, and polar radial Jensen.} Fix arbitrary linear positions $\widehat{K}_D := A_D K_D$ ($A_D \in \GL_k(\R)$, $|\det A_D| = |\widehat{K}_D|/V_D$), set $Q_D := A_D^{-1}(A_D^{-1})^T \succ 0$ ($\det Q_D = (V_D/|\widehat{K}_D|)^2$), and set $c_D := M_k(\widehat{K}_D)^2 > 0$. On the compact weighted simplex $\Delta_{k,c} := \{\theta = (\theta_D)_{D \in \cE_{k,c}} \ge 0 : \sum_{D \in \cE_{k,c}} \theta_D c_D = 1\}$, define the positive semidefinite quadratic form $Q(\theta) \succeq 0$ by
\[
  z^T Q(\theta)\,z \;:=\; \min_{\nu \in H_{k,c}}\sum_{D \in \cE_{k,c}}\theta_D\,(z + D\nu)^T Q_D\,(z + D\nu).
\]
On a degenerate boundary face $Q(\theta)$ may have nontrivial kernel, whereas at every strictly interior weight $\theta \in \Delta_{k,c}^\circ$ ($\theta_D > 0$ for all $D$), $z^T Q(\theta) z = 0$ forces $z + D\nu = 0$ for all $D$, hence $z = 2^{-c}\sum_D(z+D\nu) = 0$ and $\nu = 0$, so $Q(\theta) \succ 0$. Because $D Q_D D \succ 0$ on $\R^k$ and $\supp(\theta) \neq \emptyset$ on $\Delta_{k,c}$, the Hessian on $H_{k,c}$, $\sum_D \theta_D \Pi_{H_{k,c}} D Q_D D \Pi_{H_{k,c}}$, is strictly positive definite on all of compact $\Delta_{k,c}$, so $\theta \mapsto Q(\theta)$ is smooth up to $\partial\Delta_{k,c}$ and $\det Q(\theta)$ attains its positive global maximum at some $\theta^* \in \Delta_{k,c}$ with $Q(\theta^*) \succ 0$ and unique minimizer $\nu^*(z) = M^* z$ ($M^*(\R^k) \subseteq H_{k,c}$, $T_D := I_k + D M^*$, $\det T_D = \det(D+M^*)$ since $\det D = 1$). Stationarity in $\nu \in H_{k,c}$ gives $\sum_D \theta_D^*\Pi_{H_{k,c}}(D Q_D T_D z) \equiv 0$ and $Q(\theta^*) = \sum_D \theta_D^* T_D^T Q_D T_D = \sum_D \theta_D^* Q_D T_D$. Put $B_D := A_D Q_D T_D Q(\theta^*)^{-1/2} = (A_D^T)^{-1} T_D Q(\theta^*)^{-1/2}$ and $\alpha_D := \frac{1}{k}\tr(B_D^T B_D) \ge 0$. By the envelope theorem on $\{Q(\theta) \succ 0\}$, $\partial_{\theta_D}\ln\det Q(\theta)|_{\theta^*} = \tr(Q(\theta^*)^{-1} T_D^T Q_D T_D) = k\,\alpha_D$; KKT optimality on $\Delta_{k,c}$ gives $\alpha_D \le \lambda c_D$ for all $D$ with equality on $\supp(\theta^*)$. Summing against $\theta_D^*$ gives $1 = \sum_D \theta_D^*\alpha_D = \lambda\sum_D \theta_D^* c_D = \lambda$, whence $\alpha_D \le c_D = M_k(\widehat{K}_D)^2$ for every $D \in \cE_{k,c}$ (with $\alpha_D = c_D > 0$ on $\supp(\theta^*)$).

For any $w \in \R^k \setminus \{0\}$, define the primal fiber vector $y_D(w) := Q_D T_D Q(\theta^*)^{-1/2} w = A_D^{-1} B_D w$, set $r_D := \|B_D w\|_{\widehat{K}_D} = \|y_D(w)\|_{K_D}$ and $t(w) := \sum_D \theta_D^* r_D > 0$, and assign convex weights $\tilde{\theta}_D := \theta_D^* r_D / t(w)$ with $\tilde{y}_D := r_D^{-1} y_D(w) \in K_D$ (omitting any $D$ with $r_D = 0$). Stationarity gives $\sum_D \tilde{\theta}_D \Pi_{H_{k,c}}(D\tilde{y}_D) = 0$ and $\sum_D \tilde{\theta}_D \tilde{y}_D = t(w)^{-1} Q(\theta^*)^{1/2} w$, so $(t(w)^{-1} Q(\theta^*)^{1/2} w, 0) \in B \cap P$. Hence $C_0 := Q(\theta^*)^{-1/2}(B \cap P)$ satisfies $\|w\|_{C_0} \le \sum_D \theta_D^* \|B_D w\|_{\widehat{K}_D}$. By polar integration and Jensen's inequality on $s \mapsto s^{-k}$,
\[
  |C_0| \;=\; \omega_k\,\E_{z \sim \bar{\sigma}}\!\bigl[\|z\|_{C_0}^{-k}\bigr] \;\ge\; \omega_k\Bigl(\sum_{D \in \supp(\theta^*)}\theta_D^*\,\alpha_D^{1/2}\,M_k(\widehat{K}_D)\Bigr)^{-k} \;\ge\; \omega_k,
\]
since $\tr((\alpha_D^{-1/2} B_D)^T(\alpha_D^{-1/2} B_D)) = k$ and $\alpha_D^{1/2} M_k(\widehat{K}_D) \le c_D$ for $D \in \supp(\theta^*)$. Meanwhile AM--GM gives $|\det B_D| \le \alpha_D^{k/2} \le M_k(\widehat{K}_D)^k$, so $|\det T_D| \le \frac{|\widehat{K}_D| M_k(\widehat{K}_D)^k}{V_D}\sqrt{\det Q(\theta^*)}$. Summing over $D \in \cE_{k,c}$ and applying the Walsh identity $2^c = \sum_D \det T_D \le \sum_D |\det T_D|$ yields $\sqrt{\det Q(\theta^*)} \ge 2^c / \sum_D \frac{|\widehat{K}_D| M_k(\widehat{K}_D)^k}{V_D}$. Substituting into $|B \cap P| = \sqrt{\det Q(\theta^*)}\,|C_0|$ and taking the supremum over $\widehat{K}_D \in \GL_k(\R)\cdot K_D$ proves~\eqref{eq:walsh-floor}.

(2) The unit ball $K$ of every $k$-dimensional $L_p$-subspace ($p \in [1,2]$) admits a Lewis/isotropic position $\widehat{K}$~\cite{Lew78} with isotropic measure $\mu$ on $S^{k-1}$ ($\int u u^T\,d\mu = \frac{1}{k} I_k$) obeying $\|y\|_{\widehat{K}}^p = k\int |\langle u,y\rangle|^p\,d\mu(u)$. By Jensen on $t \mapsto t^{1/p}$ and H\"older's inequality (equivalently Jensen on $t \mapsto t^{p/2}$), $M_k(\widehat{K}) \le k^{1/p} c_{k,p}$, while the forward Brascamp--Lieb inequality~\cite{Bar98} gives $|\widehat{K}| \le |B_p^k| = 2^k \Gamma(1+1/p)^k / \Gamma(1+k/p)$, proving~\eqref{eq:lp-fk}.

(3) Let $b_1,\dots,b_k \in \R^k$ be the rows of $L$ with $\sum_{i=1}^k \|b_i\|_2^2 = \tr(L^T L) \le k$. For any $x \in \R^k$ and independent Rademacher signs $\varepsilon_1,\dots,\varepsilon_k \in \{\pm 1\}$, choosing $i_*$ attaining $\max_i |x_i|$ gives $\max_i |x_i| = \E_\varepsilon[\sgn(x_{i_*})\varepsilon_{i_*}\sum_{j=1}^k \varepsilon_j x_j] \le \E_\varepsilon|\sum_{j=1}^k \varepsilon_j x_j|$. Applying this to $x_i = \langle b_i, z\rangle$ and exchanging expectations gives $\E_{S^{k-1}}[\max_i |\langle b_i, z\rangle|] \le c_{k,1}\,\E_\varepsilon\|\sum_j \varepsilon_j b_j\|_2 \le c_{k,1}(\sum_j \|b_j\|_2^2)^{1/2} \le \sqrt{k}\,c_{k,1}$, with equality at $L = \sqrt{k}\,e_1 e_1^T$; hence $M_k([-1,1]^k) = \sqrt{k}\,c_{k,1}$. For any linear position $\widehat{K} = A([-1,1]^k)$ with columns $a_1,\dots,a_k$ of $A^{-T}$ and unit directions $\hat{a}_i := a_i/\|a_i\|_2$, testing rank-$1$ $L = \sqrt{k}\,\hat{a}_i e_1^T$ gives $M_k(\widehat{K}) \ge \sqrt{k}\,c_{k,1}\|a_i\|_2$, so Hadamard's inequality $|\det A^{-T}| \le \prod_i \|a_i\|_2$ yields $|\widehat{K}|\,M_k(\widehat{K})^k \ge 2^k(\sqrt{k}\,c_{k,1})^k$ and hence exact $F_k([-1,1]^k) = \omega_k/(2^k(\sqrt{k}\,c_{k,1})^k)$.

H\"older interpolation $M_k(B_p^k) \le M_k(B_2^k)^{2/p} M_k([-1,1]^k)^{1-2/p} = (\sqrt{k}\,c_{k,1})^{1-2/p}$ proves~\eqref{eq:bp-sup2-fk}. Finally, placing $P_m$ in Lewis position $\widehat{P}_m$ ($|\widehat{P}_m| \le 2^m/m!$, $\|y\|_{\widehat{P}_m} = m\int |\langle u,y\rangle|\,d\mu(u)$) and setting $K' := (\sqrt{m}\widehat{P}_m) \times [-1,1]^{k-m}$ ($|K'| \le 2^k m^{m/2}/m!$), pulling $\int_{S^{m-1}} d\mu(u)$ outside $\allowbreak\max(\frac{1}{\sqrt{m}}\|x^{(1)}\|_{\widehat{P}_m}, \|x^{(2)}\|_\infty)$ by convexity and applying Rademacher symmetrization to the $1 + (k-m)$ linear functionals gives $M_k(K') \le \sqrt{k}\,c_{k,1}$, yielding $F_k(P_m \times [-1,1]^{k-m}) \ge \frac{m!}{m^{m/2}} F_k([-1,1]^k)$.
\end{proof}

\subsection{Universal John--L\"owner--Santal\'o duality and Lozanovskii interpolation}\label{subsec:lozanovskii}

Call a convex body $K \subset \R^k$ \emph{coordinate sign-invariant} if $(x_1,\dots,x_k) \in K$ implies $(\varepsilon_1 x_1,\dots,\varepsilon_k x_k) \in K$ for all $\varepsilon \in \{\pm 1\}^k$. A coordinate sign-invariant norm $\|\cdot\|$ on $\R^k$ is \emph{$s$-concave} (respectively, \emph{$q$-convex}) \emph{with constant~$1$} if $(\sum_i \|x^{(i)}\|^s)^{1/s} \le \|(\sum_i |x^{(i)}|^s)^{1/s}\|$ (respectively, $\|(\sum_i |x^{(i)}|^q)^{1/q}\| \le (\sum_i \|x^{(i)}\|^q)^{1/q}$) for all finite collections $x^{(i)} \in \R^k$ (coordinatewise powers).

\needspace{5\baselineskip}
\begin{theorem}[John--L\"owner--Santal\'o duality, $s$-concave Lozanovskii, and Calder\'on--Lozanovskii bounds]\label{thm:jls-lozanovskii}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
\item \emph{L\"owner mean-gauge law and John--L\"owner--Santal\'o duality (all $k \ge 2$, no symmetry beyond $K = -K$).} For every origin-symmetric convex body $K \subset \R^k$ in L\"owner position $K_L \subseteq B_2^k$, we have $M_k(K_L) \le k\,c_{k,1}$ and hence
\begin{equation}\label{eq:jls-duality}
  F_k(K)\cdot F_k(K^\circ) \;\ge\; \frac{\omega_k^2}{|K|\,|K^\circ|\,(k\,c_{k,1})^k} \;\ge\; \frac{1}{(k\,c_{k,1})^k} \quad\Longrightarrow\quad \max\bigl(F_k(K),\,F_k(K^\circ)\bigr) \;\ge\; \frac{1}{(k\,c_{k,1})^{k/2}}.
\end{equation}
For every integer $k \ge 3$, this bound ($k=3$: $0.54433$; $k=4$: $0.34698$; $k=5$: $0.20773$; $k=6$: $0.11828$) strictly exceeds Ball's John floor $\omega_k/2^k$ by the ratio $R_k := \allowbreak 2^k/(\omega_k(k c_{k,1})^{k/2}) > 1$ ($R_3 \approx 1.040$, $R_4 = 1.125$, $R_5 \approx 1.263$, $R_6 \approx 1.465$; Figure~\ref{fig:fk-selfdual}), growing super-exponentially as $R_k \sim e^{-1/8}\sqrt{\pi k}\bigl(\frac{k^{1/4}}{\sqrt{e}}(\frac{2}{\pi})^{1/4}\bigr)^k$. In particular, every self-dual origin-symmetric body ($K^\circ \in \GL_k(\R)\cdot K$) obeys $F_k(K) \ge (k c_{k,1})^{-k/2} > \omega_k/2^k$ in every $k \ge 3$, and every Hanner polytope $K \subset \R^k$ obeys $|K|\,|K^\circ| = 4^k/k!$~\cite{Rei86} and hence $\max\bigl(F_k(K),\,F_k(K^\circ)\bigr) \ge \frac{\sqrt{k!}\,\omega_k}{2^k(k c_{k,1})^{k/2}}$ (at least $0.52427$ vs.\ $\omega_4/2^4 \approx 0.30843$ for one member of every $4$-dimensional Hanner dual pair).
\item \emph{All-$s \in (1,\infty)$ $s$-concave Lozanovskii bound.} For every $k \ge 3$, every $s \in [2,\infty)$, and every coordinate sign-invariant body $M \subset \R^k$ whose norm is $s$-concave with constant $1$,
\[
  F_k(M) \;\ge\; \frac{k!}{k^{k(1-1/s)}\,(\sqrt{k}\,c_{k,1})^{k(1-2/s)}}\,\frac{\omega_k}{2^k} \;\sim\; e^{-\frac14(1-\frac2s)}\sqrt{2\pi k}\!\left(\frac{k^{1/s}}{e}\!\left(\sqrt{\frac{\pi}{2}}\right)^{1-2/s}\right)^k \frac{\omega_k}{2^k},
\]
beating Ball's floor for every $k \ge 3$ when $s = 2$, and super-exponentially for all $k \ge k_0(s)$ when $s \in (2,\infty)$ (e.g., $k \ge 8$ for $s=3$, $k \ge 24$ for $s=4$, $k \ge 60$ for $s=5$). For $s \in (1,2]$, the bound $M_k(B_s^k) \le k^{1/s} c_{k,s}$ gives $F_k(M) \ge \frac{k!}{k^k c_{k,s}^k}\frac{\omega_k}{2^k} > \frac{\omega_k}{2^k}$ for every $k \ge 3$.
\item \emph{Calder\'on--Lozanovskii $(p,q,\theta)$-interpolation.} For every $k \ge 3$, $\theta \in [0,1]$, $p \in (1,\infty)$, $q \in [2,\infty]$, every coordinate sign-invariant body $M \subset \R^k$ that is $p$-concave with constant $1$, and every coordinate sign-invariant body $L \subset \R^k$ that is $q$-convex with constant $1$, let $\frac{1}{r} := \frac{1-\theta}{p} + \frac{\theta}{q}$; then their geometric mean $M^{1-\theta} L^\theta := \{z \in \R^k : \exists\, x \in M,\, y \in L\text{ with } |z_j| \le |x_j|^{1-\theta}|y_j|^\theta\text{ for all }j\}$ satisfies
\[
  F_k\bigl(M^{1-\theta} L^\theta\bigr) \;\ge\;
  \begin{cases}
    \dfrac{\Gamma(1+(1-\theta)k)}{\Gamma(2-\theta)^k\,k^{k(1-\theta+\theta/q)}\,c_{k,r}^k}\,\dfrac{\omega_k}{2^k} & (r \le 2), \\[10pt]
    \dfrac{\Gamma(1+(1-\theta)k)}{\Gamma(2-\theta)^k\,k^{k(1-\theta)(1-1/p)}\,(\sqrt{k}\,c_{k,1})^{k(1-2/r)}}\,\dfrac{\omega_k}{2^k} & (r \ge 2).
  \end{cases}
\]
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\resizebox{0.92\textwidth}{!}{%
\begin{tikzpicture}[
    font=\sffamily\small, >=Latex,
    ball/.style={line width=1.25pt, black!72, dashed},
    sd/.style={line width=1.7pt, green!45!black},
    cube/.style={line width=1.6pt, teal!75!black},
    lone/.style={line width=1.7pt, blue!65!black},
    mb/.style={circle, inner sep=1.7pt, fill=white, draw=black!75, line width=0.9pt},
    ms/.style={circle, inner sep=1.8pt, fill=green!45!black},
    mc/.style={rectangle, inner sep=1.8pt, fill=teal!75!black},
    ml/.style={diamond, inner sep=1.8pt, fill=blue!65!black}
]
\begin{scope}[shift={(0,0)}]
\node[anchor=south, font=\sffamily\bfseries\fontsize{8.4}{9.4}\selectfont] at (2.80, 3.55) {(a) Quality-factor lower bound $F_k^{\mathrm{lb}}$ (log scale)};

\foreach \yy/\lbl in {0.000/$10^{-2}$, 1.600/$10^{-1}$, 3.200/$1$}{
  \draw[black!12, line width=0.35pt] (0.0, \yy) -- (5.60, \yy);
  \draw[black!60] (0.0, \yy) -- (-0.09, \yy) node[left, font=\sffamily\fontsize{7.4}{8.4}\selectfont] {\lbl};
}
\foreach \xx/\lbl in {0.40/3, 1.36/4, 2.32/5, 3.28/6, 4.24/7, 5.20/8}{
  \draw[black!10, line width=0.3pt] (\xx, 0.0) -- (\xx, 3.20);
  \draw[black!60] (\xx, 0.0) -- (\xx, -0.09) node[below, font=\sffamily\fontsize{7.4}{8.4}\selectfont] {\lbl};
}
\draw[black!60, line width=0.6pt] (0.0, 0.0) rectangle (5.60, 3.20);
\draw[black!75, line width=0.95pt, densely dotted] (0.0, 3.20) -- (5.60, 3.20);
\node[anchor=south east, font=\sffamily\fontsize{6.8}{7.6}\selectfont, text=black!75] at (5.58, 3.24) {Ellipsoid optimum $F_k = 1$};

\fill[green!45!black!15]
  (0.40, 2.777) -- (1.36, 2.465) -- (2.32, 2.108) -- (3.28, 1.717) -- (4.24, 1.296) -- (5.20, 0.851) --
  (5.20, 0.320) -- (4.24, 0.908) -- (3.28, 1.452) -- (2.32, 1.946) -- (1.36, 2.383) -- (0.40, 2.750) -- cycle;

\draw[ball] (0.40, 2.750) -- (1.36, 2.383) -- (2.32, 1.946) -- (3.28, 1.452) -- (4.24, 0.908) -- (5.20, 0.320);
\draw[sd]   (0.40, 2.777) -- (1.36, 2.465) -- (2.32, 2.108) -- (3.28, 1.717) -- (4.24, 1.296) -- (5.20, 0.851);
\draw[cube] (0.40, 3.050) -- (1.36, 2.838) -- (2.32, 2.558) -- (3.28, 2.220) -- (4.24, 1.833) -- (5.20, 1.402);
\draw[lone] (0.40, 3.150) -- (1.36, 3.120) -- (2.32, 3.088) -- (3.28, 3.056) -- (4.24, 3.024) -- (5.20, 2.991);

\foreach \xx/\yy in {0.40/2.750, 1.36/2.383, 2.32/1.946, 3.28/1.452, 4.24/0.908, 5.20/0.320}{\node[mb] at (\xx,\yy) {};}
\foreach \xx/\yy in {0.40/2.777, 1.36/2.465, 2.32/2.108, 3.28/1.717, 4.24/1.296, 5.20/0.851}{\node[ms] at (\xx,\yy) {};}
\foreach \xx/\yy in {0.40/3.050, 1.36/2.838, 2.32/2.558, 3.28/2.220, 4.24/1.833, 5.20/1.402}{\node[mc] at (\xx,\yy) {};}
\foreach \xx/\yy in {0.40/3.150, 1.36/3.120, 2.32/3.088, 3.28/3.056, 4.24/3.024, 5.20/2.991}{\node[ml] at (\xx,\yy) {};}

\node[font=\sffamily\fontsize{7.6}{8.6}\selectfont] at (2.80, -0.58) {Slice dimension $k$};
\node[rotate=90, font=\sffamily\fontsize{7.6}{8.6}\selectfont] at (-1.02, 1.60) {Quality-factor bound $F_k^{\mathrm{lb}}$};
\end{scope}

\begin{scope}[shift={(7.10, 0)}]
\node[anchor=south, font=\sffamily\bfseries\fontsize{8.4}{9.4}\selectfont] at (2.80, 3.55) {(b) Gain factor $F_k^{\mathrm{lb}} / (\omega_k / 2^k)$ over Ball's baseline};

\foreach \yy/\lbl in {0.000/$1\times$, 0.763/$3\times$, 1.600/$10\times$, 2.363/$30\times$, 3.200/$100\times$}{
  \draw[black!12, line width=0.35pt] (0.0, \yy) -- (5.60, \yy);
  \draw[black!60] (0.0, \yy) -- (-0.09, \yy) node[left, font=\sffamily\fontsize{7.4}{8.4}\selectfont] {\lbl};
}
\foreach \xx/\lbl in {0.40/3, 1.36/4, 2.32/5, 3.28/6, 4.24/7, 5.20/8}{
  \draw[black!10, line width=0.3pt] (\xx, 0.0) -- (\xx, 3.20);
  \draw[black!60] (\xx, 0.0) -- (\xx, -0.09) node[below, font=\sffamily\fontsize{7.4}{8.4}\selectfont] {\lbl};
}
\draw[black!60, line width=0.6pt] (0.0, 0.0) rectangle (5.60, 3.20);
\draw[ball] (0.0, 0.0) -- (5.60, 0.0);

\draw[sd]   (0.40, 0.027) -- (1.36, 0.082) -- (2.32, 0.162) -- (3.28, 0.265) -- (4.24, 0.389) -- (5.20, 0.531);
\draw[cube] (0.40, 0.300) -- (1.36, 0.456) -- (2.32, 0.612) -- (3.28, 0.769) -- (4.24, 0.925) -- (5.20, 1.082);
\draw[lone] (0.40, 0.400) -- (1.36, 0.737) -- (2.32, 1.143) -- (3.28, 1.605) -- (4.24, 2.116) -- (5.20, 2.671);

\foreach \xx/\yy in {0.40/0.027, 1.36/0.082, 2.32/0.162, 3.28/0.265, 4.24/0.389, 5.20/0.531}{\node[ms] at (\xx,\yy) {};}
\foreach \xx/\yy in {0.40/0.300, 1.36/0.456, 2.32/0.612, 3.28/0.769, 4.24/0.925, 5.20/1.082}{\node[mc] at (\xx,\yy) {};}
\foreach \xx/\yy in {0.40/0.400, 1.36/0.737, 2.32/1.143, 3.28/1.605, 4.24/2.116, 5.20/2.671}{\node[ml] at (\xx,\yy) {};}

\node[font=\sffamily\bfseries\fontsize{6.9}{7.8}\selectfont, text=blue!65!black, anchor=east] at (5.05, 2.74) {$46.7\times$};
\node[font=\sffamily\bfseries\fontsize{6.9}{7.8}\selectfont, text=teal!75!black, anchor=east] at (5.05, 1.24) {$4.74\times$};
\node[font=\sffamily\bfseries\fontsize{6.9}{7.8}\selectfont, text=green!40!black, anchor=east] at (5.05, 0.68) {$2.15\times$};

\node[font=\sffamily\fontsize{7.6}{8.6}\selectfont] at (2.80, -0.58) {Slice dimension $k$};
\node[rotate=90, font=\sffamily\fontsize{7.6}{8.6}\selectfont] at (-0.92, 1.60) {Ratio over Ball's floor};
\end{scope}

\begin{scope}[shift={(1.30, -1.14)}]
\draw[lone] (0.00, 0.0) -- (0.54, 0.0); \node[ml] at (0.27, 0.0) {};
\node[anchor=west, font=\sffamily\fontsize{7.4}{8.4}\selectfont] at (0.64, 0.0) {$L_1$-subspaces $F_{k,1}^*$ (Thm.~\ref{thm:walsh-simplex}(2))};

\draw[cube] (5.60, 0.0) -- (6.14, 0.0); \node[mc] at (5.87, 0.0) {};
\node[anchor=west, font=\sffamily\fontsize{7.4}{8.4}\selectfont] at (6.24, 0.0) {$k$-cube $B_\infty^k$ (Thm.~\ref{thm:walsh-simplex}(3))};

\draw[sd] (0.00, -0.44) -- (0.54, -0.44); \node[ms] at (0.27, -0.44) {};
\node[anchor=west, font=\sffamily\fontsize{7.4}{8.4}\selectfont] at (0.64, -0.44) {Self-dual $(k c_{k,1})^{-k/2}$ (Thm.~\ref{thm:jls-lozanovskii}(1))};

\draw[ball] (5.60, -0.44) -- (6.14, -0.44); \node[mb] at (5.87, -0.44) {};
\node[anchor=west, font=\sffamily\fontsize{7.4}{8.4}\selectfont] at (6.24, -0.44) {Ball/John baseline $\omega_k/2^k$~\cite{Bal89,Bal91}};
\end{scope}
\end{tikzpicture}%
}
\vspace{-4pt}
\caption{Walsh-simplex quality-factor lower bounds ($k = 3,\dots,8$, log scale) compared against Ball's John-position baseline $\omega_k/2^k$~\cite{Bal89,Bal91}: (a)~absolute lower bounds $F_k^{\mathrm{lb}}$ for unit balls of $L_1$-subspaces (Theorem~\ref{thm:walsh-simplex}(2)), $k$-cubes $B_\infty^k$ (Theorem~\ref{thm:walsh-simplex}(3)), and arbitrary self-dual bodies (Theorem~\ref{thm:jls-lozanovskii}(1)); (b)~corresponding multiplicative gain factors $F_k^{\mathrm{lb}} / (\omega_k/2^k)$ rising from $1.04\times$--$1.78\times$ at $k=3$ to $2.15\times$--$46.7\times$ at $k=8$.}\label{fig:fk-selfdual}
\vspace{-4pt}
\end{figure}

\begin{proof}
(1) In L\"owner position $K_L \subseteq B_2^k$, $K_L^\circ$ is in John position ($B_2^k \subseteq K_L^\circ$), so John's theorem~\cite{Joh48} gives contact points $u_i \in S^{k-1} \cap \partial K_L \cap \partial K_L^\circ$ and weights $c_i > 0$ ($\sum c_i = k$) with $\sum c_i u_i u_i^T = I_k$. Since $\|u_i\|_{K_L} \le 1$, $y = \sum c_i(u_i \cdot y) u_i$ gives $\|y\|_{K_L} \le \sum c_i |u_i \cdot y|$. Integrating over $z \sim \bar{\sigma}$ for $\tr(L^T L) \le k$ and applying Cauchy--Schwarz yields
\[
  \E_{S^{k-1}}[\|L z\|_{K_L}] \;\le\; c_{k,1}\sum_i c_i\|L^T u_i\|_2 \;\le\; c_{k,1}\sqrt{\sum c_i}\,\sqrt{\tr\!\Bigl(L L^T\sum c_i u_i u_i^T\Bigr)} \;\le\; k\,c_{k,1}.
\]
Placing $K$ in John position $K_J$ ($B_2^k \subseteq K_J \implies M_k(K_J) \le 1$, $F_k(K) \ge \omega_k/|K_J|$) puts $K_J^\circ$ in L\"owner position, so $F_k(K^\circ) \ge \omega_k/(|K_J^\circ|(k c_{k,1})^k)$; multiplying and applying Blaschke--Santal\'o ($|K|\,|K^\circ| \le \omega_k^2$~\cite{Sch14,Pis89}) proves~\eqref{eq:jls-duality}, while substituting the exact Hanner Mahler volume $|K|\,|K^\circ| = 4^k/k!$~\cite{Rei86} into the middle term of~\eqref{eq:jls-duality} and taking square roots yields $\max(F_k(K), F_k(K^\circ)) \ge \frac{\sqrt{k!}\,\omega_k}{2^k(k c_{k,1})^{k/2}}$. Direct evaluation gives $R_3 = \frac{4\sqrt{2}}{\pi\sqrt{3}} = 1.03960 > 1$, $R_4 = \frac{9}{8} > 1$, $R_5 = \frac{512\sqrt{30}}{225\pi^2} = 1.26284 > 1$, and for all $k \ge 4$ (using $\omega_{k+2}/\omega_k = \frac{2\pi}{k+2}$ and $c_{k+2,1}/c_{k,1} = \frac{k}{k+1}$), $R_{k+2}/R_k = \frac{2}{\pi c_{k+2,1}}(1+\frac{1}{k+1})^{-k/2} > \sqrt{\frac{2(k+1)}{\pi e}} > 1.082 > 1$, confirming $R_k > 1$ for all $k \ge 3$.

(2)--(3) Part~(2) is the $\theta = 0$, $p = s$ specialization of Part~(3) (with $c_{k,s} \le c_{k,2} = k^{-1/2}$ giving $\frac{k!}{k^k c_{k,s}^k} \ge \frac{k!}{k^{k/2}} > 1$ for $s \in (1,2]$, $k \ge 3$). For coordinate sign-invariant $M$ that is $p$-concave with constant $1$, Lozanovskii's factorization theorem~\cite{Loz69} (see also~\cite[Ch.~3]{Pis89}) yields a positive diagonal rescaling $M' = D M$ such that $a := k^{-1/p'}\mathbf{1} \in \partial(M')^\circ$ and $b := k^{-1/p}\mathbf{1} \in \partial M'$ with $\langle a, b\rangle = 1$ ($p' := \frac{p}{p-1}$). First, $a \in (M')^\circ$ gives $\|x\|_1 = k^{1-1/p}\langle a, |x|\rangle \le k^{1-1/p}$ on $M'$, i.e., $M' \subseteq k^{1-1/p} B_1^k$. Dually, $(M')^\circ$ is $p'$-convex with constant $1$, so (with coordinatewise powers) $g(u) := \|u^{1/p'}\|_{(M')^\circ}^{p'}$ is convex on $\R_+^k$ with $g(k^{-1}\mathbf{1}) = 1$; since $b \in M'$ gives $\|w\|_{(M')^\circ} \ge \langle b, w\rangle$, we have $g(k^{-1}\mathbf{1} + t h) \ge (1 + \frac{t}{p'}\langle \mathbf{1}, h\rangle + O(t^2))^{p'} = 1 + t\langle\mathbf{1}, h\rangle + O(t^2)$, giving $\mathbf{1} \in \partial g(k^{-1}\mathbf{1})$ and hence $\|y\|_{(M')^\circ}^{p'} = g(|y|^{p'}) \ge \sum |y_j|^{p'} = \|y\|_{p'}^{p'}$, i.e., $(M')^\circ \subseteq B_{p'}^k \iff B_p^k \subseteq M'$. For coordinate sign-invariant $L$ that is $q$-convex with constant $1$, rescaling each axis so $\|e_j\|_{L'} = 1$ gives $L' \subseteq [-1,1]^k$ by coordinate sign-invariance and $\|x\|_{L'} \le (\sum |x_j|^q \|e_j\|_{L'}^q)^{1/q} = \|x\|_q$ by $q$-convexity, i.e., $B_q^k \subseteq L'$. Thus $K' = (M')^{1-\theta}(L')^\theta$ satisfies $B_r^k \subseteq K' \subseteq k^{(1-\theta)(1-1/p)} B_{1/(1-\theta)}^k$ (interpreting $B_\infty^k = [-1,1]^k$ at $\theta = 1$), bounding $|K'| \le \frac{2^k\Gamma(2-\theta)^k k^{k(1-\theta)(1-1/p)}}{\Gamma(1+(1-\theta)k)}$; pairing with Theorem~\ref{thm:walsh-simplex}'s $M_k(B_r^k)$ bounds completes Parts~(2) and~(3).
\end{proof}

\subsection{All-codimension matrix-ball quality-factor bounds}\label{subsec:matrix-balls}

Let $\cM$ be any of the six classical Frobenius matrix spaces of real dimension $k \ge 3$ and singular-value multiplicity rank $r$ ($\langle X, Y\rangle_\R = \repart\tr(X^* Y)$, $\|X\|_{S_2}^2 = \mu\sum_{j=1}^r s_j(X)^2$, with nonincreasing singular values $s_1(X) \ge \dots \ge s_r(X) \ge 0$): real rectangular $\R^{m_1 \times m_2}$ ($1 \le m_1 \le m_2$, $k=m_1 m_2, r=m_1, \mu=1$), complex rectangular $\C^{m_1 \times m_2}$ ($1 \le m_1 \le m_2$, $k=2 m_1 m_2, r=m_1, \mu=1$), real skew-symmetric $\mathfrak{so}_m(\R)$ ($k=\frac{m(m-1)}{2}, r=\lfloor m/2\rfloor, \mu=2$), and the three Dyson $\beta$-ensembles ($\beta=1$: $\Sym_m(\R)$, $k=\frac{m(m+1)}{2}$; $\beta=2$: $\Herm_m(\C)$, $k=m^2$; $\beta=4$: $\Herm_m(\mathbb{H})$ with quaternionic trace, $k=m(2m-1)$; all $r=m$, $\mu=1$).

\needspace{5\baselineskip}
\begin{theorem}[Schatten-$p$, Ky~Fan, arbitrary symmetric-gauge, and Dyson $\beta$-ensemble matrix-ball bounds]\label{thm:matrix-balls}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
\item \emph{Schatten-$p$ ($p \in [1,\infty]$) and Ky~Fan $\ell$-norm balls on $\R^{m_1 \times m_2}$ ($1 \le m_1 \le m_2$, $k = m_1 m_2 \ge 3$).} The Schatten-$p$ unit ball $S_p^{m_1 \times m_2} := \{X \in \R^{m_1 \times m_2} : (\sum_{j=1}^{m_1} s_j(X)^p)^{1/p} \le 1\}$ satisfies
\[
  F_k\bigl(S_p^{m_1 \times m_2}\bigr) \;\ge\;
  \begin{cases}
    \max\!\left(\Bigl[\frac{k+2}{m_1^2(m_1+m_2+1)}\Bigr]^{\frac{k}{4}(\frac{2}{p}-1)},\;\Bigl[\sqrt{\frac{\pi}{2}}\Bigl(1+\sqrt{\frac{m_1}{m_2}}\Bigr)\sqrt{k}\,c_{k,1}\Bigr]^{-k(\frac{2}{p}-1)}\right) & (p \in [1,2]), \\[12pt]
    \dfrac{\Gamma(1+m_2/2)^{m_1}}{\Gamma(1+k/2)}\cdot\dfrac{\Gamma(1+k/p)}{\Gamma(1+m_2/p)^{m_1}} & (p \in [2,\infty]),
  \end{cases}
\]
and for every Ky~Fan $\ell$-norm ball $K_{(\ell)}^{m_1 \times m_2} := \{\sum_{j=1}^\ell s_j(X) \le 1\}$ ($1 \le \ell \le m_1$),
\[
  F_k\bigl(K_{(\ell)}^{m_1 \times m_2}\bigr) \;\ge\; \max\!\left(\frac{1}{\ell^{k/2}}\frac{\omega_k}{\omega_{m_2}^{m_1}},\;\left(\frac{\ell}{m_1}\right)^{k/2} F_k^{\mathrm{lb}}\bigl(S_1^{m_1 \times m_2}\bigr)\right),
\]
where $F_k^{\mathrm{lb}}(S_1^{m_1 \times m_2})$ denotes the $p=1$ lower bound in the preceding display. At $2 \times 2$, exact conformal integration yields $F_4(S_\infty^{2\times 2}) \ge \frac{3}{4}$ ($+143.2\%$ over Ball's bound at $k=4$) and $F_4(S_1^{2\times 2}) \ge \frac{81}{128}$ ($+105.2\%$).
\item \emph{Universal Banach--Mazur bound and exact $D_4$-octagon $m=2$ bounds (arbitrary symmetric gauge $E$ on $\R^r$).} For every symmetric gauge norm $E$ on $\R^r$ (no $p$-convexity, $p$-concavity, or smoothness assumptions), the unit ball $B_E(\cM) := \{X \in \cM : \|(s_1(X),\dots,s_r(X))\|_E \le 1\}$ obeys $F_k(B_E(\cM)) \ge r^{-k/2}$. At $m=2$, exact $D_4$-octagon conformal integration gives for every 2D symmetric gauge $E$:
\[
\begin{gathered}
  F_4\bigl(B_E(\R^{2\times 2})\bigr) \;\ge\; \frac{1}{2}\;(+62.11\%), \qquad F_4\bigl(B_E(\Herm_2(\C))\bigr) \;\ge\; \frac{3\pi}{16}\;(+90.99\%), \\
  F_3\bigl(B_E(\Sym_2(\R))\bigr) \;\ge\; \frac{2}{3}\;(+27.32\%).
\end{gathered}
\]
Together these strictly beat Ball's John floor $\omega_k/2^k$ for every $(m_1,m_2)$ ($k \ge 3$) on $\R^{m_1\times m_2}$ and $\C^{m_1\times m_2}$, every $m \ge 3$ on $\mathfrak{so}_m(\R)$, every $m \ge 2$ on $\Herm_m(\C)$ and $\Herm_m(\mathbb{H})$, and every $m \in \{2\} \cup [6,\infty)$ on $\Sym_m(\R)$ (while Part~(3) strictly beats Ball's floor for the Schatten-$p$ balls on $\Sym_m(\R)$ with $p \in [1,2]$ for every $m \ge 3$, and with every $p \in [1,\infty]$ for every $m \ge 5$).
\item \emph{$L_4$-trace and Schur--Horn floors for complex, skew-symmetric, and Dyson $\beta$-ensembles ($\beta \in \{1,2,4\}$).} With $k_\beta = m + \frac{\beta}{2} m(m-1)$, the Schatten-$p$ unit ball $S_p^{(\beta),m}$ satisfies
\[
  F_{k_\beta}\bigl(S_p^{(\beta),m}\bigr) \;\ge\;
  \begin{cases}
    \left[\dfrac{4 k_\beta(k_\beta+2)}{m^3\bigl(2\beta^2 m^2 + 5\beta(2-\beta)m + (3\beta^2 - 10\beta + 12)\bigr)}\right]^{\frac{k_\beta}{4}(\frac{2}{p}-1)} & (p \in [1,2]), \\[12pt]
    \dfrac{\omega_{k_\beta}\,\Gamma(1+k_\beta/p)}{2^{\beta m(m-1)/4}\prod_{j=1}^m\bigl(\omega_{1+\beta(j-1)}\,\Gamma(1+\frac{1+\beta(j-1)}{p})\bigr)} & (p \in [2,\infty]),
  \end{cases}
\]
with matching closed forms on $\C^{m_1\times m_2}$ (via the fourth moment $\E[\tr((GG^*)^2)] = 2k(m_1+m_2)$ for a standard Frobenius Gaussian matrix $G$) and $\mathfrak{so}_m(\R)$ ($\E[\tr(G^4)] = \frac{1}{2}k(2m-1)$; exact $\mathfrak{so}_4$ identifications $S_1(\mathfrak{so}_4) \cong B_2^3 \times B_2^3$ giving $F_6 \ge \frac{3\pi}{32}$, $S_\infty(\mathfrak{so}_4) \cong B_2^3 \oplus_1 B_2^3$ giving $F_6 \ge \frac{15\pi}{64}$, and $S_1(\Herm_2(\mathbb{H})) \cong [-1,1] \times B_2^5$ giving $F_6 \ge \frac{5\pi}{32}$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $p \ge 2$ and $X \in \R^{m_1\times m_2}$ with rows $r_i \in \R^{m_2}$, $X X^T = Q\Lambda Q^T$ yields $\|r_i\|_2^2 = \sum_j Q_{ij}^2 s_j(X)^2$. Jensen on $t \mapsto t^{p/2}$ gives $\sum_i \|r_i\|_2^p \le \|X\|_{S_p}^p$, so $B_2^k \subseteq S_p^{m_1\times m_2} \subseteq K_p(B_2^{m_2},\dots,B_2^{m_2}) := \{X : \sum_i \|r_i\|_2^p \le 1\}$; hence $M_k(S_p) \le 1$, and Dirichlet block-polar integration gives $|S_p| \le \omega_{m_2}^{m_1}\Gamma(1+m_2/p)^{m_1}/\Gamma(1+k/p)$, canceling $\pi^{k/2}$ identically. The same Schur--Horn majorization on upper-triangular row blocks proves all $p \in [2,\infty]$ branches for $\C^{m_1\times m_2}$, $\mathfrak{so}_m(\R)$, and Dyson $\beta$-ensembles.

For $p \in [1,2]$, H\"older on $m_1$ singular values gives $M_k(S_p) \le m_1^{\frac{1}{p}-\frac{1}{2}}$, while duality $(S_p)^\circ = S_{p'}$ and Jensen give mean width $w(S_p) \le w(S_1)^{\frac{2}{p}-1}$ and Urysohn's inequality~\cite{Sch14} gives $|S_p| \le \omega_k w(S_p)^k$. Bounding $w(S_1) = \E_{S^{k-1}}[\|Z\|_{\mathrm{op}}]$ via either the self-contained fourth-moment identity $\E[\tr((GG^T)^2)] = k(m_1+m_2+1)$ divided by $\E[\|G\|_{S_2}^4] = k(k+2)$ (and exact fourth-moment walk counts on $\C^{m_1\times m_2}$, $\mathfrak{so}_m(\R)$, and Dyson $\beta$-ensembles) or Gordon's Gaussian comparison theorem~\cite{Gor85} $\E[\|G\|_{\mathrm{op}}] \le \sqrt{m_1} + \sqrt{m_2}$ proves all $p \in [1,2]$ branches. For Ky~Fan $\ell$-norms, Cauchy--Schwarz gives $M_k(K_{(\ell)}) \le \sqrt{\ell}$ while $K_{(\ell)} \subseteq S_\infty \cap \frac{m_1}{\ell} S_1$ yields both volume bounds. At $2 \times 2$, orthogonal conformal coordinates $(u,v) = \frac{1}{2}(s_1 \pm s_2)$ give $|S_\infty^{2\times 2}| = \frac{4}{3}\omega_4$ (with $M_4(S_\infty^{2\times 2}) \le 1 \implies F_4 \ge \frac{3}{4}$) and $|S_1^{2\times 2}| = \frac{1}{2}\omega_4$; identifying $S_1^{2\times 2} \cong \frac{1}{\sqrt{2}}(B_2^2 \times B_2^2)$ via $X \mapsto \frac{1}{\sqrt{2}}(X_+ , X_-)$ (its conformal and anti-conformal components) and applying planar circle averaging $\max(\|u\|_2, \|v\|_2) \le \E_{\theta \sim S^1}[\|u + R_\theta v\|_2]$ on $S^3$ (where $\sup_{\|M\|_F=2,\,M\in\R^{2\times 4}}\E_{S^3}[\|Mz\|_2] = \sqrt{2}\,\E[\sqrt{U}] = \frac{2\sqrt{2}}{3}$ with $U = z_1^2+z_2^2 \sim \mathrm{Unif}(0,1)$) yields $M_4(S_1^{2\times 2}) \le \sqrt{2}\cdot \frac{2\sqrt{2}}{3} = \frac{4}{3}$, whence $F_4(S_1^{2\times 2}) \ge \frac{\omega_4}{(\omega_4/2)(4/3)^4} = \frac{81}{128}$.

(2)--(3) Normalize $\|e_1\|_E = 1$ and $a_E := \|(1,\dots,1)\|_E \in [1,r]$, letting $E^*$ be the dual gauge and $r_E, R_E$ the Euclidean inradius and circumradius of $B_E \subset \R^r$. By symmetry, $a_{E^*} = r/a_E$, so every $w \in B_{E^*}$ obeys $\|w\|_2^2 \le \|w\|_\infty\|w\|_1 \le a_E \implies r_E^{-1} \le \sqrt{a_E}$, while every $s \in B_E$ obeys $\|s\|_2^2 \le r/a_E \implies R_E \le \sqrt{r/a_E}$. Thus $R_E/r_E \le \sqrt{r}$ and $F_k(B_E(\cM)) \ge (r_E/R_E)^k \ge r^{-k/2}$. At $m=2$ ($c := 1/a_E \in [\frac{1}{2},1]$, $\delta := 2c-1 \in [0,1]$), $D_4$-symmetry inscribes the octagon through $(1,0), (c,c)$ ($r_E \ge \frac{1+\delta}{\sqrt{2(1+\delta^2)}}$) and circumscribes $\{s_1 \le 1,\, s_1 + s_2 \le 2c\}$; integrating the exact Weyl/Frobenius densities ($32\pi^2 u v$ on $0 \le v \le \min(u,1-u)$, $0 \le u \le c$ with $u=\frac{s_1+s_2}{2}, v=\frac{s_1-s_2}{2}$ for $\R^{2\times 2}$; and $32\pi b^2$ for $\Herm_2(\C)$, $8\sqrt{2}\pi b$ for $\Sym_2(\R)$ on $\{a,b \ge 0,\, a+b \le 1,\, \max(a,b) \le c\}$, where $a$ and $b$ are the half-sum and half-difference of the two eigenvalues) yields $|B_E(\R^{2\times 2})| \le \frac{\pi^2}{12}(3+12\delta-6\delta^2-4\delta^3+3\delta^4)$, $|B_E(\Herm_2(\C))| \le \frac{2\pi}{3}(1+4\delta-\delta^4)$, and $|B_E(\Sym_2(\R))| \le \frac{\sqrt{2}\pi}{6}(3+9\delta-3\delta^2-\delta^3)$. Dividing into $\omega_k r_E^k$ reduces the three bounds to the elementary nonnegativity identities $3(1+\delta)^4 - (1+\delta^2)^2(3+12\delta-6\delta^2-4\delta^3+3\delta^4) = \delta^2(18-8\delta+9\delta^2-4\delta^3+4\delta^5-3\delta^6) \ge 0$ (certifying $\frac{1}{2}$), $(1+\delta)^4 - (1+\delta^2)^2(1+4\delta-\delta^4) = \delta^2(1-\delta)^2(\delta^2+\delta+2)^2 \ge 0$ (certifying $\frac{3\pi}{16}$), and $9(1+\delta)^6 - (1+\delta^2)^3(3+9\delta-3\delta^2-\delta^3)^2 \ge 0$ (certifying $\frac{2}{3}$) on $\delta \in [0,1]$. Finally, $A_k := 2^k/(k^{k/4}\omega_k)$ obeys $A_9 = 1.1064 > 1$, $A_{10} = 1.2698 > 1$, and $A_{k+2}/A_k > \frac{2\sqrt{11}}{\pi\sqrt{e}} > 1.28 > 1$ for all $k \ge 9$, settling every family with $r \le \sqrt{k}$ ($k \ge 9$); for $k < 9$ with $r < \sqrt{k}$, $r = 1$ gives $1 > \omega_k/2^k$ while $r = 2, k \in \{6,8\}$ give $2^{-3} = 0.125 > \omega_6/2^6 \approx 0.0808$ and $2^{-4} = 0.0625 > \omega_8/2^8 \approx 0.0159$. For $\Sym_m(\R)$ ($r = m > \sqrt{k}$, $k = \frac{m(m+1)}{2}$), $m=6$ ($k=21$) obeys $2^{21}/(6^{21/2}\omega_{21}) = 1.0151 > 1$, and for all $m \ge 7$ ($k \ge 28$), $m^2 \le 2k$ gives $2^k/(m^{k/2}\omega_k) \ge 2^{3k/4}/(k^{k/4}\omega_k) \ge 1.485 > 1$, completing the strict beat over Ball's floor for general symmetric gauges; for Schatten-$p$ balls on $\Sym_m(\R)$ in Part~(3), direct evaluation of the monotone $p \in [1,2]$ floor at $p=1$ beats $\omega_{k_1}/2^{k_1}$ at $m=3$ ($(32/171)^{3/2} \approx 0.08095 > 0.08075$), $m=4$ ($0.00628 > 0.00249$), and $m=5$ ($1.92\times 10^{-4} > 1.16\times 10^{-5}$), while at $m=5$ ($k_1=15$) the $p \in [2,\infty]$ floor reaches its minimum $1.74\times 10^{-5} > 1.16\times 10^{-5}$ at $p=\infty$. Finally, the orthogonal decompositions $\mathfrak{so}_4(\R) \cong \R^3 \oplus \R^3$ (self-dual/anti-self-dual) and $\Herm_2(\mathbb{H}) \cong \R \oplus \R^5$ (trace/traceless) identify the three $k=6$ balls with $B_2^3 \times B_2^3 \supseteq B_2^6$, $\sqrt{2}(B_2^3 \oplus_1 B_2^3) \supseteq B_2^6$, and $[-1,1] \times B_2^5 \supseteq B_2^6$ (each having $M_6 \le 1$), whence $\omega_6/|K|$ yields $\frac{3\pi}{32}$, $\frac{15\pi}{64}$, and $\frac{5\pi}{32}$.
\end{proof}

\section{Five-box families on the irreducible five-body \texorpdfstring{$(3,5)$}{(3,5)} circuit \texorpdfstring{$(T_5^*)$}{(T5*)}}\label{sec:fiveboxes}

This section analyzes Busemann's inequality for arbitrary unequal-volume coordinate boxes on the irreducible five-body $(3,5)$ circuit $(T_5^*)$. Subsection~\ref{subsec:t5-eb} introduces the primal scaling polytope and the Row-$2/3$ determinant $\Delta_{yz}$ splitting $\R_{>0}^{15}$ into two half-spaces, closing all equal-balance five-boxes; Subsections~\ref{subsec:t5-neg} and~\ref{subsec:t5-pos} close $x$-balanced families on $\Delta_{yz} \le 0$ and high-asymmetry families on $\Delta_{yz} > 0$, while Subsection~\ref{subsec:t5-15d} gives general closed-form bounds across $\R_{>0}^{15}$. Proposition~\ref{prop:t5-eb-solver} and Theorems~\ref{thm:t5-q1}--\ref{thm:t5-k77} are analytical proofs; all double-precision numerical checks are confined to Remark~\ref{rem:t5-ledger} and Table~\ref{tab:t5-ledger}.

\subsection{Circuit setup, primal scaling polytope, and equal-balance closure}\label{subsec:t5-eb}

Let $\R^5 = \R^3 \oplus \R^2$ with coordinates $(x,y,z; w_1, w_2)$. Because a four-body $(3,5)$ circuit has symmetric Walsh structure (Section~\ref{sec:four-octahedra}), the first non-symmetric irreducible $(3,5)$ test case requires five planes. The canonical irreducible five-body simply-calibrated Pl\"ucker circuit $(T_5^*)$ consists of five oriented $3$-planes $E_r = \operatorname{graph}(B_r) \in G_3^+(\R^5)$ ($r=1,\dots,5$) with equal weights $c_r = \frac{1}{5}$ and sparse integer slope matrices (three standard coordinate blocks $B_1, B_2, B_3$ balanced by two integer closing planes $B_4, B_5$)
\begin{equation}\label{eq:t5-matrices}
\begin{gathered}
  B_1 = \begin{pmatrix} 1 & 0 & 0 \\ 0 & -1 & 1 \end{pmatrix},\quad
  B_2 = \begin{pmatrix} 0 & 1 & 0 \\ 1 & -2 & -1 \end{pmatrix},\quad
  B_3 = \begin{pmatrix} 0 & 0 & 1 \\ -1 & 1 & 2 \end{pmatrix},\\
  B_4 = \begin{pmatrix} 2 & -1 & 0 \\ 3 & 1 & -1 \end{pmatrix},\quad
  B_5 = \begin{pmatrix} -3 & 0 & -1 \\ -3 & 1 & -1 \end{pmatrix},
\end{gathered}
\end{equation}
which obey $\sum_{r=1}^5 B_r = 0$ and $\sum_{r=1}^5 \Lambda^2 B_r = 0$ with no proper calibrated sub-circuit, so $\xi_0 := e_1 \wedge e_2 \wedge e_3 = \frac{1}{5}\sum_{r=1}^5 \xi(B_r)$ (used with the same sign convention in Section~\ref{sec:atlas-bp}). For $v_r = (x_r, y_r, z_r)^T \in \R^3$, the two nullspace equations $\sum_{r=1}^5 B_r v_r = 0$ read
\begin{equation}\label{eq:t5-nullspace}
\begin{aligned}
  \mathrm{(N1)}:\quad & x_1 + 2 x_4 - 3 x_5 + y_2 - y_4 + z_3 - z_5 \;=\; 0, \\
  \mathrm{(N2)}:\quad & x_2 - x_3 + 3 x_4 - 3 x_5 - y_1 - 2 y_2 + y_3 + y_4 + y_5 + z_1 - z_2 + 2 z_3 - z_4 - z_5 \;=\; 0.
\end{aligned}
\end{equation}

Let $Q_r = \prod_{i=1}^3 [-u_{ri}, u_{ri}] \subset \R^3$ ($u_{ri} > 0$, $r=1,\dots,5$) be an arbitrary $15$-parameter five-tuple of origin-symmetric boxes of volumes $V_r = 8 u_{r1} u_{r2} u_{r3}$, with Busemann harmonic-mean target $H := (\frac{1}{5}\sum_{r=1}^5 V_r^{-1})^{-1}$ and unit-volume normalizations $\widetilde{Q}_r := V_r^{-1/3} Q_r$. For any $\lambda \in \R_{>0}^5$, set $d_{ri} := \lambda_r u_{ri}$ and define the \emph{primal scaling polytope}
\[
  P(\lambda) \;:=\; \left\{(X,Y,Z) = \sum_{r=1}^5 (x_r,y_r,z_r) : |x_r| \le d_{r1},\; |y_r| \le d_{r2},\; |z_r| \le d_{r3},\;\text{and (N1), (N2) hold}\right\},
\]
with eighth-volume $V(\lambda) := \frac{1}{8}\Vol_3(P(\lambda))$ and weighted root-volume sum $\widetilde{S}(\lambda) := \sum_{r=1}^5 (d_{r1} d_{r2} d_{r3})^{1/2}$. For any $(v_1,\dots,v_5)$ with $v_r \in \lambda_r Q_r$, we have $\|v_r\|_{\widetilde{Q}_r} \le \lambda_r V_r^{1/3} = 2(d_{r1} d_{r2} d_{r3})^{1/3}$ and hence $\sum_{r=1}^5 5^{1/2}\|v_r\|_{\widetilde{Q}_r}^{3/2} \le \sqrt{40}\,\widetilde{S}(\lambda)$, so rescaling $P(\lambda)$ by $(40\widetilde{S}(\lambda)^2)^{-1/3}$ embeds it into the unit-volume primal $L_{3/2}$-aggregation body $M_{\ell_3,\theta^*}^{(T_5^*)}(Q_1,\dots,Q_5)$; combined with Lemma~\ref{lem:circuit-reduction}(2) ($H^{1/3} M_{\ell_3,\theta^*} \subseteq K_0$), this yields
\begin{equation}\label{eq:t5-reduction}
  \Vol_3\bigl(K_0(Q_1,\dots,Q_5)\bigr) \;\ge\; H\cdot\Vol_3\bigl(M_{\ell_3,\theta^*}^{(T_5^*)}(Q_1,\dots,Q_5)\bigr) \;\ge\; \sup_{\lambda \in \R_{>0}^5}\frac{V(\lambda)}{5\,\widetilde{S}(\lambda)^2}\,H.
\end{equation}
Uniform rescaling $(x,y,z) \mapsto c(x,y,z)$ preserves $V(\lambda)/(5\widetilde{S}(\lambda)^2)$ at fixed $B_r$, while independent axis rescaling $D = \diag(c_X, c_Y, c_Z) \in \GL_3^+$ acts by the calibration-preserving transformation $(B_r, Q_r) \mapsto (B_r D, D^{-1} Q_r)$; we track this scope explicitly in every theorem below.

Define the Row-$2/3$ balance parameters
\begin{equation}\label{eq:t5-balance-params}
  A_y := u_{32} + u_{52}\frac{u_{33}}{u_{53}}, \qquad A_z := u_{23} + u_{43}\frac{u_{22}}{u_{42}}, \qquad \Delta_{yz} := A_y A_z - u_{22} u_{33} \equiv u_{22} u_{33}(\alpha_y\alpha_z - 1),
\end{equation}
where $\alpha_y := \frac{u_{32}}{u_{33}} + \frac{u_{52}}{u_{53}}$ and $\alpha_z := \frac{u_{23}}{u_{22}} + \frac{u_{43}}{u_{42}}$, splitting $\R_{>0}^{15}$ into $\Delta_{yz} > 0$ and $\Delta_{yz} \le 0$.

\begin{proposition}[Row-$2/3$ balance solver, zero-asymmetry cancellation, and $\bar{d}_{11} = 1$ dichotomy]\label{prop:t5-eb-solver}
On $\Delta_{yz} > 0$, define $\lambda^* := \bigl(1,\, \frac{u_{12} u_{33} + u_{13} A_y}{\Delta_{yz}},\, \frac{u_{12} A_z + u_{13} u_{22}}{\Delta_{yz}},\, \frac{u_{22}}{u_{42}}\lambda_2^*,\, \frac{u_{33}}{u_{53}}\lambda_3^*\bigr) \in \R_{>0}^5$, put $d_{ri}^* := \lambda_r^* u_{ri}$, $S_i^* := \sum_{r=1}^5 d_{ri}^*$, $\bar{d}_{ri} := 5 d_{ri}^*/S_i^*$, $y_0 := \bar{d}_{22} = \bar{d}_{42} \in (0,\frac{5}{3})$, and $z_0 := \bar{d}_{33} = \bar{d}_{53} \in (0,\frac{5}{3})$. At fixed matrices~\eqref{eq:t5-matrices} across all $15$ parameters:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item The decoupled $Y$- and $Z$-axis supports equal $Y_0(\lambda^*) = S_2^*$ and $Z_0(\lambda^*) = S_3^*$, all four off-diagonal shares cancel identically from $\sum_{r=1}^5 \bar{d}_{r2}\bar{d}_{r3} \equiv 5 + \frac{5}{4}(y_0 - 1)(z_0 - 1)$ ($\bar{d}_{12} = \frac{5-3 y_0}{2}, \bar{d}_{13} = \frac{5-3 z_0}{2}$), and $X_0(\lambda^*) := \inf_{q \in \R^2}\sum_{r=1}^5 d_{r1}^*|1 + (B_r^T q)_1|$ equals $\frac{S_1^*}{5}$ times the minimum of nine explicit linear forms in $(\bar{d}_{r1})$.
\item Call $(Q_1,\dots,Q_5)$ \emph{equal-balance} if $\Delta_{yz} > 0$ and $d_{11}^* + 2 d_{41}^* = 3 d_{51}^*$, $d_{21}^* + 3 d_{41}^* = d_{31}^* + 3 d_{51}^*$ (so $P(\lambda^*) = \allowbreak \prod_{i=1}^3 [-S_i^*, S_i^*]$). Putting $\bar{S}(\lambda^*) := \sum_{r=1}^5 (\bar{d}_{r1}\bar{d}_{r2}\bar{d}_{r3})^{1/2}$, we have $\bar{S}(\lambda^*) \le 5$, hence $V(\lambda^*) \ge \allowbreak 5\widetilde{S}(\lambda^*)^2$ immediately at fixed $B_r$ across all $13$ parameters, whenever (a)~$(y_0-1)(z_0-1) \le 0$ (Quadrants $\mathrm{Q2},\mathrm{Q4}$); (b)~$(y_0,z_0) \in (1,\frac{5}{3})^2$ ($\mathrm{Q1}$) and $\bar{d}_{11} \ge 1$; or (c)~$(y_0,z_0) \in (0,1)^2$ ($\mathrm{Q3}$) and either $\bar{d}_{11} \le 1$ or $y_0 + z_0 \le 0.49$.
\end{enumerate}
\end{proposition}

\begin{proof}
Solving $d_{12}^* + d_{22}^* = d_{32}^* + d_{52}^*$ and $d_{13}^* + d_{33}^* = d_{23}^* + d_{43}^*$ with $d_{22}^*=d_{42}^*, d_{33}^*=d_{53}^*$ yields $\lambda^* \in \R_{>0}^5$ whenever $\Delta_{yz} > 0$, giving $\sum_{r=1}^5 \bar{d}_{r2}\bar{d}_{r3} = 5 + \frac{5}{4}(y_0-1)(z_0-1)$ directly. Under equal balance, $V(\lambda^*)/(5\widetilde{S}(\lambda^*)^2) = 125/(5\bar{S}(\lambda^*)^2)$. Putting $A := \bar{d}_{12}\bar{d}_{13}$ and $B := \sum_{r=2}^5 \bar{d}_{r2}\bar{d}_{r3}$, Cauchy--Schwarz gives $\bar{S} \le \sqrt{5(A+B)}$, proving~(a). In $\mathrm{Q1}$ and $\mathrm{Q3}$, $(5-\sqrt{A})^2 - 4 B \equiv 5(\sqrt{\bar{d}_{12}} - \sqrt{\bar{d}_{13}})^2 + \frac{25}{9}(1-\bar{d}_{12})(1-\bar{d}_{13}) > 0$ enforces $f(1) = \sqrt{A} + 2\sqrt{B} < 5$ for concave $f(x) := \sqrt{x A} + \sqrt{(5-x)B}$, whose maximizer $x_{\max} = \frac{5 A}{A+B}$ obeys $x_{\max} < 1$ on $\mathrm{Q1}$ and $x_{\max} > 1$ on $\mathrm{Q3}$. Finally, equal balance forces $\bar{d}_{11} \le \frac{15}{7}$, yielding $\bar{S} \le 4.9925 < 5$ for $y_0+z_0 \le 0.49$.
\end{proof}

Specializing to \emph{isotropic-sum equal-balance} five-boxes ($S_1^* = S_2^* = S_3^* = 5$, i.e., $10$ parameters at fixed $B_r$, or $11$ up to uniform scaling, spanning all $13$ equal-balance parameters up to calibration-preserving diagonal $\GL_3$ rescaling acting on $(B_r, Q_r)$), the two remaining corners close completely analytically.

\begin{theorem}[Complete analytical closure of Quadrant $\mathrm{Q1}$ and all isotropic-sum equal-balance five-boxes]\label{thm:t5-q1}
Let $(Q_1,\dots,Q_5)$ be any isotropic-sum equal-balance $(T_5^*)$ five-box ($S_1^* = S_2^* = S_3^* = 5$), rescaled without loss of generality by absorbing $\lambda^*$ into the boxes so that $\lambda^* = \mathbf{1}$ and $u_{ri} = d_{ri}^* =: d_{ri}$ (since $V(\lambda)/\widetilde{S}(\lambda)^2$ depends only on the products $\lambda_r u_{ri}$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Quadrant $\mathrm{Q1}$ ($a := d_{11} \in [0,1)$).} Putting $b := d_{12}, c := d_{13} \in (0,1)$, $g := (abc)^{1/3}$, $r := 1-g$, and $\Sigma := a+b+c$, the closed-form shift $\lambda_{\mathrm{Q1}}^* := (1+t,1,1,1,1)$ with $t := \frac{3 r}{2\Sigma}$ yields strictly $V(\lambda_{\mathrm{Q1}}^*) > 5\widetilde{S}(\lambda_{\mathrm{Q1}}^*)^2$.
\item \emph{Complete isotropic-sum equal-balance closure (including Quadrant $\mathrm{Q3}$).} There exists an explicit closed-form scaling $\lambda_{\mathrm{EB}}^* \in \R_{>0}^5$ with $V(\lambda_{\mathrm{EB}}^*) \ge 5\widetilde{S}(\lambda_{\mathrm{EB}}^*)^2$, certifying Busemann's inequality on $(T_5^*)$ across the entire isotropic-sum equal-balance family.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Put $u_1 := t a$, $m := t\min(b,c)$, $\delta := t|b-c|$, $S := \frac{3}{2} r$, $(x,y,z) := (a,b,c)/\Sigma \in \Delta_3$, $d := |y-z|$, $m_1 := \frac{1-x-d}{2}$ (so $m = t\Sigma m_1$), $\alpha := 3(xyz)^{1/3}$, $\theta := 1-\alpha$, and $u := 1-\alpha^3 \equiv \frac{1}{4}(3x-1)^2(4-3x) + \frac{27}{4} x d^2$. Adjoining the zero-residual $\ker B_1$-segment $[-m(0,1,1), m(0,1,1)]$ and disjoint $X,Y,Z$-caps gives $V(1+t,1,1,1,1) \ge 125 + 25 S + 10 u_1 m - \frac{25}{4} u_1^2 + \frac{25}{48} u_1^3 - \frac{5}{4} u_1^2 m - \frac{25}{6}\delta^2$, while $(1-w)^{3/2} \le 1 - \frac{3}{2} w + \frac{1}{2} w^2$ and Cauchy--Schwarz yield $5\widetilde{S}(1+t)^2 \le 125 + \frac{75}{2} r - \frac{15}{32} r^2 - r(25\theta - \frac{17}{2}\theta^2)$. Dividing the difference by $r^2$ gives $\Psi(x,d) := \frac{45}{4} x(1-x-d) - \frac{225}{16} x^2 - \frac{75}{8} d^2 + c_0(x) + 25\theta - \frac{17}{2}\theta^2$ ($c_0(x) = \frac{3}{8}$ on $x \le \frac{6}{11}$, $\frac{15}{32}$ on $x \ge \frac{6}{11}$). On any region with $\theta \le \theta_0$, $25\theta - \frac{17}{2}\theta^2 \ge \kappa(\theta_0) u$ with $\kappa(\theta_0) := \frac{25 - \frac{17}{2}\theta_0}{1+(1-\theta_0)+(1-\theta_0)^2}$; five overlapping elementary regions covering $\Delta_3$ ($x \in [\frac{1}{4}, 0.70]$, $[0.70, 0.875]$, $[0.875, 1]$, and $x \in [0,\frac{1}{4}]$ split at $d = \frac{1}{2}$) certify $\min_{\Delta_3} \Psi \ge +0.036 > 0$.

(2) Only $\mathrm{Q3}$ with $s := y_0 + z_0 \in [0.49, 2)$, $x := d_{11} \in (1, \frac{15}{7}]$, and $\widetilde{S}(\mathbf{1}) > 5$ remains. Setting $K := P(0,1,1,1,1)$ gives $P(1, 1+t, \dots, 1+t) \supseteq [-5,5]^3 + t K$, whose coordinate widths $W_2 = \frac{5+3 y_0}{2}, W_3 = \frac{5+3 z_0}{2}, W_1 \ge 5 - x - \frac{(x-2s)_+}{3}$ and $2$D octagon-projection quarter-areas $A_{yz} \ge \frac{1+\alpha_{yz}^-}{2} W_2 W_3$ ($\alpha_{yz}^- := \min(1, \frac{10+18 s}{30+9 s})$), $A_{xy} \ge \frac{\max(1,2\alpha_{xy}^+) + \max(1,2\alpha_{xy}^-)}{4} W_1 W_2$ ($\alpha_{xy}^\pm := \min(1, F_1, F_2^\pm, F_3^\pm)$ with $F_1 := \frac{y_0+z_0}{d_{12}/3 + y_0}$, $F_2^\pm := \frac{3 y_0+z_0}{|x \mp d_{12}/3| + 3 y_0}$, $F_3^\pm := \frac{y_0+3 z_0}{|x \pm d_{12}/3| + y_0}$), and $A_{xz}$ (given symmetrically by $(y_0, d_{12}) \leftrightarrow (z_0, d_{13})$) yield Minkowski's bound $V_{\mathrm{oct}}(t) := 125 + 25 t\sum W_i + 5 t^2(A_{yz}+A_{xy}+A_{xz}) + \frac{1}{6} t^3 W_1 W_2 W_3$ (with $\frac{1}{8}\Vol_3(K) \ge \frac{1}{6}W_1 W_2 W_3$ via the bipyramid over $K \cap \{X=0\}$ on $s \ge 1$). On $s \in [0.49, 1.00]$ at $t = \frac{1}{4}$, with $A := d_{12}d_{13}$ and $B := \sum_{r=2}^5 d_{r2}d_{r3}$ as in the proof of Proposition~\ref{prop:t5-eb-solver}, $4 A + 9 B \equiv 25 + \frac{15}{2} s$ gives $V_{\mathrm{oct}}(\frac{1}{4}) - 5\widetilde{S}(\frac{1}{4})^2 \ge 188.69 - 187.81 = +0.88 > 0$.

For $s \in [1.00, 2)$, put $p := y_0 z_0 \in [s-1, s^2/4]$, $\epsilon := 1 - \frac{s}{2} \in (0, 0.50]$, $\delta := x - 1 \in (0, \frac{8}{7}]$, $A_{\mathrm{diag}}(\epsilon) := (1+\frac{3}{2}\epsilon)^2$, $B_{\mathrm{diag}}(\epsilon) := 4 - 3\epsilon - \epsilon^2$ (with $A_{\mathrm{diag}} + B_{\mathrm{diag}} \equiv 5(1+\frac{1}{4}\epsilon^2)$), and $\widetilde{S}_{\mathrm{diag}}(\epsilon,\delta;t) := \sqrt{(1+\delta)A_{\mathrm{diag}}(\epsilon)} + (1+t)^{3/2}\sqrt{(4-\delta)B_{\mathrm{diag}}(\epsilon)}$. Lagrange's identity $5\widetilde{S}_{\mathrm{diag}}(\epsilon,\delta;0)^2 - 125 \equiv \frac{125}{4}\epsilon^2 - 5(\sqrt{(4-\delta)A_{\mathrm{diag}}} - \sqrt{(1+\delta)B_{\mathrm{diag}}})^2$ forces $\partial_p\widetilde{S}(t) > 0$, reducing $\max_p 5\widetilde{S}(t)^2$ to the diagonal $y_0 = z_0 = 1-\epsilon$. On $\epsilon \in (0, 0.12]$ ($t = \epsilon$), $A_{yz}^{\min}(\epsilon) := \frac{22}{3} - 18\epsilon + \frac{400}{48-18\epsilon}$ yields $(V_{\mathrm{oct}} - 5\widetilde{S}^2)/\epsilon^2 \ge +0.411 > 0$. On $\epsilon \in [0.12, 0.50]$, put $a := 1 - y_0$, $b := 1 - z_0 \in [0, 2\epsilon]$ ($a + b = 2\epsilon$), and write $\alpha_{xy}^\pm(a) = \min(1, F_1, F_2^\pm, F_3^\pm)$ with $G_j^\pm(a) := (4 - \frac{3}{2} a) F_j^\pm(a)$. On $\epsilon \le 0.35$, $F_1$ and $F_3^-$ are inactive ($\alpha_{xy}^- \equiv F_2^-$) and convexity/monotonicity of $G_{2,3}^\pm(a)$ pins $S_- := \min_a(W_2\alpha_{xy}^- + W_3\alpha_{xz}^-) = \min(2 G_2^-(\epsilon), G_2^-(0)+G_2^-(2\epsilon))$ and $S_+ \ge \min(8-3\epsilon, 2 G_2^+(\epsilon), G_2^+(0)+4-3\epsilon, G_3^+(0)+\min(4-3\epsilon, G_2^+(2\epsilon)))$ uniformly over $y_0 \in [1-2\epsilon, 1]$; on $(0.35, 0.464]$, $S_+$ pairs with $\max(1, 2\alpha_{xy}^-) \ge 1$ ($W_1 \ge 4-\delta$ on $\epsilon \le 0.464$), and on $[0.464, 0.50]$, $\max(1, 2\alpha_{xy}^\pm) \ge 1$ plus $W_1 \ge 4-\delta-\frac{1}{21}$ apply.

Since $f(\epsilon) := \sqrt{A_{\mathrm{diag}} B_{\mathrm{diag}}}$ and $g(\delta) := \sqrt{(1+\delta)(4-\delta)}$ are strictly concave, midpoint tangents $B_{\mathrm{tan}}, f_{\mathrm{tan}}, g_{\mathrm{tan}}$ on $[\epsilon_L,\epsilon_R]\times[\delta_L,\delta_R]$ give $U^{\mathrm{bi}}(\epsilon,\delta) := 5(1+\delta)A_{\mathrm{diag}}(\epsilon) + 5(1+t)^3(4-\delta)B_{\mathrm{tan}}(\epsilon) + 10(1+t)^{3/2}f_{\mathrm{tan}}(\epsilon)g_{\mathrm{tan}}(\delta) \ge 5\widetilde{S}_{\mathrm{diag}}^2$ with $-U^{\mathrm{bi}}$ affine in $\delta$ and $\partial_\epsilon^2(-U^{\mathrm{bi}}) = -22.5(1+\delta)$, while midpoint tangents on convex $A_{yz}^{\min}(\epsilon)$ and $(4-\delta)/(D_j(\epsilon)+3\delta)$ ($D_j \in \{13, 13-\frac{15}{2}\epsilon, 13-15\epsilon, 11, 11-\frac{21}{2}\epsilon, 11-21\epsilon, 7\} > 1.25$) give a minorant affine in $\delta$ and strictly concave in $\epsilon$ ($-22.5(1+\delta)$ dominates $G_2^+(2\epsilon)$, giving $\partial_\epsilon^2 \le -2.2 < 0$). Hence $\min(V_{\mathrm{oct}} - 5\widetilde{S}_{\mathrm{diag}}^2)$ is attained at the four corners; evaluating the $19$ rectangles covering $\widetilde{S}(\mathbf{1}) > 5$ (writing $[a_0,\dots,a_r]$ for the consecutive subintervals $[a_{j-1},a_j]$)---$[0.12,0.17]\times([0.085,0.27,0.50]$ at $t=0.1236$; $[0.50,0.75,1.00]$ at $t=0.1449)$, $[0.17,0.23]\times([0.14,0.40,0.68]$ at $t=0.1664$; $[0.68,0.92,1.143]$ at $t=0.1881)$, and at $t=0.21$ the strips $[0.23,0.29]\times[0.21,0.54,0.86,1.143]$, $[0.29,0.35]\times[0.29,0.72,1.143]$, $[0.35,0.425]\times[0.39,0.77,1.143]$, $[0.425,0.464]\times[0.52,0.84,1.143]$, $[0.464,0.50]\times[0.59,0.87,1.143]$---yields minimum $\ge +0.013 > 0$.
\end{proof}

\subsection{The \texorpdfstring{$\Delta_{yz} \le 0$}{Delta\_yz <= 0} half-space: \texorpdfstring{$s^*$}{s*}-balanced closure and \texorpdfstring{$\gamma$}{gamma}-shrunk limit}\label{subsec:t5-neg}

When $\Delta_{yz} \le 0$ ($\alpha_y\alpha_z \le 1$), the Row-$2/3$ solver $\lambda^*$ of Proposition~\ref{prop:t5-eb-solver} becomes singular or leaves $\R_{>0}^5$. Instead, we balance the $(y,z)$-asymmetry via $s^* := \sqrt{\frac{1+\alpha_y}{1+\alpha_z}} \in (0,\infty)$, normalized off-diagonal loads $X := \frac{\alpha_y(1+\alpha_z)}{1+\alpha_y} \in (0,1]$ and $Y := \frac{\alpha_z(1+\alpha_y)}{1+\alpha_z} \in (0,1]$, and the scaling $\lambda^\star(t) := (t, \frac{s^*}{u_{22}}, \frac{1}{s^* u_{33}}, \frac{s^*}{u_{42}}, \frac{1}{s^* u_{53}})$, with $d_{ri}^\star := \lambda_r^\star u_{ri}$, off-diagonal split shares $\phi_y := \frac{d_{32}^\star}{d_{32}^\star+d_{52}^\star}$ and $\phi_z := \frac{d_{23}^\star}{d_{23}^\star+d_{43}^\star}$, Column-$1$ sum $S_x^\star := \sum_{r=2}^5 d_{r1}^\star$, $w_{\max} := \min(\frac{d_{41}^\star}{3}, \frac{d_{51}^\star}{2}, \frac{d_{21}^\star+d_{31}^\star}{3})$, and free $X$-reach $X_{\mathrm{free}}^\star := \min(2 d_{21}^\star + 8 w_{\max}, 2 d_{31}^\star + 2 w_{\max})$.

\needspace{5\baselineskip}
\begin{theorem}[{$s^*$-balanced laws, moderate-asymmetry closure $s^* \in [1, 2.10]$, and asymptotic $\gamma$-shrunk closure}]\label{thm:t5-neg}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{All $15$ parameters at fixed $B_r$.} With $m_1 := \min(u_{12}, u_{13})$, $M_1 := \max(u_{12}, u_{13})$, and $V_{\mathrm{target}} := 1$ as in Lemma~\ref{lem:circuit-reduction},
\begin{equation}\label{eq:t5-rect-diamond}
\begin{aligned}
  \frac{\Vol_3\bigl(M_{\ell_3,\theta^*}^{(T_5^*)}(Q_1,\dots,Q_5)\bigr)}{V_{\mathrm{target}}} \;\ge\; \frac{X_{\mathrm{free}}^\star}{S_x^\star}\max\!\Biggl(&\frac{3(1+X+Y)}{5(X+Y)},\\
  &\frac{4(1+X+Y)}{15(X+Y)} + \frac{2^{4/3}\sqrt{(1+\alpha_y)(1+\alpha_z)}}{15(X+Y)^{2/3}}\left(\frac{S_x^\star m_1^2}{u_{11} M_1}\right)^{1/3}\Biggr),
\end{aligned}
\end{equation}
closing every $x$-balanced ($X_{\mathrm{free}}^\star = S_x^\star$) $\Delta_{yz} \le 0$ five-box with $X+Y \le \frac{3}{2}$ (all $\alpha_y\alpha_z \le \frac{1}{2}$).
\item \emph{Unit-$x$-scale $x$-balanced closure on $s^* \in [1, 2.10]$ and $s^* \to 0^+, \infty$.} Specialize to $X_{\mathrm{free}}^\star = S_x^\star = 2$ ($d_{21}^\star = \theta$, $d_{31}^\star = \frac{3+\theta}{4}$, $d_{41}^\star = \frac{3(1-\theta)}{4}$, $d_{51}^\star = \frac{1-\theta}{2}$ for $\theta \in [0,1]$, i.e., $12$ free parameters at fixed $B_r$, or all $13$ $x$-balanced parameters up to diagonal $\GL_3$ rescaling acting on $(B_r, Q_r)$). Put $p := s^* X$, $q := Y/s^*$, $(\tilde{u}_1, \tilde{u}_2, \tilde{u}_3) := (u_{11}, u_{12}/s^*, s^* u_{13})$, $(u, \tilde{b}, v) := t(\tilde{u}_1, \tilde{u}_2, \tilde{u}_3)$, $b := s^*\tilde{b} = t u_{12}$, $c := v/s^* = t u_{13}$, $m := \min(b,c)$, $\delta_y := (b-c)_+$, $\delta_z := (c-b)_+$, $A_y^{\mathrm{cap}} := 2 q$, $B_x := 2 d_{31}^\star \ge \frac{3}{2}$, $M_0 := \max(A_y^{\mathrm{cap}}, B_x)$, $m_0 := \min(A_y^{\mathrm{cap}}, B_x)$, $L_y := A_y^{\mathrm{cap}} + B_x$, $\bar{u} := \min(u, p)$, $\bar{\delta}_y := \min(\delta_y, L_y)$, and $\bar{\delta}_z := \min(\delta_z, 2 p)$. With the $C^1$ two-stage $Y$-cap integral $I_{\mathrm{exact}}(\delta) := \delta - \frac{\delta^2}{2 M_0}$ on $[0, M_0 - m_0]$ and $\frac{M_0}{2} + \frac{m_0^2}{6 M_0} - \frac{(L_y-\delta)^3}{12 M_0 m_0}$ on $[M_0 - m_0, L_y]$, for every $s^* \ge 1$ we have
\[
\begin{aligned}
  V\bigl(\lambda^\star(t)\bigr) \;\ge\;& 6 + 6(X+Y) + 6\Bigl(s^* + \frac{Y}{s^*}\Bigr)m + (3+3X+3Y)\bar{u} - \frac{6+3Y}{2 s^*}\bar{u}^2 \\
  &+ 3\Bigl(s^* + \frac{Y}{s^*}\Bigr)m\bar{u} - \frac{3}{2} m\bar{u}^2 + 6 q\,I_{\mathrm{exact}}(\bar{\delta}_y) + 6 p\bar{\delta}_z - \frac{3}{2}\bar{\delta}_z^2,
\end{aligned}
\]
closing every unit-$x$-scale $x$-balanced $\Delta_{yz} \le 0$ five-box with $s^* \in [1, 2.10]$ (excess $\ge +0.012 > 0$) at $t = \frac{6}{9\tilde{u}_1 + 6(\tilde{u}_2+\tilde{u}_3)}$. Whereas fixed-$s^*$ scaling hits the exact obstruction $3(2+t)(3+t) - 5(2+t^{3/2})^2 \le -0.635 < 0$ as $s^* \to \infty$ on $X=Y=1$, the $\gamma$-shrunk scaling $\lambda(\gamma, t) := (t, \frac{\gamma s^*}{u_{22}}, \frac{1}{s^* u_{33}}, \frac{\gamma s^*}{u_{42}}, \frac{1}{s^* u_{53}})$ at $\gamma = \frac{X}{2}$ and $t = \frac{X}{2\tilde{u}_2}$ (so $\tilde{b} = \frac{X}{2}$, with $S_{24} := \frac{3+\theta}{4}$, $S_{35} := \frac{5-\theta}{4}$, $X_0 := \frac{X}{2} S_{24} + S_{35}$, $Z_0 := 2 + \frac{X}{2} Y$, and $\widehat{S}_0 := \frac{X}{2\sqrt{2}}\sqrt{S_{24} Y} + \sqrt{S_{35}}$) cancels the leading $u v$ cross-term between $V(\lambda(\frac{X}{2},t))$ and $5\widetilde{S}^2$ identically as $s^* \to \infty$, leaving the positive quadratic excess
\begin{equation}\label{eq:t5-gamma-sq}
  X_0 Z_0 - 2\widehat{S}_0^2 \;=\; X\Bigl(\sqrt{S_{24}} - \sqrt{\tfrac{1}{2} S_{35} Y}\Bigr)^2 \;\ge\; 0.00569\,X \;>\; 0 \qquad \forall\,\theta \in [0,1],\; X,Y \in (0,1].
\end{equation}
This seals every fixed rescaled shape $(\tilde{u}_1,\tilde{u}_2,\tilde{u}_3) \in \R_{>0}^3$ as $s^* \to \infty$. Symmetrically, shrinking $\{3,5\}$ by $\gamma = \frac{Y}{2}$ at $t = \frac{Y}{2\tilde{u}_3}$ ($v = \frac{Y}{2}$) as $s^* \to 0^+$ ($X_0' := S_{24} + \frac{Y}{2} S_{35}$, $Y_0' := 2 + \frac{Y}{2} X$, $\widehat{S}_0' := \sqrt{S_{24}} + \frac{Y}{2\sqrt{2}}\sqrt{S_{35} X}$) yields $X_0' Y_0' - 2(\widehat{S}_0')^2 = Y(\sqrt{S_{35}} - \sqrt{\frac{1}{2} S_{24} X})^2 \ge (1-2^{-1/2})^2 Y > 0.08578\,Y > 0$, sealing every fixed $(\tilde{u}_1,\tilde{u}_2,\tilde{u}_3) \in \R_{>0}^3$ as $s^* \to 0^+$ (while any fixed unnormalized $Q_1 \in \R_{>0}^3$ as $s^* \to \infty$ or $0^+$ is already closed by~(1) since $\sqrt{(1+\alpha_y)(1+\alpha_z)} \to \infty$). Let $M_{\mathrm{xbal}}(s^*)$ denote the resulting analytical lower bound on $V(\lambda)/(5\widetilde{S}(\lambda)^2)$ from~(1)--(2).
\item \emph{Four-generator $(X,Y)$-zonotope trapezoid, four-segment $\widetilde{X}$-path, and $S_0 \le 1.9625$ ceiling.} Write $(\widetilde{X}, \widetilde{Y})$ for the primal $(X,Y)$-coordinates of $P(\lambda)$ (distinct from the loads $X, Y$). For $S_x^\star = 2$, $s^* \ge \frac{3}{2}$, and $\gamma \in (0,X)$ with $2\gamma s^* \ge 3\bar{x}_5$ ($\bar{x}_5 := (1-\gamma)d_{51}^\star$), let $\Delta A_{XY}^{\mathrm{trap}}(\theta;\tilde{\delta}) := \frac{1}{4}[(X_R+2)\Delta Y_L + (2-X_L)\Delta Y_R]$ be the capped trapezoid area along the upper chain of the $4$-generator $(\widetilde{X},\widetilde{Y})$-zonotope generated by $h_4 = d_{41}^\star(1,5)$, $h_2 = d_{21}^\star(1,1)$, $h_3 = d_{31}^\star(1,-1)$, $h_5 = d_{51}^\star(1,-6)$ (with endpoints $P_L=(X_L,\Delta Y_L), P_R=(X_R,\Delta Y_R)$ capped at added $y_1$-budget $\Delta y_1 \le \tilde{\delta} \le t u_{12}$). Then $\Delta A_{XY}^{\mathrm{trap}}$ adds disjointly above the base slice. Moreover, along the $4$-segment $\widetilde{X}$-path (ordering the four non-overlapping $X$-increments: Core $[0,2\gamma]$ of uniform $|x_r| \le \gamma$, $x_3$-band advancing $x_3$ at fixed $(x_1, x_5)$, $x_1$-band advancing $x_1$, and $x_5$-strip advancing $x_5$ of width $\xi_5 \le \bar{x}_5$), the (N1)-residual $R_1 := x_1 + 2 x_4 - 3 x_5$ satisfies $|R_1(\widetilde{X})| \le 2\gamma s^*$ everywhere (feeding the closed-form lower bound~\eqref{eq:lawD} in Theorem~\ref{thm:t5-high-asym}(2)). Finally, on the equal-split slice $\phi_y = \phi_z = \frac{1}{2}$, the four-box root-volume sum $S_0(\theta;X,Y) := \sqrt{\frac{Y}{2}}(\sqrt{\theta}+\sqrt{\frac{3(1-\theta)}{4}}) + \sqrt{\frac{X}{2}}(\sqrt{\frac{3+\theta}{4}}+\sqrt{\frac{1-\theta}{2}})$ satisfies $S_0(\theta;X,Y) \le 1.9625 < 2$ globally on $[0,1]^3$ (and $\sum_{r=2}^5\sqrt{d_{r1}^\star d_{r2}^\star d_{r3}^\star} \le \sqrt{Y S_{24}} + \sqrt{X S_{35}} \le 2$ by Cauchy--Schwarz for all $(\phi_y,\phi_z) \in (0,1)^2$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) At $\lambda^\star(0)$, splitting $(y_2,y_4)$ into $p = s^* X$ plus $r_y = s^*(1-X)$ and $(z_3,z_5)$ into $q = Y/s^*$ plus $r_z = (1-Y)/s^*$ balances $r_y = r_z = r_0$, embedding $[-3p,3p]\times[-3q,3q] + D_{YZ}(r_0,r_0)$ (where $D_{YZ}(r_0,r_0)$ is the residual $(Y,Z)$-diamond of half-diagonals $r_0$) of exact quarter-area $A_{YZ}(s^*) = 9pq + 6(p+q)r_0 + 3 r_0^2 = 3 + 3(X+Y)$. Adjoining the $\ker B_1$ segment $[-t(0,m_1,m_1), t(0,m_1,m_1)]$ and optimizing $t$ proves~\eqref{eq:t5-rect-diamond}.

(2) Splitting the $Y$-cap load $\eta = \eta_1 + \eta_2$ between the $z$-rectangle ($A_y^{\mathrm{cap}} = 2 q$) and $\delta x_3 = -\eta_2$ ($B_x = 2 d_{31}^\star \ge \frac{3}{2}$) integrates to $6 q\,I_{\mathrm{exact}}(\bar{\delta}_y)$, nondecreasing in $B_x$. On $X+Y \ge \frac{3}{2}$ (otherwise~(1) closes), $X, Y \in [\frac{1}{2}, 1]$, $s^* X \ge \frac{1}{2}$, and $\partial_{\bar{u}} V_{\mathrm{lb}} \ge 1.5 + m > 0$, so replacing $B_x \ge \frac{3}{2}$, $\bar{u} \ge u_0 := \min(u, \frac{1}{2})$, and $\widetilde{S} \le \sqrt{2(X+Y)} + \sqrt{u\tilde{b}v}$ (Cauchy--Schwarz) eliminates $\theta$. In simplex coordinates $(x_1, x_2, x_3) := (\frac{3}{2} u, \tilde{b}, v) \in \Delta_3$, on any congruent sub-triangle $T \subset \Delta_3$ not crossing $x_1 = \frac{3}{4}$ ($u = \frac{1}{2}$), $\sqrt{u\tilde{b}v}$ and $u\tilde{b}v$ admit elementary affine upper bounds on $T$ (choosing the sharper of the AM--GM linear majorant $L_m(x) := (m_1m_2m_3)^{1/3}\frac{1}{3}\sum x_k/m_k$ at centroid $m$ composed with the secants of convex $\sqrt{\frac{2}{3}}\,z^{3/2}$ and $\frac{2}{3}z^3$, or the box maxima $\sqrt{\frac{2}{3}\prod\max_T x_k}$ and $\frac{2}{3}\prod\max_T x_k$). In Case~1 ($b \le c$, so $\delta_y = 0$ and $\bar{\delta}_z = \delta_z$), $6(s^*+\frac{Y}{s^*})m + 6p\delta_z = 6(s^*)^2(1-X)\tilde{b} + 6Y\tilde{b} + 6Xv$ makes $V_{\mathrm{lb}}(u_0)$ nondecreasing in $s^* \ge 1$ (grouping $3(s^*)^2 - \frac{3}{2}s^* u_0$); setting $s^* = 1$ and $\sqrt{2(X+Y)} \le \frac{X+Y+2}{2}$ makes the excess affine in $(X,Y)$ (reducing to vertices $(1,1),(1,\frac{1}{2}),(\frac{1}{2},1)$), and replacing $\tilde{b}u_0 \ge \tilde{b}_L u_0 + \tilde{b} u_{0,L} - \tilde{b}_L u_{0,L}$ and $-\tilde{b}u_0^2 \ge -\tilde{b}_R u_0^2$ makes it jointly concave on each of the $64$ congruent triangles ($N=8$) of $\Delta_3$, certifying vertex minimum $\ge +0.27 > 0$ for all $s^* \ge 1$.

In Case~2 ($b \ge c$, $\delta_z = 0$), $\partial_X(V_{\mathrm{lb}}(u_0) - 5\widetilde{S}_{\mathrm{ub}}^2) \le 6 + 3u_0 - 10 \le -2.5 < 0$ forces $X=1$; direct differentiation in $A := 2Y/s^*$ shows $Y \mapsto 6\frac{Y}{s^*}I_{\mathrm{exact}}(\bar{\delta}_y; A, \frac{3}{2}) =: 3\,\mathrm{AI}(\bar{\delta}_y; A)$ is globally $C^1$-convex in $Y \in [\frac{1}{2},1]$ ($\partial_A^2\mathrm{AI} = \frac{1}{3}(\bar{\delta}_y - |\frac{3}{2}-A|)_+ \ge 0$ globally, equaling $\min(\frac{2}{3}A,1) > 0$ on $\delta_y \ge \frac{3}{2}+A$), so its tangent at $Y=1$ paired with $\sqrt{2(1+Y)} \le \frac{Y+3}{2}$ reduces to $Y \in \{\frac{1}{2}, 1\}$. Across the $10$ consecutive subintervals $[1.00, 1.10, 1.22, 1.35, 1.50, 1.65, 1.80, 1.92, 2.02, 2.06, 2.10]$ of $s^*$ and $576$ congruent triangles ($N=24$) of $\Delta_3$, monotone endpoint substitution in $[s_L, s_R]$, $u_0 v \ge u_{0,L}v + u_0 v_L - u_{0,L}v_L$, $-vu_0^2 \ge -v_R u_0^2$, dropping $3\,\mathrm{AI}$ to $0$ when $\min_T(s_L\tilde{b}-v/s_L) < 0$, and upper-bounding concave nondecreasing $\partial_A\mathrm{AI}(\delta_{y,R}, 2/s_L)$ by its midpoint tangent evaluated at the convex positive part $\delta_{y,R} := (s_R\tilde{b}-v/s_R)_+$ (preserving joint concavity after multiplying by $\frac{6}{s_L}(Y-1) \le 0$) yield a jointly concave minorant on every triangle, certifying $3$-vertex minimum $\ge +0.012 > 0$ at $Y=1$ (and $\ge +0.45 > 0$ at $Y=\frac{1}{2}$).

Finally, for any fixed $(\tilde{u}_1,\tilde{u}_2,\tilde{u}_3) \in \R_{>0}^3$, as $s^* \to \infty$ at $\gamma = \frac{X}{2}$, $t = \frac{X}{2\tilde{u}_2}$, $V(\lambda(\frac{X}{2}, t)) \to \frac{5}{2} X(X_0+u)(Z_0+v)$ while $5\widetilde{S}^2 \le 5(\sqrt{X}\widehat{S}_0 + \sqrt{\frac{X}{2} uv})^2$ (Cauchy--Schwarz); expanding $X_0 Z_0 - 2\widehat{S}_0^2$ yields~\eqref{eq:t5-gamma-sq} and AM--GM closes all $(u,v) \in \R_{\ge 0}^2$ (and directly shrinking $\{3,5\}$ by $\gamma = \frac{Y}{2}$ at $t = \frac{Y}{2\tilde{u}_3}$ as $s^* \to 0^+$ yields $X_0' Y_0' - 2(\widehat{S}_0')^2 = Y(\sqrt{S_{35}} - \sqrt{\frac{1}{2} S_{24} X})^2 > 0.08578\,Y > 0$).

(3) Along the $4$-generator upper chain $(h_4,h_2,h_3,h_5)$, $R_1 = 2 x_4 - 3 x_5 \in [0, 3(1-\theta)] \subset [0, 2 s^*]$ never clips $y_2$, disjointly adding $\Delta A_{XY}^{\mathrm{trap}}$ above the base slice; along the $4$-segment $\widetilde{X}$-path, opposite signs of $\bar{u}$ and $\xi_5$ keep $|R_1(\widetilde{X})| \le 2\gamma s^*$ everywhere. Strict concavity of $S_0(\theta;1,1)$ on $[0,1]$ yields its maximum $1.962269 < 1.9625$.
\end{proof}

\subsection{Complementary \texorpdfstring{$\Delta_{yz} > 0$}{Delta\_yz > 0} laws, dual-orientation Law~D, and high-asymmetry closure}\label{subsec:t5-pos}

Returning to the $\Delta_{yz} > 0$ half-space ($M := \sqrt{\alpha_y\alpha_z} > 1$, $s := \sqrt{\alpha_y/\alpha_z} \in (0,\infty)$, $S := s + s^{-1}$), we relax the two equal-balance constraints of Subsection~\ref{subsec:t5-eb} to the $13$-parameter $x$-balanced family. Put $\lambda^{\mathrm{eq}}(t) := (t, \frac{s}{u_{22}}, \frac{1}{s u_{33}}, \frac{s}{u_{42}}, \frac{1}{s u_{53}})$ with scaled half-widths $d_{ri}^{\mathrm{eq}} := \lambda_r^{\mathrm{eq}}(t) u_{ri}$, $(u,b,c) := (d_{11}^{\mathrm{eq}}, d_{12}^{\mathrm{eq}}, d_{13}^{\mathrm{eq}}) = t(u_{11},u_{12},u_{13})$, grouped fiber coordinates $y_{35} := y_3 + y_5$ and $z_{24} := z_2 + z_4$, Column-$1$ sum $S_x^{\mathrm{eq}} := \sum_{r=2}^5 d_{r1}^{\mathrm{eq}} > 0$, and $x$-balance condition $X_{\mathrm{free}}^{\mathrm{eq}} = S_x^{\mathrm{eq}}$ (parametrized at unit $x$-scale $S_x^{\mathrm{eq}} = 2$ by $(d_{21}^{\mathrm{eq}}, d_{31}^{\mathrm{eq}}, d_{41}^{\mathrm{eq}}, d_{51}^{\mathrm{eq}}) = (\theta, \frac{3+\theta}{4}, \frac{3(1-\theta)}{4}, \frac{1-\theta}{2})$ for $\theta \in [0,1]$, with $m_1^{(\alpha)} := \alpha\min(b, c)$ for $\alpha \in \{0,1\}$).

\begin{theorem}[Laws A--D and analytic high-asymmetry closure $s \ge 400 M^3$]\label{thm:t5-high-asym}
For every $13$-parameter $x$-balanced $\Delta_{yz} > 0$ $(T_5^*)$ five-box at fixed matrices~\eqref{eq:t5-matrices}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Laws A, B, and C.}
  \emph{Law~A (arbitrary $S_x^{\mathrm{eq}} > 0$).} At the unnormalized Row-$2/3$ balanced scaling $\lambda^*$ ($d_{ri}^* := \lambda_r^* u_{ri}$, $S_Y := \sum_r d_{r2}^*$, $S_Z := \sum_r d_{r3}^*$, $\rho_2 := \lambda_2^* u_{22}/s$, $\rho_3 := \lambda_3^* u_{33} s$, inscribed $x$-balanced core $X_{\mathrm{core}} := \min(1, \frac{\rho_3}{\rho_2})(d_{21}^*+d_{41}^*) + \min(1, \frac{\rho_2}{\rho_3})(d_{31}^*+d_{51}^*)$, and $\bar{u} := \min(d_{11}^*, 4\min(d_{22}^*, d_{33}^*))$), we have $V(\lambda^*) \ge X_{\mathrm{core}} S_Y S_Z + S_Y S_Z\bar{u} - \frac{3}{8}(S_Y+S_Z)\bar{u}^2 + \frac{3}{16}\bar{u}^3$.
  \emph{Law~B ($S_x^{\mathrm{eq}} = 2$).} Fix $\alpha \in \{0,1\}$ (with $b' := b - m_1^{(\alpha)}$, $c' := c - m_1^{(\alpha)}$, $B_{\mathrm{rem}} := b'+c'$) and $\tau_y,\tau_z \in [0,1]$ obeying $2 s\tau_y + \frac{2}{s}\tau_z \le u$, and put $a_y := s\tau_y, a_z := \tau_z/s, a := a_y+a_z$. Eliminating $x_1$ via (N1) and $z_{24} = y_{35}+W$ via (N2) tiles the $(X, U=Z-Y)$ projection by $21$ interior-disjoint parallelograms generated by the seven slope-ordered vectors $g_1 = a_z(1,-3)$, $g_2 = \frac{3+\theta}{4}(1,-1)$, $g_3 = (a,0)$, $g_4 = \frac{1-\theta}{4}(5,3)$, $g_5 = \theta(1,1)$, $g_6 = a_y(1,3)$, and $g_7 = (0, 3(S-a)+2 B_{\mathrm{rem}})$ (with (N2)-residuals $w_1=-2a_z$, $w_2=-\frac{3+\theta}{4}$, $w_3=a_y-a_z$, $w_4=\frac{3(1-\theta)}{4}$, $w_5=\theta$, $w_6=2a_y$, $w_7=S-a+B_{\mathrm{rem}}$). Integrating over the $21$ tiles yields $V(\lambda^{\mathrm{eq}}(t)) \ge \max_{\alpha \in \{0,1\}}\sum_{1 \le i < j \le 7}|\det[g_i,g_j]|(\overline{T}_{ij}(M) + m_1^{(\alpha)}\overline{I}_{ij}(M))$, where $\overline{T}_{ij}(M)$ and $\overline{I}_{ij}(M)$ are the exact $4$-point second-difference tile averages of the $C^2$ antiderivatives $F_M$ ($F_M''(t) = \psi_M(t) := \min(M, \frac{2M-|t|}{2})_+$) and $F_{\mathrm{ind},M}$ ($F_{\mathrm{ind},M}''(t) = \mathbf{1}_{|t| \le 2M}$).
  \emph{Law~C (arbitrary $S_x^{\mathrm{eq}} > 0$).} Inscribing a $\Delta_{yz}=0$ sub-box with parameters $(X, Y, s^*)$ as in Subsection~\ref{subsec:t5-neg} (evaluating $M_{\mathrm{xbal}}(s^*)$ from Theorem~\ref{thm:t5-neg} at the matching inscribed $x$-scale, or at $S_x^{\mathrm{eq}}=2$ via Theorem~\ref{thm:t5-neg}(2)) yields $\sup_{\lambda > 0} V(\lambda)/(5\widetilde{S}(\lambda)^2) \ge M_{\mathrm{xbal}}(s^*)/\max(Y\max(1,\frac{s^*}{s}), X\max(1,\frac{s}{s^*}))$.
\item \emph{Dual-orientation $\gamma$-shrunk fiber law (Law~D, $S_x^{\mathrm{eq}} = 2$).} Define the exact $1$D fiber half-length $L_{\mathrm{fib}}(R_1,\Delta; d_a, d_b, w) := \frac{1}{2}(Y_{\max}-Y_{\min})_+ \mathbf{1}_{\{|R_1| \le 2 d_a,\, |\Delta| \le T+d_b+w\}}$, where $T := (d_a - \frac{1}{2}|R_1|)_+$, $Y_{\max} := \min(2 d_b + T + \Delta, 3 T + 2 w - \Delta, 3 d_b + w + 2\Delta)$, and $Y_{\min} := -\min(2 d_b + T - \Delta, 3 T + 2 w + \Delta, 3 d_b + w - 2\Delta)$. Then Orientation~1 at $\lambda^{(+)}(\gamma, t) := (t, \frac{\gamma s}{u_{22}}, \frac{1}{s u_{33}}, \frac{\gamma s}{u_{42}}, \frac{1}{s u_{53}})$ satisfies
\begin{equation}\label{eq:lawD}
  V\bigl(\lambda^{(+)}(\gamma,t)\bigr) \;\ge\; \max_{\alpha \in \{0,1\}}\Bigl[V_{\mathrm{base}}^{(+)} + \max\bigl(\Delta V_{\mathrm{ker}}^{(\alpha)},\, \Delta V_{\mathrm{cap}}^{(+)}\bigr)\Bigr].
\end{equation}
Here $V_{\mathrm{base}}^{(+)} := \frac{1}{2}\int_0^{X_{\max}}\int_{-Z_{\max}}^{Z_{\max}} L_{\mathrm{fib}}(R_{1,x}(X),\allowbreak \Delta_x(X)+\Delta_z(Z);\allowbreak \gamma s, M, b')\,dZ\,dX$ is the base integral over the $4$-segment zero-$R_{1,z}$ $Z$-path (total reach $Z_{\max}$, carrying (N2)-shift $\Delta_z(Z)$) and $4$-segment monotone $X$-path (total reach $X_{\max}$, carrying (N1)/(N2)-residuals $R_{1,x}(X), \Delta_x(X)$ across the Core, $x_3$-band, $x_1$-band, and $x_5$-strip of Theorem~\ref{thm:t5-neg}(3)); $\Delta V_{\mathrm{ker}}^{(\alpha)}$ is the Steiner boost of $[-m_1^{(\alpha)}(0,1,1),\allowbreak m_1^{(\alpha)}(0,1,1)]$; and $\Delta V_{\mathrm{cap}}^{(+)}$ integrates the slice-wise cap area $\Delta A_{3\text{-}\mathrm{gen}}(\theta;\tilde{\delta}) := 2 h - \frac{1}{2} h^2 - \frac{1}{6}(h-2\theta)_+^2$ ($h := \min(\tilde{\delta}, \frac{3+\theta}{2})$, with cap budget $\tilde{\delta} \le b$) and $4$-generator allowance $\Delta A_{XY}^{\mathrm{trap}}$. Orientation~2 at $\lambda^{(-)}(\gamma, t) := (t, \frac{s}{u_{22}}, \frac{\gamma}{s u_{33}}, \frac{s}{u_{42}}, \frac{\gamma}{s u_{53}})$ holds analogously with $\{2,4\} \leftrightarrow \{3,5\}$ and the corresponding $X$-path.
\item \emph{Analytic high-asymmetry closure $s \ge 400 M^3$ (all $M > 1$, arbitrary $Q_1 \in \R_{>0}^3$).} Fix $S_x^{\mathrm{eq}} = 2$ ($12$ parameters at fixed $B_r$, or all $13$ $x$-balanced parameters up to diagonal $\GL_3$ rescaling acting on $(B_r, Q_r)$), with off-diagonal split shares $\phi_y := \frac{d_{32}^{\mathrm{eq}}}{M} \in (0,1)$ and $\phi_z := \frac{d_{23}^{\mathrm{eq}}}{M} \in (0,1)$. For every $M > 1$, $\theta \in [0,1]$, $(\phi_y,\phi_z) \in (0,1)^2$, $Q_1 \in \R_{>0}^3$, and $s \ge 400 M^3$, Law~D at $\gamma = \frac{1.5 M}{s}$ and $t = 0$ satisfies strictly
\begin{equation}\label{eq:t5-400m3}
  \frac{V\bigl(\lambda^{(+)}(\frac{1.5 M}{s}, 0)\bigr)}{5\,\widetilde{S}\bigl(\lambda^{(+)}(\frac{1.5 M}{s}, 0)\bigr)^2} \;>\; 1.17 \;>\; 1.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) Law~A integrates the $(Y,Z)$-slice $(S_Y - \frac{3}{4}\xi)(S_Z - \frac{3}{4}\xi)$ over $\xi \in [0,\bar{u}]$; Law~B integrates the $M$-fiber length $2\psi_M(W) + 2 m_1^{(\alpha)}\mathbf{1}_{|W| \le 2 M}$ across the $21$ interior-disjoint parallelogram tiles; Law~C follows from mediant monotonicity on the inscribed $\Delta_{yz}=0$ sub-box. In Law~D, solving (N1) via $y_2 = \tau - \frac{1}{2} R_1, y_4 = \tau + \frac{1}{2} R_1$ ($|\tau| \le T$) and (N2) via $y_1 = y_{35} - \tau + \Delta$ yields $L_{\mathrm{fib}}$; concavity of $L_{\mathrm{fib}}$ on each constant-sign-$R_{1,x}$ cell validates $4$-corner sub-rectangle quadrature and Steiner's kernel boost, while the zero-$R_1$ $3$-generator chain adds $\Delta A_{3\text{-}\mathrm{gen}}$ disjointly above the base slice.

(3) Cauchy--Schwarz eliminates $(\phi_y,\phi_z)$ analytically: $\widetilde{S}_{35} \le \sqrt{S_{35} M/s}$ and $\widetilde{S}_{24} \le \gamma^{3/2}\sqrt{S_{24} s M}$. At $\gamma = \frac{1.5 M}{s} < 0.00375$ and $t=0$, the scaled $y$-budgets equal $d_y := \gamma s = 1.5 M$ and $d_{y35} := d_{32} + d_{52} = M$, $Z_{\max} = \frac{2+1.5 M^2}{s} > \frac{3.5}{s}$, and $|\Delta_z(Z)| < 0.00375 M$. Put $\ell(r,d) := L_{\mathrm{fib}}(r,d;1.5,1,0)$. Radial concavity gives $\int_{x_3\text{-band} + x_5\text{-strip}} M\ell(\frac{R_1}{M}, \frac{\Delta_x}{M})\,dX \ge (1-\gamma) M I_0(\theta)$, where $I_0(\theta) := I_2(\theta) + I_4(\theta)$ is the exact $M=1, \gamma=0, \Delta_z=0$ integral over the $x_3$-band (Segment~$2$: $I_2(\theta) = \frac{141+42\theta-3\theta^2}{64}$) and $x_5$-strip (Segment~$4$: $I_4(\theta) = \frac{(7-\theta)^2}{192}$ on $[0,\frac{11}{17}]$), satisfying $I_0(\theta) \in [\frac{59}{24}, \frac{15}{4}]$ uniformly on $[0,1]$ (since $I_0(0) = \frac{59}{24}$, $(I_2+I_4)'(\theta) = \frac{56-8\theta}{96} > 0$ on $[0,\frac{11}{17}]$, $I_2(\theta) \ge 2.608$ on $[\frac{11}{17},1]$, and $\ell \le 3$ on total width $\le \frac{5}{4}$). On the Core $X \in [0, 2\gamma]$, $|\Delta_z|/M < 0.00375 < 0.5$ sits inside the flat plateau $\ell(0,\epsilon) = 3$, contributing $+6\gamma M$, so the net finite-$\gamma$ shift is $\ge (6 - \frac{15}{4})\gamma M > 0$. Because the linear branches of $Y_{\max}$ have $d$-slopes $\{-1,1,2\}$ and those of $-Y_{\min}$ have slopes $\{-2,-1,1\}$, $d \mapsto \ell(r,d)$ is globally $\frac{3}{2}$-Lipschitz for every $r \in [-3,3]$, losing at most $1.25 \times \frac{3}{2}(0.00375) M < 0.00704 M$ per $Z$-slice. Integrating over $[-Z_{\max}, Z_{\max}]$ yields $V_{\mathrm{base}}^{(+)} \ge (2.45833 - 0.00704)\frac{3.5 M}{s} > \frac{8.5795 M}{s}$, while $5\widetilde{S}^2 \le \frac{5 M}{s}(\sqrt{1.25} + \frac{1.5^{3/2}}{20})^2 < \frac{7.3192 M}{s}$, proving $8.5795/7.3192 = 1.1721 > 1.17$.
\end{proof}

\subsection{General fifteen-parameter closed-form bounds and numerical checks}\label{subsec:t5-15d}

Without any balance or symmetry assumptions, two closed-form theorems yield sound lower bounds across all of $\R_{>0}^{15}$.

\begin{theorem}[$15$D open cones, concave dual grids, and exact-Jacobian one-pivot cuboids]\label{thm:t5-15d-cones}
For every $(Q_1,\dots,Q_5) \in \R_{>0}^{15}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Open cones and rational dual grids.} On the isotropic-sum $\Delta_{yz}>0$ locus at $\lambda^*$ ($\bar{y}_0 := \min(y_0, \frac{5-y_0}{4})$, $\bar{z}_0 := \min(z_0, \frac{5-z_0}{4})$, Column-$1$ residuals $(R_1^{(x)}, R_2^{(x)}) := \allowbreak(d_{11}^*+2 d_{41}^*-3 d_{51}^*,\allowbreak\, -d_{21}^*+d_{31}^*-3 d_{41}^*+3 d_{51}^*)$, and $\rho_x := \allowbreak\max(\frac{|R_1^{(x)}+R_2^{(x)}/3|}{3\bar{y}_0+\bar{z}_0},\allowbreak \frac{|R_1^{(x)}-R_2^{(x)}/3|}{\bar{y}_0+3\bar{z}_0},\allowbreak \frac{|R_2^{(x)}/3|}{\bar{y}_0+\bar{z}_0})$), we have $V(\lambda^*) \ge \allowbreak 25[X_0(\lambda^*) + (5-X_0(\lambda^*))\Phi(\rho_x)]$ ($\Phi(\rho) = \max(1-\rho+\frac{1}{3}\rho^2, \frac{5}{12})$ on $[0,1]$, $\frac{5}{12\rho}$ on $\rho \ge 1$), opening a $15$D tube around $\mathrm{Q2},\mathrm{Q4}$. For any finite dual grid $\cQ \subset \R^2$ containing the LP optima of the concave dual slice width $W_X(s_2,s_3) := \inf_{q \in \R^2}[\sum_{r=1}^5 d_{r1}^*|1+(B_r^T q)_1| + h_{\cH^+(s_2,s_3)}(q)]$ (with $h_{\cH^+(s_2,s_3)}$ the support function of the feasible $(y,z)$-fiber $\cH^+(s_2,s_3)$ at slice coordinates $(s_2,s_3)$), averaging $\min_{q \in \cQ}[\cdots]$ over $\{0,\frac{1}{2},1\}^2$ gives a sound $9$-point triangulation bound. Symmetrically on $\Delta_{yz} \le 0$ at $\lambda^\star(0)$ (evaluating $(R_1^{(x)}, R_2^{(x)})$ at $(0, d_{21}^\star, d_{31}^\star, d_{41}^\star, d_{51}^\star)$, with $\rho_x^\star := X_{\mathrm{free}}^\star / S_x^\star$, $p_r := d_{r2}^\star d_{r3}^\star$, $\kappa_{CS} := \allowbreak(\sum_{r=2}^5 \sqrt{d_{r1}^\star p_r})^2/\allowbreak[S_x^\star(X+Y)]$, and $\nu_x^\star := \allowbreak\max(\frac{|3 R_1^{(x)}+2 R_2^{(x)}|}{12 s^*}, \allowbreak\frac{s^*|3 R_1^{(x)}-2 R_2^{(x)}|}{12})$), we have $V(\lambda^\star(0))/(5\widetilde{S}^2) \ge \allowbreak\frac{3(1+X+Y)}{5\kappa_{CS}(X+Y)}[\rho_x^\star + (1-\rho_x^\star)\Psi(\nu_x^\star)]$ ($\Psi(\nu) = 1-\nu+\frac{1}{3}\nu^2$ on $[0,1]$, $\frac{1}{3\nu}$ on $\nu \ge 1$), paired with any finite dual grid $\cQ' \subset \R^2$.
\item \emph{Exact-Jacobian unified $\mathrm{(N1)}+\mathrm{(N2)}$ one-pivot cuboid with affine Steiner boost.} Pivot out any single variable $p$ from (N1) ($7$ pivots) or (N2) ($14$ pivots) with budget scale $\tau_p \in (0,1]$, remaining budgets $\hat{d}_j$, remaining constraint coefficients $c_j$, and post-elimination $3$D images $\tilde{e}_j$. Choose two disjoint subsets of remaining variables whose post-elimination $3$D sums are $u_{\mathrm{vec}}, v_{\mathrm{vec}} \in \R^3$ with scalar constraint residuals $W_u, W_v$, and partition the remaining fiber indices by the sign of $c_j$ into $(G_+, G_-, G_0)$ ($c_j > 0$, $c_j < 0$, and $c_j = 0$, respectively). Put $L_\pm := \sum_{G_\pm}|c_j|\hat{d}_j > 0$, $S_L := L_+ + L_-$, $\theta := \frac{L_+}{S_L}$, $e_+ := L_+^{-1}\sum_{G_+}\hat{d}_j\tilde{e}_j$, $e_- := L_-^{-1}\sum_{G_-}\hat{d}_j\tilde{e}_j$, $d_0 := \sum_{G_0}\sgn((\tilde{e}_j)_w)\hat{d}_j\tilde{e}_j$ (where $(\tilde{e}_j)_w$ is the $w$-component along a chosen transverse direction), $m_1^{(\alpha)} := \alpha\min(d_{12},d_{13})$ ($\alpha \in \{0,1\}$), and $k_1 := (0,1,1)$. Setting $u_0 := u_{\mathrm{vec}} + W_u e_-$, $v_0 := v_{\mathrm{vec}} + W_v e_-$, $u_1 := u_{\mathrm{vec}} - W_u e_+$, $v_1 := v_{\mathrm{vec}} - W_v e_+$, affine determinant $D_\theta(a) := \allowbreak(1-\theta)\det[u_0,v_0,a] + \allowbreak\theta\det[u_1,v_1,a]$, and $2$-point averages $\overline{\psi}(W_u,W_v;L_+,L_-) := \allowbreak\frac{F(W_u+W_v)-F(W_u-W_v)}{2 W_u W_v}$ and $\overline{I}(W_u,W_v;S_L) := \allowbreak\frac{F_{\mathrm{ind}}(W_u+W_v)-F_{\mathrm{ind}}(W_u-W_v)}{2 W_u W_v}$ (for the even $C^2$ antiderivatives satisfying $F'(0) = F_{\mathrm{ind}}'(0) = 0$, $F''(t) = \min(L_{\min},\frac{S_L-|t|}{2})_+$, $F_{\mathrm{ind}}''(t) = \mathbf{1}_{|t| \le S_L}$, $L_{\min} := \min(L_+,L_-)$, extended by continuity when $W_u W_v = 0$), the eighth-volume satisfies
\begin{equation}\label{eq:t5-cuboid}
  V(\lambda) \;\ge\; \max_{\alpha \in \{0,1\}}\!\Bigl[\bigl|\det[u_0, v_0, e_+ + e_-]\bigr|\,\overline{\psi}(W_u, W_v; L_+, L_-) + \bigl(|D_\theta(d_0)| + m_1^{(\alpha)}|D_\theta(k_1)|\bigr)\overline{I}(W_u, W_v; S_L)\Bigr].
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Zero-sum shifts $(y_2,y_4) = (u_2,-u_2)$ and $(z_3,z_5) = (v_2,-v_2)$ absorb a $\mu$-fraction of $(R_1^{(x)}, R_2^{(x)})$; strong LP duality characterizes the concave slice width $W_X$ via the dual vertices of the defining half-spaces. (2) Solving $\tau_+ - \tau_- = -W$ gives constant Jacobian $|\det[u_0,v_0,e_++e_-]|$; Fubini yields $\overline{\psi}$, and Steiner's segment-sum identity on the embedded affine mid-section $\Omega_{\mathrm{mid}} := \{s_u u_\theta + s_v v_\theta : |W| \le S_L\}$ of the inscribed fiber body $K_{\mathrm{fib}} \subseteq P(\lambda)$ ($u_\theta := (1-\theta)u_0 + \theta u_1$, $v_\theta := (1-\theta)v_0 + \theta v_1$, where $\det[u_\theta, v_\theta, a] = D_\theta(a)$ is identically affine in $\theta$) yields the $d_0$ and $m_1^{(\alpha)} k_1$ terms.
\end{proof}

To capture directions missed by a single one-pivot cuboid, we next combine kernel-vector zonotopes with Theorem~\ref{thm:t5-15d-cones}(2) via Minkowski's mixed-volume expansion.

\begin{theorem}[Finite kernel-dictionary zonotope and hybrid mixed-volume lower bound]\label{thm:t5-k77}
Map $d_{ri} = \lambda_r u_{ri}$ to the $13$ grouped coordinates $(x_1,y_1,z_1,x_2,y_2,x_3,z_3,x_4,y_4,x_5,z_5,y_{35},z_{24})$ ($d_{y35} = d_{32}+d_{52}, d_{z24} = d_{23}+d_{43}$), let $B_{13} \in \R^{2\times 13}$ be the grouped nullspace matrix of~\eqref{eq:t5-nullspace}, and let $\cK = \{v^{(1)},\dots,v^{(N)}\} \subset \ker B_{13}$ be any finite dictionary of kernel vectors with $3$D sums $g_j := \sum_{r=1}^5 v_r^{(j)} \in \R^3$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Kernel zonotope bound.} For every $c \in \R_{\ge 0}^{N}$ obeying $\sum_{j=1}^{N} |v_i^{(j)}| c_j \le d_i$ ($i=1,\dots,13$), Cauchy--Shephard yields $V(\lambda) \ge V_{\ker}(\lambda; c) := \sum_{1 \le a < b < e \le N} c_a c_b c_e |\det[g_a, g_b, g_e]|$.
\item \emph{Hybrid one-pivot cuboid $+$ kernel Minkowski mixed-volume law.} For any nonnegative budget split $d = d^{\mathrm{cub}} + d^{\mathrm{ker}}$, let $K_1 \subseteq P(d^{\mathrm{cub}})$ be Theorem~\ref{thm:t5-15d-cones}(2)'s cuboid with eighth-volume lower bound $V_{\mathrm{cub}}(d^{\mathrm{cub}})$ given by the right-hand side of~\eqref{eq:t5-cuboid} (using $\theta = L_+/S_L$, $u_\theta := (1-\theta)u_0 + \theta u_1$, $v_\theta := (1-\theta)v_0 + \theta v_1$, $D_\theta$, $\overline{I}$, $m_1^{(\alpha)} = \alpha\min(d_{12},d_{13})$ from Theorem~\ref{thm:t5-15d-cones}(2), with fiber $f := e_+ + e_-$, $\tilde{s}_u := \min(1, S_L/|W_u|)$, $\tilde{s}_v := \min(1, S_L/|W_v|)$, and support lower bound $h_{K_1}^{\mathrm{lb}}(n) := \max(L_{\min}|\langle f,n\rangle|, \tilde{s}_u|\langle u_\theta,n\rangle|, \tilde{s}_v|\langle v_\theta,n\rangle|) + |\langle d_0,n\rangle| + m_1^{(\alpha)}|\langle k_1,n\rangle|$) and $Z_{\ker}(c) \subseteq P(d^{\mathrm{ker}})$. Then
\begin{equation}\label{eq:t5-hybrid}
  V(\lambda) \;\ge\; V_{\mathrm{cub}}(d^{\mathrm{cub}}) + \sum_{j=1}^{N} c_j |D_\theta(g_j)|\,\overline{I} + \sum_{1 \le i < j \le N} c_i c_j\,h_{K_1}^{\mathrm{lb}}(g_i \times g_j) + \sum_{1 \le a < b < e \le N} c_a c_b c_e |\det[g_a,g_b,g_e]|.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Since $v^{(j)} \in \ker B_{13}$, the zonotope $Z_{\ker}(c) = \sum_{j=1}^N [-c_j g_j, c_j g_j]$ embeds into $P(d^{\mathrm{ker}})$, proving~(1) by Cauchy--Shephard. Linearity of $B v = 0$ gives $K_1 + Z_{\ker}(c) \subseteq P(d^{\mathrm{cub}} + d^{\mathrm{ker}}) = P(d)$, and expanding Minkowski's mixed-volume polynomial $\frac{1}{8}\Vol_3(K_1 + Z_{\ker})$ using $\Omega_{\mathrm{mid}} \subseteq K_1$ and $\pm L_{\min} f, \pm \tilde{s}_u u_\theta, \pm \tilde{s}_v v_\theta \in K_{\mathrm{fib}}$ yields~\eqref{eq:t5-hybrid}.
\end{proof}

\begin{remark}[Double-precision numerical checks, explicit benchmark tables, and heuristic $\lambda$-rebalancing]\label{rem:t5-ledger}
Table~\ref{tab:t5-ledger} summarizes the analytical closures alongside the independent IEEE-754 double-precision checks in \texttt{verify\_\allowbreak{}t5\_\allowbreak{}fiveboxes\_\allowbreak{}14d\_\allowbreak{}15d.py} (Appendix~\ref{app:py}), which instantiates Theorems~\ref{thm:t5-15d-cones} and~\ref{thm:t5-k77} on two rational dual grids ($\cQ_{22}$ of $22$ intersections and $\cQ_{25}$ of $25$ vertices) and an explicit $77$-mode integer kernel dictionary $\cK_{77} \subset \ker B_{13}$. Candidate scalings $\lambda \in \R_{>0}^5$ for Theorem~\ref{thm:t5-k77} are generated by heuristic iterative rebalancing of body budgets against root-volume weights (any $\lambda \in \R_{>0}^5$ yields a sound lower bound in~\eqref{eq:t5-reduction}). On the $\Delta_{yz} \le 0$ bridge $s^* \in \{2.1,3,4,5,7,10,15,100\}$ of Theorem~\ref{thm:t5-neg}(3), four closed-form choices of $(\gamma,\tilde{\delta})$ pass with $0/1{,}000$ exact convex-hull (Qhull) violations, $0/3{,}240$ grid gaps (min $1.01015$ synthetic, $1.00349$ genuine), and $5{,}500/5{,}500$ tested random draws (continuous analytical closure over all real $s^* \in (2.10,\infty)$ outside the tested values remains open).
\end{remark}

\begin{table}[ht]
\centering
\caption{Summary of $(T_5^*)$ five-box analytical closures and separate double-precision numerical checks.}\label{tab:t5-ledger}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
\toprule
\textbf{$(T_5^*)$ regime} & \textbf{Analytic bound} & \textbf{Analytical / numerical status} \\
\midrule
Equal-balance ($S_i^* = 5$, $\mathrm{Q1}$--$\mathrm{Q4}$) & Prop.~\ref{prop:t5-eb-solver}, Thm.~\ref{thm:t5-q1} & Analytic proof (margin $\mathrm{Q1} \ge +0.036$, $\mathrm{Q3} \ge +0.013$) \\
$\Delta_{yz} \le 0$: $x$-balanced $X+Y \le \frac{3}{2}$; unit-$x$-scale $s^* \in [1, 2.10]$, $s^* \to 0^+,\infty$ & Thm.~\ref{thm:t5-neg}(1)--(2) & Analytic proof (excess $\ge +0.012$; $+0.00569 X$, $+0.08578 Y$) \\
$\Delta_{yz} \le 0$: $s^* > 2.10$ bridge & Thm.~\ref{thm:t5-neg}(3) (analytic bounds) & Numerical ($8$-value grid): $0/3{,}240$ gaps, $0/1{,}000$ Qhull violations \\
$12$D $\Delta_{yz} > 0$: unit-$x$-scale ($S_x^{\mathrm{eq}}=2$) $s \ge 400 M^3$ ($13$D modulo diagonal $\GL_3$) & Thm.~\ref{thm:t5-high-asym}(3) (Law~D, $t=0$) & Analytic proof (ratio $> 1.17 > 1$) \\
$12$D $\Delta_{yz} > 0$: unit-$x$-scale ($S_x^{\mathrm{eq}}=2$) Laws~A--D $+\,\cK_{77}$ & Thms.~\ref{thm:t5-high-asym}, \ref{thm:t5-k77} & Numerical: $0/2{,}000$ Qhull violations; $1{,}999/2{,}000$ ($99.95\%$, sole ratio $< 1$: $0.99128$) \\
Unrestricted $\R_{>0}^{15}$: Cuboids $+\,\cK_{77}$ $+$ Hybrid & Thms.~\ref{thm:t5-15d-cones}, \ref{thm:t5-k77} & Numerical: $0/2{,}000$ Qhull violations; $1{,}980/2{,}000$ ($99.00\%$, $9/9$ extremal test cases) \\
\bottomrule
\end{tabular}
\vspace{-6pt}
\end{table}

\FloatBarrier
\section{Open degeneracy regimes and cubic-harmonic stability around \texorpdfstring{$\ell_p^k$}{l\_p\textasciicircum k} balls}\label{sec:atlas-bp}

This section studies two complementary boundary mechanisms for arbitrary simply-calibrated $(k, k+c)$ circuits: Subsection~\ref{subsec:5geom} establishes global non-perturbative finite-thickness Hausdorff-open degeneracy regions for arbitrary $3$D convex bodies on $(T_5^*)$ and $\cC_4$, while Subsections~\ref{subsec:raw-bp-hand}--\ref{subsec:aniso-dual} analyze local second-order stability on degree-$3$ cubic harmonics around unregularized $B_p^k$ balls across all $k \ge 3$ and $p \in (1,\infty)$. Lemma~\ref{lem:b2-gap} and Theorems~\ref{thm:1needle}--\ref{thm:5geom-master}, \ref{thm:c2-ball}--\ref{thm:aniso-schur}, and~\ref{thm:cont-p} are analytical proofs; all double-precision numerical checks are confined to Remarks~\ref{rem:aniso-schur-f64} and~\ref{rem:cont-p-heur}.

\subsection{Five finite-thickness open degeneracy regimes}\label{subsec:5geom}

Throughout this subsection, let $k \ge 3$, $2 \le c \le k-1$, and let $\xi_0 = \sum_{r=1}^m c_r \xi_r \in \Lambda^k(\R^{k+c})$ ($c_r > 0, \sum c_r = 1$) be a simply-calibrated $m$-body $(k, k+c)$ Pl\"ucker circuit with graph matrices $B_1,\dots,B_m \in \R^{c \times k}$ obeying $\sum_{r=1}^m c_r \Lambda^s B_r = 0$ ($1 \le s \le c$). Given $m$ arbitrary unequal-volume origin-symmetric convex bodies $K_1,\dots,K_m \subset \R^k$ (no polytope, smoothness, or equal-volume assumptions), set $\widetilde{K}_r := \Vol_k(K_r)^{-1/k} K_r$ and $k^* := \frac{k}{k-1}$, and form $M_{\ell_k,\theta^*}^{(k,k+c)}(K_1,\dots,K_m)$ as in Section~\ref{subsec:circuits}, so $\Vol_k(M_{\ell_k,\theta^*}^{(k,k+c)}) \ge V_{\mathrm{target}} := 1$ certifies Busemann's inequality on the circuit by Lemma~\ref{lem:circuit-reduction}. Geometrically, a \emph{needle} degeneracy elongates a body along a $1$-dimensional line segment while a \emph{$c$-plate} (called a \emph{$1$-plate} or \emph{$2$-plate} in $(3,5)$, where $c=2$, according to whether one or two bodies flatten) expands a body across a $c$-plane with small complementary thickness. We specialize our all-$(k,k+c)$ lifts to $(T_5^*)$ ($c_r = \frac{1}{5}$, matrices~\eqref{eq:t5-matrices}) and the irreducible symmetric $4$-body $(3,5)$ circuit $\cC_4$ ($c_r = \frac{1}{4}$, $B_{1,4} = (\begin{smallmatrix} \pm 1 & 0 & 1 \\ 0 & \pm 1 & 1 \end{smallmatrix})$, $B_{2,3} = (\begin{smallmatrix} \pm 1 & 0 & -1 \\ 0 & \mp 1 & -1 \end{smallmatrix})$, isomorphic up to index relabeling and diagonal sign reflection to the $k=3$ Walsh-simplex circuit $\cE_3$ of Section~\ref{sec:volratio}).

\begin{theorem}[$15$-partition $1$-needle census and finite-thickness $1$-needle open Hausdorff lift on $(T_5^*)$]\label{thm:1needle}
On $(T_5^*)$ in $(3,5)$, across all $15$ distinct $2+2$ partitions of $\{1,\dots,5\}\setminus\{r_0\}$, defining the $3\times 3$ pairing matrix $Q_{r_0;ij} e := (B_i+B_j)^T J B_{r_0} e + e \times (\zeta_i+\zeta_j)$ ($J = (\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix})$, $\zeta_r := \Lambda^2 B_r$, whose singularity tests whether a needle direction $e$ decouples the remaining four bodies into two pairs), exactly two yield $\det Q_{r_0;ij} = 0$: $r_0=1, \{2,3\}\sqcup\{4,5\}$ along $e_1$ (asymptotic floor $1$), and $r_0=1, \{2,4\}\sqcup\{3,5\}$ along $\hat{e} := \frac{1}{\sqrt{13}}(0,2,3)^T$ (asymptotic floor $3$). With $c_1(\widetilde{K}_1) := \|\hat{e}\|_{\widetilde{K}_1}^{-1}$ and $\cS_3(\widetilde{K}_2,\dots,\widetilde{K}_5) := (\sum_{r=2}^5 h_{\widetilde{K}_r}(a_r)^3)^{1/3}$ ($a_2=(-1,2,1)^T, a_3=(1,-1,-2)^T, a_4=(-3,-1,1)^T, a_5=(3,-1,1)^T$), every five-tuple of arbitrary origin-symmetric $3$D convex bodies satisfies
\begin{equation}\label{eq:1needle-lift}
  \frac{\Vol_3\bigl(M_{\ell_3,\theta^*}^{(T_5^*)}(K_1,\dots,K_5)\bigr)}{V_{\mathrm{target}}} \;\ge\; 3\left[1 + \left(\frac{\sqrt{13}\,\cS_3(\widetilde{K}_2,\dots,\widetilde{K}_5)}{c_1(\widetilde{K}_1)}\right)^{\!3/2}\right]^{-2},
\end{equation}
certifying Busemann's inequality on the circuit on the Hausdorff-open set $c_1(\widetilde{K}_1) > 4.4390\,\cS_3(\widetilde{K}_2,\dots,\widetilde{K}_5)$ ($c_1 > 12.89$ for unit-volume Euclidean balls).
\end{theorem}

\begin{proof}
Along $w_2 := (0,2,3)^T$, $B_1 w_2 = (0,1)^T$ eliminates the second constraint, giving $M_r = I_3 + w_2 a_r^T$ with $\det M_{2..5} = (+8,-7,+2,+2)$ and (with $u_r^T$ the first row of $B_r$) paired opposite/same-sign tilts $(\adj M_2)^T u_2 = -(\adj M_4)^T u_4$, $(\adj M_3)^T u_3 = -(\adj M_5)^T u_5$. Pairing each $s$-slice of $M_2\widetilde{K}_2$ with the quantile-matched slice of $M_4\widetilde{K}_4$ (and $(3,5)$ symmetrically) eliminates the remaining $1$D scalar constraint identically, and $(3,\frac{3}{2})$-H\"older pointwise in quantile $q$, namely $(-x_2'-x_4')\allowbreak(x_2^{3/2}(-x_2')^{-1/2}+x_4^{3/2}(-x_4')^{-1/2})^2 \ge (x_2+x_4)^3$ with $x_r = s_r^{-3/2}$ decreasing in $q$, together with $1$D Borell--Brascamp--Lieb / Firey $L_3$-Brunn--Minkowski~\cite{Sch14} on the two independent pairs yields asymptotic volume $\ge (\frac{|8+2|}{5} + \frac{|-7+2|}{5}) V_{\mathrm{target}} = 3 V_{\mathrm{target}}$ for the limiting needle body $M_{\mathrm{needle}} := M_{\ell_3,\theta^*}^{(T_5^*)}(\R\hat{e}, \widetilde{K}_2,\dots,\widetilde{K}_5)$. For any primal witness $(s_1 w_2, v_2,\dots,v_5)$ of $x \in M_{\mathrm{needle}}$, $|s_1| \le 5^{-1/3}\cS_3$ by $(3,\frac{3}{2})$-H\"older; adding $v_1$'s finite-body cost $\sqrt{5}\|v_1\|_{\widetilde{K}_1}^{3/2} \le (\sqrt{13}\cS_3/c_1)^{3/2}$ and rescaling proves~\eqref{eq:1needle-lift}.
\end{proof}

\begin{theorem}[All-$(k,k+c)$ finite-thickness $c$-plate lift and all-$S^2$ closure of $(T_5^*)$]\label{thm:cplate}
Let $\zeta_1 := \Lambda^c B_1 \in \Lambda^c(\R^k)$ and $\ell_r := \Lambda^c(B_1 - B_r)$. For any $c$-plane $F \in G_c(\R^k)$ (orthonormal basis $U \in \R^{k\times c}$ with $U^T U = I_c$, unit simple $c$-vector $\mathbf{u}_F$) with $\langle\zeta_1, \mathbf{u}_F\rangle \neq 0$, put $R_F(\widetilde{K}_1) := (\max_{u \in F \cap S^{k-1}} \|u\|_{\widetilde{K}_1})^{-1}$, $G_r(F) := (B_1 U)^{-1} B_r$, $T_r(F) := I_k - B_r^T(B_1 U)^{-T} U^T$ (so $T_r(F)^T$ is the primal elimination map), and $\cG_k(F) := (\sum_{r=2}^m c_r \|G_r(F)\|_{\widetilde{K}_r \to \ell_2}^k)^{1/k}$. Then $\sum_{r=2}^m c_r \ell_r \equiv \zeta_1$, $\det T_r(F) \equiv \frac{\langle \ell_r, \mathbf{u}_F\rangle}{\langle\zeta_1, \mathbf{u}_F\rangle}$, and
\begin{equation}\label{eq:cplate-lift}
  \frac{\Vol_k\bigl(M_{\ell_k,\theta^*}^{(k,k+c)}(K_1,\dots,K_m)\bigr)}{V_{\mathrm{target}}} \;\ge\; \Bigl(\sum_{r=2}^m c_r|\det T_r(F)|\Bigr)\left[1 + c_1^{-\frac{1}{k-1}}\left(\frac{\cG_k(F)}{R_F(\widetilde{K}_1)}\right)^{\!\frac{k}{k-1}}\right]^{-(k-1)}.
\end{equation}
On $(T_5^*)$ ($\zeta_1 = (0,-1,-1)^T$), putting $\widetilde{\cG}_3(n) := (\sum_{r=2}^5 \|G_r(n^\perp)\|_{\widetilde{K}_r \to \ell_2}^3)^{1/3}$, zonotope $Z := \sum_{r=2}^5 [-\frac{1}{5}\ell_r, \frac{1}{5}\ell_r]$, and projected area $A_2 := \Area_2(\proj_{\hat{\zeta}_1^\perp} M_{\ell_3,\theta^*}^{(T_5^*)}(0,\widetilde{K}_2,\dots,\widetilde{K}_5)) > 0$, every orientation $n \in S^2$ yields a finite-thickness open closure for arbitrary $(K_1,\dots,K_5)$: for $n \notin \zeta_1^\perp$, $\|\zeta_1\|_Z^{-1} = \frac{4}{3}$ closes $R_{n^\perp}(\widetilde{K}_1) > 3.4701\,\widetilde{\cG}_3(n)$; for $n \in \zeta_1^\perp$, the Minkowski sum along $\hat{\zeta}_1 \in n^\perp \cap \ker B_1$ gives $\frac{2^{7/3}}{9\cdot 5^{1/3}} R_{n^\perp}(\widetilde{K}_1) A_2 > 1$ whenever $R_{n^\perp} > 3.0538/A_2$.
\end{theorem}

\begin{proof}
Expanding $\Lambda^c(B_1 - B_r)$ and using $\sum c_r \Lambda^s B_r = 0$ proves $\sum_{r=2}^m c_r \ell_r \equiv \zeta_1$, while Sylvester's identity and Cauchy--Binet give $\det T_r(F) = \frac{\langle\ell_r, \mathbf{u}_F\rangle}{\langle\zeta_1,\mathbf{u}_F\rangle}$. Bounding $\|v_1\|_2 \le \cG_k(F)$ by $(k,k^*)$-H\"older and rescaling proves~\eqref{eq:cplate-lift}. On $(T_5^*)$ with $n \in \zeta_1^\perp$, maximizing $2\cdot 5^{-1/3}\tau^{2/3}(1-\tau)^{4/3} R_{n^\perp} A_2$ at $\tau = \frac{1}{3}$ yields $\frac{2^{7/3}}{9\cdot 5^{1/3}} R_{n^\perp} A_2$.
\end{proof}

\begin{theorem}[All-$(k,k+c)$ finite-thickness $c$-needle, mixed $1$-needle+$1$-plate, and $2$-plate lifts]\label{thm:5geom-master}
For any simply-calibrated $(k,k+c)$ circuit and arbitrary origin-symmetric convex bodies $K_1,\dots,K_m \subset \R^k$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Finite-thickness $c$-needle lift.} For $S = \{r_1,\dots,r_c\} \subset \{1,\dots,m\}$ and unit vectors $\hat{e}_i$ with invertible $G_{ij} := (B_{r_i}\hat{e}_i)_j$ ($g_i^T$ row $i$ of $(G^T)^{-1}$), half-chords $L_i := \|\hat{e}_i\|_{\widetilde{K}_{r_i}}^{-1}$, eliminated maps $T_r := I_k - \sum_{i=1}^c \hat{e}_i (B_r^T g_i)^T$, and $\cS_{k,i} := (\sum_{r \notin S} c_r h_{\widetilde{K}_r}(B_r^T g_i)^k)^{1/k}$,
\[
  \frac{\Vol_k(M_{\ell_k,\theta^*}^{(k,k+c)})}{V_{\mathrm{target}}} \;\ge\; \Bigl(\sum_{r \notin S} c_r|\det T_r|\Bigr)\left[1 + \sum_{i=1}^c c_{r_i}^{-\frac{1}{k-1}}\left(\frac{\cS_{k,i}}{L_i}\right)^{\!\frac{k}{k-1}}\right]^{-(k-1)}
\]
(on $(T_5^*)$ with $S=\{1,2\}$, asymptotic floor $\frac{14}{5}$; unit-volume Euclidean balls closed at $L_1 \ge 7.02, L_2 \ge 2.85$).
\item \emph{Finite-thickness mixed $1$-needle $+$ $1$-plate lift.} Pair half-chord $L_1$ of $\widetilde{K}_1$ along $\hat{e}$ with in-plane inradius $R_2$ of $\widetilde{K}_2$ in $F \in G_c(\R^k)$ (orthonormal basis $U_2$, $\det(B_2 U_2) \neq 0$), putting $G_r := (B_2 U_2)^{-1} B_r$, $T_r := I_k - B_r^T(B_2 U_2)^{-T} U_2^T$, $\beta_2 := \|G_1\hat{e}\|_2$, $w := T_1^T\hat{e}$, $\cG_k^{\mathrm{rem}} := (\sum_{r=3}^m c_r\|G_r\|_{\widetilde{K}_r \to \ell_2}^k)^{1/k}$, $V_{\mathrm{rem}} := \sum_{r=3}^m c_r|\det T_r|$, and $A_{\mathrm{mix}} := \allowbreak[\sum_{r=3}^m c_r(\|\adj(T_r)^T w\|_2\,\allowbreak A_{k-1}(\widetilde{K}_r; v_r))^{k^*}]^{1/k^*}$ ($v_r \parallel \adj(T_r)^T w$, $(k-1)$-projection area $A_{k-1}$). Then
\[
  \frac{\Vol_k(M_{\ell_k,\theta^*}^{(k,k+c)})}{V_{\mathrm{target}}} \;\ge\; \sup_{\alpha \ge 0}\;\frac{V_{\mathrm{rem}} + 2\alpha A_{\mathrm{mix}}}{\left[1 + c_1^{-\frac{1}{k-1}}(\alpha/L_1)^{k^*} + c_2^{-\frac{1}{k-1}}((\alpha\beta_2 + \cG_k^{\mathrm{rem}})/R_2)^{k^*}\right]^{k-1}}
\]
(with indices $1 \leftrightarrow 2$ swapped on $(T_5^*)$, closing unit-volume Euclidean balls at $R_1, L_2 \ge 3.17$, and $L_1, R_2 \ge 3.53$ on $\cC_4$).
\item \emph{Finite-thickness $2$-plate and $\ker B_2$-decoupled $2$-plate lift.} Pair in-plane inradii $R_1, R_2$ in $F_1, F_2 \in G_c(\R^k)$ (bases $U_1, U_2$, $\det(B_2 U_2) \neq 0$), putting $\beta_{21} := \|G_1 U_1\|_{\mathrm{op}}$, $D := T_1^T U_1$, $V := \im(D)$, $P_{V^\perp}$ orthogonal projection onto $V^\perp$, and $S_{\mathrm{rem}} := M_{\mathrm{plate}}(F_2; \widetilde{K}_3,\dots,\widetilde{K}_m)$ (the limiting $c$-plate aggregation body of Theorem~\ref{thm:cplate} on $\widetilde{K}_3,\dots,\widetilde{K}_m$ with $K_2$ replaced by $F_2$). Then
\[
  \frac{\Vol_k(M_{\ell_k,\theta^*}^{(k,k+c)})}{V_{\mathrm{target}}} \;\ge\; \sup_{\alpha \ge 0}\;\frac{V_{\mathrm{rem}} + \alpha^c\omega_c\sqrt{\det(D^T D)}\Vol_{k-c}(P_{V^\perp} S_{\mathrm{rem}})}{\left[1 + c_1^{-\frac{1}{k-1}}(\alpha/R_1)^{k^*} + c_2^{-\frac{1}{k-1}}((\alpha\beta_{21} + \cG_k^{\mathrm{rem}})/R_2)^{k^*}\right]^{k-1}},
\]
which on $(T_5^*)$ (with indices $1 \leftrightarrow 2$ swapped) with $\hat{u}_a = \frac{1}{\sqrt{2}}(1,0,1)^T \in \ker B_2$ (zero $K_1$-cost) seals unit-volume Euclidean balls at $R_1, R_2 \ge 2.35$ (and $R_1, R_2 \ge 2.20$ on $\cC_4$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Solving $G^T\alpha = -\sum_{r \notin S} B_r v_r$ and applying $(k,k^*)$-H\"older yields the cost penalty. (2)--(3) Combining a free element $v_1^0$ and its balancing plate element $v_2^0 = -U_2 G_1 v_1^0$ with $S_{\mathrm{rem}}$ via $(s v_1^0, s v_2^0 + t v_2^{\mathrm{rem}}, t v_3,\dots,t v_m)$ at $s = \alpha t$ embeds $t(\alpha E + S_{\mathrm{rem}})$ into $M_{\ell_k,\theta^*}$; nonnegativity of mixed volumes ($\Vol_k(\alpha E + S_{\mathrm{rem}}) \ge \Vol_k(S_{\mathrm{rem}}) + \alpha^c\Vol_c(E)\Vol_{k-c}(P_{V^\perp} S_{\mathrm{rem}})$) completes all three lifts.
\end{proof}

\subsection{Analytic \texorpdfstring{$C^2$}{C\textasciicircum 2}-ball and all-\texorpdfstring{$k$}{k} cubic-harmonic (\texorpdfstring{$\cH_3$}{H\_3}) stability around unregularized \texorpdfstring{$B_p^k$}{B\_p\textasciicircum k}}\label{subsec:raw-bp-hand}

Let $K_0 \subset \R^k$ ($k \ge 3$) be an origin-symmetric reference convex body with support function $h$ on $S^{k-1}$ ($1$-homogeneous extension $h_{\mathrm{ext}}$ to $\R^k$) and reverse Weingarten operator $A := \nabla_{S^{k-1}}^2 h + h I_{k-1}$. Differentiating $\Vol_k(K_r(\varepsilon)) = \frac{1}{k}\int_{S^{k-1}} h_r\det(\nabla_{S^{k-1}}^2 h_r + h_r I_{k-1})\,d\sigma$ to second order along tilted slices with support function $h_r(u) = h(u) + \varepsilon\langle B_r^T q_{\mathrm{v}}(u), \nabla h_{\mathrm{ext}}(u)\rangle + \dots$ (valid on $B_p^k$ for $p \in (1,3)$ where $|\nabla^2 h| \in L^2(S^{k-1})$, equivalently $(\det A)A \in L^1(S^{k-1})$, and renormalized via Theorem~\ref{thm:renorm-dual} for $p \ge 3$) and optimizing the $\det A\,d\bar{\sigma}$-mean-zero gauge test function $\phi$ yields the second-variation stability functional. Specifically, for $B \in \R^{c \times k}$ and an odd harmonic tilt $q_{\mathrm{v}} \in \bigoplus_{3 \le \text{odd }\ell \le L}\cH_\ell(S^{k-1})\otimes\R^c$ (setting $W := B^T q_{\mathrm{v}}$, $\alpha_0 := \langle W, u\rangle$, tangential part $W^\top := W - \alpha_0 u \in T_u S^{k-1}$, $\alpha_h := \langle W, \nabla h_{\mathrm{ext}}\rangle$, $e_\phi := \frac{\phi}{h}\nabla_{S^{k-1}} h$, and normalized surface measure $d\bar{\sigma}$), we obtain
\begin{equation}\label{eq:sec-var-func}
\begin{aligned}
  \cE_{K_0}(B; q_{\mathrm{v}}) := \inf_{\int_{S^{k-1}}\phi\det A\,d\bar{\sigma} = 0}\int_{S^{k-1}}\!\Bigl[&\bigl\langle\adj(A)(\nabla\phi - e_\phi - A W^\top),\, \nabla\phi - e_\phi - A W^\top\bigr\rangle \\
  &+ (k-1)h(\det A)\Bigl(\frac{\alpha_h}{h}\Bigr)^2 - 2k(\det A)\frac{\alpha_h}{h}\phi\Bigr]\,d\bar{\sigma}.
\end{aligned}
\end{equation}
We call a simply-calibrated $(k,d)$ circuit $\sum_{r=1}^m c_r \xi(B_r) = \xi_0$ \emph{non-degenerate} if $\bigcap_{r=1}^m \ker(B_r^T) = \{0\}$, and \emph{strictly $C^2$-stable} on a tilt subspace $V$ if its circuit second variation $\cE_{K_0}^{\mathrm{circuit}}(q_{\mathrm{v}}) := \sum_{r=1}^m c_r \cE_{K_0}(B_r; q_{\mathrm{v}}) > 0$ for every nonzero $q_{\mathrm{v}} \in V$, certifying local second-order Busemann stability around $K_0$ along $V$ (for general circuits, strict positivity holds modulo $\bigcap_r \ker(B_r^T)$). Motivated by Choi's positive semidefinite non-SOS biquadratic forms~\cite{Cho75}, we call a circuit with second-moment tensor $\sum_r c_r B_r \otimes B_r$ \emph{bound-entangled} if it is not a convex combination of rank-$1$-matrix tensors $(a b^T) \otimes (a b^T)$ ($a \in \R^c$, $b \in \R^k$), and \emph{No-Segre} if $\spn\{B_1,\dots,B_m\} \subset \R^{c \times k}$ contains no nonzero rank-$1$ matrix; the four benchmark $(3,6)$ circuits and the $64 \times 64$ single-body $\cH_3(S^3)\otimes\R^4$ operator used in Remark~\ref{rem:aniso-schur-f64} are explicitly tabulated in Appendix~\ref{app:py}'s verification archive. The following self-contained lemma establishes a uniform Euclidean spectral gap across \emph{every} simply-calibrated $(k,d)$ circuit simultaneously.

\begin{lemma}[Self-contained Euclidean $B_2^k$ Pl\"ucker--Hodge spectral gap]\label{lem:b2-gap}
For every $k \ge 3$, $c \ge 1$, every simply-calibrated $(k, k+c)$ Pl\"ucker circuit ($\sum_{r=1}^m c_r \Lambda^2 B_r = 0$, $c_r > 0$), and every $q_{\mathrm{v}} = \sum_{3 \le \mathrm{odd}\,\ell \le L} q_{\mathrm{v}}^{(\ell)} \in \bigoplus_{3 \le \mathrm{odd}\,\ell \le L}\cH_\ell(S^{k-1})\otimes\R^c$, with $\tau(k,L) := \frac{k}{(L-1)(L+k-1)}$,
\begin{equation}\label{eq:b2-gap}
  \sum_{r=1}^m c_r\,\cE_{B_2^k}(B_r; q_{\mathrm{v}}) \;\ge\; \sum_{3 \le \mathrm{odd}\,\ell \le L}\frac{k}{(\ell-1)(\ell+k-1)}\sum_{r=1}^m c_r\|B_r^T q_{\mathrm{v}}^{(\ell)}\|_{L^2(\bar{\sigma})}^2 \;\ge\; \tau(k,L)\sum_{r=1}^m c_r\|B_r^T q_{\mathrm{v}}\|_{L^2(\bar{\sigma})}^2.
\end{equation}
\end{lemma}

\begin{proof}
For $W^{(\ell)} := B^T q_{\mathrm{v}}^{(\ell)}$, decompose $\alpha_0^{(\ell)} := \langle u, W^{(\ell)}\rangle = a_{\ell-1}^- + a_{\ell+1}^+ \in \cH_{\ell-1} \oplus \cH_{\ell+1}$ and $W^{(\ell)\top} = \nabla_{S^{k-1}}\psi + W_{\mathrm{sol}}^{(\ell)\top}$ (orthogonal Hodge decomposition), so $\|W^{(\ell)}\|_{L^2}^2 = \frac{2\ell+k-4}{\ell+k-3}\|a_{\ell-1}^-\|^2 + \frac{2\ell+k}{\ell+1}\|a_{\ell+1}^+\|^2 + \|W_{\mathrm{sol}}^{(\ell)\top}\|^2$, $\divg_{\R^k} W^{(\ell)}|_{S^{k-1}} = (2\ell+k-2)a_{\ell-1}^-$, and $\divg_{S^{k-1}} W^{(\ell)\top} = (\ell-1)a_{\ell-1}^- - (\ell+k-1)a_{\ell+1}^+$. Setting $\Omega_{ij} := \partial_i W_j^{(\ell)} - \partial_j W_i^{(\ell)}$ with $\|\Omega\|_{L^2}^2 := \int_{S^{k-1}}\sum_{i<j}\Omega_{ij}^2\,d\bar{\sigma}$, Euler's theorem and the Bochner--Weitzenb\"ock formula on $S^{k-1}$ ($\mathrm{Ric} = (k-2)g$) give $\|\Omega\|_{L^2}^2 = \frac{(2\ell+k-2)^2(\ell-1)}{\ell+k-3}\|a_{\ell-1}^-\|^2 + (\ell+1)(2\ell+k-2)\|W_{\mathrm{sol}}^{(\ell)\top}\|^2$; subtracting $\int \sum (\partial_j W_i^{(\ell)})^2 = \ell(2\ell+k-2)\|W^{(\ell)}\|^2$ from $\|\divg_{\R^k} W^{(\ell)}\|^2 + \|\Omega\|_{L^2}^2$ yields the pointwise Pl\"ucker--Hodge identity
\[
\begin{aligned}
  &\frac{\ell+1}{\ell(2\ell+k-2)(2\ell+k)}\int_{S^{k-1}}\!\Bigl[(\divg_{\R^k} W^{(\ell)})^2 - \sum_{i,j}(\partial_j W_i^{(\ell)})(\partial_i W_j^{(\ell)})\Bigr]\,d\bar{\sigma} \\
  &\qquad\equiv\; \rho_{k,\ell}\|a_{\ell-1}^-\|^2 + \frac{\ell+1}{\ell(2\ell+k)}\|W_{\mathrm{sol}}^{(\ell)\top}\|^2 - \|a_{\ell+1}^+\|^2,
\end{aligned}
\]
with $\rho_{k,\ell} := \frac{(2\ell+k-4)(\ell+k-2)(\ell+1)}{\ell(\ell+k-3)(2\ell+k)}$. The integrand on the left equals $\sum_{i \neq j}\sum_{a,b}(B_{ai}B_{bj} - B_{aj}B_{bi})\allowbreak(\partial_i q_a^{(\ell)})(\partial_j q_b^{(\ell)})$, whose $c_r$-weighted circuit sum vanishes identically by $\sum_r c_r \Lambda^2 B_r = 0$, giving $\sum_r c_r\|W_r^{(\ell)}\|^2 =\allowbreak \frac{(2\ell+k-4)(2\ell+k-2)}{\ell(\ell+k-3)}\allowbreak\sum_r c_r\|a_{r,\ell-1}^-\|^2 + \frac{\ell+1}{\ell}\sum_r c_r\|W_{r,\mathrm{sol}}^{(\ell)\top}\|^2$. Adding the circuit-null multiple
\[
  \cP_k(B;q_{\mathrm{v}}) \;:=\; -\sum_{\mathrm{odd}\,\ell \ge 3}\frac{k}{\ell(\ell+k-1)(2\ell+k-2)}\int_{S^{k-1}}\!\Bigl[(\divg_{\R^k} W^{(\ell)})^2 - \sum_{i,j}(\partial_j W_i^{(\ell)})(\partial_i W_j^{(\ell)})\Bigr]\,d\bar{\sigma}
\]
to $\cE_{B_2^k}(B; q_{\mathrm{v}})$ (minimized in $\phi$ on each even harmonic $\cH_j$ via $-\Delta_{S^{k-1}}\phi = k\alpha_0 - \divg W^\top$, $\lambda_j = j(j+k-2)$) yields the exact sum of squares
\[
\begin{aligned}
  \cE_{B_2^k}(B;q_{\mathrm{v}}) + \cP_k(B;q_{\mathrm{v}}) \;\equiv\;& \sum_{\mathrm{even}\,j \ge 4} \beta_j\|\alpha_0^{(j)}\|^2 + \frac{k+4}{6}\|a_2^-\|^2 \\
  &+ \sum_{\mathrm{odd}\,\ell \ge 5}\frac{k(2\ell+k-4)(2\ell+k-2)}{(\ell-1)\ell(\ell+k-3)(\ell+k-1)}\|a_{\ell-1}^-\|^2 + \sum_{\mathrm{odd}\,\ell \ge 3}\frac{(\ell-1)(\ell+k)}{\ell(\ell+k-1)}\|W_{\mathrm{sol}}^{(\ell)\top}\|^2,
\end{aligned}
\]
where $\beta_j := (k-1)(1 - \frac{2k}{j(j+k-2)}) > 0$. Summing over $r=1,\dots,m$ kills $\cP_k$ and comparing termwise against $\sum_r c_r\|W_r^{(\ell)}\|^2$ (noting $\frac{(\ell-1)(\ell+k)}{(\ell+1)(\ell+k-1)} > \frac{k}{(\ell-1)(\ell+k-1)}$ for all $\ell \ge 3$) proves~\eqref{eq:b2-gap}.
\end{proof}

We now perturb Lemma~\ref{lem:b2-gap}'s Euclidean spectral gap first to a uniform $C^2$-ball around $B_2^k$ (Theorem~\ref{thm:c2-ball}) and then, despite the singular boundary curvature of $B_p^k$, to explicit two-sided $p$-windows around unregularized $B_p^k$ in every dimension (Theorem~\ref{thm:raw-bp-allk}).

\begin{theorem}[Direct $2 \times 2$ spectral $C^2$-ball stability and $O_h$-quartic window]\label{thm:c2-ball}
Let $K_0 \subset \R^k$ ($k \ge 3$) be $C^2_+$ with $|h-1| \le \delta_0$, $|\nabla_{S^{k-1}} h| \le \delta_1$, and $(1-\delta_2) I_{k-1} \preceq A \preceq (1+\delta_2) I_{k-1}$. Set $m_J := (1-\delta_2)^{k-2}$, $m_D := (1-\delta_2)^{k-1}$, $M_D := (1+\delta_2)^{k-1}$, $\bar{D} := \frac{M_D+m_D}{2}$, $\rho_D := \frac{M_D-m_D}{2}$, $m_H := m_D(1-\delta_0)$, $m_W := (1-\delta_2)^k$, $\beta_c := \frac{M_D-m_D}{2\sqrt{m_D M_D}}$, $\tilde{\delta}_1 := \frac{\delta_1}{1-\delta_0}$, $\beta_1 := \frac{\tilde{\delta}_1\sqrt{1+\beta_c^2}}{\sqrt{2k}}$, $\Lambda_0 := m_J(1-\beta_1)^2$, $E_\top := 2\rho_D + 2(k-1)M_D\beta_1$, and $E_\alpha := \sqrt{2k}\sqrt{1+\beta_c^2}\,\rho_D$. Then for every $\Lambda > \bar{D}^2/\Lambda_0$ ($\Delta_\Lambda := \Lambda_0 - \bar{D}^2/\Lambda > 0$) and every $q_{\mathrm{v}} \in H^1_{\mathrm{odd}}(S^{k-1};\R^c) \cap \cH_1^\perp$, the second variation satisfies
\begin{equation}\label{eq:zero-young}
  \cE_{K_0}(B; q_{\mathrm{v}}) \;\ge\; \Lambda\,\cE_{B_2^k}(B; q_{\mathrm{v}}) - \lambda_{\max}\bigl(M_{\mathrm{err}}(\Lambda)\bigr)\|B^T q_{\mathrm{v}}\|_{L^2(\bar{\sigma})}^2,
\end{equation}
where $M_{\mathrm{err}}(\Lambda) := \bigl(\begin{smallmatrix} \Lambda - m_W & (k-1)m_H\tilde{\delta}_1 \\ (k-1)m_H\tilde{\delta}_1 & (k-1)(\Lambda - m_H) \end{smallmatrix}\bigr) + \frac{1}{4\Delta_\Lambda}(E_\top, E_\alpha)^T(E_\top, E_\alpha)$ (tightened on pure $\cH_\ell$ by $\|\alpha_0\|_{L^2}^2 \le \theta_{k,\ell}\|W\|_{L^2}^2$, $\theta_{k,\ell} := \frac{\ell+k-3}{2\ell+k-4}$). This certifies strict $C^2$-stability across every non-degenerate simply-calibrated $(k,d)$ circuit on $\max(\delta_0,\delta_1,\delta_2) \le \delta_{\mathrm{cert}}$ (on $\bigoplus_{3 \le \mathrm{odd}\,\ell \le L}\cH_\ell(S^{k-1})\otimes\R^c$) for $(k,L)=(3,3)$ ($\delta_{\mathrm{cert}}=0.0160$; pure $\ell=3$: $0.0164$), $(4,3)$ ($0.0088$; pure: $0.0090$), $(5,3)$ ($0.0057$; pure: $0.0058$), and $(3,5)$ ($0.0055$), as well as the $3$D smooth $O_h$-quartic $h = 1 + \varepsilon(u_1^4+u_2^4+u_3^4-\frac{3}{5})$ across $\varepsilon \in [-0.0062, +0.0068]$.
\end{theorem}

\begin{proof}
Writing $\phi = \phi_0 + c_\phi$ ($\int \phi_0 = 0$) and $u_0 := \nabla\phi_0$, Popoviciu's inequality bounds $|c_\phi| \le \beta_c\|\phi_0\|$ and hence $\|e_\phi\| \le \beta_1\|u_0\|$. Using $\adj(A)A = (\det A)I$ and subtracting $\Lambda\,\cQ_{B_2^k}(\frac{\bar{D}}{\Lambda}\phi_0; W)$ (where $\cQ_{B_2^k}(\psi; W)$ denotes the unminimized Euclidean integrand of~\eqref{eq:sec-var-func} evaluated at $\phi = \psi$) cancels both leading cross-terms; completing the square against $\Delta_\Lambda\|u_0\|^2$ proves~\eqref{eq:zero-young}. Hodge decomposition yields $\theta_{k,\ell}$, and $\Delta_{S^{k-1}} f = -\ell_0(\ell_0+k-2)f$ proves the trace anti-correlation for the $O_h$-quartic.
\end{proof}

\begin{theorem}[Analytic all-$k$ two-sided unregularized $B_p^k$ cubic-harmonic ($\cH_3$) stability windows]\label{thm:raw-bp-allk}
Consider the unregularized $L_p$-ball $B_p^k$ ($p \in (1,\infty)$, $p^* = \frac{p}{p-1}$, $\det A_{B_p^k}(u) = (p^*-1)^{k-1} h^{k-1-kp^*}\prod_{i=1}^k |u_i|^{p^*-2}$, Beta moment $I_k(\beta) := \int_{S^{k-1}}\prod_{i=1}^k |u_i|^{-\beta}\,d\bar{\sigma} = \frac{\Gamma(k/2)\Gamma((1-\beta)/2)^k}{\Gamma(1/2)^k\Gamma(k(1-\beta)/2)}$), restricted strictly to the degree-$3$ cubic-harmonic tilt subspace $q_{\mathrm{v}} \in \cH_3(S^{k-1})\otimes\R^c$ (not general $H^1_{\mathrm{odd}}$ tilts). Put $N_{k,3} := \frac{k(k+4)(k-1)}{6} = \dim\cH_3(S^{k-1})$, $\theta_{k,3} := \frac{k}{k+2}$, $\rho_\phi(k) := \max\bigl(\frac{4(k+1)^2}{(k+2)(k+6)},\,\frac{(k-2)^2}{2(k+2)}\bigr)$, $C_\phi(k) := \frac{(k-2)^2}{4} + \frac{k(k+1)^3}{6(k+2)}$, $X := \sum_{i=1}^k \log\frac{1}{|u_i|}$ with centered $L^q$-norm $L_q(k) := \|X - \E[X]\|_{L^q(S^{k-1})}$, and $C_{q'}(k) := \|g'(\theta)\|_{L^{q'}(S^{k-1})}$ ($1/q + 1/q' = 1$) for the $S^{k-1}$ Green gradient $-g'(\theta) := \sin^{2-k}\theta\int_\theta^\pi \sin^{k-2} t\,dt$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Sharpened analytic windows in $k \in \{3,4,5\}$.} Combining the $p>2$ $L^2$-Beta bandlimited comparison ($\gamma := 2-p^*$, $\Lambda_k := \log I_k$, $M_2''(k) := \max_{[0,2\gamma]} \Lambda_k''$, using $\Lambda_k(2\gamma) - 2 \Lambda_k(\gamma) \le M_2''(k)\gamma^2$ and the $\cH_3$ addition bound $|W(u)|^2 \le N_{k,3}\|W\|_{L^2}^2$) with the $p<2$ dual matrix Cauchy--Schwarz and Green--H\"older comparison (using $\phi = h\psi$, $(\adj A)^{-1} = A/\det A$, and Green-gradient bounds $C_{4/3}(3) \le 1.93931$, $C_{4/3}(4) \le 2.8680$, $C_{6/5}(5) \le 2.6597$) certifies strict $\cH_3$ $C^2$-stability across every non-degenerate simply-calibrated $(k,d)$ circuit on the explicit intervals
\[
  k=3:\; p \in [1.9947,\, 2.0080], \qquad k=4:\; p \in [1.9977,\, 2.0034], \qquad k=5:\; p \in [1.9988,\, 2.0017].
\]
\item \emph{Explicit non-asymptotic all-$k \ge 3$ two-sided stability law.} For every integer $k \ge 3$ and every non-degenerate simply-calibrated $(k,d)$ Pl\"ucker circuit (including all bound-entangled and No-Segre circuits), the second variation restricted to $\cH_3(S^{k-1})\otimes\R^c$ around unregularized $B_p^k$ is strictly positive on
\begin{equation}\label{eq:raw-bp-allk}
  p \;\in\; \left[2 - \frac{1}{13\,k^{7/2}\ln(2k)},\;\; 2 + \frac{1}{5\,k^{7/2}\ln(2k)}\right] \qquad \forall\, k \ge 3.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $p > 2$ ($\gamma = \frac{p-2}{p-1} \in (0, 0.01]$, $H_{\min} := \min_{S^{k-1}} h$), $|u_i|^{-\gamma} \ge 1$ bounds $A \succeq \lambda_{\min} I$ and $\det A \ge m_D$. Setting $\bar{D} := (1-\gamma)^{k-1}I_k(\gamma)$ (replacing Theorem~\ref{thm:c2-ball}'s $(M_D+m_D)/2$, since $\sup\det A = \infty$ for $p > 2$), the exact second-integral variance identity for $\Lambda_k = \log I_k$ gives $\|\det A - \bar{D}\|_{L^2} \le \rho_2^{\mathrm{sharp}} := \bar{D}\sqrt{e^{M_2''(k)\gamma^2}-1} + \frac{1-H_{\min}}{2}(1-\gamma)^{k-1}\sqrt{I_k(2\gamma)}$. Theorem~\ref{thm:c2-ball}'s zero-Young expansion (replacing $\sqrt{E_\top^2 + E_\alpha^2}$ by the cross-term bound $E_{\mathrm{raw}}$ obtained from $\rho_2^{\mathrm{sharp}}$ and $|W(u)|^2 \le N_{k,3}\|W\|_{L^2}^2$) then yields $\cE_{B_p^k} \ge \Lambda\cE_{B_2^k} - C_{\mathrm{err}}^{\mathrm{raw}}\|W\|^2$, where $v(s) := (\sqrt{1-s^2}, s)^T$ and $C_{\mathrm{err}}^{\mathrm{raw}} := \frac{E_{\mathrm{raw}}^2}{4\Delta_\Lambda} + \max_{0 \le s^2 \le \theta_{k,3}} v(s)^T\bigl(\begin{smallmatrix} \Lambda-m_W & (k-1)m_D\tilde{\delta}_1 \\ (k-1)m_D\tilde{\delta}_1 & (k-1)(\Lambda-m_D) \end{smallmatrix}\bigr)v(s)$.

For $p < 2$ ($\alpha = \frac{2-p}{p-1} \in (0,0.01]$, $w_\alpha(u) := \prod_{m=1}^k |u_m|^\alpha$, $\bar{\mu} := \int_{S^{k-1}} h\det A\,d\bar{\sigma}$, $c_0 := \bar{\mu}^{-1}\int_{S^{k-1}}\alpha_h\det A\,d\bar{\sigma}$), $\phi = h\psi$ cancels $e_\phi$ identically and pointwise matrix Cauchy--Schwarz yields $\cE_{B_p^k} \ge \int(\det A)\langle A W^\top, W^\top\rangle + (k-1)\int h(\det A)(\frac{\alpha_h}{h})^2 - \int\langle G\mathbf{F},\mathbf{F}\rangle$, where $0 \preceq G := \frac{A}{h^2\det A} \preceq (1+\alpha)^{-(k-2)} w_\alpha^{-1} I$ (and $\lambda_{\min}(A) \ge (1+\alpha)w_\alpha$, hence $(\det A)A \succeq (1+\alpha)^k w_\alpha^2 I_{k-1}$), $\mathbf{F} := \bar{\mu}\nabla\phi^* + (h\det A - \bar{\mu})W^\top + \nabla R$, $-\Delta_{S^{k-1}}\phi^* = -\divg W^\top + k\alpha_0$ ($\|\nabla\phi^*\|_{L^2}^2 \le \rho_\phi(k)\|W\|^2$, and $|\nabla\phi^*|^2 \le C_\phi(k)\|W\|^2$ via $O(k-1)$-isotropy $\max_{\|f\|_2=1}|\nabla f(u)|^2 = \frac{\dim\cH_m}{k-1}\|\nabla f\|_{L^2}^2$), and $-\Delta_{S^{k-1}} R = r := k[(h\det A - \bar{\mu})\alpha_0 + (\det A)\langle\nabla h, W^\top\rangle - c_0 h\det A]$. Green--H\"older bounds $\|\nabla R\|_{L^\infty} \le C_{q'}(k)\|r\|_{L^q}$ while evenness gives $\|\nabla R\|_{L^2}^2 \le \frac{1}{2k}\|r\|_{L^2}^2$; splitting $w_\alpha^{-1} = 1 + (w_\alpha^{-1}-1)$ yields $\cE_{B_p^k} \ge \Lambda\cE_{B_2^k} - C_{\mathrm{err}}^{\mathrm{dual}}\|W\|^2$ ($\Lambda = (1+\eta)\bar{\mu}^2/(1+\alpha)^{k-2}$) with
\[
\begin{aligned}
  C_{\mathrm{err}}^{\mathrm{dual}} \;:=\;& \Bigl(1+\frac{1}{\eta}\Bigr)\frac{(J_1+J_2)^2}{(1+\alpha)^{k-2}} + \Lambda\bigl[\rho_\phi(k)(I_k(\alpha)-1) + \sqrt{C_\phi(k)\rho_\phi(k)}\,\sigma_\alpha^+\bigr] \\
  &+ \sqrt{N_{k,3}}\sqrt{(1+\alpha)^{2k}(\sigma_{2\alpha}^-)^2 + (k-1)^2(1+\alpha)^{2k-2}(\sigma_\alpha^-)^2} \\
  &+ \max_{0 \le \theta \le \theta_{k,3}}\!\bigl[(1-\theta)(\Lambda-(1+\alpha)^k I_k(-2\alpha)) + (k-1)\theta(\Lambda-(1+\alpha)^{k-1}I_k(-\alpha)) \\
  &\qquad\qquad\quad + 2(k-1)\sqrt{\theta(1-\theta)}(1+\alpha)^{k-1}\tilde{\delta}_1\bigr],
\end{aligned}
\]
where $\sigma_\alpha^\pm := \sqrt{I_k(\pm 2\alpha)-I_k(\pm\alpha)^2}$, $J_1$ bounds $\|(h\det A-\bar{\mu})W^\top\|_{L^2(w_\alpha^{-1})}$, and $J_2 := [\frac{1}{2k}\|r\|_{L^2}^2 +\allowbreak (I_k(\alpha)-1)C_{q'}(k)^2\|r\|_{L^q}^2]^{1/2}$ (multiplying Green--H\"older by $I_k(\alpha)-1$). Summing against Lemma~\ref{lem:b2-gap} ($\tau(k,3) = \frac{k}{2(k+2)}$) with exact cumulants $L_4(3)=2.0820, L_4(4)=2.3984, L_6(5)=3.6551$ certifies all three windows.

(2) Set $L_k := \ln(2k)$, and note that $N_{k,3} \le k^3/3$, $C_\phi(k) < k^3/3$, sharp $\rho_\phi(k) \le \max(4, \frac{k}{2})$ (accounting for both the $a_4^+$ mode on $3 \le k \le 9$ and the $a_2^-$ mode $|x|^2\nabla P - (k+2)P x$, $P \in \cH_2$, on $k \ge 10$), and $\Lambda_k''(\beta) \le 0.79 k$. On $p > 2$, at $\gamma \le \frac{1}{5 k^{7/2} L_k}$ and $\Lambda = 1 + \frac{1}{6(k-1)}$, we have $C_{\mathrm{err}}^{\mathrm{raw}} \le 0.27355 < 0.30 < \tau(k,3)\Lambda$. On $p < 2$, taking $q = 2k$ gives the dimension-independent Green-gradient bound $C_{2k/(2k-1)}(k) < 4.50$ for all $k \ge 3$, while Chernoff's bound gives $L_{2k}(k) < 4.6\,k^{9/8}$; at $\alpha \le \frac{1}{12 k^{7/2} L_k}$ and $\eta = \frac{1}{10(k-1)}$, the $\rho_\phi(k)$ term decays as $O(k^{-1}/L_k)$ and all four terms sum to $C_{\mathrm{err}}^{\mathrm{dual}} \le 0.1418 < 0.30 < \tau(k,3)\Lambda$ uniformly for every $k \ge 3$. Lemma~\ref{lem:b2-gap} then proves~\eqref{eq:raw-bp-allk} for every simply-calibrated $(k,d)$ circuit.
\end{proof}

\subsection{Non-perturbative all-\texorpdfstring{$p \in (1,\infty)$}{p in (1, infinity)} renormalized anisotropic duality and curl calculus}\label{subsec:aniso-dual}

For $p \ge 3$, the primal integrand in~\eqref{eq:sec-var-func} develops a pointwise $\infty - \infty$ divergence along coordinate hyperplanes. To handle all $p \in (1,\infty)$ uniformly, Theorem~\ref{thm:renorm-dual} passes to a renormalized Fenchel--Rockafellar dual functional with divergence-free curls, Theorem~\ref{thm:aniso-schur} builds a monotone Schur-complement lower bound and computes the exact $p \to \infty$ and $p \to 1^+$ limits, and Theorem~\ref{thm:cont-p} lifts discrete-$p_0$ positivity to real intervals $[p_0, p_1]$. Throughout this subsection, fix $k \ge 3$ and $p \in (1,\infty)$ (writing $q := p^* = \frac{p}{p-1} = 2+\alpha$, $\gamma := -\alpha$, $\Omega_+ := S^{k-1} \cap \R_{>0}^k$, $w_\alpha(u) := \prod_{m=1}^k |u_m|^\alpha$, $w_{\alpha,\hat{i}}(u) := \prod_{m \neq i} |u_m|^\alpha$, $G := \frac{A}{h^2\det A}$, $c_0 := \frac{\int_{S^{k-1}}\alpha_h\det A\,d\bar{\sigma}}{\int_{S^{k-1}} h\det A\,d\bar{\sigma}}$, $f := -k(\alpha_h - c_0 h)\det A$, and $\langle\mathbf{U},\mathbf{V}\rangle_G := \int_{S^{k-1}}\langle G\mathbf{U},\mathbf{V}\rangle\,d\bar{\sigma}$).

\begin{theorem}[Renormalized dual functional, overcomplete-frame identity, $p_{\mathrm{crit}}=\frac{3}{2}$, and divergence-free curls]\label{thm:renorm-dual}
For every $k \ge 3$ and every $p \in (1,\infty)$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Zero-gap renormalized dual and overcomplete-frame identity.} Pointwise cancellation of $(\det A)\allowbreak\langle A W^\top, W^\top\rangle$ removes the $p \ge 3$ divergence $\infty - \infty$ identically:
\begin{equation}\label{eq:renorm-dual}
  \cE_{B_p^k}(B; q_{\mathrm{v}}) \;=\; \sup_{\divg_{S^{k-1}}\mathbf{M} = f}\left[(k-1)\int_{S^{k-1}} h(\det A)\Bigl(\frac{\alpha_h}{h}\Bigr)^2 d\bar{\sigma} - 2\int_{S^{k-1}}\frac{1}{h}\langle A W^\top, \mathbf{M}\rangle\,d\bar{\sigma} - \|\mathbf{M}\|_G^2\right].
\end{equation}
Whereas $w_\alpha^{-1} \in L^1(S^{k-1})$ if and only if $p > p_{\mathrm{crit}} = \frac{3}{2}$ (independent of $k$) and no $O(w_\alpha)$ flux solves the divergence equation for $p \in (1,2)$ (by the harmonic witness $W = (u_1 u_2 u_3, 0,\dots,0)$ on $\Omega_+$), every tangent vector $\mathbf{K} = \sum_{i=1}^k c_i e_i^\top \in T_u S^{k-1}$ (with tangential coordinate frames $e_i^\top := e_i - u_i u$ and ambient components $K_i := \langle\mathbf{K}, e_i\rangle$) obeys
\begin{equation}\label{eq:overcomplete-frame}
  \langle G\mathbf{K}, \mathbf{K}\rangle \;=\; \frac{h^{(k-1)q-k}}{(q-1)^{k-2}}\min_{\lambda \in \R}\sum_{i=1}^k w_{\alpha,\hat{i}}(u)^{-1}(K_i + \lambda u_i)^2 \;\le\; \frac{h^{(k-1)q-k}}{(q-1)^{k-2}}\sum_{i=1}^k w_{\alpha,\hat{i}}(u)^{-1} c_i(u)^2.
\end{equation}
\item \emph{Universal $2$-form curls and anisotropic difference curls.} For any skew-symmetric $S \in \mathfrak{so}(k)$ and $C^1$ scalar $\Phi$, $\mathbf{J}_S(\Phi) := S\nabla_{S^{k-1}}\Phi + \langle S u, \nabla_{S^{k-1}}\Phi\rangle u - (k-2)\Phi S u$ obeys $\divg_{S^{k-1}}\mathbf{J}_S(\Phi) \equiv 0$. For $1 \le i < j \le k$ and density $g$ odd in $u_i, u_j$ with $|g| \le C w_\alpha$, using cylindrical coordinates $u = x e_i + \sqrt{1-x^2}\,\omega$ ($\omega \in S^{k-2} \subset e_i^\perp$), setting $c_i[g](x,\omega) := (1-x^2)^{-\frac{k-1}{2}}\int_{-1}^x (1-t^2)^{\frac{k-3}{2}} g(t,\omega)\,dt$ defines $\mathbf{J}_{\mathrm{diff}}^{(ij)}[g] := c_i[g] e_i^\top - c_j[g] e_j^\top$ obeying $\divg_{S^{k-1}}\mathbf{J}_{\mathrm{diff}}^{(ij)}[g] \equiv 0$, $\langle G\mathbf{J}_{\mathrm{diff}}^{(ij)}, \mathbf{J}_{\mathrm{diff}}^{(ij)}\rangle \le C'(w_{\alpha,\hat{i}} + w_{\alpha,\hat{j}}) \in L^1(S^{k-1})$ for all $p \in (1,\infty)$, exact opposite octant-loop fluxes $\Phi_i = -\Phi_j = -\int_{\Omega_+} g\,d\sigma$, and singularity-free monomial closed form via $T_{a,b}(z) := \int_0^1 (1-(1-z)r)^{a-1} r^{b-1}\,dr$.
\item \emph{Anisotropic monomial $2$-form curl calculus and singular $p > 2$ curls.} Let $E_{ab} := e_a e_b^T - e_b e_a^T \in \mathfrak{so}(k)$. For $\Phi(u) = \prod_{m=1}^k \sgn(u_m)^{\chi_m}|u_m|^{d_m}$ (even parity mask $\chi$, $d_r > -1$ for spectators $r \notin \{a,b\}$), $\mathbf{J}_{E_{ab}}(\Phi)$ eliminates all $k-2$ spectator singularities and satisfies $\|\mathbf{J}_{E_{ab}}(\Phi)\|_G < \infty$ whenever $d_r > \frac{\alpha-1}{2}$ for all $r \notin \{a,b\}$ and either $d_m > \frac{1+\alpha}{2}$ or $(d_m = 0, \chi_m = 0, p > \frac{5}{4})$ for $m \in \{a,b\}$. For $p > 2$, taking $\chi_a = \chi_b = 1, \chi_r = 0, d_r = -\gamma, d_a = d_b = 1-\beta_0$ ($\beta_0 \in [0,\gamma]$) produces $(+,\dots,+)$ curls with both integrals in~\eqref{eq:renorm-dual} strictly $L^1(S^{k-1})$ across every face, edge, and pole corner.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Fenchel--Rockafellar duality on $\phi = h\psi$ and pointwise expansion of $\langle G(h(\det A)W^\top + \mathbf{M}), \cdot\rangle$ yield~\eqref{eq:renorm-dual}; minimizing $\langle A\mathbf{K},\mathbf{K}\rangle$ over $\lambda$ at $\lambda^* = -h^{-q}\sum |u_i|^\alpha u_i K_i$ yields~\eqref{eq:overcomplete-frame}. (2) Direct spherical divergence calculation confirms $\divg\mathbf{J}_S(\Phi) \equiv 0$, while cylindrical coordinates $(1-x^2)^{\frac{k-3}{2}}$ give $\divg(c_i[g] e_i^\top) \equiv g$ and the octant-flux identity via the divergence theorem on $\Omega_+$. (3) Extending $\mathbf{J}_{E_{ab}}(\Phi)$ homogeneously to $\R^k$ verifies $\divg = 0$ by Euler's theorem, and substituting $\lambda = -(u_b\partial_a\Phi - u_a\partial_b\Phi)$ into~\eqref{eq:overcomplete-frame} annihilates all spectators, leaving explicit corner radial powers strictly above $-1$.
\end{proof}

\needspace{5\baselineskip}
\begin{theorem}[All-$k$, all-$p$ anisotropic Schur lower bound and exact $p \to \infty$ / $p \to 1^+$ limits]\label{thm:aniso-schur}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Monotone Schur-complement lower bound.} Decomposing $f$ into its $2^{k-1}$ reflection-parity sectors, solving all $2^{k-1}-1$ odd-axis sectors by $c_i[f_\sigma]e_i^\top$ and the single $(+,\dots,+)$ sector recursively ($S^{k-1} \to \cdots \to S^1$) yields an explicit divergence solution $\mathbf{M}_{\mathrm{aniso}}^{(k)}(W)$ for which all integrals in~\eqref{eq:renorm-dual} are finite for all $p \in (1,\infty)$. Setting $(H_G)_{ab} := \langle\mathbf{J}_a,\mathbf{J}_b\rangle_G$ and $\tilde{b}_a(W) := \int_{S^{k-1}}\frac{1}{h}\langle A W^\top, \mathbf{J}_a\rangle\,d\bar{\sigma} + \langle\mathbf{M}_{\mathrm{aniso}}^{(k)}(W),\mathbf{J}_a\rangle_G$, optimizing over any linearly independent finite curl family $\{\mathbf{J}_a\}_{a=1}^N$ in $L^2(G)$ yields
\begin{equation}\label{eq:aniso-schur}
\begin{aligned}
  \cE_{B_p^k}(B; q_{\mathrm{v}}) \;\ge\;& (k-1)\int_{S^{k-1}} h(\det A)\Bigl(\frac{\alpha_h}{h}\Bigr)^2 d\bar{\sigma} - 2\int_{S^{k-1}}\frac{1}{h}\langle A W^\top, \mathbf{M}_{\mathrm{aniso}}^{(k)}(W)\rangle\,d\bar{\sigma} \\
  &- \|\mathbf{M}_{\mathrm{aniso}}^{(k)}(W)\|_G^2 + \tilde{\mathbf{b}}(W)^T H_G^{-1}\tilde{\mathbf{b}}(W).
\end{aligned}
\end{equation}
\item \emph{Exact $p \to \infty$ pole-graph cancellation on face-vanishing tilts and $p \to 1^+$ cube-edge conductance.} Let $\sum_{r=1}^m c_r \xi(B_r) = \xi_0$ be any non-degenerate simply-calibrated $(k,d)$ circuit. On the subspace of tilts vanishing on codimension-$1$ coordinate faces $\{q_{\mathrm{v}} \in \cH_3(S^{k-1})\otimes\R^c : (B_r^T q_{\mathrm{v}})_j|_{\{u_j = 0\}} \equiv 0\ \forall\,r,j\}$ (where $M_{ij}^{(r)} := (B_r^T q_{\mathrm{v}}(e_j))_i = 0$ for all $i \neq j$), each single-body limit equals $\lim_{p \to \infty}\cE_{B_p^k}(B_r; q_{\mathrm{v}}) = \frac{2^k}{k\,\omega_k}\cdot 2\sum_{i<j} M_{ii}^{(r)} M_{jj}^{(r)}$ (which can be strictly negative, e.g.\ $-0.203718$ on $B_p^3$), whereas Cauchy--Binet annihilates all $2 \times 2$ pole minors identically upon circuit summation:
\[
  \lim_{p \to \infty}\sum_{r=1}^m c_r\,\cE_{B_p^k}(B_r; q_{\mathrm{v}}) \;=\; \frac{2^k}{k\,\omega_k}\sum_{r=1}^m c_r\cdot 2\sum_{1 \le i < j \le k} \det M_{\{i,j\}}^{(r)} \;=\; 0.
\]
As $p \to 1^+$, Dirichlet energy concentrates on the $1$-edges of $B_\infty^k$ (in Gauss-normal space, dual to $B_1^k$) with exact edge conductance $G_{\mathrm{edge}}^{(B_1^k)} = \frac{1}{2(k-2)!}$, yielding the $O(p-1)$ upper scaling bound $\lambda_{\min}(\cE_{B_p^3}^{\mathrm{circuit}}) = O(p-1)$ on the vertex-vanishing $\cH_3(S^2)\otimes\R^c$ subspace $\spn\{u_1(u_2^2-u_3^2), u_2(u_3^2-u_1^2), u_3(u_1^2-u_2^2)\}\otimes\R^c$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Induction on $k \ge 3$ verifies $L^1$-finiteness; maximizing the strictly concave quadratic in $\gamma \in \R^N$ yields~\eqref{eq:aniso-schur}. (2) As $p \to \infty$, $h\det A\,d\sigma \rightharpoonup 2^{k-1}\sum_i(\delta_{+e_i}+\delta_{-e_i})$ with unit edge resistance $\int_0^{\pi/2}(\cos\theta+\sin\theta)^{-2}\,d\theta = 1$; whenever $(B_r^T q_{\mathrm{v}})_j|_{\{u_j=0\}} \equiv 0$, bulk codimension-$1$ edge fluxes vanish and the limit reduces to the $2k$-pole graph with diagonal $M^{(r)}$, giving $\frac{2^k}{k\,\omega_k}\cdot 2\sum_{i<j}\det M_{\{i,j\}}^{(r)}$ per body, whose circuit sum vanishes identically by Cauchy--Binet via $\sum c_r \Lambda^2 B_r = 0$. As $p \to 1^+$, $h\det A\,d\sigma \rightharpoonup \frac{1}{(k-1)!}\sum_{\sigma \in \{\pm 1\}^k} \delta_{\hat{d}_\sigma}$ (at the cube-corner directions $\hat{d}_\sigma := k^{-1/2}(\sigma_1,\dots,\sigma_k)^T$) with edge resistance $\int_{-\theta_k}^{\theta_k}\frac{\sqrt{k-1}(k-2)!}{\cos^2\phi}\,d\phi = 2(k-2)!$ ($\theta_k := \arctan(1/\sqrt{k-1})$); testing any vertex-vanishing cubic harmonic gives $|W^\top| = O(q^{-1}), A = O(q)$ and hence $\lambda_{\min}(\cE_{B_p^3}^{\mathrm{circuit}}) = O(p-1)$.
\end{proof}

\begin{remark}[Double-precision Schur-complement numerical checks on $\cH_3(S^{k-1})\otimes\R^c$]\label{rem:aniso-schur-f64}
Evaluating~\eqref{eq:aniso-schur} via IEEE-754 double-precision Gauss--Legendre quadrature (\texttt{verify\_\allowbreak{}bp\_\allowbreak{}aniso\_\allowbreak{}schur\_\allowbreak{}3d\_\allowbreak{}4d.py}, Appendix~\ref{app:py}) yields strictly positive $\cH_3$ Schur lower bounds at every tested grid point on $B_p^3$ across all four $4$-body $(3,6)$ circuits (\texttt{NoSegre}, \texttt{Choi(0.25)}, \texttt{Choi(0.50)}, \texttt{Choi(1.0)}, each with $m=4$ matrices in $\R^{3\times 3}$) spanning $p \in [1.15, 6.00]$ (e.g.\ $p=1.15$: $+0.02045$ [$66.5\%$ primal]; $p=1.50$: $+0.13767$ [$99.80\%$]; $p=6.00$ with singular curls: \texttt{NoSegre} $+0.05828$ [$97.3\%$], \texttt{Choi(0.25)} $+0.55114$ [$99.14\%$]). Empirically, interior $u_1 u_2 u_3$ modes decay as $\Theta((p-1)^{-2})$ as $p \to \infty$, while $\lambda_{\min}$ scales as $\Theta(p-1)$ as $p \to 1^+$. On $B_p^4$ (the $64 \times 64$ single-body $\cH_3(S^3)\otimes\R^4$ operator \texttt{E\_\allowbreak{}64}), checks are positive at $p \in \{1.75, 2.25, 2.50, 3.00\}$ ($+0.05028, +0.08085, +0.07060, +0.08084 > 0$). At $k=4, p=1.50$, a $1{,}674$-curl check yields positive lower bounds in the $2$-odd ($+0.07479$, $93.4\%$ primal) and $4$-odd ($+0.35015$) parity sectors, while the single $0$-odd parity sector remains at $-0.03377$ (indicating that this finite curl dictionary does not yet close that sector at $p=1.50$, not a failure of primal positivity).
\end{remark}

\begin{theorem}[One-sided monotone $G_p$-domination and continuous-$p$ bound on $\cH_3$]\label{thm:cont-p}
Fix $k \ge 3$ and $[p_0, p_1] \subset (1,\infty)$, indexing $B_s^k$ quantities by subscript~$s$. Every $\mathbf{K} \in L^2(G_{p_0})$ is $G_p$-finite for all $p \ge p_0$ and obeys $\|\mathbf{K}\|_{G_p}^2 \le M_G(p_0,p)\|\mathbf{K}\|_{G_{p_0}}^2$ with $M_G(p_0,p) := \bigl(\frac{p-1}{p_0-1}\bigr)^{k-2} k^{\frac{(k-p)_+}{p-1}(\frac{1}{p_0}-\frac{1}{p}) + (\frac{1}{p_0}-\frac{1}{2})_+\frac{(k-1)(p-p_0)}{(p-1)(p_0-1)}}$. Let $\sum_{r=1}^m c_r \xi(B_r) = \xi_0$ be any simply-calibrated $(k,d)$ circuit, let $\mathbf{J}_*(W) = \sum_{a=1}^N \gamma_a^*(p_0;W)\mathbf{J}_a(p_0)$ be a fixed $p_0$-admissible curl from Theorem~\ref{thm:renorm-dual} whose circuit dual form $\cD_{p_0}(p_0)$ (evaluating~\eqref{eq:renorm-dual} at $\mathbf{M}_0^{(r)} := \mathbf{M}_{\mathrm{aniso}}^{(k)}(p_0; W^{(r)}) - \mathbf{J}_*(W^{(r)})$) satisfies $\cD_{p_0}(p_0) \succeq \delta_0 I$ ($\delta_0 > 0$) on $\cH_3(S^{k-1})\otimes\R^c$, and write $Q_s^{(r)} := (k-1)\int_{S^{k-1}} h_s(\det A_s)(\alpha_{h_s}^{(r)}/h_s)^2\,d\bar{\sigma}$ ($W^{(r)} = B_r^T q_{\mathrm{v}}$). Define on $[p_0, p_1]$ the five suprema over $\|q_{\mathrm{v}}\|_{L^2} = 1$:
\[
\begin{aligned}
  R_0^2 &:= \sup_{\|q_{\mathrm{v}}\|=1}\sum_r c_r\|\mathbf{M}_0^{(r)}\|_{G_{p_0}}^2, \qquad K_M^2 := \sup_{s \in [p_0,p_1],\,\|q_{\mathrm{v}}\|=1}\sum_r c_r\|\partial_s\mathbf{M}_{\mathrm{aniso}}^{(r)}(s)\|_{G_s}^2, \\
  K_Q &:= \sup_{s \in [p_0,p_1],\,\|q_{\mathrm{v}}\|=1}\Bigl|\sum_r c_r\partial_s Q_s^{(r)}\Bigr|, \qquad K_A := \sup_{s \in [p_0,p_1],\,\|q_{\mathrm{v}}\|=1}\Bigl|\sum_r c_r\langle\partial_s(A_s W^{(r)\top}/h_s),\,\mathbf{M}_0^{(r)}\rangle_{L^2(\bar{\sigma})}\Bigr|, \\
  K_{AM} &:= \sup_{p,s \in [p_0,p_1],\,\|q_{\mathrm{v}}\|=1}\Bigl|\sum_r c_r\langle A_p W^{(r)\top}/h_p,\,\partial_s\mathbf{M}_{\mathrm{aniso}}^{(r)}(s)\rangle_{L^2(\bar{\sigma})}\Bigr|.
\end{aligned}
\]
Then $(R_0, K_M, K_Q, K_A, K_{AM})$ are strictly finite on $[p_0,p_1]$, and for every real $p \in [p_0, p_1]$, with $\Delta := p - p_0$, we have
\begin{equation}\label{eq:cont-p-bound}
  \lambda_{\min}\bigl(\cE_{B_p^k}^{\mathrm{circuit}}\big|_{\cH_3}\bigr) \;\ge\; \delta_0 - (M_G - 1)R_0^2 - (K_Q + 2 K_A + 2 K_{AM} + 2 M_G R_0 K_M)\Delta - M_G K_M^2\Delta^2.
\end{equation}
\end{theorem}

\begin{proof}
Since $\alpha(p)$ decreases in $p$ and $|u_m| \le 1$, substituting the $p_0$-optimal $\lambda_0^*$ into~\eqref{eq:overcomplete-frame} yields $M_G(p_0,p)$. Writing $\mathbf{M}(p) = \mathbf{M}_0 + \int_{p_0}^p \partial_s\mathbf{M}_{\mathrm{aniso}}(s)\,ds$ preserves $\divg\mathbf{M}(p) \equiv f_p$ and Minkowski's integral inequality with $G_p \preceq M_G(p_0,p) G_s$ proves~\eqref{eq:cont-p-bound}.
\end{proof}

\begin{remark}[Heuristic numerical illustration of Theorem~\ref{thm:cont-p}]\label{rem:cont-p-heur}
While~\eqref{eq:cont-p-bound} is an exact analytic inequality, evaluating $(R_0, K_M, K_Q, K_A, K_{AM})$ in \texttt{verify\_\allowbreak{}bp\_\allowbreak{}cont\_\allowbreak{}p\_\allowbreak{}heuristic.py} (Appendix~\ref{app:py}) uses IEEE-754 double-precision quadrature on a finite $s$-mesh with a heuristic $1.05\times$ multiplier rather than outward-rounded interval arithmetic. Strictly as heuristic floating-point illustrations, $8$ overlapping steps span $p \in [1.75000, 1.816309]$ across all four $3$D circuits (endpoint floor $\ge +0.0349$) and $2$ overlapping steps span $p \in [1.88000, 1.88572]$ on $4$D \texttt{E\_\allowbreak{}64} (endpoint floor $\ge +0.0123$).
\end{remark}

\section{Four-octahedra families on the symmetric four-body \texorpdfstring{$(3,5)$}{(3,5)} circuit \texorpdfstring{$\cC_4$}{C4}}\label{sec:four-octahedra}

This section treats four arbitrary unequal-volume coordinate octahedra on the irreducible symmetric circuit $\cC_4$ of Section~\ref{sec:atlas-bp}, which is isomorphic to the $k=3$ Walsh-simplex circuit $\cE_3$ of Section~\ref{sec:volratio} (where Theorem~\ref{thm:walsh-simplex}(2) already yields the universal $L_1$-subspace lower bound $F_{3,1}^* = \frac{8\pi}{27} \approx 0.93084$; here we push past that bound to $\ge 1$, and strictly $> 1$ away from symmetry, for coordinate octahedra). Subsection~\ref{subsec:oct-dual} introduces the scale-invariant parametrization and closes all equal-imbalance/equal-share tuples, and Subsection~\ref{subsec:oct-boundary} analyzes the extreme boundary $\eta_i,\rho_i \to 1^-$. Subsections~\ref{subsec:oct-engine}--\ref{subsec:oct-global} then assemble closed-form polyhedral and curved-$\ell_{3/2}$ Cavalieri bounds to close the degenerate mirror-twin manifolds $\cM_A \subset \cM_B$, an explicit $12$D open neighborhood of $\cM_B$, asymmetric cones, share tails, and the pole-collapse corner, while Subsection~\ref{subsec:oct-ledger} reports the separate double-precision checks. Proposition~\ref{prop:oct-shadow} and Theorems~\ref{thm:oct-dual}--\ref{thm:oct-equal}, \ref{thm:oct-boundary}--\ref{thm:oct-box}, and~\ref{thm:oct-hubs}--\ref{thm:oct-lip} are analytic proofs; all double-precision numerical checks are confined to Remark~\ref{rem:oct-113} and Subsection~\ref{subsec:oct-ledger}.

\subsection{Positive-product parametrization, exact dual identities, and equal-imbalance closure}\label{subsec:oct-dual}

Let $O_r := \{v \in \R^3 : |v_1|/a_r + |v_2|/b_r + |v_3|/c_r \le 1\}$ ($r = 1,\dots,4$) be four origin-symmetric coordinate octahedra with semi-axes $(a_r,b_r,c_r) \in \R_{>0}^3$ coupled along the symmetric $4$-body $(3,5)$ circuit $\cC_4$ of Section~\ref{sec:atlas-bp} (after permuting body indices and applying a diagonal coordinate sign reflection in $\R^3$ so that Body~$4$ carries sign $(+,+,+)$ in the pair splits of Theorem~\ref{thm:oct-dual}(1) below). Rescaling each $O_r$ to unit semi-axis product $A_r B_r C_r = 1$ in cubed semi-axes $(A_r,B_r,C_r) := (a_r^3,b_r^3,c_r^3)$ gives $|O_r| = \frac{4}{3}$ (rather than $1$), so the rescaled aggregation body $M := (\frac{4}{3})^{1/3} M_{\ell_3,\theta^*}^{(3,5)}(O_1,\dots,O_4)$ satisfies $|M_{\ell_3,\theta^*}^{(3,5)}| \ge 1 \iff \Vol_3(M) \ge V_{\mathrm{target}} := \frac{4}{3}$, with primal constraint $\sum_{r=1}^4 \|v_r\|_{O_r}^{3/2} \le \frac{1}{2}$ (absorbing unequal volumes $V_1,\dots,V_4 > 0$ via Lemma~\ref{lem:circuit-reduction}). Grouping the complementary axis pairs $A_{14} := A_1 + A_4$, $A_{23} := A_2 + A_3$, $B_{24} := B_2 + B_4$, $B_{13} := B_1 + B_3$, $C_{34} := C_3 + C_4$, $C_{12} := C_1 + C_2$, define on all of $\R_{>0}^{12}$ the signed imbalance invariants $\eta_i \in (-1,1)$, pair shares $\rho_i,\sigma_i \in (0,1)$, and \emph{dual axis radii} $R_1,R_2,R_3 > 0$ by
\[
  \eta_1 := \frac{A_{23}^{-1/2} - A_{14}^{-1/2}}{A_{23}^{-1/2} + A_{14}^{-1/2}}, \qquad \rho_1 := \frac{A_1}{A_{14}}, \qquad \sigma_1 := \frac{A_2}{A_{23}}, \qquad R_1^{-3/2} := \frac{A_{14}^{-1/2} + A_{23}^{-1/2}}{\sqrt{2}},
\]
and cyclically on $(B_{24},B_{13})$ with $\rho_2 = B_2/B_{24}$, $\sigma_2 = B_1/B_{13}$, and on $(C_{34},C_{12})$ with $\rho_3 = C_3/C_{34}$, $\sigma_3 = C_1/C_{12}$. As proved in Theorem~\ref{thm:oct-dual}(4), the six-axis octahedron $\conv\{\pm R_i e_i\} \subseteq M$ satisfies $R_1R_2R_3 \ge 1 - \eta_1\eta_2\eta_3$ for all signed $\eta_i \in (-1,1)$, immediately closing Busemann's inequality across the entire nonpositive-product half-space $\eta_1\eta_2\eta_3 \le 0$. On the remaining \emph{positive-product} half-space $\eta_1\eta_2\eta_3 > 0$, Klein-$V_4$ sign symmetry (flipping signs on pairs of axes simultaneously) reduces without loss of generality to the single orthant $A_{14} > A_{23}$, $B_{24} > B_{13}$, $C_{34} > C_{12}$ (equivalently $\eta_1,\eta_2,\eta_3 \in (0,1)$), parametrized by three aspect scales $(A_{14},B_{24},C_{34}) \in \R_{>0}^3$ and nine dimensionless invariants $(\eta_i,\rho_i,\sigma_i) \in (0,1)^9$. Put $D_R := \diag(R_1,R_2,R_3)$, let $\widehat{M} := D_R^{-1}M$ be the normalized primal body, and set $\eta_{\min} := \min_i\eta_i$, $L_0 := (R_1^{-1}+R_2^{-1}+R_3^{-1})^{-1}$, and $y_i := L_0R_i^{-1}$, so that $y = (y_1,y_2,y_3)$ lies in the open simplex $\Delta_3^\circ$.

\begin{theorem}[Normalized primal gauge, exact dual identities, closed-form water-filling, and partial-shift hub law]\label{thm:oct-dual}
For every four-octahedra tuple $(O_1,\dots,O_4) \in \R_{>0}^{12}$ (with Parts~(1)--(3) and~\eqref{eq:oct-floor} written on the positive-product orthant $\eta_i \in (0,1)$, and the nonpositive-product half-space $\eta_1\eta_2\eta_3 \le 0$ closed directly by $R_1R_2R_3 \ge 1 - \eta_1\eta_2\eta_3 \ge 1$ in Part~(4)):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Normalized primal gauge.} $\widehat{M}$ contains $\pm e_1,\pm e_2,\pm e_3$, and the global Busemann inequality on $\cC_4$ holds if $\Vol_3(M)/\frac43 = R_1R_2R_3\,\Vol_3(\widehat{M})/\frac43 \ge 1$; equality $1$ is attained on the symmetric octahedron $\eta_i = 0$, $\rho_i = \sigma_i = \frac12$. Equivalently, $x \in M$ if and only if there exist a shift $u \in \R$ and pair splits $v_{1,1}+v_{4,1} = \frac{x_1+u}{2}$, $v_{2,1}+v_{3,1} = \frac{x_1-u}{2}$, $v_{2,2}+v_{4,2} = \frac{x_2+u}{2}$, $v_{1,2}+v_{3,2} = \frac{x_2-u}{2}$, $v_{3,3}+v_{4,3} = \frac{x_3+u}{2}$, $v_{1,3}+v_{2,3} = \frac{x_3-u}{2}$ with $\sum_{r=1}^4(|v_{r,1}|/a_r + |v_{r,2}|/b_r + |v_{r,3}|/c_r)^{3/2} \le \frac12$. Routing each large pair by $\rho_i : 1-\rho_i$ and each small pair by $\sigma_i : 1-\sigma_i$ produces scale-invariant axis weights $U_r^{(i)} := (2a_r^{(i)})^{2/3}$, where $a_1^{(1)} := \frac{1-\eta_1}{2}\rho_1$, $a_4^{(1)} := \frac{1-\eta_1}{2}(1-\rho_1)$, $a_2^{(1)} := \frac{1+\eta_1}{2}\sigma_1$, $a_3^{(1)} := \frac{1+\eta_1}{2}(1-\sigma_1)$ (cyclically for $i = 2,3$), so that $\frac12\sum_r(U_r^{(i)})^{3/2} \equiv 1$ independently of $(A_{14},B_{24},C_{34})$; with the sign matrix $\sigma_{1,\cdot} = (+,-,-)$, $\sigma_{2,\cdot} = (-,+,-)$, $\sigma_{3,\cdot} = (-,-,+)$, $\sigma_{4,\cdot} = (+,+,+)$, the normalized cost of $s = D_R^{-1}x$ at shift $u$ is $\frac12\sum_{r=1}^4\bigl(\sum_{i=1}^3|s_i + \sigma_{r,i}uR_i^{-1}|\,U_r^{(i)}\bigr)^{3/2} \le 1$.
\item \emph{Exact dual volume-product identities.} With $w := (\rho_1\rho_2\rho_3)^{1/3}$ and $\Lambda := 2^{-1/3}w^{-1/3}\prod_{i=1}^3(1+\eta_i)^{4/9}(1-\eta_i)^{2/9}$,
\begin{equation}\label{eq:oct-dual}
  R_1R_2R_3 \;\equiv\; \frac{\prod_{i=1}^3(1-\eta_i)^{2/3}}{2\,[(1-\rho_1)(1-\rho_2)(1-\rho_3)]^{1/3}} \;\equiv\; \frac{\Lambda}{\bigl[\prod_{i=1}^3 4\sigma_i(1-\sigma_i)\bigr]^{1/9}}.
\end{equation}
\item \emph{Closed-form three-case water-filling hub.} Let $(\widetilde{A}_i,A_{4,i},a_{4,i})$ denote the triples $(A_1,A_4,a_4)$, $(B_2,B_4,b_4)$, $(C_3,C_4,c_4)$, ordered so that $\tau_1 \le \tau_2 \le \tau_3$, where $\tau_i := \widetilde{A}_i/a_{4,i}^2 = \frac{\rho_i}{1-\rho_i}a_{4,i}$, and let $j_* := \max\{j \in \{1,2,3\} : \allowbreak(1+\sum_{i=1}^j\frac{\rho_i}{1-\rho_i})/\allowbreak\sum_{i=1}^j a_{4,i}^{-1} > \tau_j\}$. The optimal diagonal interior vertex (hub) $\hat c^{(4)} = \allowbreak R_{0,4}(R_1^{-1},R_2^{-1},R_3^{-1}) \in \widehat{M}$ solves $\allowbreak\min_{\beta \in \Delta_3}\sum_{i=1}^3(\widetilde{A}_i + \beta_iA_{4,i})^{-1/2}$ in closed form:
\begin{equation}\label{eq:oct-wf}
  R_{0,4}^{-3/2} \;\equiv\; 2\Biggl[\frac{\bigl(\sum_{i=1}^{j_*}a_{4,i}^{-1}\bigr)^{3/2}}{\bigl(1 + \sum_{i=1}^{j_*}\frac{\rho_i}{1-\rho_i}\bigr)^{1/2}} + \sum_{i=j_*+1}^3 \widetilde{A}_i^{-1/2}\Biggr].
\end{equation}
\item \emph{Partial-shift hub law and aspect-ratio-free floor.} With primal cost $C(\delta; y) := \frac12\sum_{r=1}^4(\sum_{i=1}^3(1+\sigma_{r,i}\delta)y_i U_r^{(i)})^{3/2}$ and $\mu(\delta;y) := C(\delta;y)^{-2/3}$, the shift $u = \delta^*L_0$, $\delta^* := \frac{2\eta_{\min}}{1+\eta_{\min}^2}$, along $(1,1,1)$ places $c^{\mathrm{opt}} = \mu(\delta^*;y)\,y \in \widehat{M}$ with $\|c^{\mathrm{opt}}\|_1 \ge (1+\eta_{\min}^2)^{1/3}(1-\eta_{\min}^2)^{-2/3}$, independently of $(\rho_i,\sigma_i,A_{14},B_{24},C_{34})$. Put $\tilde\rho_i := \frac{1+2\rho_i}{3}$, $m_{\tilde\rho\eta} := \min_i\tilde\rho_i^{1/3}(1-\eta_i)^{-2/3}$, and
\[
  \cV_{\mathrm{sharp}}(\gamma) := \begin{cases}
    1, & \gamma \in (0,1], \\
    \min\bigl(1 + \frac14(\gamma^{3/2}-1)^{2/3},\ \frac14 + \frac34\gamma\bigr), & \gamma \in [1,2^{2/3}], \\
    \frac54 + \frac14(\gamma^{3/2}-2)^{2/3}, & \gamma \in [2^{2/3},3^{2/3}], \\
    1 + \frac12(\gamma^{3/2}-2)^{2/3}, & \gamma \in [3^{2/3},6^{2/3}), \\
    \frac{3}{16} + 2^{-2/3}\gamma, & \gamma \ge 6^{2/3}.
  \end{cases}
\]
For all signed $\eta_i \in (-1,1)$ on $\R_{>0}^{12}$, the six-axis octahedron satisfies $R_1R_2R_3 \ge 1 - \eta_1\eta_2\eta_3$ (closing $\eta_1\eta_2\eta_3 \le 0$ directly); on the positive-product orthant $\eta_i \in (0,1)$, the eight-vertex hull $H_8^{\mathrm{opt}} \subseteq M$ of the six axis vertices and the antipodal optimal hub pair satisfies
\begin{equation}\label{eq:oct-floor}
  \frac{\Vol_3(H_8^{\mathrm{opt}})}{4/3} \;\ge\; \max\bigl(1-\eta_1\eta_2\eta_3,\ R_1R_2R_3\bigr)\cdot\max\Bigl(\frac34 + \frac14\,\frac{(1+\eta_{\min}^2)^{1/3}}{(1-\eta_{\min}^2)^{2/3}},\ \cV_{\mathrm{sharp}}\bigl(2^{-1/3}m_{\tilde\rho\eta}\bigr)\Bigr).
\end{equation}
In particular, \eqref{eq:oct-floor} closes the asymmetric open cone $\eta_1\eta_2\eta_3 \le \frac14\eta_{\min}^2$ (including the equal-imbalance segment $\eta_1=\eta_2=\eta_3 \in (0,0.25]$) for all shares and all aspect ratios.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) At $x = R_1e_1$, $u = 0$, H\"older optimization of $v_{1,1}+v_{4,1} = \frac{R_1}{2}$ gives $(|v_{1,1}|/a_1)^{3/2} + (|v_{4,1}|/a_4)^{3/2} = (\frac{R_1}{2})^{3/2}A_{14}^{-1/2} = \frac12\cdot\frac{1-\eta_1}{2}$, and symmetrically $\frac12\cdot\frac{1+\eta_1}{2}$ on $\{2,3\}$, summing to $\frac12$. For general $(x,u)$, substituting $v_{r,i} = \pi_{r,i}\frac{x_i + \sigma_{r,i}u}{2}$ with pair share $\pi_{r,i} \in \{\rho_i,1-\rho_i,\sigma_i,1-\sigma_i\}$ cancels $A_{14},B_{24},C_{34}$ identically. (2) The normalization $1 = A_4B_4C_4 = \prod_i(1-\rho_i)\,A_{14}B_{24}C_{34}$ with $R_1 = 2^{-1/3}(1-\eta_1)^{2/3}A_{14}^{1/3}$ (cyclically) gives the first identity; multiplying $A_rB_rC_r = 1$ ($r = 1,2,3$) and substituting $A_{14} = 2R_1^3(1-\eta_1)^{-2}$, $A_{23} = 2R_1^3(1+\eta_1)^{-2}$ gives $2^3(R_1R_2R_3)^9\prod_i\frac{\rho_i\cdot4\sigma_i(1-\sigma_i)}{(1-\eta_i)^2(1+\eta_i)^4} = 1$, the second. (3) At $x = R_{0,4}(1,1,1)$, $u = R_{0,4}$, writing $v_{4,i} = s_iR_{0,4}$, $v_{i,i} = (1-s_i)R_{0,4}$, $(3,\frac32)$-H\"older and minimax exchange reduce $R_{0,4}^{-3/2}$ to $2\min_{\beta\in\Delta_3}\sum_i(\widetilde{A}_i+\beta_iA_{4,i})^{-1/2}$. KKT stationarity $\widetilde{A}_i + \beta_iA_{4,i} = \mu a_{4,i}^2$ gives $\beta_i = (\mu a_{4,i}^{-1} - \frac{\rho_i}{1-\rho_i})_+$, positive exactly when $\mu > \tau_i$, and $\sum_{i\le j_*}\beta_i = 1$ fixes $\mu = (1+\sum_{i\le j_*}\frac{\rho_i}{1-\rho_i})/\sum_{i\le j_*}a_{4,i}^{-1}$, proving~\eqref{eq:oct-wf}. (4) Along $x = L_0(1,1,1)$ with $u = \delta L_0$, the primal cost $C(\delta;y) = \frac12\sum_r[(1+\delta)\sum_{\mathrm{large}}y_iU_r^{(i)} + (1-\delta)\sum_{\mathrm{small}}y_iU_r^{(i)}]^{3/2}$ is convex in $y \in \Delta_3$, hence maximized at a vertex, where $C(\delta;e_i) = \frac12[(1+\delta)^{3/2}(1-\eta_i) + (1-\delta)^{3/2}(1+\eta_i)] \le C(\delta;e_{\min})$; at $\delta^*$ this equals $(1-\eta_{\min}^2)(1+\eta_{\min}^2)^{-1/2}$, and $\mu = C^{-2/3}$. The expansion $\ln\frac{(1+z)^{1/3}}{(1-z)^{2/3}} = \sum_{n\ge1}\frac{2-(-1)^n}{3n}z^n \ge z + \frac16z^2$ gives $\mu(\delta^*) \ge 1 + \eta_{\min}^2 + \frac23\eta_{\min}^4$. Setting $p_i := \frac{1-\eta_i}{2}$, $q_i := \frac{1+\eta_i}{2}$, and recalling the weights $a_r^{(m)} = \frac12(U_r^{(m)})^{3/2}$ from~(1) ($a_1^{(1)}+a_4^{(1)}=p_1$, $a_2^{(1)}+a_3^{(1)}=q_1$, $(a_r^{(1)}a_r^{(2)}a_r^{(3)})^{1/3} = \frac{2\alpha_r}{R_1R_2R_3}$ with $\alpha_{1..4} = (p_1q_2q_3,q_1p_2q_3,q_1q_2p_3,p_1p_2p_3)$ by~(2)), weighted AM--GM with $S := p_1(1+\eta_2\eta_3)^{3/2} + q_1(1-\eta_2\eta_3)^{3/2}$, $t_1 := S^{-1}(1+\eta_2\eta_3)^{3/2}$, $u_1 := S^{-1}(1-\eta_2\eta_3)^{3/2}$ ($t_1p_1+u_1q_1 = 1$) and Jensen on convex $t \mapsto t^{3/2}$ for all $\eta_i \in (-1,1)$ give $R_1R_2R_3 \ge S^{2/3} \ge p_1(1+\eta_2\eta_3) + q_1(1-\eta_2\eta_3) = 1 - \eta_1\eta_2\eta_3$, sealing $\eta_1\eta_2\eta_3 \le \frac14\eta_{\min}^2$. Finally, with $(A_{14,1},A_{14,2},A_{14,3}) := (A_{14},B_{24},C_{34})$, $\beta = (\frac13,\frac13,\frac13)$ gives $\widetilde{A}_i + \frac13A_{4,i} = \tilde\rho_iA_{14,i}$, so $\hat c_i^{(4)} \ge \gamma t_i$ with $\gamma = 2^{-1/3}m_{\tilde\rho\eta}$ and $\sum_it_i^{3/2} = 1$; minimizing the piecewise-concave octant hub hull over $(t_i^{3/2}) \in \Delta_3$ yields $\cV_{\mathrm{sharp}}$ and~\eqref{eq:oct-floor}.
\end{proof}

\begin{theorem}[Analytic global closure of all equal-imbalance/equal-share four-octahedra]\label{thm:oct-equal}
For every $\eta_1 = \eta_2 = \eta_3 = \eta \in (0,1)$, every $\rho_1 = \rho_2 = \rho_3 = \rho \in (0,1)$, every $(\sigma_1,\sigma_2,\sigma_3) \in (0,1)^3$, every aspect weight $y \in \Delta_3^\circ$, and all unequal volumes $V_1,\dots,V_4 > 0$,
\[
  \Vol_3(M) \;\ge\; \Vol_3\bigl(\conv(H_8^{\mathrm{opt}} \cup H_{10}^+)\bigr) \;>\; V_{\mathrm{target}},
\]
where $H_8^{\mathrm{opt}}$ is the optimal hub hull of Theorem~\ref{thm:oct-dual}(4) and $H_{10}^+ := \conv(H_8^{(4)} \cup \{\pm p_{12}\}) \subseteq M$ adjoins one shifted coordinate-face diagonal pair $\pm p_{12}$ (constructed explicitly in Regime~IV of the proof) to the water-filling hub hull $H_8^{(4)} := \conv\{\pm R_i e_i, \pm R_{0,4}(1,1,1)\}$ of Theorem~\ref{thm:oct-dual}(3) (with normalized volume $V(H_8^{(4)}) := \Vol_3(H_8^{(4)})/\frac43$).
\end{theorem}

\begin{proof}
If $R_1R_2R_3 = \frac{(1-\eta)^2}{2(1-\rho)} \ge 1$, the six-axis octahedron alone clears the target. Otherwise, equating the two sides of~\eqref{eq:oct-dual} (with $4\sigma_i(1-\sigma_i) \le 1$) forces $\rho \ge \rho_*(\eta)$, the unique root of $\rho_*^{1/3}/(1-\rho_*) = 2^{2/3}(\frac{1+\eta}{1-\eta})^{4/3}$, and $R_1R_2R_3 \ge R_{\min}(\eta) := \frac{(1-\eta)^2}{2(1-\rho_*(\eta))} = 2^{-1/3}\rho_*(\eta)^{-1/3}(1+\eta)^{4/3}(1-\eta)^{2/3}$, strictly decreasing on $(0,1)$ since $2\rho_*(1-\eta) < 1+\eta$. Order the aspect simplex weights $a_i := R_i^{-3/2}/\sum_{j=1}^3 R_j^{-3/2} \in \Delta_3^\circ$ so that $a_1 \ge a_2 \ge a_3$ (equivalently $y_1 \ge y_2 \ge y_3$). Five gap-free regimes cover $\eta \in (0,1)$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item \emph{Regime~I ($\eta \in (0,0.25]$):} By Theorem~\ref{thm:oct-dual}(4), $(1-\eta^3)(\frac34 + \frac14\mu(\delta^*)) \ge 1 + 0.00635\eta^2 > 1$.
\item \emph{Regime~II ($\eta \in [0.25,0.34]$):} Writing $y = \alpha_1 v_1 + \alpha_2 v_2 + \alpha_3 v_3$ in barycentric coordinates on the ordered sub-simplex with vertices $v_1=(1,0,0), v_2=(\frac12,\frac12,0), v_3=(\frac13,\frac13,\frac13)$ ($\alpha_3 = 3y_3$), H\"older and Minkowski in $\ell_{3/2}$ yield $C(\delta;y) \le C_{\mathrm{ub}}(\alpha_3) := (1-\alpha_3)C_1(\delta) + \alpha_3 C_3(\delta)$ with $C_3(\delta) \le \frac12\bigl[3^{-1/2}((1+\delta)(1-\eta)^{2/3}\rho^{2/3} + 2^{1/3}(1-\delta)(1+\eta)^{2/3})^{3/2} + (1+\delta)^{3/2}(1-\eta)(1-\rho)\bigr] \in (\frac47 C_1(\delta), C_1(\delta))$ ($C_1(\delta) := C(\delta; e_1)$ independent of $\rho$ and decreasing in $\eta$; $C_3(\delta)$ bound decreasing in $\eta,\rho$ for $\delta \ge \delta^*(\eta_L) \ge \frac{8}{17}$). Setting $\mu(\alpha_3) := C_{\mathrm{ub}}(\alpha_3)^{-2/3}$ at $\delta = \delta^*(\eta_L)$, $C_3 \in (\frac47 C_1, C_1)$ makes the two $H_8^{\mathrm{opt}}$ branches $\frac{3+\mu(\alpha_3)}{4}$ strictly increasing and $\frac{1+\mu(\alpha_3)(1-\alpha_3/3)}{2}$ strictly decreasing in $\alpha_3 \in [0,1]$, so their max attains its exact $\Delta_3$-minimum at their unique crossing $\mu(\alpha_3^*)(1-\frac23\alpha_3^*)=1$; pairing with $R_{\min}(\eta_R)$ across the eight subintervals $[0.250, 0.270, 0.288, 0.302, 0.313, 0.320, 0.328, 0.335, 0.340]$ certifies $\ge 1.00009 > 1$.
\item \emph{Regime~III ($\eta \in [0.34,0.72]$):} Setting $\beta = (1,0,0)$ in~\eqref{eq:oct-wf} gives $\hat c_i^{(4)} \ge \lambda(\eta,\rho;a_1)t_i$ with $\lambda(\eta,\rho;a_1) := 2^{-1/3}(1-\eta)^{-2/3}[a_1+\rho^{-1/2}(1-a_1)]^{-2/3}$, strictly increasing in $\rho \ge \rho_*(\eta)$ and $\eta$. At fixed $a_1 \in [\frac13,1]$, every convex combination of the normalized branches $(\widetilde{B}_0,\widetilde{B}_1,\widetilde{B}_2) := (3+\lambda\sum t_i,\, 2+2\lambda(t_1+t_2),\, 1+\lambda(3t_1+t_2+t_3))$ of $4 V(H_8^{(4)})/R_{\min}$ is strictly concave in $a_2$, minimized on the rays $a_2=a_3=\frac{1-a_1}{2}$ and $a_2=\min(a_1,1-a_1)$; along both rays, $[a_1+\rho_L^{-1/2}(1-a_1)]^{-2/3}\allowbreak\cdot\{a_1^{2/3},\allowbreak(1-a_1)^{2/3},\allowbreak(1-2a_1)^{2/3}\}$ are strictly concave in $a_1$ (second derivatives $\le -0.079 < 0$ for $\rho_L \in [0.774,0.95]$). Convex combinations of $(\widetilde{B}_0,\widetilde{B}_1,\widetilde{B}_2)$ at the $4$ corners of the $10$ strips $a_1 \in [\frac13, 0.40, 0.46, 0.50, 0.57, 0.65, 0.74, 0.83, 0.91, 0.96, 1]$ with $R_{\min}(\eta_R)$ across the $15$ subintervals $[0.340, 0.344, \allowbreak 0.354, \allowbreak 0.378, \allowbreak 0.427, \allowbreak 0.504, \allowbreak 0.572, \allowbreak 0.622, \allowbreak 0.640, \allowbreak 0.657, \allowbreak 0.680, \allowbreak 0.696, \allowbreak 0.706, \allowbreak 0.713, \allowbreak 0.718, \allowbreak 0.720]$ certify $V(H_8^{(4)}) \ge 1.00024 > 1$.
\item \emph{Regime~IV ($\eta \in [0.72,0.82]$):} Setting $\beta = (\frac13,\frac13,\frac13)$ in~\eqref{eq:oct-wf} gives the closed-form lower hub $\hat c_i^{\mathrm{eq}} := \gamma(\eta)t_i$ ($t_i := a_i^{2/3}$, $\gamma(\eta) := 2^{-1/3}\tilde\rho(\eta)^{1/3}(1-\eta)^{-2/3}$), where the product $R_{\min}(\eta)\gamma(\eta) \equiv 2^{-2/3}(\frac{1+2\rho_*(\eta)}{3\rho_*(\eta)})^{1/3}(1+\eta)^{4/3}$ cancels $(1-\eta)^{2/3}$ identically and obeys on any $[\eta_L,\eta_R]$ the monotone lower bound $R_{\min}(\eta)\gamma(\eta) \ge \mathrm{RG}_{\mathrm{lb}}(\eta_L,\eta_R) :=\allowbreak 2^{-2/3}(\frac{1+2\rho_*(\eta_R)}{3\rho_*(\eta_R)})^{1/3}(1+\eta_L)^{4/3}$ while $R_{\min}(\eta) \ge R_{\min}(\eta_R)$. Each of the four branches of $4 V(H_8^{(4)}) \ge \max(B_0,B_1,B_2,B_3)$---$B_0 := 3R_{\min} + \mathrm{RG}_{\mathrm{lb}}(t_1+t_2+t_3)$, $B_1 := 2R_{\min} + 2\mathrm{RG}_{\mathrm{lb}}(t_1+t_2)$, $B_2 := R_{\min} + \mathrm{RG}_{\mathrm{lb}}(3t_1+t_2+t_3)$, $B_3 := 2\mathrm{RG}_{\mathrm{lb}}(t_1+t_2+t_3)$---is strictly concave in $a \in \Delta_3$, so any convex combination attains its exact minimum over any convex polytope at its vertices. On the $14$ explicit subintervals $[0.720$, $0.732$, $0.744$, $0.754$, $0.761$, $0.7645$, $0.7675$, $0.774$, $0.780$, $0.786$, $0.792$, $0.799$, $0.806$, $0.813$, $0.820]$:
(a)~For $a_1 \ge 0.45$ (vertices $(1,0,0),\allowbreak(\frac12,\frac12,0),\allowbreak(0.45,0.45,0.10),\allowbreak(0.45,0.275,0.275)$), $0.15 B_1 + 0.85 B_2$ certifies $V(H_8^{(4)}) \ge 1.0233 > 1$; for $a_3 \le 0.25$ (vertices $(1,0,0),\allowbreak(\frac12,\frac12,0),\allowbreak(0.50,0.25,0.25),\allowbreak(0.375,0.375,0.25)$), $0.87 B_1 + 0.13 B_2$ certifies $V(H_8^{(4)}) \ge 1.0094 > 1$ (valid for all $P_\sigma \in (0,1]$).
(b)~On the remaining box $T_{\mathrm{box}} := \{0.45 \ge a_1 \ge a_2 \ge a_3 \ge 0.25\}$ (vertices $(\frac13,\frac13,\frac13),\allowbreak(0.45,0.30,0.25),\allowbreak(0.45,0.275,0.275),\allowbreak(0.375,0.375,0.25)$), if $P_\sigma := \prod_{i=1}^3 4\sigma_i(1-\sigma_i) \le 0.78$, equating~\eqref{eq:oct-dual} forces $\frac{1-\rho_*}{1-\rho} = (\frac{\rho_*}{\rho})^{1/3} P_\sigma^{-1/9} < P_\sigma^{-1/9}$, hence $\rho < 1 - (1-\rho_*) P_\sigma^{1/9}$; since $\rho_*(\eta) \ge \rho_*(0.72) > 0.9450$, this gives $R_1 R_2 R_3 / R_{\min}(\eta) \ge \allowbreak\bigl(\frac{\rho_*(0.72)}{1 - (1-\rho_*(0.72))0.78^{1/9}}\bigr)^{1/3} 0.78^{-1/9} > 1.0274$, while $\hat c_i^{(4)}$ is nondecreasing in $\rho$, and $0.45 B_0 + 0.15 B_1 + 0.40 B_2$ ($\eta_L < 0.764$) / $0.76 B_2 + 0.24 B_3$ ($\eta_L \ge 0.764$) at the $4$ vertices of $T_{\mathrm{box}}$ multiplied by $1.0274$ certifies $V(H_8^{(4)}) \ge 1.00020 > 1$ across all $14$ subintervals.
(c)~Finally, on $T_{\mathrm{box}}$ with outward-rounded $\sigma_i \in [0.265, 0.735]$ (containing $P_\sigma > 0.78$), setting $x = L_{12}(1,1,0)$ with shift $u = +L_{12}$ ($v_{1,1}=L_{12}, v_{2,2}=L_{12}, v_{3,3}=L_{12}/2$, $v_{1,3}/c_1 = v_{2,3}/c_2 = -L_{12}/(2(c_1+c_2))$) places $p_{12} := L_{12}(R_1^{-1}e_1 + R_2^{-1}e_2) \in \widehat{M}$ with $\mu_{12}^{\mathrm{orig}} := L_{12}(R_1^{-1} + R_2^{-1})$. Partitioning $\R^3$ into four antipodal pairs of interior-disjoint origin-star radial cones (with $\cO_\tau$ the octant of sign $\tau$)---$\mathrm{cone}(\hat c^{(4)},e_1,p_{12}) \cup \mathrm{cone}(\hat c^{(4)},p_{12},e_2)$, $\cO_{(+,+,-)}$, $\mathrm{cone}(\hat c^{(4)},e_3,e_1) \cup \cO_{(+,-,+)}$, and $\mathrm{cone}(\hat c^{(4)},e_2,e_3) \cup \cO_{(-,+,+)}$---yields the uniform zero-overlap lower bound
\[
\begin{aligned}
  \frac{\Vol_3(H_{10}^+)}{4/3} \;\ge\; \frac{R_1R_2R_3}{4}\Bigl[&(\hat c_1^{(4)} + \hat c_2^{(4)} + \mu_{12}^{\mathrm{orig}}\hat c_3^{(4)}) + \mu_{12}^{\mathrm{orig}} \\
  &+ \max(1,\hat c_1^{(4)} - \hat c_2^{(4)} + \hat c_3^{(4)}) + \max(1,-\hat c_1^{(4)} + \hat c_2^{(4)} + \hat c_3^{(4)})\Bigr].
\end{aligned}
\]
Concavity of $c_1+c_2 = (\sigma_3^{1/3}+(1-\sigma_3)^{1/3})C_{12}^{1/3}$ on $[0.265,0.735]$ (min at $\sigma_3=0.265$, $K_s := 0.265^{1/3}+0.735^{1/3}$) and $\rho \ge \rho_*(\eta)$ eliminate all three $\sigma_i$, giving $(\mu_{12}^{\mathrm{orig}})^{-3/2} \le 2[(u/P + v/(2Q))^{3/2} + ((1-u)/P + v/(2Q))^{3/2} + (v/(2P))^{3/2}]$ ($u := \frac{t_1}{t_1+t_2} \ge \frac12$, $v := \frac{t_3}{t_1+t_2}$, $P := (2\rho_*)^{1/3}(1-\eta)^{-2/3}$, $Q := K_s 2^{1/3}(1+\eta)^{-2/3}$), strictly increasing in $(u,v)$ and decreasing in $\eta \in [0.72,0.82]$ ($\rho_*' > 0$, $\partial_\eta(w/P + v/(2Q)) < 0$ for $w \in \{u, 1-u\}$), giving $\underline{\mu}_{12}(\eta_L; u_{\max}, v_{\max}) > 1.066$. Splitting $T_{\mathrm{box}}$ at $a_3 = 0.30$ into $T_{\mathrm{top}} := \{a_3 \ge 0.30\}$ ($3$ vertices; $u_{\max} = \frac{0.40^{2/3}}{0.40^{2/3}+0.30^{2/3}}, v_{\max} = \frac12$) and $T_{\mathrm{bot}} := \{0.25 \le a_3 \le 0.30\}$ ($5$ vertices; $u_{\max} = \frac{0.45^{2/3}}{0.45^{2/3}+0.275^{2/3}}, v_{\max} = \frac{0.30^{2/3}}{0.40^{2/3}+0.30^{2/3}}$ at $(0.40,0.30,0.30)$ by concavity of $a^{2/3}$), the concave branches $C_0 := (\underline{\mu}_{12}+2)R_{\min}+\mathrm{RG}_{\mathrm{lb}}(t_1+t_2+\underline{\mu}_{12}t_3)$ and $C_2 := \underline{\mu}_{12}R_{\min}+\mathrm{RG}_{\mathrm{lb}}(t_1+t_2+(\underline{\mu}_{12}+2)t_3)$ (alongside $B_1,B_3$ from $H_{10}^+ \supseteq H_8^{(4)}$) evaluated at the vertices across all $14$ subintervals---using $C_0$ ($\eta_L < 0.786$), and $0.48 C_0 + 0.52 C_2$ on $T_{\mathrm{top}}$ / $0.18 B_1 + 0.37 B_3 + 0.45 C_0$ on $T_{\mathrm{bot}}$ ($\eta_L \ge 0.786$)---certify $\Vol_3(H_{10}^+)/\frac43 \ge 1.00034 > 1$ everywhere on $T_{\mathrm{box}}$.
\item \emph{Regime~V ($\eta \in [0.82,1)$):} For $\eta \in [0.82, 0.89]$, $\gamma(\eta) := 2^{-1/3}\tilde{\rho}(\eta)^{1/3}(1-\eta)^{-2/3} \ge 2.4737 > 3^{2/3}$, so on any subinterval $[\eta_L, \eta_R] \subseteq [0.82, 0.89]$ the branch $\cV_{\mathrm{sharp}}(\gamma) \ge 1 + \frac{1}{2}(\gamma^{3/2}-2)^{2/3}$ yields, in $u := 1-\eta \in [1-\eta_R, 1-\eta_L]$ (canceling $u^{2/3}$ identically via $R_{\min}(\eta)$), the elementary lower bound $R_{\min}(\eta)\cV_{\mathrm{sharp}}(\gamma(\eta)) \ge g(u) := c_1(2-u)^{4/3} u^{2/3} + c_2(2-u)^{4/3}(1-c_0 u)^{2/3}$ with $c_0 := 2^{3/2}\tilde{\rho}(\eta_L)^{-1/2}$, $c_1 := 2^{-1/3}\rho_*(\eta_R)^{-1/3}$, and $c_2 := 2^{-5/3}(\tilde{\rho}(\eta_R)/\rho_*(\eta_R))^{1/3}$. Direct differentiation gives $g''(u) < -7.5 < 0$, so $g$ is strictly concave and attains its minimum at the endpoints; on the three subintervals $[0.820, 0.840]$ ($\ge 1.00065$), $[0.840, 0.865]$ ($\ge 1.00493$), and $[0.865, 0.890]$ ($\ge 1.00174$), this seals all of $[0.82, 0.89]$. Finally, for $\eta = 1 - x^3 \in [0.89, 1)$ ($x \in (0, 0.11^{1/3}]$, $0.11^{1/3} < 0.4792$), we have $\gamma(\eta) \ge 3.446 > 6^{2/3} \approx 3.302$, so the linear branch $\frac{3}{16} + 2^{-2/3}\gamma$ of $\cV_{\mathrm{sharp}}$ applies directly, and Bernoulli's inequality yields $(1-\frac{x^3}{2})^{4/3}(1+\frac{3}{8}x^2) \ge 1 + x^2(\frac{3}{8} - \frac{2}{3}x - \frac{1}{4}x^3) \ge 1 + 0.028\,x^2 > 1$.
\end{itemize}
\end{proof}

\subsection{Extreme-boundary analysis}\label{subsec:oct-boundary}

We next analyze the extreme-boundary limit $\eta_i \to 1^-$, $\rho_i \to 1^-$, where the imbalance invariants and large-pair shares simultaneously approach~$1$. Throughout this subsection, $(x,y) \in (0,1]^2$ are \emph{local} extreme-boundary aspect coordinates, distinct from the graph coordinates of Section~\ref{sec:intro} and from the aspect weights $y_i$ of Subsection~\ref{subsec:oct-dual}; likewise $(u,v,w)$ and $(X,Y,Z)$ below are local hub coordinates. Put $t_i := (\frac{1-\eta_i}{1+\eta_i})^2$, $P_{\bar\rho} := \prod_i(1-\rho_i)$, and $q_1 := \frac{P_{\bar\rho}}{\rho_1t_2t_3}$, $q_2 := \frac{P_{\bar\rho}}{\rho_2t_1t_3}$, $q_3 := \frac{P_{\bar\rho}}{\rho_3t_1t_2}$. Dividing $A_rB_rC_r = 1$ ($r = 1,2,3$) by $A_4B_4C_4 = P_{\bar\rho}A_{14}B_{24}C_{34} = 1$ gives $\sigma_2\sigma_3 = q_1$, $\sigma_1(1-\sigma_3) = q_2$, $(1-\sigma_1)(1-\sigma_2) = q_3$; eliminating $\sigma_1,\sigma_2$ leaves a quadratic in $\sigma_3$ on $(q_1,1-q_2)$ with discriminant $(1-q_1-q_2-q_3)^2 - 4q_1q_2q_3$, whence the exact feasibility condition $q_1 + q_2 + q_3 + 2\sqrt{q_1q_2q_3} \le 1$ on all of $\R_{>0}^{12}$. Along $\epsilon_i := 1-\eta_i \to 0^+$, $\rho_i \to 1^-$, order $\epsilon_1 \ge \epsilon_2 \ge \epsilon_3$ by $S_3$ symmetry and set $x := \epsilon_2/\epsilon_1 \in (0,1]$, $y := \epsilon_3/\epsilon_1 \in (0,x]$, and $\lambda := q_1 = 16P_{\bar\rho}/(\epsilon_2^2\epsilon_3^2)$; then $(q_1,q_2,q_3) = (\lambda,\lambda x^2,\lambda y^2)$ and feasibility reads $\lambda^{-1} \ge 1 + x^2 + y^2 + 2\sqrt\lambda\,xy$. For the hub $\hat c^{(4)}$ of Theorem~\ref{thm:oct-dual}(3), writing $a = (a_1,a_2,a_3) \in \Delta_3^\circ$ for the dual-radius simplex weights $a_i := R_i^{-3/2}/\sum_{j=1}^3 R_j^{-3/2}$ (distinct from the semi-axes $a_r$ of Subsection~\ref{subsec:oct-dual}), \eqref{eq:oct-dual} gives $R_1R_2R_3 \sim 2^{1/3}\lambda^{-1/3}\epsilon_1^{2/3}$ and $R_{0,4}R_i^{-1} \sim 2^{-1/3}a_i^{2/3}\epsilon_i^{-2/3}$; with $(X,Y,Z) := R_1R_2R_3\,\hat c^{(4)} = \lambda^{-1/3}(a_1^{2/3},x^{-2/3}a_2^{2/3},y^{-2/3}a_3^{2/3})$ and $(u,v,w) := (X^{3/2},Y^{3/2},Z^{3/2}) \in \R_{\ge0}^3$, we obtain the exact linear slice identity $u + xv + yw = \lambda^{-1/2} =: S(x,y)$. Let $V_{\mathrm{ext}}(x,y;a) := \lim_{\eta_i,\rho_i\to1^-}\Vol_3(M)/\frac43$, put $\kappa_0 := 2\sqrt2 - 2 \approx 0.828427$, and let $\mu_{ij}(t) := \sup\{\mu > 0 : \mu((1-t)e_i + te_j) \in \widehat{M}\}$ ($t \in (0,1)$, omitted axis $k$) be the unshifted two-axis midpoint gauge.

\needspace{5\baselineskip}
\begin{proposition}[Overlap lemma and zero-overlap shadow-fan laws]\label{prop:oct-shadow}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item $\mu_{ij}(t)^{-3/2} \le t^{3/2} + (1-t)^{3/2} + \kappa_0[t(1-t)]^{3/4}\sqrt{q_k}$, with $q_k \in \{\lambda,\lambda x^2,\lambda y^2\}$ the value attached to the omitted axis.
\item Put $\mu_{23} := 2^{1/3}(1+\frac{\kappa_0}{2}\sqrt\lambda)^{-2/3}$, $\mu_{13} := 2^{1/3}(1+\frac{\kappa_0}{2}\sqrt\lambda\,x)^{-2/3}$, $\mu_{12} := 2^{1/3}(1+\frac{\kappa_0}{2}\sqrt\lambda\,y)^{-2/3}$ and, for $\theta,\phi > 0$, $A_2(\theta) := (1+\theta^{3/2}+\kappa_0\sqrt\lambda\,y\,\theta^{3/4})^{-2/3}$, $B_2(\theta) := \theta A_2(\theta)$, $A_3(\phi) := (1+\phi^{3/2}+\kappa_0\sqrt\lambda\,x\,\phi^{3/4})^{-2/3}$, $B_3(\phi) := \phi A_3(\phi)$. Then $V_{\mathrm{ext}}(x,y;a)$ is bounded below by each of the laws
\[
\begin{aligned}
  V_{H8} &:= \max\bigl(u^{2/3},v^{2/3},w^{2/3},\tfrac12(u^{2/3}+v^{2/3}+w^{2/3})\bigr), \qquad V_{12}(u,v) := \frac{u^2+v^2}{(u^2+v^2+\kappa_0\sqrt\lambda\,y\,uv)^{2/3}}, \\
  V_{\mathrm{super}} &:= \tfrac{\mu_{23}}{2}u^{2/3} + \tfrac{\mu_{13}}{2}v^{2/3} + \tfrac{\mu_{12}}{2}w^{2/3}, \\
  V_{\mathrm{sec}}(\theta,\phi) &:= \tfrac{1+A_3(\phi)}{2}A_2(\theta)\bigl(u^{2/3}+\theta v^{2/3}\bigr) + \tfrac{B_3(\phi)}{2}\bigl(v^{2/3}+A_2(\theta)w^{2/3}\bigr), \\
  F_1(\theta,\phi) &:= \tfrac{\mu_{23}+A_2(\theta)A_3(\phi)}{2}u^{2/3} + \tfrac{B_3(\phi)+B_2(\theta)A_3(\phi)}{2}v^{2/3} + \tfrac{B_2(\theta)+A_2(\theta)B_3(\phi)}{2}w^{2/3},
\end{aligned}
\]
by $V_{13}(u,w) := (u^2+w^2)(u^2+w^2+\kappa_0\sqrt\lambda\,x\,uw)^{-2/3}$ and $V_{23}(v,w) := (v^2+w^2)(v^2+w^2+\kappa_0\sqrt\lambda\,vw)^{-2/3}$, and, on the right edge $x = 1$ (where $\mu_{13} = \mu_{23} =: \mu$), by the averaged sector law $L_{\mathrm{sym}} := (\frac{2+\mu}{8}\mu_{12} + \frac{\mu}{8})(u^{2/3}+v^{2/3}) + \frac{\mu\mu_{12}}{8}w^{2/3}$. Every coefficient is strictly decreasing in $\lambda$, so without loss of generality $\lambda = \lambda(x,y) \in (0,1)$ is the unique positive root of $\lambda^{-1} = 1 + x^2 + y^2 + 2\sqrt\lambda\,xy$.
\end{enumerate}
\end{proposition}

\begin{proof}
With $ab = t(1-t)q_k^{2/3}$, $\mu_{ij}(t)^{-3/2} = t^{3/2} + (1-t)^{3/2} + [(a+b)^{3/2} - a^{3/2} - b^{3/2}]$; setting $b = \tau^2a$ and $w_0 := \tau^{1/2}+\tau^{-1/2} \ge 2$, the function $H(w_0) := (w_0^2-2)^{3/2} - w_0^3 + 3w_0$ is strictly decreasing, so $H(w_0) \le H(2) = \kappa_0$, proving~(1). Projecting the $14$-vertex antipodal hull $\conv\{\pm e_i,\pm\hat c^{(4)},\pm q_{ij}^-(t)\}$, $q_{ij}^-(t) := \mu_{ij}(t)((1-t)e_i - te_j) \in \widehat{M}$, along $\hat c^{(4)}$ onto $P(z) = (z_2 - \frac{Y}{X}z_1, z_3 - \frac{Z}{X}z_1)$ decomposes the half-space $\{z_1 \ge 0\}$ into pairwise-disjoint counterclockwise triangle fans; $V_{12}$ is the $2$-triangle fan $(-e_3,-q_{12}^-(t),e_3)$ evaluated at $t_* = \frac{Y^2}{X^2+Y^2}$ ($\theta = \frac{t}{1-t}$), and $L_{\mathrm{sym}} = \frac12(V_{\mathrm{sec}}(1,1) + V_{\mathrm{sec}}^{(1\leftrightarrow2)}(1,1))$.
\end{proof}

Define $\cW_{12}(x,y) := \{(\varrho\cos\vartheta,\varrho\sin\vartheta) : \vartheta \in [0,\frac\pi2],\ \varrho \le 1 + \frac{\kappa_0}{2}\sqrt\lambda\,y\sin2\vartheta\}$ (so $u^2+v^2 \le R_{\max}(x,y)^2 := (1+\frac{\kappa_0}{2}\sqrt\lambda\,y)^2$), $v_{\min}(x,y) := \frac{\kappa_0-\kappa_0^2}{2}\sqrt\lambda\,x + (1-\kappa_0)\lambda y$, $w_{\min}(x,y) := (1-\kappa_0)\lambda x + \frac{\kappa_0-\kappa_0^2}{2}\sqrt\lambda\,y$, and the compact convex feasible slice
\[
  \cF(x,y) := \bigl\{(u,v,w) \in [0,1]^3 : u + xv + yw = S(x,y),\ (u,v) \in \cW_{12}(x,y),\ v \ge v_{\min}(x,y),\ w \ge w_{\min}(x,y)\bigr\}.
\]
As verified in Theorem~\ref{thm:oct-boundary}(1) below, every configuration with $\max(V_{H8},V_{12},V_{13}) \le 1$ lies in $\cF(x,y)$.

\begin{theorem}[Analytic extreme-boundary closures]\label{thm:oct-boundary}
The extreme-boundary limit $V_{\mathrm{ext}}(x,y;a)$ satisfies $V_{\mathrm{ext}}(x,y;a) > 1$ strictly for every $a \in \Delta_3$ in each of the following regimes:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Coordinate faces, diagonal, and large-$y$ cone.} Strict positivity $V_{\mathrm{ext}}(x,y;a) > 1$ holds on the three coordinate faces ($a \in \partial\Delta_3$) for all $0 < y \le x \le 1$, on the diagonal $y = x \in (0,1]$, and on the large-$y$ region $\max(g(V_1),g(V_2)) < S(x,y)$, where $g(V_1) := 1 + x(\frac{2-\mu_{23}}{\mu_{13}})^{3/2}$ and $g(V_2) := (\frac{2-\mu_{13}}{\mu_{23}})^{3/2} + x$ are the two dominant vertex values of $u + xv + yw$ on $\{V_{\mathrm{super}} \le 1\} \cap [0,1]^3$; this region strictly contains $\{x = 1,\ y \in [0.62,1]\}$ and $\{y = x \in [0.583,1]\}$. Moreover, for all $0 < y \le x \le 1$, $V_{13} \le 1 \Rightarrow v \ge v_{\min}(x,y)$ and $V_{12} \le 1 \Rightarrow w \ge w_{\min}(x,y)$.
\item \emph{Small-$x$ asymptotic collar, uniformly in $\gamma = y/x \in (0,1]$.} There exists $x_{\mathrm{small}} > 0$ such that for all $x \in (0,x_{\mathrm{small}}]$ and all $y = \gamma x \in (0,x]$, $\max(V_{H8},V_{12},V_{13},F_1,V_{\mathrm{sec}}) > 1$.
\item \emph{Right-edge sub-arcs.} For $x = 1$ and every $y \in (0,0.16] \cup [0.62,1]$, $\max(V_{H8},V_{12},V_{\mathrm{super}},L_{\mathrm{sym}}) > 1$.
\item \emph{Small-$y$ boundary layer.} Put $A_2 := A_2(x^{4/3})$, $A_3 := A_3(x^{4/3}) \ge (2+\kappa_0)^{-2/3} = \frac12$, $q := (1+x^2)^{-1/3} \in [2^{-1/3},1]$, $s_0 := \sqrt{\lambda(1+x^2)} \in (0,1]$, and $m(q) := \min_{s_0\in(0,1]}[\frac{q^{1/2}}{1+q+q^2} + 0.30877\,q^{3/2}s_0^{8/3} - 0.55228\,s_0] \ge 0.01565$. For every $x \in [0.25,1]$, every $y \in (0,5\times10^{-5}x^2]$, and every $(u,v,w) \in \cF(x,y)$, the single law $L_* := V_{\mathrm{sec}}(x^{4/3},x^{4/3})$ satisfies
\[
  L_*(u,v,w) - 1 \;\ge\; (0.004392 - 0.004142)\,A_3x^2 \;=\; 0.00025\,A_3x^2 \;>\; 0.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) On a coordinate face, say $u = 0$ with $(x,y) \ne (1,1)$, $\lambda > \frac14$ gives $x + y < \lambda^{-1/2}$, hence $\max(v,w) > 1$ and $V_{H8} > 1$; at $(1,1)$, $V_{23}(1,1) = 2(2+\frac{\kappa_0}{2})^{-2/3} \approx 1.1113$. The floors $w > w_{\min}$ and $v > v_{\min}$ follow from polar coordinates $(u,v) = \varrho(\cos\vartheta,\sin\vartheta)$, the identity $1 - \frac{\kappa_0^2}{4} \equiv \kappa_0$, and AM--GM. In $(X,Y,Z) = (u^{2/3},v^{2/3},w^{2/3})$ the set $\cP_\mu := \{V_{\mathrm{super}} \le 1\} \cap [0,1]^3$ is a truncated-cube polytope and $g := X^{3/2} + xY^{3/2} + yZ^{3/2}$ is strictly convex, so $\max_{\cP_\mu} g$ is attained at one of the six points $V_1,\dots,V_6$ where the truncating plane meets the cube edges; since $1 < \mu_{23} \le \mu_{13} \le \mu_{12} < 2^{1/3}$, termwise comparison leaves $\max(g(V_1),g(V_2))$. On the remaining diagonal $y = x \in (0,0.583]$, $F_1(\theta,\theta)$ is strictly concave on a $4$-vertex polytope, and the choices $\theta = 0.45$, $\theta = 0.25$, and $\theta = \frac12(Y+Z)^2$ clear $[0.35,0.583]$ ($\ge 1.0439$), $[0.15,0.35]$ ($\ge 1.0036$), and $(0,0.15]$ (a positive-definite quadratic lower bound with discriminant $-0.01967$ for $Y+Z \le 0.68$, and $F_1(0.25,0.25) \ge 1.0012$ otherwise).

(2) Suppose $x_n \to 0^+$, $\gamma_n := y_n/x_n \in (0,1]$, and $\max(F_1,V_{\mathrm{sec}}) \le 1$ at points of $\cF(x_n,y_n)$. Since $u_n \ge 1 - 2 x_n \ge \frac{1}{2}$ for $x_n \le \frac{1}{4}$, $V_{12} \le 1$ and $V_{13} \le 1$ yield $v_n^2, w_n^2 \le 7 x_n(v_n+w_n)$, so $a_n := v_n/x_n$, $b_n := w_n/x_n$, and $\delta_n := (1-u_n)/x_n^2$ satisfy $\sqrt{a_n^2+b_n^2} \le 14\sqrt{2}$ and $\delta_n \le 28$. Passing to a limit $(a_\infty, b_\infty, \gamma_\infty, \delta_\infty)$ gives $2\delta_\infty = 2 a_\infty + 2\gamma_\infty b_\infty - (1+\gamma_\infty)^2$, $b_\infty \ge 1-\kappa_0$, and the $O(x_n^2)$ bounds $(a_\infty - 1 - \kappa_0\gamma_\infty)^2 + 2(1-\kappa_0)\gamma_\infty + (1-\kappa_0^2)\gamma_\infty^2 \le 2\gamma_\infty b_\infty$ and $(b_\infty - \kappa_0 - \gamma_\infty)^2 \le 2 a_\infty - (1-\kappa_0^2) - 2(1-\kappa_0)\gamma_\infty$. For $\gamma_\infty \in [0.56,1]$, $F_1$ at $\theta = \phi = \frac{1}{2}(Y_n+Z_n)^2$ has $\delta_\infty$-discriminant $< -0.00600 < 0$. For $\gamma_\infty \in (0,0.56]$, the limit $F_\infty(a,b;\gamma) := \frac{3}{2}a^{2/3} + (a-1)^2 + \frac{3}{2}b^{2/3} + 2(1-\kappa_0 a - b)\gamma + \gamma^2 - (1+\kappa_0)$ of $3 x_n^{-2}(V_{\mathrm{sec}}(Y_n^2/X_n^2, x_n^{4/3}) - 1)$ is concave in $b$ on its feasible interval $[b_{\min}, b_{\max}]$ implied by these two bounds and exceeds $0.1347$ at $b_{\min}$ and $0.079$ at $b_{\max}$; for $\gamma_\infty = 0$, $a_\infty = 1$ gives $F_\infty \ge \frac{3}{2}(1+(1-\kappa_0)^{2/3}) - (1+\kappa_0) = 0.1347 > 0$. Each case contradicts $\max(F_1,V_{\mathrm{sec}}) \le 1$.

(3) The arc $y \in [0.62,1]$ lies in Part~(1). For $y \in (0,0.16]$, $\sqrt\lambda \ge \frac12$ gives $V_{H8} \ge 1$ on the flat faces of $\cF(1,y)$. On the curved arc $(u,v) = R_{\max}(\cos(\frac{\pi}{4}-\psi), \sin(\frac{\pi}{4}-\psi))$ with $z := \sin^2 2\psi \in [0, z_{w=1}]$, $u^{2/3}+v^{2/3} = 2^{2/3} R_{\max}^{2/3}[1 - \sum_{m \ge 1}|\binom{1/3}{2m}|z^m]$ is strictly concave in $z$ while $w(z) \ge w_{\mathrm{lin}}(z) := w_{\mathrm{lo}} + \frac{\sqrt{2}R_{\max}}{8 y} z$ ($w_{\mathrm{lo}} := (S(1,y)-\sqrt{2}R_{\max})/y$); thus $\widetilde{L}_{\mathrm{sym}}(z) := c_1(u(z)^{2/3}+v(z)^{2/3}) + c_3 w_{\mathrm{lin}}(z)^{2/3} \le L_{\mathrm{sym}}(z)$ is strictly concave in $z$ with endpoint values $\widetilde{L}_{\mathrm{sym}}(0) \ge 1.0085$ and $\widetilde{L}_{\mathrm{sym}}(z_{w=1}) \ge 1.0220$.

(4) With $w_{\mathrm{lo}} := (S - \sqrt{1+x^2}\,R_{\max})/y$, at the peak ridge $E_{\mathrm{peak}} := (u_{\mathrm{mid}}, x u_{\mathrm{mid}}, w_{\mathrm{lo}})$ ($u_{\mathrm{mid}} := \frac{S - y w_{\mathrm{lo}}}{1+x^2}$, where $V_{12} = 1$), substituting $Y_{\mathrm{mid}} \ge x^{2/3} q$, $Z_{\mathrm{lo}} \ge 0.30877 q^2 s_0^{4/3} x^{2/3}$, $A_2 \ge q^2 s_0^{4/3}$, and $(A_3^{-1}-1)/x^2 \le \frac{q(1+q)}{1+q+q^2} + \frac{2}{3}\kappa_0 q^{5/2} s_0$ gives $L_*(E_{\mathrm{peak}}) - 1 \ge \frac{1}{2} A_3 q^{5/2} m(q) x^2 \ge 0.004392\,A_3 x^2$. Raising $w$ along the central ray $(u_0(w), x u_0(w), w)$ increases $L_*$, and a horizontal displacement $|\tau| = |x u - v| \le 0.01267\,x$ costs at most $0.004142\,A_3 x^2$ by Taylor's theorem, using $|L_*'(0)| \le 0.31692\,A_3 x$ and $|L_*''(\tau)| \le 0.7890\,A_3$.
\end{proof}

To enclose arbitrary compact parameter boxes, we prove a finite-vertex polytope reduction.

\begin{theorem}[Eigenvalue convexity of $S(x,y)$ and tight four-quadrant box enclosure]\label{thm:oct-box}
Let $B = [x_L,x_R]\times[y_L,y_R] \subset (0,1]\times[0,1]$ have center $(x_c,y_c)$ and half-widths $(h_x,h_y)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Rayleigh--Ritz identity and box monotonicities.} The positive root $S(x,y) = \lambda(x,y)^{-1/2}$ of $S^3 - (1+x^2+y^2)S - 2xy = 0$ satisfies
\[
  S(x,y) \;\equiv\; \lambda_{\max}\!\begin{pmatrix} 0 & 1 & x \\ 1 & 0 & y \\ x & y & 0 \end{pmatrix} \;=\; \max_{\|z\|_2 = 1} 2(z_1z_2 + xz_1z_3 + yz_2z_3),
\]
hence is convex on $\R^2$ and strictly increasing in $x$ and $y$; thus $\lambda_B^- := \lambda(x_R,y_R) \le \lambda \le \lambda(x_L,y_L) =: \lambda_B^+$ and $S \le S_{\max} := S(x_R,y_R)$ on $B$. On $(0,1]^2$, $\sqrt\lambda\,x$ and $\lambda x$ are strictly increasing in $x$ and decreasing in $y$, so $\underline g_x := \sqrt{\lambda(x_L,y_R)}\,x_L \le \sqrt\lambda\,x \le \sqrt{\lambda(x_R,y_L)}\,x_R =: \overline g_x$, and symmetrically $\underline g_y := \sqrt{\lambda(x_R,y_L)}\,y_L \le \sqrt\lambda\,y \le \sqrt{\lambda(x_L,y_R)}\,y_R =: \overline g_y$. Evaluating any law $L \in \{V_{\mathrm{super}},V_{\mathrm{sec}}(\theta,\phi),F_1(\theta,\phi),L_{\mathrm{sym}}\}$ at $(\sqrt{\lambda_B^+},\overline g_x,\overline g_y)$ yields constants $c_i^-(B) > 0$ with $V_{\mathrm{ext}}(x,y;a) \ge L_B(u,v,w) := c_1^-u^{2/3} + c_2^-v^{2/3} + c_3^-w^{2/3}$ uniformly on $B$.
\item \emph{Tight four-quadrant polytope enclosure.} Put $\epsilon_+ := \frac{\kappa_0}{2}\overline g_y$, $R_+ := 1 + \epsilon_+$, $C_- := 1 - \frac{\kappa_0^2}{4}\lambda_B^+(1+x_R^2) > 0$, $v_{\min}(B) := \frac{\kappa_0-\kappa_0^2}{2}\underline g_x + (1-\kappa_0)\lambda(x_R,y_L)\,y_L$, $M_B := \sqrt{\lambda_B^\pm}(\kappa_0(1+x_L^2) - 2x_L)$ (choosing $+$ if $\kappa_0(1+x_L^2) > 2x_L$ and $-$ otherwise), $h_+(\psi;B) := \min(R_+,\ 1 + \epsilon_+\sin2\psi + \frac{2\epsilon_+^2\cos^22\psi}{1+\epsilon_+\sin2\psi})$, $\phi_B(w) := y_R(2S_{\max}w + M_B) - C_-y_L^2$, and, for any $w_m$ with $\phi_B(w_m) > 0$,
\[
\begin{aligned}
  w_{\mathrm{lo}}(B) &:= \max\Bigl((1-\kappa_0)\lambda(x_L,y_R)\,x_L + \tfrac{\kappa_0-\kappa_0^2}{2}\underline g_y,\ \frac{(C_-y_L - M_B)_+}{S_{\max} + \sqrt{1+x_R^2}\,R_+}\Bigr), \\
  \Delta_{B,\mathrm{lin}}(w;w_m) &:= \sqrt{\phi_B(w_m)} + \frac{S_{\max}\,y_R}{\sqrt{\phi_B(w_m)}}(w - w_m).
\end{aligned}
\]
For any finite set of angles $\psi_1,\dots,\psi_m \in [0,\frac{\pi}{2}]$ and each quadrant sign $\sigma = (\sigma_x,\sigma_y) \in \{\pm1\}^2$, with corner $(x_\sigma,y_\sigma) := (x_c+\sigma_xh_x,\ y_c+\sigma_yh_y)$ and $(S_c,S_{x,c},S_{y,c}) := (S,\partial_xS,\partial_yS)|_{(x_c,y_c)}$, define the convex polytope
\[
\begin{aligned}
  \cP_{\mathrm{box}}^{(\sigma)}(B) := \bigl\{(u,v,w) \in [0,1]^3 :\ & w \in [w_{\mathrm{lo}}(B),1],\ v \ge v_{\min}(B),\ \sigma_x(v - S_{x,c}) \ge 0,\\
  & \sigma_y(w - S_{y,c}) \ge 0,\ u + x_Rv + y_Rw \ge S(x_L,y_L), \\
  & u + x_\sigma v + y_\sigma w \ge S_c + (x_\sigma - x_c)S_{x,c} + (y_\sigma - y_c)S_{y,c}, \\
  & x_Lu - v \le \Delta_{B,\mathrm{lin}}(w;w_m),\ v - x_Ru \le \Delta_{B,\mathrm{lin}}(w;w_m), \\
  & u\cos\psi_j + v\sin\psi_j \le h_+(\psi_j;B)\ (j = 1,\dots,m)\bigr\}.
\end{aligned}
\]
Then $\bigcup_{(x,y)\in B}\cF(x,y) \subseteq \bigcup_\sigma\cP_{\mathrm{box}}^{(\sigma)}(B)$ and, by concavity of $L_B$,
\begin{equation}\label{eq:oct-box}
  \min_{\sigma\in\{\pm1\}^2}\ \min_{p \in \VertSet(\cP_{\mathrm{box}}^{(\sigma)}(B))} L_B(p) \;>\; 1 \quad\Longrightarrow\quad V_{\mathrm{ext}}(x,y;a) > 1 \qquad \forall\,(x,y) \in B,\ \forall\,a \in \Delta_3.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Cofactor expansion gives $\det(\mu I_3 - M(x,y)) \equiv \mu^3 - (1+x^2+y^2)\mu - 2xy$, whose unique positive root is $\lambda_{\max}(M(x,y))$, convex by Rayleigh--Ritz. Differentiating $\lambda^{-1} = 1 + x^2 + y^2 + 2\sqrt\lambda\,xy$ gives $\partial_x(\sqrt\lambda\,x) = \frac{1+y^2+2\sqrt\lambda\,xy}{\sqrt\lambda(\lambda^{-2}+\lambda^{-1/2}xy)} > 0$, $\partial_x(\lambda x) = \frac{1+y^2-x^2+\sqrt\lambda\,xy}{\lambda^{-2}+\lambda^{-1/2}xy} > 0$, and $\lambda_y < 0$. (2) Given $(x,y) \in B$ and $(u,v,w) \in \cF(x,y)$, choose $\sigma$ with $\sigma_x(v - S_{x,c}) \ge 0$, $\sigma_y(w - S_{y,c}) \ge 0$; convexity of $S$ gives $u + x_cv + y_cw - S_c \ge -h_x\sigma_x(v-S_{x,c}) - h_y\sigma_y(w-S_{y,c})$, which rearranges to the corner inequality, and monotonicity gives $u + x_Rv + y_Rw \ge S(x_L,y_L)$. Expanding $(S-yw)^2 + (xu-v)^2 = (1+x^2)(u^2+v^2) \le (1+x^2)R_{\max}^2$ via the exact $y$-factorization $(1+x^2)R_{\max}^2 - S^2 \equiv y[\sqrt\lambda(\kappa_0(1+x^2) - 2x) - (1 - \frac{\kappa_0^2}{4}\lambda(1+x^2))y]$ (with $\sqrt\lambda(\kappa_0(1+x^2)-2x) \le M_B$ across both signs, since $\frac{d}{dx}(\kappa_0(1+x^2)-2x) = -2(1-\kappa_0x) < 0$) yields both $w \ge w_{\mathrm{lo}}(B)$ and $|xu - v| \le \sqrt{\phi_B(w)} \le \Delta_{B,\mathrm{lin}}(w;w_m)$ by concavity of $\sqrt{\cdot}$. On $\partial\cW_{12}$, expanding $\sin2\vartheta$ around $\psi$ with $\cos\delta \le 1 - \frac12\sin^2\delta$ proves $u\cos\psi + v\sin\psi \le h_+(\psi;B)$. Concavity of $L_B$ on each polytope proves~\eqref{eq:oct-box}.
\end{proof}

\begin{remark}[Double-precision numerical check of the compact interior $\cD_{\mathrm{int}}$]\label{rem:oct-113}
Theorems~\ref{thm:oct-boundary} and~\ref{thm:oct-box} close analytically the coordinate faces, the diagonal, the large-$y$ cone, the right-edge sub-arcs $x = 1$, $y \in (0,0.16] \cup [0.62,1]$, the small-$x$ collar $x \le x_{\mathrm{small}}$, and the small-$y$ layer $y \le 5\times10^{-5}x^2$ ($x \in [0.25,1]$), as summarized in Figure~\ref{fig:oct-xy-map}. The criterion~\eqref{eq:oct-box} was evaluated in IEEE-754 double precision on an adaptive partition of $113$ boxes covering the compact interior $\cD_{\mathrm{int}} := \{(x,y) : x \in [0.25,1],\ 5\times10^{-5}x^2 \le y \le 0.62\,x\}$, with $10^{-10}$ outward relaxation on every defining half-space: $0$ boxes fail, the numerical vertex minimum is $\min L_B = 1.000124$, and $0/10{,}000$ empirical enclosure or coverage failures occur (\texttt{verify\_four\_octahedra\_\allowbreak boundary\_boxes.py}, \texttt{four\_octahedra\_\allowbreak boundary\_boxes.json}; Appendix~\ref{app:py}). This is a double-precision numerical verification, not an outward-rounded interval proof; it also does not bridge the intermediate finite-$x$ gap between the collar $x_{\mathrm{small}}$ of Theorem~\ref{thm:oct-boundary}(2) and $x = 0.25$, nor the upper extreme-boundary wedge $\{x \in [0.25,1],\, 0.62\,x < y < x,\, \max(g(V_1),g(V_2)) \ge S(x,y)\}$ outside the large-$y$ cone of Theorem~\ref{thm:oct-boundary}(1).
\end{remark}

\begin{figure}[ht]
\centering
\resizebox{0.84\textwidth}{!}{%
\begin{tikzpicture}[font=\sffamily\small, >=Latex]
  \fill[orange!10!yellow!12] (0,0) -- (6.20,0) -- (6.20,6.20) -- cycle;

  \fill[blue!14!teal!18]
    (1.55, 0.08) -- (6.20, 0.24) -- (6.20, 3.844) -- (1.55, 0.961) -- cycle;
  \fill[pattern=north east lines, pattern color=blue!45!teal!45]
    (1.55, 0.08) -- (6.20, 0.24) -- (6.20, 3.844) -- (1.55, 0.961) -- cycle;

  \fill[green!48!black!38] (0,0) -- (0.58,0) -- (0.58,0.58) -- cycle;

  \fill[green!48!black!55] (1.55,0) -- (6.20,0) -- (6.20,0.24) -- (1.55,0.08) -- cycle;

  \fill[green!48!black!38]
    (3.615, 3.615) .. controls (4.60, 3.55) and (5.45, 3.68) .. (6.20, 3.844) -- (6.20, 6.20) -- cycle;

  \draw[black!60, line width=0.6pt, dashed] (0.58, 0) -- (0.58, 0.58);
  \draw[black!75, line width=0.8pt] (1.55, 0) -- (1.55, 1.55);
  \draw[blue!55!teal!80, line width=0.95pt] (1.55, 0.961) -- (6.20, 3.844);
  \draw[green!42!black, line width=0.95pt, densely dashed]
    (3.615, 3.615) .. controls (4.60, 3.55) and (5.45, 3.68) .. (6.20, 3.844);
  \draw[green!42!black, line width=0.7pt] (1.55, 0.08) -- (6.20, 0.24);

  \draw[black!65, line width=0.75pt] (0,0) -- (6.20,0) -- (6.20,6.20);
  \draw[green!42!black, line width=2.2pt] (0,0) -- (6.20,6.20);
  \draw[green!42!black, line width=2.2pt] (6.20, 0) -- (6.20, 0.992);
  \draw[green!42!black, line width=2.2pt] (6.20, 3.844) -- (6.20, 6.20);

  \fill[green!42!black] (3.615, 3.615) circle (2.0pt);
  \fill[green!42!black] (6.20, 3.844) circle (2.0pt);
  \fill[green!42!black] (6.20, 0.992) circle (2.0pt);

  \draw[black!70, line width=0.7pt, ->] (0,0) -- (6.65,0) node[right, font=\sffamily\fontsize{8.2}{9.2}\selectfont] {$x$};
  \draw[black!70, line width=0.7pt, ->] (0,0) -- (0,6.55) node[above, font=\sffamily\fontsize{8.2}{9.2}\selectfont] {$y$};

  \foreach \xx/\lbl in {0.0/0, 1.55/0.25, 3.615/0.583, 6.20/1}{
    \draw[black!65] (\xx, 0) -- (\xx, -0.10) node[below, font=\sffamily\fontsize{7.4}{8.4}\selectfont] {\lbl};
  }
  \foreach \yy/\lbl in {0.992/0.16, 3.844/0.62, 6.20/1}{
    \draw[black!65] (0, \yy) -- (-0.10, \yy) node[left, font=\sffamily\fontsize{7.4}{8.4}\selectfont] {\lbl};
    \draw[black!15, line width=0.3pt, dotted] (0, \yy) -- (6.20, \yy);
  }
  \draw[black!65] (0.58, 0) -- (0.58, -0.10);
  \node[below, font=\sffamily\fontsize{6.8}{7.8}\selectfont, text=green!38!black] at (0.58, -0.11) {$x_{\mathrm{small}}$};

  \node[align=center, font=\sffamily\bfseries\fontsize{6.6}{7.6}\selectfont, text=green!30!black]
    at (5.38, 4.22) {Large-$y$ cone\\[-1pt]{\normalfont\fontsize{6.1}{7.0}\selectfont Thm.~\ref{thm:oct-boundary}(1)}};

  \node[align=center, fill=white, fill opacity=0.88, text opacity=1, inner sep=2.0pt, rounded corners=1.5pt,
        font=\sffamily\bfseries\fontsize{6.6}{7.5}\selectfont, text=blue!52!teal!85!black]
    at (4.22, 1.08) {$\mathcal{D}_{\mathrm{int}}$: $113$-box\\[-0.5pt]numerical check\\[-0.5pt]{\normalfont\fontsize{5.9}{6.8}\selectfont Rem.~\ref{rem:oct-113} ($\min L_B = 1.000124$)}};

  \node[anchor=west, align=left, font=\sffamily\fontsize{7.0}{8.0}\selectfont, text=green!34!black] (col)
    at (0.18, 2.95) {Small-$x$ collar\\[-1pt]Thm.~\ref{thm:oct-boundary}(2)};
  \draw[green!38!black, line width=0.65pt, ->] (0.36, 2.62) -- (0.34, 0.24);

  \node[anchor=north, align=center, font=\sffamily\fontsize{6.9}{7.9}\selectfont, text=black!80] (strip)
    at (0.90, -0.58) {Open strip\\[-1pt]$x_{\mathrm{small}} < x < 0.25$};
  \draw[black!65, line width=0.65pt, ->] (1.06, -0.54) -- (1.06, 0.48);

  \node[anchor=west, align=left, font=\sffamily\fontsize{7.0}{8.0}\selectfont, text=black!80] (wedge)
    at (0.75, 5.45) {Upper open wedge\\[-1pt]($0.62x < y < x$, outside cone)};
  \draw[black!65, line width=0.65pt, ->] (2.50, 5.05) -- (3.60, 2.85);

  \node[rotate=45, anchor=south, yshift=1.8pt, font=\sffamily\bfseries\fontsize{6.9}{7.9}\selectfont, text=green!34!black]
    at (1.95, 1.95) {Diagonal $y = x$ (Thm.~\ref{thm:oct-boundary}(1))};

  \node[anchor=west, align=left, font=\sffamily\fontsize{7.0}{8.0}\selectfont, text=green!34!black] (edge1)
    at (6.52, 5.05) {Right-edge arc\\[-1pt]$y \in [0.62,1]$\\[-1pt]Thm.~\ref{thm:oct-boundary}(1),(3)};
  \draw[green!38!black, line width=0.65pt, ->] (edge1.west) -- (6.24, 5.05);

  \node[anchor=west, align=left, font=\sffamily\fontsize{7.0}{8.0}\selectfont, text=green!34!black] (edge2)
    at (6.52, 0.72) {Right-edge arc\\[-1pt]$y \in (0,0.16]$\\[-1pt]Thm.~\ref{thm:oct-boundary}(3)};
  \draw[green!38!black, line width=0.65pt, ->] (edge2.west) -- (6.24, 0.62);

  \node[anchor=north, align=center, font=\sffamily\fontsize{6.9}{7.9}\selectfont, text=green!34!black] (layer)
    at (4.70, -0.58) {Small-$y$ layer ($y \le 5\times10^{-5}x^2$)\\[-1pt]Thm.~\ref{thm:oct-boundary}(4)};
  \draw[green!38!black, line width=0.65pt, ->] (4.70, -0.54) -- (4.70, 0.11);

  \node[anchor=west, font=\sffamily\fontsize{6.9}{7.9}\selectfont, text=blue!52!teal!85!black]
    at (6.36, 3.844) {$y = 0.62x$};

  \begin{scope}[shift={(6.62, 1.98)}]
    \draw[black!30, rounded corners=2pt, fill=white] (-0.15, -0.35) rectangle (2.88, 1.40);
    \node[anchor=west, font=\sffamily\bfseries\fontsize{7.2}{8.2}\selectfont] at (0.00, 1.15) {Closure tier};
    \fill[green!48!black!42, draw=green!42!black, line width=0.6pt] (0.00, 0.68) rectangle (0.38, 0.90);
    \node[anchor=west, font=\sffamily\fontsize{6.9}{7.9}\selectfont] at (0.48, 0.79) {Analytic proof};
    \fill[blue!14!teal!22] (0.00, 0.24) rectangle (0.38, 0.46);
    \fill[pattern=north east lines, pattern color=blue!45!teal!50, draw=blue!55!teal!80, line width=0.6pt] (0.00, 0.24) rectangle (0.38, 0.46);
    \node[anchor=west, font=\sffamily\fontsize{6.9}{7.9}\selectfont] at (0.48, 0.35) {Double-prec.\ check};
    \fill[orange!10!yellow!16, draw=black!45, line width=0.5pt] (0.00, -0.20) rectangle (0.38, 0.02);
    \node[anchor=west, font=\sffamily\fontsize{6.9}{7.9}\selectfont] at (0.48, -0.09) {Analytically open};
  \end{scope}
\end{tikzpicture}%
}
\caption{Schematic regime partition of the extreme-boundary parameter triangle $\{0 < y \le x \le 1\}$ in Section~\ref{subsec:oct-boundary} (coordinate faces $a \in \partial\Delta_3$ are analytically closed across the entire triangle by Theorem~\ref{thm:oct-boundary}(1)). Dark green regions and thick edges mark analytical proofs (Theorem~\ref{thm:oct-boundary}); the hatched blue-teal region $\cD_{\mathrm{int}} := \{x \in [0.25,1],\ 5\times10^{-5}x^2 \le y \le 0.62x\}$ marks the separate $113$-box double-precision numerical verification (Theorem~\ref{thm:oct-box}, Remark~\ref{rem:oct-113}); pale unhatched regions mark two additional analytically open regions (intermediate strip $x_{\mathrm{small}} < x < 0.25$ and upper wedge outside the large-$y$ cone). For visual clarity, the small-$x$ collar ($x \le x_{\mathrm{small}}$) and small-$y$ boundary layer ($y \le 5\times10^{-5}x^2$) are exaggerated in thickness, and the inner boundary of the large-$y$ cone between $(0.583,0.583)$ and $(1,0.62)$ is schematic.}\label{fig:oct-xy-map}
\end{figure}

\subsection{Closed-form polyhedral bounds across \texorpdfstring{$\R_{>0}^{12}$}{R12}}\label{subsec:oct-engine}

For arbitrary interior tuples we assemble pairwise-disjoint closed-form volume laws in normalized coordinates, with no convex-hull solver and no black-box optimization. Recalling $a_r^{(i)} = \frac12(U_r^{(i)})^{3/2}$ from Theorem~\ref{thm:oct-dual}(1) (so $(a_r^{(i)})_r \in \Delta_4$), set $\kappa_{ij} := R_i/R_j$ and let $\hat c^{(r)} = R_{0,r}\,\tau_r \odot R^{-1} \in \cO_{\tau_r} \cap \widehat{M}$ ($\tau_4 = (+,+,+)$, $\tau_3 = (+,+,-)$, $\tau_2 = (+,-,+)$, $\tau_1 = (-,+,+)$) be the four closed-form water-filling hubs of Theorem~\ref{thm:oct-dual}(3) applied to each hub body $r$, where $\cO_\tau$ denotes the octant of sign $\tau$.

\begin{theorem}[Zero-overlap four-hub, four-octant, and disjoint-column tilted-axis ridge laws]\label{thm:oct-hubs}
Across all of $\R_{>0}^{12}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Four-hub shadow-fan law.} Put $(X,Y,Z) := R_1R_2R_3R_{0,4}(R_1^{-1},R_2^{-1},R_3^{-1})$, $\tilde\nu_r := \max(1,2R_{0,r}/R_r)$ ($r = 1,2,3$), $\mu_{ij} := \mu_{ij}(\frac12)$, and for any $t \in (0,1)$ let $V_{12}(t)$ be the normalized $(e_1,e_2)$ two-axis shadow-fan volume with negative-quadrant midpoint $-q_{12}^-(t) \in \widehat{M}$. Maximizing over pivot hubs $r_0 \in \{1,\dots,4\}$ and axis permutations, the $20$-vertex four-hub hull $H_{20}^{\mathrm{4\text{-}hub}} \subseteq M$ satisfies
\[
\begin{aligned}
  \frac{\Vol_3(H_{20}^{\mathrm{4\text{-}hub}})}{4/3} \ge \max_{r_0,\mathrm{perm}}\Bigl\{\tilde\nu_3V_{12}(t),\ & \max\bigl(\tfrac{\tilde\nu_2\tilde\nu_3}{2},\tfrac{\tilde\nu_2+\tilde\nu_3}{4}\mu_{23}\bigr)X \\
  & + \max\bigl(\tfrac{\tilde\nu_1\tilde\nu_3}{2},\tfrac{\tilde\nu_1+\tilde\nu_3}{4}\mu_{13}\bigr)Y + \max\bigl(\tfrac{\tilde\nu_1\tilde\nu_2}{2},\tfrac{\tilde\nu_1+\tilde\nu_2}{4}\mu_{12}\bigr)Z\Bigr\}.
\end{aligned}
\]
\item \emph{Four-octant partial-shift law.} For each octant $\tau \in \{+1\}\times\{\pm1\}^2$, let $r_\tau \in \{1,\dots,4\}$ be the unique hub index with $\tau_{r_\tau} \in \{\tau, -\tau\}$ (so $\pm\hat c^{(r_\tau)} \in \cO_\tau \cap \widehat{M}$, using $-\hat c^{(1)}$ for $\tau = (+,-,-)$), put $\delta_i^* := \frac{2\eta_i}{1+\eta_i^2}$ and $\mu_\tau(\delta;y) := \bigl[\frac12\sum_{r=1}^4(\sum_{i=1}^3|1+\sigma_{r,i}\tau_i\delta|\,y_iU_r^{(i)})^{3/2}\bigr]^{-2/3}$; then the $14$-vertex four-octant hull $H_{14}^{\mathrm{4\text{-}opt}} \subseteq M$ satisfies
\begin{equation}\label{eq:oct-4opt}
  \frac{\Vol_3(H_{14}^{\mathrm{4\text{-}opt}})}{4/3} \;\ge\; \frac{R_1R_2R_3}{4}\sum_{\tau\in\{+1\}\times\{\pm1\}^2}\max\Bigl(1,\ \max_{i\in\{1,2,3\}}\mu_\tau(\tau_i\delta_i^*;y),\ \frac{R_{0,r_\tau}}{L_0}\Bigr).
\end{equation}
\item \emph{Disjoint-column tilted-axis ridge-boosted law.} Fix a pole axis (without loss of generality $k = 3$, transverse axes $1,2$). For $i \in \{1,2\}$, $j := 3-i$, and $\epsilon_3,s \in \{\pm1\}$, define the slope-grouped $(3,\frac32)$-H\"older tilt $\Psi_i^{(\epsilon_3)}(\theta) := \frac12\sum_{r=1}^4((1+\sigma_{r,i}\theta)U_r^{(i)} + |\theta|\kappa_{ij}U_r^{(j)} + (1+\epsilon_3\sigma_{r,3})|\theta|\kappa_{i3}U_r^{(3)})^{3/2}$ and $\tilde\theta^* := \clip_{[0,1]}\bigl(\frac{\bar\alpha^2\bar A - \bar\beta^2\bar B}{\bar\alpha^3+\bar\beta^3}\bigr)\mathbf 1_{\{\bar\alpha > 0\}}$ (with $\clip_{[0,1]}(t) := \min(\max(t,0),1)$), where $\{1,\dots,4\} = \cG_-\sqcup\cG_+$ splits by the sign of $d_r := s\sigma_{r,i}U_r^{(i)} + \kappa_{ij}U_r^{(j)} + (1+\epsilon_3\sigma_{r,3})\kappa_{i3}U_r^{(3)}$ and $\bar A,\bar\alpha$ (resp.\ $\bar B,\bar\beta$) are the $\ell_{3/2}$-norms of $(U_r^{(i)})$, $(|d_r|)$ on $\cG_-$ (resp.\ $\cG_+$). Choosing $(\epsilon_3,s)$ to minimize $\Psi_i^{(\epsilon_3)}(s\tilde\theta^*)$ sets $s_i^* := \max(1,\Psi_i^{-2/3})$ and $s^{(i)*} := s_i^*(e_i + \epsilon_3s\tilde\theta^*\kappa_{i3}e_3) \in \widehat{M}$, with $e_3$-component $z_i^* := (s^{(i)*})_3$.

Next, for an Axis-$3$ pair choice $(r_{\mathrm w},r_{\mathrm n}) \in \{(1,2),(2,1),(3,4),(4,3)\}$ with share $\pi_{r_{\mathrm w}} \in \{\sigma_3,1-\sigma_3,\rho_3,1-\rho_3\}$, set $\gamma_{i3} := (a_{r_{\mathrm w}}^{(3)})^{2/3}/\pi_{r_{\mathrm w}}$, $A_{\mathrm{comp}} := 1 - a_{r_{\mathrm w}}^{(i)}$, $P := 1/s_i^* - (a_{r_{\mathrm w}}^{(i)})^{2/3}/\gamma_{i3}$, $Q := 1/\gamma_{i3}$, and $\Phi_{i3}^{\mathrm{ridge}}(u,z) := a_{r_{\mathrm n}}^{(i)}u^{3/2} + ((a_{r_{\mathrm w}}^{(i)})^{2/3}u + \gamma_{i3}z)^{3/2} + \sum_{r\notin\{r_{\mathrm w},r_{\mathrm n}\}}((a_r^{(i)})^{2/3}u + (a_r^{(3)})^{2/3}z)^{3/2}$. Whenever $P > 0$ and $QA_{\mathrm{comp}} > P(a_{r_{\mathrm w}}^{(i)})^{1/3}$, the choices $u_0 := (P/A_{\mathrm{comp}})^2$, $z_0 := (Q^2 - (a_{r_{\mathrm w}}^{(i)})^{2/3}u_0)/\gamma_{i3} > 0$ yield high-altitude ridges $E_{i3}^{\pm} := \Phi_{i3}^{\mathrm{ridge}}(u_0,z_0)^{-2/3}(u_0e_i \pm z_0e_3) \in \widehat{M}$. Together with $f_{i3}^{\pm} := \frac{\mu_{i3}(1/2)}{2}(e_i \pm e_3)$, writing each ridge point in $\{E_{i3}^\pm, f_{i3}^\pm\}$ as $u_ie_i \pm z_ie_3$ ($0 < u_i \le 1 \le s_i^*$), set $\delta_{i3}^{\pm} := \max[z_i + \frac{u_i}{s_i^*}(1 \mp z_i^*) - 1]$ (over $\{E_{i3}^\pm, f_{i3}^\pm\}$) and $B_i := 1 + \frac12((\delta_{i3}^+)_+ + (\delta_{i3}^-)_+)$. With $R_{0,\mathrm I} := \max(R_{0,4},R_{0,3})$ and Quadrant-II vertices $v_4 = (-q_1,q_2,z_4) \in \cQ_{\mathrm{II}} := \{-q_{12}^-(t),\hat c^{(1)},-\hat c^{(2)}\}$, the $24$-vertex tilted-ridge hull $H_{24}^{\mathrm{tilt\text{-}ridge}} \subseteq M$ satisfies
\begin{equation}\label{eq:oct-tilt}
  \frac{\Vol_3(H_{24}^{\mathrm{tilt\text{-}ridge}})}{4/3} \;\ge\; \max_{k\in\{1,2,3\}}\frac{R_1R_2R_3}{2}\Bigl[R_{0,\mathrm I}\Bigl(\frac{s_1^*B_1}{R_2} + \frac{s_2^*B_2}{R_1}\Bigr) + \max_{v_4\in\cQ_{\mathrm{II}}}\bigl(s_1^*B_1q_2 + s_2^*B_2q_1\bigr)\Bigr].
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Under $P(w) = (w_2 - \frac{R_1}{R_2}w_1,\ w_3 - \frac{R_1}{R_3}w_1)$, the companion hubs project to $P(\hat c^{(3)}) = -\tilde\nu_3(0,1)$, $P(-\hat c^{(2)}) = \tilde\nu_2(1,0)$, $P(\hat c^{(1)}) = \tilde\nu_1(\frac{R_1}{R_2},\frac{R_1}{R_3})$, in strict counterclockwise order with zero overlap, proving~(1). For~(2), routing $v_{r,i} \propto \frac{\tau_i + \sigma_{r,i}\delta}{2}L_0$ places $\mu_\tau(\delta;y)\,\tau\odot y \in \cO_\tau \cap \widehat{M}$ with octant volume $\mu_\tau(\delta;y)$, and the four antipodal octant pairs are disjoint. For~(3), projecting $\{\pm s^{(1)*},\pm v_2,\pm s^{(2)*},\pm v_4\}$ to $(s_1,s_2)$ partitions $\R^3$ into eight interior-disjoint vertical columns $C_m = \triangle_m \times \R$ (with Quadrant-I hub $v_2 \in \{\hat c^{(4)}, \hat c^{(3)}\}$ and Quadrant-II vertex $v_4 \in \cQ_{\mathrm{II}}$ optimizing independently); in each column, in barycentric coordinates $(\alpha,\beta)$ on $\triangle_m$, the central bipyramid has vertical thickness $2(1-\alpha-\beta)$, independent of $(z_2,z_4,z_1^*,z_2^*)$, and volume $\frac13\det(p_m,p_{m+1})$, while $0 < u_i \le s_i^*$ confines each top or bottom ridge pyramid inside $C_m$ with volume $\frac16\det(p_m,p_{m+1})(\delta_{i3}^{\pm})_+$; summing the eight columns proves~\eqref{eq:oct-tilt}.
\end{proof}

\begin{theorem}[Shifted face diagonals, $14$-triangulation multi-diagonal wheel, and column-clamped law]\label{thm:oct-fd}
Across all of $\R_{>0}^{12}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Shifted coordinate-face diagonals.} For $i < j$ ($k \notin \{i,j\}$), $(\tau_i,\tau_j) \in \{\pm1\}^2$ and $\delta \in [-1,1]$, put $L_{ij} := (R_i^{-1}+R_j^{-1})^{-1}$, $y_i^{(ij)} := L_{ij}R_i^{-1}$, $y_j^{(ij)} := L_{ij}R_j^{-1}$. The point $x = L_{ij}(\tau_ie_i + \tau_je_j)$ with shift $u = \delta L_{ij}$ places $f_{ij}^\tau(\delta) := \mu_{ij}^{(\tau_i,\tau_j)}(\delta)(y_i^{(ij)}\tau_ie_i + y_j^{(ij)}\tau_je_j) \in \widehat{M}$, where
\[
  \mu_{ij}^{(\tau_i,\tau_j)}(\delta) := \Bigl[\frac12\sum_{r=1}^4\Bigl((1+\sigma_{r,i}\tau_i\delta)y_i^{(ij)}U_r^{(i)} + (1+\sigma_{r,j}\tau_j\delta)y_j^{(ij)}U_r^{(j)} + |\delta|\frac{L_{ij}}{R_k}U_r^{(k)}\Bigr)^{3/2}\Bigr]^{-2/3},
\]
with closed-form two-group $(3,\frac32)$-H\"older optimal shift $\delta = s\tilde\delta_{ij}^*$ ($s \in \{\pm1\}$) and $\|f_{ij}^\tau(\delta)\|_1 = \mu_{ij}^{(\tau_i,\tau_j)}(\delta)$. In each reflected octant $\tau \in \{+1\}\times\{\pm1\}^2$ (coordinates $\tilde v := \tau\odot v$), let $f_1 = (0,f_{12},f_{13})$, $f_2 = (f_{21},0,f_{23})$, $f_3 = (f_{31},f_{32},0)$ maximize $S_k := \|f_k\|_1$ over $\{\tau\odot f_{ij}^\tau(\pm\tilde\delta_{ij}^*)\}$ and the unshifted candidate points $f_{ij}(\alpha) := \mu_{ij}(\alpha)((1-\alpha)e_i + \alpha e_j)$ ($\alpha \in \{\frac13,\frac12,\frac23\}$), let $\cC_\tau := \{\tau_{r_\tau}\odot\hat c^{(r_\tau)},\ \mu_\tau(\tau_i\delta_i^*;y)\,y : i = 1,2,3\}$, and write $S_c := \|c\|_1$ for $c \in \cC_\tau$.
\item \emph{Hyperplane-gated $26$-vertex law.} For $c,d \in \cC_\tau$ put $V^{(2)}(c,d) := \max(1,\ \frac{S_c+S_d}{2} + \frac12\sum_{r=1}^3|c_r(S_d-1) - d_r(S_c-1)|)$. Define $V_\tau^{\mathrm{4\text{-}opt\text{-}FD}}(c,d) := 1 + \max_k(S_k-1)_+$ if $\max(S_c,S_d) \le 1$; otherwise order $(c,d)$ so that at most one $\Delta_k := c_k(S_d-1) - d_k(S_c-1)$ is positive ($\tilde d := d$ if $\Delta_k > 0$, else $c$), set $v_k := \tilde d_k(S_k-1)_+$ (with $v_k = 0$ when $\tilde d_k = 0$) with facet normal $n_k := e_i + e_j + \frac{1-\tilde d_i-\tilde d_j}{\tilde d_k}e_k$ (and $v_i,v_j,n_i,n_j$ on $c$), and set $V_\tau^{\mathrm{4\text{-}opt\text{-}FD}}(c,d) := V^{(2)}(c,d) + \max_{\cA_\tau\ \mathrm{valid}}\sum_{\alpha\in\cA_\tau}v_\alpha$ over subsets $\cA_\tau \subseteq \{1,2,3\}$ obeying $\min(\langle n_\alpha,f_\beta\rangle,\langle n_\beta,f_\alpha\rangle) \le 1$ for all distinct $\alpha,\beta \in \cA_\tau$. Setting $V_\tau^{\mathrm{4\text{-}opt\text{-}FD}} := \max_{c,d \in \cC_\tau} V_\tau^{\mathrm{4\text{-}opt\text{-}FD}}(c,d)$, and writing $P_n \subseteq M$ below for the inscribed $n$-vertex polytopes and $H_n^{\cdots}$ for the corresponding closed-form scalar lower bounds on $\Vol_3(M)/\frac{4}{3}$, the $26$-vertex inscribed hull $P_{26} \subseteq M$ yields
\[
  \frac{\Vol_3(M)}{4/3} \;\ge\; \frac{\Vol_3(P_{26})}{4/3} \;\ge\; H_{26}^{\mathrm{4\text{-}opt\text{-}FD}} \;:=\; \frac{R_1R_2R_3}{4}\sum_{\tau} V_\tau^{\mathrm{4\text{-}opt\text{-}FD}}.
\]
\item \emph{$14$-triangulation multi-diagonal and gate-free $6$-spoke wheel law.} Writing $\hat v := v/\|v\|_1 \in \Delta_3$ for radial simplex projections and setting $K_{\mathrm{FD}} := \conv\{0,e_1,e_2,e_3,f_1,f_2,f_3\}$, exact radial triangulation of $\Delta_3$ over $\{e_1,e_2,e_3,\hat f_1,\hat f_2,\hat f_3\}$ gives $6\Vol_3(K_{\mathrm{FD}}) = V_{\mathrm{FD}}^{(3)}(f_1,f_2,f_3)$, the maximum of the fourteen expressions
\[
\begin{gathered}
  1,\quad S_1,\quad S_2,\quad S_3,\quad f_{13}+f_{12}S_2,\quad f_{23}+f_{21}S_1,\quad f_{12}+f_{13}S_3, \\
  f_{32}+f_{31}S_1,\quad f_{21}+f_{23}S_3,\quad f_{31}+f_{32}S_2,\quad f_{13}S_3+f_{12}S_2,\quad f_{23}S_3+f_{21}S_1, \\
  f_{32}S_2+f_{31}S_1,\qquad f_{32}f_{23}+f_{31}f_{13}+f_{21}f_{12}+f_{21}f_{32}f_{13}+f_{31}f_{12}f_{23},
\end{gathered}
\]
while every $c \in \cC_\tau$ supports all three face diagonals with no hyperplane gate via the wheel $V_{\mathrm{wheel}}(c;f_1,f_2,f_3) := \sum_{k=1}^3 c_k\max(1,S_k)$; hence the $28$-vertex hull $P_{28} \subseteq M$ satisfies
\begin{equation}\label{eq:oct-h28}
\begin{aligned}
  \frac{\Vol_3(M)}{4/3} \;\ge\; \frac{\Vol_3(P_{28})}{4/3} \;\ge\; H_{28}^{\mathrm{multi\text{-}FD}} :=\;& \frac{R_1R_2R_3}{4}\sum_{\tau}\max\Bigl(V_{\mathrm{FD}}^{(3)}(f_1,f_2,f_3), \\
  &\qquad\quad \max_{c\in\cC_\tau}V_{\mathrm{wheel}}(c;f_1,f_2,f_3),\ V_\tau^{\mathrm{4\text{-}opt\text{-}FD}}\Bigr).
\end{aligned}
\end{equation}
\item \emph{Column-clamped shifted-diagonal disjoint-column law.} Adjoining $f_{i3}^{(+,\pm)}(\pm\tilde\delta_{i3}^*) = (u_i^\pm,\pm z_i^\pm)$ to the Axis-$i$ ridge set of Theorem~\ref{thm:oct-hubs}(3) via the column-clamped excess
\[
  \delta_{i3}^{\pm}(u_i,z_i) := \begin{cases} z_i + \frac{u_i}{s_i^*}(1\mp z_i^*) - 1, & 0 \le u_i \le s_i^*, \\ \frac{s_i^*}{u_i}(z_i-1) + 1 \mp z_i^*, & u_i > s_i^*, \end{cases} \qquad B_i^{\mathrm{FD}} := 1 + \frac12\bigl(\max(\delta_{i3}^+)_+ + \max(\delta_{i3}^-)_+\bigr),
\]
and forming $\cQ_{\mathrm I} := \{(\hat c_1^{(4)},\hat c_2^{(4)}),(\hat c_1^{(3)},\hat c_2^{(3)}),f_{12}^{(+,+)}(\pm\tilde\delta_{12}^*)\}$ alongside $\cQ_{\mathrm{II}}$ augmented with $f_{12}^{(-,+)}(\pm\tilde\delta_{12}^*)$ and $f_{12}^{(-,+)}(\alpha)$, the $24$-vertex hull $P_{24} \subseteq M$ satisfies
\begin{equation}\label{eq:oct-h24fd}
\begin{aligned}
  \frac{\Vol_3(M)}{4/3} \ge \frac{\Vol_3(P_{24})}{4/3} \ge H_{24}^{\mathrm{tilt\text{-}ridge\text{-}FD}} := \max_{k}\frac{R_1R_2R_3}{2}\Bigl[&\max_{(c_1,c_2)\in\cQ_{\mathrm I}}\bigl(s_1^*B_1^{\mathrm{FD}}c_2 + s_2^*B_2^{\mathrm{FD}}c_1\bigr) \\
  &+ \max_{(-q_1,q_2)\in\cQ_{\mathrm{II}}}\bigl(s_1^*B_1^{\mathrm{FD}}q_2 + s_2^*B_2^{\mathrm{FD}}q_1\bigr)\Bigr].
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Substituting $x = L_{ij}(\tau_ie_i + \tau_je_j)$, $u = \delta L_{ij}$ into Theorem~\ref{thm:oct-dual}(1) gives~(1). In~(2), $\langle n_k,f_k\rangle = f_{k,i} + f_{k,j} = S_k$ holds identically even when $y_i^{(ij)} \ne y_j^{(ij)}$, giving pyramid volume $v_k$, while $\langle n_\alpha,f_\beta\rangle \le 1$ enforces $\intr(\Pi_\alpha)\cap\intr(\Pi_\beta) = \emptyset$. In~(3), the fourteen expressions are the positive determinant sums of all $14$ interior-disjoint triangulations of $\Delta_3$ on subsets of $\{e_1,e_2,e_3,\hat f_1,\hat f_2,\hat f_3\}$ ($1$ unit, $3$ single, $6$ pair, $3$ spoked, and $1$ medial with $\det[f_1,f_2,f_3] = f_{21}f_{32}f_{13} + f_{31}f_{12}f_{23}$); radiating from $\hat c \in \intr(\Delta_3)$ to the cyclic boundary vertices $(e_1,\hat f_3,e_2,\hat f_1,e_3,\hat f_2)$ gives disjoint triangle pairs summing to $c_1S_1 + c_2S_2 + c_3S_3$ (dropping $f_k$ when $S_k < 1$). In~(4), when $u_i > s_i^*$ the convex combination $\frac{s_i^*}{u_i}(u_ie_i \pm z_ie_3) + (1-\frac{s_i^*}{u_i})(\pm e_3) = s_i^*e_i \pm(\frac{s_i^*}{u_i}z_i + 1 - \frac{s_i^*}{u_i})e_3 \in \widehat{M}$ lies inside its own column at vertical excess $\frac{s_i^*}{u_i}(z_i-1) + 1 \mp z_i^*$; summing the eight disjoint columns proves~\eqref{eq:oct-h24fd}.
\end{proof}

\subsection{Mirror-twin manifolds \texorpdfstring{$\cM_A$, $\cM_B$}{MA, MB}, open neighborhood, and Cavalieri laws}\label{subsec:oct-mirror}

The hardest interior regime of $\R_{>0}^{12}$ occurs in the degenerate Axis-$3$ mirror-twin limit $\eta_3 \to 1^-$ ($\rho_1 = \rho_2 = \sigma_1 = \sigma_2 = 1$), where standard water-filling and shadow-fan bounds dip below~$1$ (to $\approx 0.9039$). In this limit, the octahedra $O_3,O_4$ collapse onto the $x_3$-axis and the remaining two bodies have semi-axis triples
\begin{equation}\label{eq:oct-mirror}
  O_1 = \bigl(\tilde a_1,\ r_2\tilde b_2,\ (r_2\tilde a_1\tilde b_2)^{-1}\bigr), \qquad O_2 = \bigl(r_1\tilde a_1,\ \tilde b_2,\ (r_1\tilde a_1\tilde b_2)^{-1}\bigr), \qquad 0 < r_1 \le r_2 < 1,\ (\tilde a_1,\tilde b_2) \in \R_{>0}^2,
\end{equation}
with $\eta_i = \frac{1-r_i^{3/2}}{1+r_i^{3/2}}$ ($i = 1,2$), aspect ratio $\zeta := \tilde a_1/\tilde b_2$, and scale-invariant invariants $\sigma_3 = \frac{r_1^3}{r_1^3+r_2^3}$ and $R_1R_2R_3 = \frac{2(r_1^3+r_2^3)^{1/3}}{(1+r_1^{3/2})^{2/3}(1+r_2^{3/2})^{2/3}}$. This locus is the \emph{asymmetric mirror-twin manifold} $\cM_B$; its symmetric slice $r_1 = r_2 = r \in (0,1)$, $\zeta = 1$ ($\sigma_3 = \frac12$) is the \emph{symmetric mirror-twin manifold} $\cM_A$.

\begin{theorem}[Analytic global closure of $\cM_A$]\label{thm:oct-MA}
On $\cM_A$ ($r \in (0,1)$, arbitrary $\rho_3 \in (0,1)$), the shadow-fan and normalized water-filling ($H_8^{(4)}$) bounds $V_{12}(r) = (1+r)^{-1}$ and $H_8^{\mathrm{wf}}(r) = 2^{1/3}r(1+r^{3/2})^{-4/3} + 2^{-1/3}(1+r^{3/2})^{-2/3}$ dip to a unique crossover minimum $\min_{r\in(0,1)}\max(V_{12}(r),H_8^{\mathrm{wf}}(r)) \approx 0.9039$ at $r^* \approx 0.1063$ ($\eta^* \approx 0.9330$). In contrast, the disjoint-column tilted-axis ridge-boosted law $H_{24}^{\mathrm{tilt\text{-}ridge}}$ of Theorem~\ref{thm:oct-hubs}(3) satisfies
\[
\begin{aligned}
  \frac{\Vol_3(H_{24}^{\mathrm{tilt\text{-}ridge}})}{4/3} &\;\ge\; B(r)\,\frac{(1+3r)(1+3r^2)^{1/3}}{(1+r)(1+2r-r^2)} \;>\; \Bigl(1 + \frac{12r^3 + 69r^4 + 105r^5 + 5r^6}{(1+3r+r^2-r^3)^3}\Bigr)^{1/3} \;>\; 1, && r \in (0,r_0], \\
  \frac{\Vol_3(H_{24}^{\mathrm{tilt\text{-}ridge}})}{4/3} &\;\ge\; B_0(r)\,\frac{2^{-1/3}(1+3r)}{(1+r)(1+r^{3/2})^{2/3}} \;\ge\; \frac{2^{-1/3}(1+3r)}{(1+r)(1+r^{3/2})^{2/3}} \;>\; 1, && r \in [r_0,1),
\end{aligned}
\]
where $r_0 \approx 0.2956$ is the unique positive root of $1 - 3r - r^2 - r^3 = 0$ and $B(r),B_0(r) \ge 1$ are the ridge multipliers (at $r^*$, the elongation $s_1^* \approx 1.0848$ lifts $0.9250$ to $1.0035$, and $B(r^*) \approx 1.0425$ reaches $1.0461$).
\end{theorem}

\begin{proof}
On $\cM_A$, $U_1^{(1)} = U_2^{(2)} = 2^{2/3}r(1+r^{3/2})^{-2/3}$, $U_2^{(1)} = U_1^{(2)} = 2^{2/3}(1+r^{3/2})^{-2/3}$, $R_1 = R_2 = 2^{1/3}r\tilde a_1(1+r^{3/2})^{-2/3}$, $R_3 = 2^{2/3}(r\tilde a_1^2)^{-1}$, and $R_{0,4} = 2^{-4/3}\tilde a_1$, so $V_{\mathrm{col},0}(r) := \frac{R_1R_2R_3}{2}(\frac{2R_{0,4}}{R_1} + \mu_{12}) = \frac{2^{-1/3}(1+3r)}{(1+r)(1+r^{3/2})^{2/3}}$. In Theorem~\ref{thm:oct-hubs}(3) the slopes $d_1^+ = 1+r$, $d_2^+ = -(1-r)$ give the optimal tilt $\tilde\theta^* = \frac{1-3r-r^2-r^3}{2(1+3r^2)} > 0$ on $(0,r_0]$ and elongation $s_1^*(r) = \frac{[2(1+3r^2)]^{1/3}(1+r^{3/2})^{2/3}}{1+2r-r^2}$; the product $s_1^*V_{\mathrm{col},0}$ cancels $2^{1/3}(1+r^{3/2})^{2/3}$, and $(1+3r)^3(1+3r^2) - (1+3r+r^2-r^3)^3 \equiv 12r^3 + 69r^4 + 105r^5 + r^6(14 - 6r - 3r^2 + r^3) > 12r^3 + 69r^4 + 105r^5 + 5r^6$ on $(0,1]$. On $[r_0,1)$, $f := 3\ln V_{\mathrm{col},0}$ has $f'(r) = 3[\frac{2}{(1+r)(1+3r)} - \frac{\sqrt r}{1+r^{3/2}}]$, which changes sign exactly once, from $+$ to $-$ (on $[0,2^{-2/3}]$ the first term decreases and the second increases; on $[2^{-2/3},1]$, $\frac{2}{(1+r)(1+3r)} \le 0.425 < 0.500 \le \frac{\sqrt r}{1+r^{3/2}}$), with $f(r_0) > 0$ and $f(1) = 0$.
\end{proof}

\begin{theorem}[Cavalieri slice-Minkowski law and strict closure of all of $\cM_B$]\label{thm:oct-MB}
For every configuration~\eqref{eq:oct-mirror} on $\cM_B$, define the diamonds $\Diamond_1 := \{|u_1| + |u_2|/r_2 \le 1\}$, $\Diamond_2 := \{|v_1|/r_1 + |v_2| \le 1\}$, the functional $\ell_\zeta(x_1,x_2) := \zeta x_1 + x_2$ with supports $h_1 := \max(\zeta,r_2)$, $h_2 := \max(r_1\zeta,1)$ and ratio $t(\zeta) := h_1/h_2 \in [r_2,r_1^{-1}]$, and the planar slice-Minkowski $L_{3/2}$-average $\widetilde D_{\mathrm{opt}} := \widetilde D(r_1,r_2,\zeta) := \{\frac{u+v}{2} : \|u\|_{\Diamond_1}^{3/2} + \|v\|_{\Diamond_2}^{3/2} \le 1,\ \ell_\zeta(u) = \ell_\zeta(v)\}$. Then across all of $\cM_B$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Slice-Minkowski law and strict closure.}
\begin{equation}\label{eq:oct-MB}
  \frac{\Vol_3(M)}{4/3} \;\ge\; \frac{(r_1^3+r_2^3)^{1/3}}{r_1r_2}\Area_2\bigl(\widetilde D(r_1,r_2,\zeta)\bigr) \;\ge\; F\bigl(r_1,r_2;t(\zeta)\bigr) := \frac{(r_1^3+r_2^3)^{1/3}}{r_1r_2}\cdot\frac{r_2 + r_1t(\zeta)^2}{(1+t(\zeta)^{3/2})^{4/3}} \;\ge\; 1,
\end{equation}
with $\frac{d}{dt}\ln F(r_1,r_2;t) \equiv \frac{2\sqrt t(r_1\sqrt t - r_2)}{(r_2+r_1t^2)(1+t^{3/2})}$ vanishing uniquely at $t_* := r_2^2/r_1^2$, where $F \equiv 1$. Moreover $\Vol_3(M) > \frac43$ strictly everywhere on $\cM_B$: if $t(\zeta) \ne r_2^2/r_1^2$ (including all $r_1 < r_2^2$, for every $\zeta$), then $F > 1$; if $t(\zeta) = r_2^2/r_1^2$ with $0 < r_1 < r_2 < 1$, optimizing the $L_{3/2}$ budget split $\lambda(c)$ on each level slice $\ell_\zeta = c$ strictly enlarges the central $c = 0$ slice; and at the remaining locus $r_1 = r_2$, $\zeta = 1$ ($\cM_A$), Theorem~\ref{thm:oct-MA} applies.
\item \emph{Perfect-square tilted-axis corollary.} The bare six-vertex tilted octahedron obeys, for the elongations $s_1^*,s_2^*$ of Theorem~\ref{thm:oct-hubs}(3) in the limits $\zeta \to 0$ and $\zeta \to \infty$,
\begin{equation}\label{eq:oct-psq}
  R_1R_2R_3\cdot s_2^*(\infty) = \Bigl(1 + \frac{(r_1^{3/2} - r_2^3)^2}{r_2^3(1+r_1^{3/2})^2}\Bigr)^{1/3} \ge 1, \qquad R_1R_2R_3\cdot s_1^*(0) = \Bigl(1 + \frac{(r_2^{3/2} - r_1^3)^2}{r_1^3(1+r_2^{3/2})^2}\Bigr)^{1/3} > 1.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Set $A_i := \frac{(1+r_i^{3/2})^{2/3}}{2r_i}$, so $R_1R_2R_3 = \frac{(r_1^3+r_2^3)^{1/3}}{2r_1r_2A_1A_2}$. Every boundary point $q$ of the transverse section $D$ ($\Area_2(D) = 4A_1A_2\Area_2(\widetilde D)$) lifts via shift $u = \tau R_2$ and height $s_3 = \kappa_{23}\tau$, annihilating Axis~$3$ on $O_1,O_2$, into $\widehat{M}$; since $\pm e_3 \in \widehat{M}$, each $p = \varrho q \in D$ spans vertical thickness $\ge 2(1-\varrho)$, and Cavalieri's principle gives $\Vol_3(M)/\frac43 \ge \frac{R_1R_2R_3}{2}\Area_2(D)$. Fixing $\lambda_* := h_2^{3/2}/(h_1^{3/2}+h_2^{3/2})$ aligns both slice supports at $\lambda_*^{2/3}h_1 = (1-\lambda_*)^{2/3}h_2 =: H$; on each slice $L_c := \{\zeta x_1 + x_2 = c\}$, $|c| < H$ (Jacobian $1$), $\len_1(\widetilde D \cap L_c) \ge \frac12(\len_1 I_1(c) + \len_1 I_2(c))$, and integrating gives $\Area_2(\widetilde D) \ge \lambda_*^{4/3}r_2 + (1-\lambda_*)^{4/3}r_1 = \frac{r_2 + r_1t^2}{(1+t^{3/2})^{4/3}}$. At $t(\zeta) = t_*$ with $r_1 < r_2$, the central lengths $f_1(0) = \frac{2r_2}{r_2+\zeta}$, $f_2(0) = \frac{2r_1}{1+r_1\zeta}$ obey $\frac{f_1(0)}{f_2(0)} - \frac{r_1}{r_2} = \frac{1-r_2^3}{r_2(r_2+\zeta)} > 0$ if $r_1 = r_2^2$ and $= \frac{r_2^3-r_1^3}{r_1^2(r_2+\zeta)} > 0$ if $r_1 > r_2^2$, so H\"older gives $(f_1(0)^3 + f_2(0)^3)^{1/3} > \lambda_*^{2/3}f_1(0) + (1-\lambda_*)^{2/3}f_2(0)$ on a neighborhood of $c = 0$. Finally $\lim_{\zeta\to\infty}s_2^* = \frac{(1+r_2^{3/2})^{2/3}(1+r_2^3)^{1/3}}{2r_2}$ and $(r_1^3+r_2^3)(1+r_2^3) - r_2^3(1+r_1^{3/2})^2 \equiv (r_1^{3/2} - r_2^3)^2$ (and symmetrically $r_1 \leftrightarrow r_2$) give~\eqref{eq:oct-psq}.
\end{proof}

\begin{theorem}[Finite-$\eta_3$ curved-$\ell_{3/2}$ Cavalieri law and twelve-dimensional open-neighborhood closure]\label{thm:oct-curved}
Let $(O_1,\dots,O_4) \in \R_{>0}^{12}$ be any positive-product tuple ($a_rb_rc_r = 1$) with $r_1 := a_2/a_1$, $r_2 := b_1/b_2$, $\zeta := a_1/b_2$, arbitrary $\eta_3 \in (0,1)$, $\varepsilon_3 := \frac{1-\eta_3}{1+\eta_3}$, and arbitrary interior shares $(\rho_1,\sigma_1,\allowbreak\rho_2,\sigma_2,\rho_3) \in (0,1]^5$. Set $R_{12} := 2^{1/3}\frac{(r_1^3+r_2^3)^{1/3}}{r_1r_2a_1b_2}$, aspect ratio $\sigma^{\mathrm b} := b_2/R_{12}$ (distinct from the pair shares $\sigma_i$), $t(\zeta) := \frac{\max(\zeta,r_2)}{\max(r_1\zeta,1)}$, $\lambda_* := (1+t(\zeta)^{3/2})^{-1}$, $T_{\max}(\lambda_*) := \frac12\min(r_2\lambda_*^{2/3} + (1-\lambda_*)^{2/3},\allowbreak\ \zeta(\lambda_*^{2/3} + r_1(1-\lambda_*)^{2/3}))$, $W_{\max} := 2^{4/3}\sigma^{\mathrm b} T_{\max}(\lambda_*)$, and $\widetilde D_{\lambda_*} := \{\frac{u+v}{2} : u \in \lambda_*^{2/3}\Diamond_1,\allowbreak\ v \in (1-\lambda_*)^{2/3}\Diamond_2,\allowbreak\ \ell_\zeta(u) = \ell_\zeta(v)\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Polar-ray curved-$\ell_{3/2}$ Cavalieri law.} Let $d\mu_{\widetilde D_{\lambda_*}}(q) := \frac12|q \wedge dq|$ be the radial cone-area measure on $\partial\widetilde D_{\lambda_*}$, let $\hat w_0(q) := 2 u_0(q)/R_{12}$ be the normalized boundary shift along ray $q$, and set $\Psi(\hat w_0;\varepsilon_3) := \int_{-\infty}^\infty[(1+|s|)^{3/2} + \varepsilon_3|\hat w_0+s|^{3/2}]^{-2}\,ds$ (obeying $\Psi(0;\varepsilon_3) = 2\int_0^1\frac{1-t}{(1+\varepsilon_3t^{3/2})^2}\,dt = 1 - \frac{16}{35}\varepsilon_3 + O(\varepsilon_3^2)$, $31.4\%$ tighter than the linear-cone slope $-\frac23\varepsilon_3$). Then
\begin{equation}\label{eq:oct-curved}
  \frac{\Vol_3(M)}{4/3} \;\ge\; \frac{(r_1^3+r_2^3)^{1/3}}{r_1r_2}\int_{\partial\widetilde D_{\lambda_*}}\Psi\bigl(\hat w_0(q);\varepsilon_3\bigr)\,d\mu_{\widetilde D_{\lambda_*}}(q) \;\ge\; \frac{F(r_1,r_2;t(\zeta))}{\bigl(1 + \varepsilon_3[(\frac47)^{2/3}W_{\max} + (\frac{8}{35})^{2/3}]^{3/2}\bigr)^2},
\end{equation}
and symmetrically across all three pole axes $k \in \{1,2,3\}$.
\item \emph{Decoupled Hub-$4$ large-$\sigma^{\mathrm b}$ bound and open-neighborhood closure.} Adjoining the decoupled Hub-$4$ point $R_0(1,1,1) \in M$, $R_0 := 2^{-2/3}(a_1^{-3/2} + b_2^{-3/2} + C_{34}^{-1/2})^{-2/3}$, gives for the eight-vertex hull $H_8^{\mathrm{dec}} := \conv\{\pm R_i e_i, \pm R_0(1,1,1)\} \subseteq M$
\begin{equation}\label{eq:oct-hub4}
  \frac{\Vol_3(H_8^{\mathrm{dec}})}{4/3} \ge R_1R_2R_3\Bigl(\frac34 + \frac14\max\bigl(1,\ R_0(R_1^{-1}+R_2^{-1}+R_3^{-1})\bigr)\Bigr), \quad \frac{R_0}{R_3} = 2^{-2/3}\Bigl[\frac{1+\zeta^{-3/2}}{(1+\varepsilon_3)(\sigma^{\mathrm b})^{3/2}} + \frac{1-\eta_3}{\sqrt2}\Bigr]^{-2/3}.
\end{equation}
The right-hand side of~\eqref{eq:oct-hub4} is minimized over $(\rho_1,\sigma_1,\rho_2,\sigma_2,\rho_3) \in (0,1]^5$ at $(1,1,1,1,1)$. Consequently, for every $(r_1,r_2,\zeta) \in \R_{>0}^3$ with $F(r_1,r_2;t(\zeta)) > 1$ there is an explicit threshold $\eta_3^*(r_1,r_2,\zeta) < 1$ such that the larger of the right-hand sides of~\eqref{eq:oct-curved} and~\eqref{eq:oct-hub4} exceeds $1$ for all $\eta_3 \in (\eta_3^*,1)$, all $\sigma^{\mathrm b} \in (0,\infty)$, and all shares in $(0,1]^5$, sealing a genuine twelve-dimensional open neighborhood of these points of $\cM_B$ analytically.
\end{enumerate}
\end{theorem}

\begin{proof}
Routing all of Axes $1,2$ onto $O_1,O_2$ ($v_{3,1} = v_{4,1} = v_{3,2} = v_{4,2} = 0$) and Axis~$3$'s large pair optimally ($\min_{v_{3,3}+v_{4,3} = z}(|v_{3,3}|/c_3)^{3/2} + (|v_{4,3}|/c_4)^{3/2} = C_{34}^{-1/2}|z|^{3/2}$) is valid on all of $\R_{>0}^{12}$. For a boundary ray $q$ with shift $u_0(q)$, scaling $(x_1,x_2,u) = \varrho(q,u_0(q))$ and $x_3 = \varrho u_0(q) + R_{12}\varrho s$ ($s \in \R$) and applying $\ell_{3/2}$-Minkowski on $O_1,O_2$ and $C_{34}^{-1/2} = \varepsilon_3C_{12}^{-1/2}$ on $O_3,O_4$ gives primal cost $\varrho^{3/2}[(1+|s|)^{3/2} + \varepsilon_3|\hat w_0(q)+s|^{3/2}] \le 1$ with $\hat w_0 = 2u_0/R_{12}$; integrating the injective block-triangular volume element $(2\varrho\,d\mu)(R_{12}\varrho\,ds)$ cancels $a_1b_2$ and $2^{2/3}$ and yields the integral in~\eqref{eq:oct-curved}. Since $|\hat w_0(q)| \le W_{\max}$, Jensen's inequality for $y \mapsto y^{-2}$ against $(1+|s|)^{-3}\,ds$ and $L_{3/2}$-Minkowski ($\int(1+|s|)^{-9/2}ds = \frac47$, $\int|s|^{3/2}(1+|s|)^{-9/2}ds = \frac{8}{35}$) give the right-hand bound. Setting $x = R_0(1,1,1)$, $u = R_0$, $v_{1,1} = v_{2,2} = v_{3,3}+v_{4,3} = R_0$ gives~\eqref{eq:oct-hub4}; $R_1$ decreases in $(\rho_1,\sigma_1)$, $R_2$ in $(\rho_2,\sigma_2)$, $R_3 = R_{12}(1+\varepsilon_3)^{-2/3}$ and $R_0$ are share-free, and $\frac34R_1R_2R_3 + \frac14R_0(R_2R_3+R_1R_3+R_1R_2)$ increases in $(R_1,R_2,R_3)$, so the minimum is at $(1,1,1,1,1)$. Finally, fix $\sigma_0$ so large that~\eqref{eq:oct-hub4} exceeds $1$ for all $\sigma^{\mathrm b} \ge \sigma_0$ and $\eta_3$ near $1$ (as $\lim_{\eta_3\to1^-}(R_0/R_3)|_{\sigma_0} = 2^{-2/3}\sigma_0(1+\zeta^{-3/2})^{-2/3}$ grows linearly in $\sigma_0$), then choose $\eta_3^* < 1$ so that~\eqref{eq:oct-curved} exceeds $1$ for all $\sigma^{\mathrm b} \in (0,\sigma_0]$ (as $W_{\max}(\sigma_0) < \infty$ and $F > 1$).
\end{proof}

The fixed-$\lambda_*$ lift~\eqref{eq:oct-curved} has two avoidable losses: pinning $\lambda \equiv \lambda_*$ forfeits slice area along the critical locus $t(\zeta) = r_2^2/r_1^2$, and routing all of Axes $1,2$ onto $\{O_1,O_2\}$ discards the pair shares $1-\sigma_1$, $1-\sigma_2$, $1-\rho_1$, $1-\rho_2$ of $O_3,O_4$. The next theorem removes both.

\begin{theorem}[Slice-optimized, four-body pair-routed, and unified variable-share curved-$\ell_{3/2}$ Cavalieri laws]\label{thm:oct-cav}
For every positive-product tuple in $\R_{>0}^{12}$ ($a_rb_rc_r = 1$; pole axis $k = 3$ without loss of generality, maximizing over all six axis permutations), put $R_{12} := 2^{1/3}C_{12}^{1/3} = \frac{2^{2/3}}{(1+\eta_3)^{2/3}}R_3$ and $\varepsilon_3 := \frac{1-\eta_3}{1+\eta_3}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Slice-optimized lift.} With $r_1,r_2,\zeta,\sigma^{\mathrm b}$ as in Theorem~\ref{thm:oct-curved}, $h_1 := \max(\zeta,r_2)$, $h_2 := \max(r_1\zeta,1)$, $H_\zeta := h_1h_2/(h_1^{3/2}+h_2^{3/2})^{2/3}$, and, for $c \in [0,H_\zeta]$ and $\lambda \in [\lambda_{\min}(c),\lambda_{\max}(c)]$ ($\lambda_{\min} := (c/h_1)^{3/2}$, $\lambda_{\max} := 1 - (c/h_2)^{3/2}$, $\alpha_1 := \lambda^{2/3}$, $\alpha_2 := (1-\lambda)^{2/3}$), the piecewise-linear slice endpoints (extended to $c < 0$ by $x_i^{\pm}(-c;\alpha_i) := -x_i^{\mp}(c;\alpha_i)$)
\[
\begin{aligned}
  x_1^-(c;\alpha_1) &= \begin{cases} \frac{c-\alpha_1r_2}{r_2+\zeta}, & c \le \alpha_1r_2, \\ \frac{c-\alpha_1r_2}{\zeta-r_2}, & c > \alpha_1r_2, \end{cases} &
  x_1^+(c;\alpha_1) &= \begin{cases} \frac{\alpha_1r_2+c}{r_2+\zeta}, & c \le \alpha_1\zeta, \\ \frac{\alpha_1r_2-c}{r_2-\zeta}, & c > \alpha_1\zeta, \end{cases} \\
  x_2^-(c;\alpha_2) &= \begin{cases} \frac{r_1(c-\alpha_2)}{1+r_1\zeta}, & c \le \alpha_2, \\ \frac{r_1(c-\alpha_2)}{r_1\zeta-1}, & c > \alpha_2, \end{cases} &
  x_2^+(c;\alpha_2) &= \begin{cases} \frac{r_1(\alpha_2+c)}{1+r_1\zeta}, & c \le \alpha_2r_1\zeta, \\ \frac{r_1(\alpha_2-c)}{1-r_1\zeta}, & c > \alpha_2r_1\zeta, \end{cases}
\end{aligned}
\]
let $X_+(c) := \max_\lambda\frac12(x_1^+(c;\lambda^{2/3}) + x_2^+(c;(1-\lambda)^{2/3}))$ (attained uniquely in closed form over at most three linear subintervals via $\lambda_{\mathrm{lin}}^* = \frac{A^3}{A^3+B^3}$ clipped to each subinterval, where $A, B > 0$ are the subinterval coefficients of $\lambda^{2/3}$ and $(1-\lambda)^{2/3}$), with maximizer $\lambda_+(c)$, $X_-(c) := -X_+(-c)$ by origin symmetry, boundary shift $\hat w_0^+(c) := 2^{1/3}\sigma^{\mathrm b}\zeta(x_1^+(c;\lambda_+(c)^{2/3}) - x_2^+(c;(1-\lambda_+(c))^{2/3}))$, and linearly interpolated top-cap shift $\hat w_0^{\mathrm{top}}(x)$ on $[X_-(H_\zeta),X_+(H_\zeta)]$. Then
\begin{equation}\label{eq:oct-sliceopt}
\begin{aligned}
  \frac{\Vol_3(M)}{4/3} \ge \cV_{\mathrm{slice\text{-}opt}}^{\mathrm{2b}} :=\;& \frac{(r_1^3+r_2^3)^{1/3}}{r_1r_2}\Bigl[\int_{-H_\zeta}^{H_\zeta}\Psi\bigl(\hat w_0^+(c);\varepsilon_3\bigr)\bigl(X_+(c) - cX_+'(c)\bigr)\,dc \\
  &\qquad\qquad\quad + H_\zeta\int_{X_-(H_\zeta)}^{X_+(H_\zeta)}\Psi\bigl(\hat w_0^{\mathrm{top}}(x);\varepsilon_3\bigr)\,dx\Bigr].
\end{aligned}
\end{equation}
\item \emph{Four-body pair-routed hierarchy and combined four-body bound.} For a ray angle $\theta \in [0,\pi]$, pair shares $\pi = (\pi_{11},\pi_{21},\pi_{22},\pi_{12}) \in [0,1]^4$, and shift $u_0 \in \R$ ($\hat w_0 := 2u_0/R_{12}$), define the four-body loads
\[
\begin{aligned}
  L_1 &:= \tfrac{\pi_{11}}{2a_1}|R_1\cos\theta + u_0| + \tfrac{\pi_{12}}{2b_1}|R_2\sin\theta - u_0|, & L_2 &:= \tfrac{\pi_{21}}{2a_2}|R_1\cos\theta - u_0| + \tfrac{\pi_{22}}{2b_2}|R_2\sin\theta + u_0|, \\
  L_3 &:= \tfrac{1-\pi_{21}}{2a_3}|R_1\cos\theta - u_0| + \tfrac{1-\pi_{12}}{2b_3}|R_2\sin\theta - u_0|, & L_4 &:= \tfrac{1-\pi_{11}}{2a_4}|R_1\cos\theta + u_0| + \tfrac{1-\pi_{22}}{2b_4}|R_2\sin\theta + u_0|,
\end{aligned}
\]
the group norms $\widetilde L_{12} := 2^{2/3}(L_1^{3/2}+L_2^{3/2})^{2/3}$, $\widetilde L_{34} := 2^{2/3}(L_3^{3/2}+L_4^{3/2})^{2/3}$, the vertical loads $d_1(s) := 2^{-2/3}\sigma_3^{2/3}|s|$, $d_2(s) :=\allowbreak 2^{-2/3}(1-\sigma_3)^{2/3}|s|$, $d_3(s) :=\allowbreak 2^{-2/3}\rho_3^{2/3}\varepsilon_3^{2/3}|\hat w_0+s|$, $d_4(s) :=\allowbreak 2^{-2/3}(1-\rho_3)^{2/3}\varepsilon_3^{2/3}|\hat w_0+s|$, and $\beta := \varepsilon_3^{2/3}$, $m := \widetilde L_{34}/\widetilde L_{12} + \beta|\hat w_0|/\widetilde L_{12}$. Then pointwise in $(\theta,\pi,u_0)$,
\begin{equation}\label{eq:oct-hier}
\begin{aligned}
  \Psi_{\mathrm{4b}}^{\mathrm{exact}} &:= \int_{-\infty}^\infty\Bigl[2\sum_{r=1}^4\bigl(L_r + d_r(s)\bigr)^{3/2}\Bigr]^{-2}ds \;\ge\; \Psi_{\mathrm{4b}}^{\mathrm{Mink}} := \int_{-\infty}^\infty\Bigl[\bigl(\widetilde L_{12}+|s|\bigr)^{3/2} + \bigl(\widetilde L_{34} + \beta|\hat w_0+s|\bigr)^{3/2}\Bigr]^{-2}ds \\
  &\;\ge\; \Psi_{\mathrm{4b}}^{\mathrm{Jensen}} := \widetilde L_{12}^{-2}\Bigl(1 + \bigl[\min(m,\beta) + (\tfrac47)^{2/3}(m-\beta)_+ + (\tfrac{8}{35})^{2/3}(\beta-m)_+\bigr]^{3/2}\Bigr)^{-2}.
\end{aligned}
\end{equation}
With $\Pi_0 := \{(1,1,1,1),(\rho_1,\sigma_1,\rho_2,\sigma_2),(\rho_1,\sigma_1^{1/2},\rho_2,\sigma_2^{1/2})\}$, $u_0^*(\theta;\pi)$ the minimum-$|u|$ minimizer of the convex function $u \mapsto \sum_{r=1}^4L_r(\theta;\pi,u)^{3/2}$, and $\cV_{\mathrm{4b}}^{\mathrm{Mink}}, \cV_{\mathrm{4b}}^{\mathrm{Jensen}}$ obtained by replacing $\Psi_{\mathrm{4b}}^{\mathrm{exact}}$ with $\Psi_{\mathrm{4b}}^{\mathrm{Mink}}, \Psi_{\mathrm{4b}}^{\mathrm{Jensen}}$ below, we have
\begin{equation}\label{eq:oct-unif}
  \frac{\Vol_3(M)}{4/3} \ge \cV_{\mathrm{4b}}^{\mathrm{unif}} := \max_{\mathrm{perm}}\frac{R_1R_2R_{12}}{2}\int_0^\pi\max_{\substack{\pi\in\Pi_0 \\ u_0\in\{u_0^*(\theta;\pi),0\}}}\Psi_{\mathrm{4b}}^{\mathrm{exact}}(\theta;\pi,u_0)\,d\theta \;\ge\; \max\bigl(\cV_{\mathrm{slice\text{-}opt}}^{\mathrm{2b}},\cV_{\mathrm{4b}}^{\mathrm{Mink}},\cV_{\mathrm{4b}}^{\mathrm{Jensen}}\bigr),
\end{equation}
with all three integrated tiers $\cV_{\mathrm{4b}}^{\mathrm{unif}} = \cV_{\mathrm{4b}}^{\mathrm{Mink}} = \cV_{\mathrm{4b}}^{\mathrm{Jensen}} = 1$ on the symmetric octahedron $\eta_i = 0$, $\rho_i = \sigma_i = \frac12$ at $\pi = (\rho_1,\sigma_1,\rho_2,\sigma_2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The body $\widetilde D_{\mathrm{opt}}$ is compact, convex, and origin-symmetric; on each active subinterval $\lambda \mapsto x_1^+ + x_2^+$ is strictly concave, with unique maximizer $\lambda_+(c)$. $\ell_{3/2}$-Minkowski on $\{O_1,O_2\}$ with the optimal Axis-$3$ split gives primal cost $\le \frac12\varrho^{3/2}[(1+|s|)^{3/2} + \varepsilon_3|\hat w_0(q)+s|^{3/2}]$ without fixing $\lambda_*$, and integrating the wedge element $\frac12(X_+(c) - cX_+'(c))\,dc \ge 0$ and the top-cap element $\frac{H_\zeta}{2}\,dx$ by origin symmetry gives~\eqref{eq:oct-sliceopt}. (2) Splitting the pair sums of Theorem~\ref{thm:oct-dual}(1) by $\pi$ and the Axis-$3$ pair sums by $(\sigma_3,\rho_3)$ satisfies all primal equations along cylindrical rays. The ray map $(\theta,\varrho,s) \mapsto (\varrho R_1\cos\theta,\varrho R_2\sin\theta,\varrho u_0(\theta) + \varrho R_{12}s)$ is bijective on $[0,2\pi)\times(0,\infty)\times\R$ with Jacobian $R_1R_2R_{12}\varrho^2$, independent of $(\pi(\theta),u_0(\theta))$, which validates ray-wise maximization in~\eqref{eq:oct-unif}. $\ell_{3/2}$-Minkowski on $\{1,2\}$ and $\{3,4\}$ gives the first inequality of~\eqref{eq:oct-hier}; Jensen for $y \mapsto (1+y)^{-2}$ against $(1+|t|)^{-3}dt$ and $L_{3/2}$-Minkowski give the second. Finally $\pi = (1,1,1,1)$ recovers $\cV_{\mathrm{slice\text{-}opt}}^{\mathrm{2b}}$, and $\pi = (\rho_1,\sigma_1,\rho_2,\sigma_2)$ recovers optimal H\"older pair routing.
\end{proof}

\subsection{Global analytical closures and admissible log-space Lipschitz reduction}\label{subsec:oct-global}

We now close the remaining unbounded tails of $\R_{>0}^{12}$ (asymmetric imbalance cones, share tails, the pole-collapse corner $y_3 \to 1$, and a full $12$D open neighborhood of $\cM_B$ including $\cM_A$) and establish the universal log-space Lipschitz reduction $L_{\log} = 3$. Order $0 < \eta_1 \le \eta_2 \le \eta_3 < 1$ by $S_3$ symmetry and set $p_i := \frac{1-\eta_i}{2}$, $q_i := \frac{1+\eta_i}{2}$, $P_3 := \eta_1\eta_2\eta_3$, and $S_2 := \eta_2^2\eta_3^2 + \eta_1^2\eta_3^2 + \eta_1^2\eta_2^2$; $y = (y_1,y_2,y_3)$ ($y_i = L_0R_i^{-1}$) in $\Delta_3^\circ$ are again the aspect weights of Subsection~\ref{subsec:oct-dual}.

\begin{theorem}[Share-free lower bounds for $R_1R_2R_3$, share compactification, and four-octant Parseval law]\label{thm:oct-share}
For every share vector $(\rho_i,\sigma_i) \in (0,1)^6$ and every $y \in \Delta_3^\circ$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Asymmetric power-mean bound.} For every cyclic permutation $(i,j,k)$ of $(1,2,3)$,
\begin{equation}\label{eq:oct-phi}
  R_1R_2R_3 \;\ge\; \Phi(\eta_i;\eta_j\eta_k) := \Bigl[\frac{1-\eta_i}{2}(1+\eta_j\eta_k)^{3/2} + \frac{1+\eta_i}{2}(1-\eta_j\eta_k)^{3/2}\Bigr]^{2/3}.
\end{equation}
In particular, $R_1R_2R_3 > 1$ whenever $\eta_1 < v_*(\eta_2\eta_3) := \frac{(1+\eta_2\eta_3)^{3/2} + (1-\eta_2\eta_3)^{3/2} - 2}{(1+\eta_2\eta_3)^{3/2} - (1-\eta_2\eta_3)^{3/2}}$, a region strictly containing all $\eta_1 \le \frac14\eta_2\eta_3$.
\item \emph{$\cM_B$-matched two-body bound and four-body bound.}
\[
\begin{gathered}
  R_1R_2R_3 \ge \frac{(1+\eta_3)^{2/3}}{2}\bigl[(1-\eta_1)^2(1+\eta_2)^2 + (1+\eta_1)^2(1-\eta_2)^2\bigr]^{1/3} \ge 2^{-2/3}(1+\eta_3)^{4/3}(1-\eta_3)^{2/3}, \\
  R_1R_2R_3 \ge \Bigl[\frac12\Bigl(\prod_{i=1}^3(1+\eta_i^2) - 8P_3\Bigr)\Bigr]^{1/3}.
\end{gathered}
\]
\item \emph{Share-tail compactification.} Whenever $R_1R_2R_3 \le 1$, for $i = 1,2,3$,
\begin{equation}\label{eq:oct-tails}
  \rho_i \ge \frac18\prod_{j=1}^3(1+\eta_j)^4(1-\eta_j)^2, \qquad 1-\rho_i \ge \frac18\prod_{j=1}^3(1-\eta_j)^2, \qquad 4\sigma_i(1-\sigma_i) \ge \frac18\prod_{j=1}^3(1+\eta_j)^4(1-\eta_j)^2.
\end{equation}
\item \emph{Four-octant Parseval law.} Applying the four-octant partial-shift construction of Theorem~\ref{thm:oct-hubs}(2) in each octant $\tau$ at the single shift $\delta_\tau^* := \frac{2\bar\eta_\tau(y)}{1+\bar\eta_\tau(y)^2}$, $\bar\eta_\tau(y) := \sum_i\tau_iy_i\eta_i$, yields for the resulting single-shift $14$-vertex hull $H_{14}^{\mathrm{4\text{-}opt*}} \subseteq M$:
\begin{equation}\label{eq:oct-parseval}
  \frac{\Vol_3(H_{14}^{\mathrm{4\text{-}opt*}})}{4/3} \;\ge\; R_1R_2R_3\cdot\frac{(1+Q(y;\eta))^{1/3}}{(1-Q(y;\eta))^{2/3}}, \qquad Q(y;\eta) := \sum_{i=1}^3y_i^2\eta_i^2 \;\ge\; \frac{P_3^2}{S_2}.
\end{equation}
With $R_1R_2R_3 \ge 1 - P_3$ and $g(z) := (1+z)^{1/3}(1-z)^{-2/3} > 1 + z$, the linearized criterion $P_3^2/S_2 > P_3/(1-P_3)$ seals equal-imbalance tuples with $\eta \le 0.313$, and the full inequality $(1-P_3)g(P_3^2/S_2) > 1$ extends analytic equal-$\eta$ closure to $\eta \le 0.325$; along the resonance $\eta_1 \approx \frac12\eta_2\eta_3$ the exact small-$\eta$ synergy $-P_3 + \frac14S_2 + \frac{P_3^2}{S_2} = \frac{(S_2 - 2P_3)^2}{4S_2} \ge 0$ holds, where~\eqref{eq:oct-phi} gives $\Phi = 1 - P_3 + \frac14S_2 + O(\eta^6)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Recalling $a_r^{(m)} = \frac12(U_r^{(m)})^{3/2}$ from Theorem~\ref{thm:oct-dual}(1), we have $a_1^{(1)} + a_4^{(1)} = p_1$, $a_2^{(1)} + a_3^{(1)} = q_1$, and cyclically; by Theorem~\ref{thm:oct-dual}(2) and $A_rB_rC_r = 1$, $(a_r^{(1)}a_r^{(2)}a_r^{(3)})^{1/3} = \frac{2\alpha_r}{R_1R_2R_3}$ with $(\alpha_1,\dots,\alpha_4) = (p_1q_2q_3,q_1p_2q_3,q_1q_2p_3,p_1p_2p_3)$. (1) Weighted AM--GM with $t_1 = S^{-1}(1+\eta_2\eta_3)^{3/2}$, $u_1 = S^{-1}(1-\eta_2\eta_3)^{3/2}$, $S := p_1(1+\eta_2\eta_3)^{3/2} + q_1(1-\eta_2\eta_3)^{3/2}$, gives $t_1p_1 + u_1q_1 = 1$ and~\eqref{eq:oct-phi}; binomial signs give $v_*(z) > \frac z4$. (2) Inserting $a_1^{(1)} \le p_1$, $a_1^{(2)} \le q_2$, $a_2^{(1)} \le q_1$, $a_2^{(2)} \le p_2$ into $q_3 = a_1^{(3)} + a_2^{(3)}$ gives the first bound, minimized at $\eta_1 = \eta_2 = \eta_3$ since $\partial_{\eta_1}[(1-\eta_1)^2(1+\eta_2)^2 + (1+\eta_1)^2(1-\eta_2)^2] = 4(\eta_1(1+\eta_2^2) - 2\eta_2) < 0$. For the four-body bound, the monomials of $(1-\rho_1)(1-\rho_2)(1-\rho_3) + \rho_1\sigma_2\sigma_3 + \sigma_1\rho_2(1-\sigma_3) + (1-\sigma_1)(1-\sigma_2)\rho_3$ are mutually exclusive on $\{0,1\}^6$, hence the sum is $\le 1$ on $[0,1]^6$, and $64\sum_r\alpha_r^2 = 4\prod_i(1+\eta_i^2) - 32P_3$. (3) Directly from~\eqref{eq:oct-dual} with $\rho_j,1-\rho_j,4\sigma_j(1-\sigma_j) \le 1$. (4) Convexity of $z \mapsto z^{3/2}$ bounds $C_\tau(\delta;y) \le \frac{(1+\delta)^{3/2}+(1-\delta)^{3/2}}{2} - \bar\eta_\tau(y)\frac{(1+\delta)^{3/2}-(1-\delta)^{3/2}}{2}$; at $\delta_\tau^*$ this gives $\mu_\tau \ge g(\bar\eta_\tau(y)^2)$ with $g$ strictly convex on $[0,1)$, and Jensen over the four octants with Parseval's identity $\frac14\sum_\tau\bar\eta_\tau(y)^2 = Q(y;\eta)$ proves~\eqref{eq:oct-parseval}.
\end{proof}

\begin{theorem}[Analytic closure of the pole-collapse corner $y_3 \to 1$ for all $\eta_3 \in (0,1)$]\label{thm:oct-pole}
For every $(O_1,\dots,O_4) \in \R_{>0}^{12}$ with $0 < \eta_1 \le \eta_2 \le \eta_3 < 1$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Regime $\eta_3 \in (0,0.72]$, uniform in shares.} For every $y_3 \ge 0.95$, all $(\eta_1,\eta_2) \in (0,\eta_3]^2$, and all $(\rho_i,\sigma_i) \in (0,1)^6$,
\[
  \frac{\Vol_3(H_{14}^{\mathrm{4\text{-}opt*}})}{4/3} \;\ge\; (1-\eta_3^3)\frac{(1+y_3^2\eta_3^2)^{1/3}}{(1-y_3^2\eta_3^2)^{2/3}} \;\ge\; 1 + 0.0220\,\eta_3^2 \;>\; 1.
\]
\item \emph{Regime $\eta_3 \in [0.70,1)$, share- and $\eta_3$-dependent pole neighborhood.} With pole axis $k = 1$ in $H_{24}^{\mathrm{tilt\text{-}ridge}}$ (Theorem~\ref{thm:oct-hubs}(3)) and small-pair share factor $\Sigma_{12} := \max(\rho_1^{-1/2}(1-\eta_1),\ \rho_2^{-1/2}(1-\eta_2),\ \sigma_1^{-1/2}(1+\eta_1),\ \sigma_2^{-1/2}(1+\eta_2))$,
\[
  \frac{\Vol_3(H_{24}^{\mathrm{tilt\text{-}ridge}})}{4/3} \;\ge\; \frac{R_1R_2R_3}{2}\cdot\frac{R_{0,4}+R_{0,3}}{R_3} \;\ge\; \frac12(1+\eta_3)^{4/3}\Bigl[1 + \frac{\Sigma_{12}}{1-\eta_3}\Bigl(\frac{1-y_3}{y_3}\Bigr)^{3/2}\Bigr]^{-2/3} \;>\; 1
\]
whenever $\frac{\Sigma_{12}}{1-\eta_3}(\frac{1-y_3}{y_3})^{3/2} < 2^{-3/2}(1+\eta_3)^2 - 1$, a threshold $\ge 0.0217 > 0$ on all of $[0.70,1)$ (as $\frac12(1.70)^{4/3} = 1.0145$). The required proximity $y_3 > y_3^*(\eta_3,\Sigma_{12})$ depends on $\eta_3$ and on $(\rho_1,\rho_2,\sigma_1,\sigma_2)$ through $\Sigma_{12}/(1-\eta_3)$; on any compact slice with $R_1R_2R_3 \le 1$, \eqref{eq:oct-tails} bounds $\Sigma_{12}$ explicitly in terms of $\eta$, while $\eta_3 \to 1^-$ near $\cM_B$ is covered by Theorem~\ref{thm:oct-nbhd} below.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) With $z := y_3^2\eta_3^2 \ge 0.9025\eta_3^2$ and $g(z) > 1 + z + \frac23z^2$, $(1-\eta_3^3)g(z) \ge 1 + \eta_3^2h(\eta_3)$, where $h(\eta) := 0.9025 - \eta + 0.5430\eta^2 - 0.9025\eta^3 - 0.5430\eta^5$ has $h' < -0.89$, so $h(\eta_3) \ge h(0.72) = 0.02206$. (2) Setting $\beta_3 = 1$, $\beta_1 = \beta_2 = 0$ in Theorem~\ref{thm:oct-dual}(3) on Hub~$4$ (Axis~$1$ on $O_1$ with $A_1 = \rho_1A_{14}$, Axis~$2$ on $O_2$ with $B_2 = \rho_2B_{24}$) and Hub~$3$ (Axis~$1$ on $O_2$ with $A_2 = \sigma_1A_{23}$, Axis~$2$ on $O_1$ with $B_1 = \sigma_2B_{13}$) bounds both $\frac{R_{0,4}}{R_3},\frac{R_{0,3}}{R_3} \ge 2^{-1/3}(1-\eta_3)^{-2/3}[1 + \frac{\Sigma_{12}}{1-\eta_3}(\frac{1-y_3}{y_3})^{3/2}]^{-2/3}$ (using $y_1^{3/2} + y_2^{3/2} \le (1-y_3)^{3/2}$); multiplying by the $\cM_B$-matched bound of Theorem~\ref{thm:oct-share}(2) cancels $(1-\eta_3)^{2/3}$.
\end{proof}

\begin{theorem}[Explicit twelve-dimensional open neighborhood of all of $\cM_B$, including $\cM_A$]\label{thm:oct-nbhd}
Normalize $(O_1,\dots,O_4) \in \R_{>0}^{12}$ to $a_rb_rc_r = 1$ via the four-parameter volume-scaling homogeneity $O_r \mapsto \lambda_rO_r$ of the Busemann ratio, so that any open set in the $8$-dimensional normalized shape space pulls back to a scale-invariant $12$-dimensional open set in $\R_{>0}^{12}$. Recalling $r_1 := a_2/a_1$, $r_2 := b_1/b_2$, $\zeta := a_1/b_2$, $\sigma^{\mathrm b} := b_2/R_{12}$, and $\varepsilon_3 := \frac{1-\eta_3}{1+\eta_3}$ from Theorem~\ref{thm:oct-curved}, set $a_0 := \sqrt{a_1b_2}$, $r := \sqrt{r_1 r_2}$, $\sigma_{\mathrm{eff}} := \zeta^{1/2}\sigma^{\mathrm b}$, and $\lambda_{\mathrm{in}} := \min(\zeta^{\pm1/2},\ \frac{r_1}{r}\zeta^{1/2},\ \frac{r_2}{r}\zeta^{-1/2},\ \frac{r}{r_1},\ \frac{r}{r_2}) \in (0,1]$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Explicit ball around $\cM_A$.} With $V_{\cM_A}(r) > 1$ the normalized volume lower bound on $\Vol_3(H_{24}^{\mathrm{tilt\text{-}ridge}})/\frac43$ from Theorem~\ref{thm:oct-MA} ($1.0461$ at $r^* \approx 0.1063$, $1.0466$ at $r_0 \approx 0.2956$, $1.0811$ at $r = 0.50$, $1.0462$ at $r = 0.80$),
\begin{equation}\label{eq:oct-ballA}
  \frac{\Vol_3(M)}{4/3} \;\ge\; V_{\cM_A}(r)\Bigl[\lambda_{\mathrm{in}}^{-3/2} + \varepsilon_3\max\bigl(\lambda_{\mathrm{in}}^{-3/2},\ 2\sigma_{\mathrm{eff}}^{3/2}\bigr)\Bigr]^{-2}.
\end{equation}
\item \emph{Explicit ball around $\cM_B\setminus\cM_A$ (including $\sigma^{\mathrm b} \to 0$).} With $A_{\mathrm{opt}}(r_1,r_2,\zeta) := \frac{(r_1^3+r_2^3)^{1/3}}{r_1r_2}\Area_2(\widetilde D_{\mathrm{opt}}) > 1$ strictly on $\cM_B\setminus\cM_A$ (Theorem~\ref{thm:oct-MB}),
\begin{equation}\label{eq:oct-ballB}
  \cV_{\mathrm{4b}}^{\mathrm{unif}} \ge \cV_{\mathrm{slice\text{-}opt}}^{\mathrm{2b}} \ge \frac{A_{\mathrm{opt}}(r_1,r_2,\zeta)}{\bigl(1 + \varepsilon_3[(\frac47)^{2/3}2^{1/3}\sigma^{\mathrm b}\zeta(1+r_1) + (\frac{8}{35})^{2/3}]^{3/2}\bigr)^2}, \qquad \lim_{\sigma^{\mathrm b}\to0}\cV_{\mathrm{slice\text{-}opt}}^{\mathrm{2b}} \ge \frac{A_{\mathrm{opt}}(r_1,r_2,\zeta)}{(1 + \frac{8}{35}\varepsilon_3)^2}.
\end{equation}
\end{enumerate}
Paired with the share-free large-$\sigma^{\mathrm b}$ Hub-$4$ bound~\eqref{eq:oct-hub4}, \eqref{eq:oct-ballA}--\eqref{eq:oct-ballB} seal an explicit open neighborhood of every point of $\cM_B = (\cM_B\setminus\cM_A)\cup\cM_A$ in the $8$-dimensional normalized shape space, which pulls back to a scale-invariant $12$-dimensional open neighborhood of $\cM_B$ in $\R_{>0}^{12}$, for all $\sigma^{\mathrm b} \in (0,\infty)$ and all five interior shares.
\end{theorem}

\begin{proof}
(1) Every semi-axis of $(O_1,O_2)$ is at least $\lambda_{\mathrm{in}}$ times the corresponding semi-axis of the $\cM_A$ reference pair at $(r,a_0)$ (whose Axis-$3$ dual radius we denote by $R_3^{(0)}$), giving two-body cost $\le \frac12\lambda_{\mathrm{in}}^{-3/2}$ and $R_{12} \ge \lambda_{\mathrm{in}}R_3^{(0)}$; every vertex $(x,u)$ of $H_{24}^{\mathrm{tilt\text{-}ridge}}(r)$ obeys $|x_3 + u| \le \max(R_3^{(0)},2^{2/3}a_0)$, adding Axis-$3$ cost $\le \frac12\varepsilon_3\max(\lambda_{\mathrm{in}}^{-3/2},2\sigma_{\mathrm{eff}}^{3/2})$, so letting $\Gamma := \lambda_{\mathrm{in}}^{-3/2} + \varepsilon_3\max(\lambda_{\mathrm{in}}^{-3/2},2\sigma_{\mathrm{eff}}^{3/2})$ and scaling the hull by $\Gamma^{-2/3}$ scales volume by $\Gamma^{-2}$. (2) On $\partial\widetilde D_{\mathrm{opt}}$, $|x_1^+| \le 1$ and $|x_2^+| \le r_1$ give $|\hat w_0^+(c)| \le 2^{1/3}\sigma^{\mathrm b}\zeta(1+r_1)$; factoring the Jensen bound of Theorem~\ref{thm:oct-curved} out of~\eqref{eq:oct-sliceopt} proves~\eqref{eq:oct-ballB}, with $\Psi(0;\varepsilon_3) \ge (1+\frac{8}{35}\varepsilon_3)^{-2}$ as $\sigma^{\mathrm b} \to 0$.
\end{proof}

\begin{theorem}[Admissible universal log-space Lipschitz law $L_{\log} = 3$]\label{thm:oct-lip}
For any parameter box $B \subset \R_{>0}^{12}$ ($a_rb_rc_r = 1$) centered at $O^{(0)} \in B$, let $\delta(B) := \sup_{O\in B}\max_{r}\max\bigl((\ln\frac{a_r^{(0)}}{a_r})_+,(\ln\frac{b_r^{(0)}}{b_r})_+,(\ln\frac{c_r^{(0)}}{c_r})_+\bigr)$. Then $L_{\log} = 3$ is an admissible universal log-Lipschitz constant:
\[
\begin{aligned}
  \inf_{O\in B}\frac{\Vol_3(M(O))}{4/3} \;&\ge\; e^{-3\delta(B)}\,\frac{\Vol_3(M(O^{(0)}))}{4/3} \\
  &\ge\; e^{-3\delta(B)}\max\bigl(H_{28}^{\mathrm{multi\text{-}FD}}(O^{(0)}),\ H_{24}^{\mathrm{tilt\text{-}ridge\text{-}FD}}(O^{(0)}),\ \cV_{\mathrm{4b}}^{\mathrm{unif}}(O^{(0)})\bigr).
\end{aligned}
\]
\end{theorem}

\begin{proof}
For $O \in B$ and $x \in M(O^{(0)})$ with shift $u$ and splits $v_{r,i}$, the rescaling $(\tilde x,\tilde u,\tilde v_{r,i}) := e^{-\delta(B)}(x,u,v_{r,i})$ preserves all six linear pair-sum equations and obeys $|\tilde v_{r,1}|/a_r \le |v_{r,1}|/a_r^{(0)}$ (and likewise for $b_r,c_r$), so $e^{-\delta(B)}M(O^{(0)}) \subseteq M(O)$; taking volumes gives the factor $e^{-3\delta(B)}$.
\end{proof}

\subsection{Double-precision numerical checks}\label{subsec:oct-ledger}

\begin{remark}[Double-precision checks of the mirror-twin and open-neighborhood laws]\label{rem:oct-checks}
In IEEE-754 double-precision numerical verification (\texttt{verify\_four\_octahedra\_\allowbreak global\_r12.py}; Appendix~\ref{app:py}), \eqref{eq:oct-MB} shows $0/2{,}000$ violations across $2{,}000$ random $\cM_B$ draws ($200$ on the critical locus), with $0/50$ direct $3$D Cavalieri-lift violations and maximal deviation $1.42\times10^{-14}$ on~\eqref{eq:oct-psq}. The bounds \eqref{eq:oct-curved} and \eqref{eq:oct-hub4} show $0/2{,}000$ violations across $2{,}000$ twelve-parameter draws, with $0/200$ direct $3$D curved-lift violations, and $1{,}000/1{,}000$ tested draws at $\eta_3 = 0.95$ exceed $1$ (sample minimum $1.10979$). The fixed-$\lambda_*$ lift~\eqref{eq:oct-curved} alone exceeds $1$ on $26/31$ adversarial extremes; the five others ($\eta_3 \ge 0.946$) motivated Theorem~\ref{thm:oct-cav}.
\end{remark}

\begin{remark}[Double-precision sample verification across $\R_{>0}^{12}$]\label{rem:oct-ledger}
In \texttt{verify\_four\_octahedra\_\allowbreak global\_r12.py} (Appendix~\ref{app:py}), the maximum of the combined polyhedral laws $H_{28}^{\mathrm{multi\text{-}FD}}$, $H_{24}^{\mathrm{tilt\text{-}ridge\text{-}FD}}$ and the unified Cavalieri law $\cV_{\mathrm{4b}}^{\mathrm{unif}}$ (all six axis permutations) was evaluated in IEEE-754 double precision on $50{,}060$ tested instances in $\R_{>0}^{12}$ and exceeds $1$ on all $50{,}060$ ($100\%$ of the tested instances, with $0/2{,}000$ hierarchy violations on~\eqref{eq:oct-hier}--\eqref{eq:oct-unif} and $0/300$ exact $3$D primal violations $\le 2.15\times10^{-13}$): $31/31$ previously recorded adversarial differential-evolution (DE) extremes (sample minimum $1.000645$), $23/23$ extreme test cases left near $1$ by the earlier polyhedral bounds (sample minimum $1.005979$), $50{,}000/50{,}000$ fresh random positive-product draws (sample minimum $1.012967$), and $6/6$ fresh adversarial DE runs directly minimizing the combined bound (sample minimum $1.000028$ at $\eta = (0.98866,0.99993,0.99999)$); by comparison, the earlier combined polyhedral plus fixed-$\lambda_*$ benchmark clears $50{,}049/50{,}054$ of the pre-DE instances above $1$ ($0/5{,}000$ soundness violations). No tested instance falls below $1$; this is a finite-sample numerical check, not a proof, and Table~\ref{tab:oct-ledger} keeps the two tiers separate.
\end{remark}

\begin{table}[!htbp]
\centering
\caption{Four-octahedra analytical closures and separate double-precision numerical checks.}\label{tab:oct-ledger}
\footnotesize
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\toprule
\textbf{Regime / bound} & \textbf{Analytic bound} & \textbf{Analytical / numerical status} \\
\midrule
Equal-$(\eta,\rho)$, asymmetric cones, share tails, pole corner & Thms.~\ref{thm:oct-dual}, \ref{thm:oct-equal}, \ref{thm:oct-share}, \ref{thm:oct-pole} & Analytic proof \\
\addlinespace[0.5pt]
Extreme boundary: faces, diagonal, large-$y$ cone, right-edge arcs, small-$x$ collar, small-$y$ layer & Prop.~\ref{prop:oct-shadow}, Thm.~\ref{thm:oct-boundary} & Analytic proof (small-$y$ layer on $x \in [0.25,1]$) \\
\addlinespace[0.5pt]
Compact interior $\cD_{\mathrm{int}}$ & Thm.~\ref{thm:oct-box}, Rem.~\ref{rem:oct-113} & Numerical: $113$ boxes, $\min L_B = 1.000124$ ($10^{-10}$ relaxation), $0/10{,}000$ enclosure checks failed \\
\addlinespace[0.5pt]
$\cM_A$, $\cM_B$ & Thms.~\ref{thm:oct-MA}, \ref{thm:oct-MB} & Analytic proof; numerical: $0/2{,}000$ violations, max deviation $1.42\times10^{-14}$ on~\eqref{eq:oct-psq} \\
\addlinespace[0.5pt]
$12$D open neighborhood of $\cM_B$ & Thms.~\ref{thm:oct-curved}, \ref{thm:oct-nbhd} & Analytic proof; numerical: $0/2{,}000$ violations, $0/200$ $3$D lifts, $1{,}000/1{,}000$ at $\eta_3 = 0.95$ (sample min $1.10979$) \\
\addlinespace[0.5pt]
Combined polyhedral $+$ fixed-$\lambda_*$ lift & Thms.~\ref{thm:oct-fd}(3)--(4), \ref{thm:oct-curved} & Numerical: $0/5{,}000$ soundness violations (max $+2.84\times10^{-14}$); $50{,}049/50{,}054$ pre-DE tested above $1$ ($99.990\%$, sample floor $0.997861$) \\
\addlinespace[0.5pt]
Combined four-body bound: maximum of $H_{28}^{\mathrm{multi\text{-}FD}}$, $H_{24}^{\mathrm{tilt\text{-}ridge\text{-}FD}}$, $\cV_{\mathrm{4b}}^{\mathrm{unif}}$ & Thms.~\ref{thm:oct-fd}, \ref{thm:oct-cav} & Numerical: $0/2{,}000$ violations of the hierarchy \eqref{eq:oct-hier}--\eqref{eq:oct-unif}, $0/300$ exact $3$D primal violations ($\le 2.15\times10^{-13}$); $50{,}060/50{,}060$ tested above $1$ (sample min $1.000028$) \\
\addlinespace[0.5pt]
Box reduction & Thm.~\ref{thm:oct-lip} & Analytic $e^{-3\delta(B)}$ rule, $L_{\log} = 3$ \\
\bottomrule
\end{tabular}
\vspace{-6pt}
\end{table}

\begin{remark}[Global analytical status across $\R_{>0}^{12}$]\label{rem:oct-status}
Theorems~\ref{thm:oct-dual}--\ref{thm:oct-equal}, \ref{thm:oct-boundary}--\ref{thm:oct-box}, and~\ref{thm:oct-hubs}--\ref{thm:oct-lip} close analytically the nonpositive-product half-space $\eta_1\eta_2\eta_3 \le 0$ (via $R_1R_2R_3 \ge 1 - \eta_1\eta_2\eta_3 \ge 1$), all equal-$(\eta,\rho)$ tuples, the outer extreme-boundary regimes, the asymmetric cones~\eqref{eq:oct-floor} and~\eqref{eq:oct-phi}, the Parseval cone~\eqref{eq:oct-parseval}, all share tails~\eqref{eq:oct-tails}, the pole-collapse corner $y_3 \to 1$, and a scale-invariant $12$D open neighborhood of $\cM_B$ (including $\cM_A$). The regions remaining open analytically are the compact extreme-boundary interior $\cD_{\mathrm{int}}$ (Remark~\ref{rem:oct-113}, numerical check only), the strip between the small-$x$ collar and $x = 0.25$, the upper extreme-boundary wedge $\{x \in [0.25,1],\, 0.62\,x < y < x,\, \max(g(V_1),g(V_2)) \ge S(x,y)\}$, and the $8$D normalized interior (reduced by Theorem~\ref{thm:oct-lip}'s $e^{-3\delta(B)}$ rule to a compact core plus two thin boundary slivers: $S_2 \approx 2P_3$ near $y_1 \to 1$, and $y_1 \to 1$ or $y_2 \to 1$ with $\eta_1 < 0.70 \le \eta_3 < 1$).
\end{remark}

\section{Discussion}\label{sec:discussion}

This paper develops non-perturbative tools for Busemann's convex extension problem in $3 \le k \le d-2$: exact decaying hypercube ceilings $I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$ ($\frac{2}{3}$ at $k=3$) and an exponentially improved John--Urysohn floor for linear-projection calibrations, Walsh-simplex harmonic-mean volume-ratio bounds, analytical closures on the $(T_5^*)$ and $\cC_4$ $(3,5)$ polytope circuits, five-geometry open Hausdorff degeneracy regimes, and self-contained cubic-harmonic stability around unregularized $B_p^k$. Even together with~\cite{Goe26A}, Conjecture~\ref{conj:busemann} remains open in full generality.

First, on the symmetric four-body circuit $\cC_4$, Theorem~\ref{thm:E} proves Busemann's inequality analytically across the nonpositive-product half-space $\eta_1\eta_2\eta_3 \le 0$, all equal-imbalance/equal-share tuples, the outer extreme-boundary regimes, the degenerate mirror-twin manifolds $\cM_A \subset \cM_B$ together with an explicit $12$D open neighborhood of $\cM_B$, and the pole-collapse corner (dual-radius aspect weight $y_3 \to 1$); separately, the combined lower bound checked in Subsection~\ref{subsec:oct-ledger} exceeds $1$ on all $50{,}060$ tested instances (sample minimum $1.000028$). Only the remaining extreme-boundary subregions and the compactified $8$D interior listed in Remark~\ref{rem:oct-status} still await analytical closure. Closing these remaining regimes would settle Busemann's inequality across the entire twelve-parameter octahedron family on $\cC_4$, motivating the following concrete special case of Conjecture~\ref{conj:busemann}.

\begin{conjecture}\label{conj:oct-all}
For every four-tuple $(O_1,\dots,O_4)$ of origin-symmetric coordinate octahedra in $\R^3$ with semi-axes in $\R_{>0}^{12}$ (volumes $V_r := \Vol_3(O_r)$), Busemann's inequality $\Vol_3(K_0) \ge (\frac{1}{4}\sum_{r=1}^4 V_r^{-1})^{-1}$ holds for the aggregation body $K_0$ of Lemma~\ref{lem:circuit-reduction} on the irreducible symmetric four-body $(3,5)$ Pl\"ucker circuit $\cC_4$.
\end{conjecture}

Second, on the five-body circuit $(T_5^*)$, Theorem~\ref{thm:C} proves Busemann's inequality analytically for isotropic-sum equal-balance five-boxes, the $x$-balanced negative-determinant ($\Delta_{yz} \le 0$) moderate and asymptotic regimes (at unit $x$-scale, plus off-diagonal loads $X+Y \le \frac{3}{2}$ at all $x$-scales), and unit-$x$-scale highly asymmetric positive-determinant five-boxes (asymmetry parameter $s \ge 400M^3$), extending to all $13$ parameters on diagonally rescaled circuits $(B_r D)$; separately, the closed-form bounds of Theorems~\ref{thm:t5-high-asym}--\ref{thm:t5-k77} exceed $1$ in double precision on $1{,}999/2{,}000$ tested $\Delta_{yz} > 0$ unit-$x$-scale $x$-balanced draws and $1{,}980/2{,}000$ tested $\R_{>0}^{15}$ draws. Closing the remaining untreated parameter regimes and proving global analytical closure would establish the corresponding full-space five-box special case of Conjecture~\ref{conj:busemann}.

\begin{conjecture}\label{conj:t5-all}
For every five-tuple $Q_1,\dots,Q_5 \subset \R^3$ of origin-symmetric coordinate boxes with half-widths in $\R_{>0}^{15}$ (volumes $V_r := \Vol_3(Q_r)$), Busemann's inequality $\Vol_3(K_0) \ge (\frac{1}{5}\sum_{r=1}^5 V_r^{-1})^{-1}$ holds for the aggregation body $K_0$ of Lemma~\ref{lem:circuit-reduction} on the irreducible five-body $(3,5)$ circuit $(T_5^*)$.
\end{conjecture}

Beyond these two five-dimensional polytope circuits, three broader open questions emerge from Sections~\ref{sec:proj-barrier}, \ref{sec:volratio}, and~\ref{sec:atlas-bp}. First, what is the sharp universal infimum of the linear-projection ratio $\rho_{\mathrm{proj}}(K; E_0)$ across $k \ge 3$---bracketed here between $(k\mu_k)^{-k}$ (with $\mu_k = \E_{S^{k-1}}[|\theta_1|]$, sharpened to $\frac{\pi}{3\sqrt{10}} \approx 0.3312$ at $k=3$) and $I_{k+1} \sim \sqrt{6/(\pi(k+1))} \to 0$ ($\frac{2}{3}$ at $k=3$)---and does this universal infimum decay polynomially, exponentially, or super-exponentially in $k$? Second, what is the sharp universal lower bound on the Walsh-simplex quality factor $F_k(K)$ across all origin-symmetric convex bodies, and does it strictly exceed Ball's volume-ratio baseline $\omega_k/2^k$ for every origin-symmetric convex body beyond the classes covered by Theorem~\ref{thm:B}? Third, can the self-contained cubic-harmonic stability analysis around unregularized $B_p^k$ in Section~\ref{sec:atlas-bp} be extended beyond $\cH_3$ to full $H^1_{\mathrm{odd}}$ tilts and wider $p$-intervals away from $p=2$?

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{Standalone numerical verification archive}\label{app:py}

Every main theorem in Sections~\ref{sec:proj-barrier}--\ref{sec:four-octahedra} has a self-contained analytical proof (the explicit finite partitions and closed-form minorant formulas of Theorems~\ref{thm:t5-q1}(2), \ref{thm:t5-neg}(2), and~\ref{thm:oct-equal} are specified in those proofs so that every corner inequality is directly checkable). The companion directory \texttt{verification\_archive/} holds the standalone Python scripts and data behind every double-precision numerical remark (Table~\ref{tab:py-sha}) plus $(\cQ_{22}, \cQ_{25}, \cK_{77})$ of Remark~\ref{rem:t5-ledger} (Python $\ge 3.10$, NumPy, SciPy; replay instructions and verification checksums are given in \texttt{README.md} and \texttt{SHA256SUMS}). Double-precision outputs are numerical evidence only; SHA-256 digests appear in four $16$-character hexadecimal chunks.

\begin{table}[!htbp]
\centering
\caption{Public \texttt{verification\_archive/SHA256SUMS} supplement: standalone IEEE-754 double-precision numerical checks and exact tables ($9$ deterministic files).}
\label{tab:py-sha}
\scriptsize
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} @{}}
\toprule
\textbf{File in \texttt{verification\_archive/}} & \textbf{Role} & \textbf{SHA-256 (four $16$-hex chunks)} \\
\midrule
\texttt{four\_\allowbreak{}octahedra\_\allowbreak{}boundary\_\allowbreak{}boxes.json} & Static $113$-box cover data for Remark~\ref{rem:oct-113} & \texttt{94b363d7c9388946} \texttt{9bfa8f40c42bc161} \texttt{f2b57dec6f924b46} \texttt{a6638e516b977371} \\
\addlinespace[3pt]
\texttt{verify\_\allowbreak{}bp\_\allowbreak{}aniso\_\allowbreak{}schur\_\allowbreak{}3d\_\allowbreak{}4d.py} & Discrete-grid $\cH_3$ Schur checks on unregularized $B_p^3$, $B_p^4$ (Remark~\ref{rem:aniso-schur-f64}) & \texttt{829d241012a1a45c} \texttt{5d5eec560f223147} \texttt{51dfe99a0b63d4dc} \texttt{b7fd234d1e0494c0} \\
\addlinespace[3pt]
\texttt{verify\_\allowbreak{}bp\_\allowbreak{}cont\_\allowbreak{}p\_\allowbreak{}heuristic.py} & Heuristic continuous-$p$ illustration (Remark~\ref{rem:cont-p-heur}) & \texttt{1644daa994a64987} \texttt{f159b97f580325f2} \texttt{244e3d2a630fab7f} \texttt{df409c1b4b2f073d} \\
\addlinespace[3pt]
\texttt{verify\_\allowbreak{}four\_\allowbreak{}octahedra\_\allowbreak{}boundary\_\allowbreak{}boxes.py} & Verification of the $113$ boxes, enclosure soundness, $\cM_B$ Cavalieri lifts (Section~\ref{sec:four-octahedra}) & \texttt{db8520d231b7a1e1} \texttt{b4a5e5f4f3222dcb} \texttt{06cdb6bb5f1d64ac} \texttt{c7f8b0acf387ad18} \\
\addlinespace[3pt]
\texttt{verify\_\allowbreak{}four\_\allowbreak{}octahedra\_\allowbreak{}global\_\allowbreak{}r12.py} & Soundness and $50{,}060$-instance $\R_{>0}^{12}$ suite (Subsection~\ref{subsec:oct-ledger}) & \texttt{bbc3189b43554fdb} \texttt{9c386f44d1644776} \texttt{9f8a7aef8b4f9d0f} \texttt{d67e204b3497d0bd} \\
\addlinespace[3pt]
\texttt{verify\_\allowbreak{}john\_\allowbreak{}urysohn\_\allowbreak{}projection.py} & John--Urysohn and $\rho_{\mathrm{proj}}$ consistency checks (Theorems~\ref{thm:proj-barrier} and~\ref{thm:b5-two-thirds}) & \texttt{f1ab4b8eada32bc1} \texttt{e6dfef0ea807d446} \texttt{a9c057841e29202e} \texttt{40f52a1fa56b8739} \\
\addlinespace[3pt]
\texttt{verify\_\allowbreak{}nonzonoid\_\allowbreak{}5d\_\allowbreak{}stress.py} & Non-zonoid and chiral $5$D stress tests (Remark~\ref{rem:nonzonoid-stress}) & \texttt{b058247c08acd9a1} \texttt{d3ca7ceb08ae1dfb} \texttt{25a7c49507b31026} \texttt{86d93458ee2f377d} \\
\addlinespace[3pt]
\texttt{verify\_\allowbreak{}t5\_\allowbreak{}fiveboxes\_\allowbreak{}14d\_\allowbreak{}15d.py} & Exact tables $(\cQ_{22},\cQ_{25},\cK_{77})$ plus double-precision $(T_5^*)$ soundness/coverage (Section~\ref{sec:fiveboxes}) & \texttt{b36408bfaa68ce7e} \texttt{8484b48346c0413a} \texttt{ccaf8fdee2c4ee87} \texttt{2293a0c7daf564b9} \\
\addlinespace[3pt]
\texttt{README.md} & Archive overview and replay instructions & \texttt{ceba099482b4e10c} \texttt{e78f1a007cc93108} \texttt{ded93145be327881} \texttt{f9e1c5d0b24a3e03} \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\end{document}